\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyhdr}
\usepackage[hidelinks,bookmarksnumbered,pdftitle={Signed intersections and the margin of an antipodal cover},pdfauthor={Atsuo Sadahiro}]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}
\newcommand{\F}{\mathbb F_2}
\newcommand{\R}{\mathbb R}
\begin{document}
\begin{center}
{\LARGE Signed intersections and the margin of\\[4pt] an antipodal cover}\\[10pt]
Atsuo Sadahiro \quad $\cdot$ \quad 1 January 2027 $\cdot$ Version 2
\end{center}
\begin{abstract}
For a family of compact convex sets, how many signed intersections certify its worst-direction margin? We express the margin as a maximum bottleneck over binary cycles and, dually, a minimum over cochains. We characterize equality in the known lower bound $2^{d-1}$ for certificate size and determine the next size. For five inputs in three dimensions the sharp maximum shortest size is eight for points and fourteen for compact convex sets. Congruent segments attain fourteen. For parallel segments with prescribed lengths the maximum is eight, ten or twelve according to whether the largest length multiplicity is five, four or at most three.

Our main quantitative result concerns a unique optimal support of size twelve. Write $t$ for the ratio of longest to shortest length minus one, and $R$ for the largest center norm. As $t$ decreases to zero, the supremum of the margin divided by $R$ is asymptotic to $t/2$. We determine the limiting shape of maximizing sequences and derive a sharp second-order length constraint for translations of one segment in a specified family. Several finite classifications and interval certificates use exact computation.
\end{abstract}

\section*{Introduction}\addcontentsline{toc}{section}{Introduction}
Project five segments onto a line through the origin. For each segment measure the distance of its projected interval from zero, with distance zero if the interval contains zero. Take the largest of the five distances, then minimize over lines. The resulting margin $M$ is defined by a continuum of directions. We ask how much finite information determines it.

A record uses three distinct labels and a sign on each. Reflect each negatively signed segment through the origin and measure the distance to the convex hull of the three resulting segments. Simultaneous reversal does not change this weight. A collection of records detects if every signed edge occurs evenly and an odd number of triples have alternating signs in label order. The least weight in such a collection is a lower bound for $M$. \hyperref[th:1]{Theorem 1} shows that the best lower bound equals $M$ and gives a dual certificate for the upper bound.

For a simple example, take the three coordinate unit vectors in $\R^3$ as point inputs. At least one coordinate of a unit direction has absolute value at least $1/\sqrt3$, and the direction $(1,1,1)/\sqrt3$ attains this bound. The four sign classes of the triple form a detecting collection. Each signed triangle has its closest point at the centroid, of norm $1/\sqrt3$. Thus four finite records certify the same answer.

The distinction between existence and uniqueness matters even when the lengths are almost equal. Four optimal twelve-face supports can coexist with bounded centers. Requiring uniqueness changes the scale of the margin. At a fixed margin the price of uniqueness can be read as a lower bound on how far a center must move from the origin.
\newpage
\section*{Main results}\addcontentsline{toc}{section}{Main results}
\paragraph{Certificate size.}
The size of a shortest optimal certificate counts the fewest faces among detecting supports whose least weight equals the margin. An inclusion-minimal detecting support may be longer. Theorems 2 and 3 characterize the first size and the gap above it. Theorems 13 and 14 give the sharp maximum of fourteen for five convex sets in space and an example with congruent segments.

For five parallel segments of prescribed positive lengths, let $\mu$ be the largest number of equal lengths. With positive margin and freely varying centers, Theorems 18 and 19 give
\[
\begin{array}{c|l|c}
 \mu&\text{possible shortest sizes}&\text{unique twelve possible}\\ \hline
 5&4,6,8&\text{no}\\
 4&4,6,8,10&\text{no}\\
 1,2,3&4,6,8,10,12&\text{yes}
\end{array}
\]
For example, changing one of five equal lengths permits ten. Changing two to a second common length permits twelve, however small the difference.

\paragraph{The sharp unrestricted asymptotic.}
Write the segments as $c_i+[-h_i,h_i]u$ with $\|u\|=1$. Set $R=\max_i\|c_i\|$ and $t=\max_i h_i/\min_i h_i-1$. At each exact spread $t>0$ take the supremum over all lengths and placements for which the optimal detecting support is unique and has twelve faces. Then
\[
 \boxed{\displaystyle F(t)=\sup\frac{M}{R}=\frac{t}{2}+o(t)
                 \qquad(t\downarrow0).}
\]
\hyperref[th:51]{Theorem 51} imposes no center bound, no choice of support and no positive lower bound on $M$. It concerns the supremum over inputs at a given spread. The table above instead holds for each prescribed length list.

\hyperref[sec:41]{Section 41} gives the matching construction. For the upper bound, \hyperref[th:50]{Theorem 50} reduces any possible excess to two finite pairs and one escaping center. \hyperref[th:44]{Theorem 44} bounds the coefficient in that limiting geometry. The key comparison is between the separation forced by opposite signs on the distant segment and the curvature of the threshold curves of the four bounded segments. Excess separation would create a shorter certificate. This order also provides a short route through the proof for readers interested primarily in the asymptotic.
\newpage
\section*{Equality and its scope}\addcontentsline{toc}{section}{Equality and its scope}
\paragraph{Geometry of maximizing sequences.}
Suppose $M/(tR)\to1/2$ in the class defining $F$. Normalize the shortest half-length to one. After rotations, sign changes and permutations, \hyperref[app:E]{Appendix E} gives
\[
 \begin{aligned}
 c_1,c_2&\to(\sqrt2,0,0),&c_3,c_4&\to(0,\sqrt2,2),\\
 tc_5&\to(0,0,2),&M&\to1,\qquad tR\to2 .
 \end{aligned}
\]
The choices of symmetries may depend on the index. The finite pairs have orthogonal horizontal directions. The fifth center escapes along the common axis. \hyperref[app:F]{Appendix F} shows that the length difference within the pair at height zero accounts asymptotically for the full spread.

\paragraph{A constrained length problem.}
For the next question normalize the shortest \emph{full} length to one. In the construction of \hyperref[sec:41]{Section 41} keep segments 1, 2, 4 and 5 fixed at each $t$. Let segment 3 have length $1+\alpha t$, $0\le\alpha\le1$, and allow its translation to vary. Require the same twelve faces $J$ of \hyperref[sec:41]{Section 41} to remain uniquely optimal and the third center to be $O(1/t)$. Put $p=t^{1/3}$. Appendices I and J give the necessary bound
\[
 \alpha\ \ge\ \frac12+\frac{427}{1024}p+
                   \frac{1367}{384}p^2-O(p^3).
\]
\hyperref[app:I]{Appendix I} constructs examples matching both corrections. The fraction $1/2$ here describes the length difference of a designated pair relative to the total difference. Its scope is narrower than that of the constant in \hyperref[th:51]{Theorem 51}. The argument leaves open the effect of changing the support or moving several segments together.

\paragraph{Units.}
The ratio $M/R$ and the spread $t$ are invariant under common dilation. To pass from the first normalization above to the second, divide centers, lengths, $M$ and $R$ by two. In the polynomial tests the doubled coordinates of \hyperref[sec:41]{Section 41} multiply the physical coordinates by two after a horizontal rotation. The construction there uses a tilted increment direction whose norm tends to one. Exact normalization divides all coordinates by the same direction norm.
\newpage
\section*{Prior work and guide to the results}\addcontentsline{toc}{section}{Prior work and guide to the results}
Alternating signs in antipodal labellings occur in Fan's generalization of Tucker's lemma \cite{Fan}. Prescott and Su give a constructive approach using a flag of hemispheres \cite{PS}. Here the signed simplices record intersections of variable threshold sets. We evaluate an ordered cup product on their quotient and use the threshold to connect that evaluation to a metric quantity. We use the ordered cup product of \cite[Section 3.2]{Hatcher}.

The numerical lower bound in Theorem 2 follows from Avvakumov and Karasev \cite[Corollary 1.2 of the preprint]{AK}. Apply it to the quotient generated by the support, with $n=d-1$. Distinct labels within a face make its closed simplex embedded and hence contractible. Freely adjoining degeneracies preserves the realization and the nondegenerate face count. Use the same covering class in all $n$ factors. Its product pairs to one with the detecting cycle by Section 2. The earlier bound of B\'ar\'any and Lov\'asz \cite[Corollary 3]{BL} concerns facets of centrally symmetric simplicial polytopes. Section 3 gives a switching proof that also identifies every equality case within our signed model. The subsequent questions concern gaps, support types and attainment for prescribed geometric inputs.

\paragraph{Three routes through the paper.}
Sections 1--5 give the two formulas and the first gap. Sections 6--13 study larger inclusion-minimal supports and the restrictions imposed by point inputs. In particular, inclusion-minimality is a property of a support, while shortest optimality compares different supports for the same input.

For the geometric classification, Sections 14--17 treat general convex inputs and congruent segments. Sections 18--22 treat parallel segments. \hyperref[th:18]{Theorem 18} gives the full spectrum for prescribed lengths and \hyperref[th:19]{Theorem 19} gives the uniqueness criterion. The classification allows the centers to vary without a prescribed bound.

For the asymptotic problem, Sections 23--27 develop the disk geometry. Theorem 20 corrects the bounded-center argument. Sections 28--34 establish finite estimates and the linear order. Sections 35--41 develop the lower construction and the crossing test. Sections 42--46 analyze finite limiting pairs. Sections 47--49 exclude degeneracies and prove the sharp coefficient. Appendices A--D supply local exclusions and checks. Appendix E handles limiting equality. Appendices F--J study length constraints and competing supports. The companion manuscript \cite{P5} addresses the bounded-center exclusion. The argument for Theorem 51 is given here.

\paragraph{Correction to the first version.}
The dimension argument in \hyperref[sec:23]{Section 23} previously omitted a label represented by just one interior sign. We now use the three labels that are not doubled as a basis. The argument through \hyperref[th:20]{Theorem 20} is independent of the companion paper. \hyperref[sec:24]{Section 24} specifies the additional hypothesis for the remaining steps.

\paragraph{Computation.}
Several exclusions depend on finite enumerations. The accompanying source archive includes the Python scripts and data in the directory \texttt{anc/}. Reproduction instructions and the distinction between finite checks and analytic arguments appear at the end of the paper.

\newpage
{\small
\makeatletter
\renewcommand*\l@section[2]{\addpenalty{-50}\vskip 3.6pt\relax
  \@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents}
\clearpage
\section{Two finite formulas}\label{sec:1}
Let $m\ge d\ge2$ and let $E_i\subset\R^d$ be nonempty compact convex sets. Define
\[
 L=\min_{\|v\|=1}\max_{i,\epsilon=\pm1}\min_{z\in E_i}\langle v,\epsilon z\rangle,
 \qquad M=\max(0,L).
\]
A face $f$ consists of $d$ distinct increasing labels and a sign on each, modulo simultaneous reversal. Its ridges are obtained by removing one signed label, again modulo reversal. Let $B$ be the ridge versus face incidence matrix over $\F$, and $a_f$ the indicator that consecutive signs alternate. Set
\[
 w_f=\operatorname{dist}\big(0,\operatorname{conv}\bigcup_{i\in f}\epsilon_i E_i\big).
\]
Here and below index membership ignores the sign when the sign is written separately.
\begin{thm}\label{th:1}
With $a$ a column, the following equalities hold:
\[
 M=\max_{Bx=0,\ a^Tx=1}\ \min_{x_f=1}w_f
  =\min_y\ \max_{(a+B^Ty)_f=1}w_f .
\]
\end{thm}
The full sign family on any fixed $d$ labels is feasible since every ridge occurs twice and exactly one class alternates. Thus both extrema have nonempty supports. The second formula bounds the margin from above using only the weights marked by one cochain. For $d=3$ the alternating indicator is the product of the two consecutive sign-change bits.

\paragraph{Local test.}
Fix $t\ge0$. On the sphere let $U_i^\epsilon$ consist of directions for which $\min_{z\in E_i}\langle v,\epsilon z\rangle>t$. Opposite sets are disjoint. A signed intersection exists exactly when $w_f>t$. Indeed the nearest point $p$ of the convex hull, if nonzero, gives the direction $p/\|p\|$ by the projection inequality. Conversely a common direction bounds the distance strictly above $t$ by compactness. This argument includes tangency as a failed strict test.

\section{Proof of Theorem 1}\label{sec:2}
Let $N$ be the nerve of the nonempty signed sets at level $t$, with both signs retained. Thus each simplex records a nonempty intersection. Reversal acts freely and no simplex contains both signs of one label. The quotient $Q$ has ordered simplices with possibly multiple faces on the same vertex set. In its simplicial chain complex the boundary in degree $d-1$ is $B$ restricted to present columns, with unused rows harmless.

On each edge of $Q$ record the bit $b$ for different endpoint signs. Triangle sums vanish. The class of $b$ classifies the double cover $|N|\to Q$: lifting an edge changes the chosen positive vertex sheet precisely by this bit. By the ordered cup product, $b^{\smile(d-1)}$ is represented by $a$ on the present faces. Over a field this class is nonzero exactly when it evaluates to one on some cycle, equivalently when $a$ on those faces is outside the row space of the restricted boundary.

If the sphere is covered, a partition of unity gives an equivariant map $S^{d-1}\to |N|$. Explicitly normalize the positive parts of the signed scores minus $t$ by their sum. The quotient map pulls $b$ back to the generator on $\R P^{d-1}$, whose $(d-1)$st power is nonzero.

If a point $u$ is missed, so is $-u$. For each nonempty simplex choose a witness direction in the intersection, antipodally on opposite simplices. Map vertices of the barycentric subdivision to these witnesses. Along a chain all witnesses belong to a common signed set from the smallest simplex. Every convex combination has signed score strictly above $t$, hence is nonzero. Normalization preserves membership since $t\ge0$. This gives an equivariant map into the sphere missing $\pm u$. Orthogonal projection onto $u^\perp$ and normalization now give an equivariant map to $S^{d-2}$. Thus $b$ comes from $\R P^{d-2}$ and its $(d-1)$st power vanishes. For $d=2$ the target quotient is a point and the cover class is zero.

Here $H^*(\R P^n;\F)=\F[h]/(h^{n+1})$ with $|h|=1$ for $n\ge1$ \cite[Theorem 3.19]{Hatcher}. In both directions the equivariant map identifies the source double cover with the pullback of the target cover. Indeed it gives a bijection on each two-point fiber and is an isomorphism in local covering charts. This justifies the pullback of the covering class. Together the two maps show that $M>t$ exactly when a detecting cycle survives on columns of weight greater than $t$. Such a cycle fails to exist exactly when some $y$ cancels $a$ on those columns. More explicitly, the annihilator of the restricted kernel is the restricted row space. If detection fails, extend a solution on the retained columns by using the same ridge coefficients on the full matrix. The cochain then has no marked weight above $t$. Conversely, such a cochain pairs to zero with every retained cycle. Thus the two nonnegative extrema and $M$ have identical strict upper-level tests for every $t\ge0$, including when $M=0$.\hfill$\square$

\paragraph{Cost of deleting intersection records.}
For any retained family $H$ and nonnegative costs $c_f$, the cheapest deletion destroying all detecting cycles costs
\[
 \min_y\sum_{f\in H} c_f\, [ (a+B^Ty)_f=1 ].
\]
Indeed a deletion succeeds precisely when a row combination matches $a$ on the remainder. This concerns records. Geometric changes to a label can affect many records simultaneously.

\section{How small can a certificate be?}\label{sec:3}
\begin{thm}\label{th:2}
Every detecting cycle has at least $2^{d-1}$ faces. Equality holds exactly for the complete sign family on a single set of $d$ labels. If $d$ is odd every larger support has at least $2^{d-1}+2$ faces.
\end{thm}
\begin{proof}
Independently reverse each label with probability one half. The resulting edge bit differs from $b$ by the coboundary of the reversal bits, so the evaluation of the cup power is unchanged. This argument takes place on the abstract signed complex generated by the support, regardless of which switched faces occur geometrically. Thus the number of alternating faces after every switch is odd. Each face alternates with probability $2^{1-d}$. Taking expectations proves the bound.

Equality forces exactly one alternating face for every switch. Two supported faces sharing a signed ridge cannot have different label sets. To see this, we may choose the total order before averaging. The ordered simplicial cup product for any order induces the same cohomological product on the realization. The latter follows by lifting the ordered face maps to singular simplices, which give the usual simplicial to singular cohomology isomorphism and preserve the front and back face formula. Over $\F$ both orders identify the same cellular cycle. Thus we can order the shared labels first and both extra labels last, then switch the common signs to alternate and choose the two extra signs independently to continue the pattern. Both faces alternate, a contradiction.

Every ridge must occur again by parity. Within a fixed label set its only other extension flips the missing sign. Closure under all single flips gives the complete family, exhausting the bound. Finally summing boundary rows shows $d|\operatorname{supp}x|$ is even.
\end{proof}
\paragraph{Consequence.}
For $M>0$ an optimal cycle of minimum possible size $2^{d-1}$ exists precisely when some $d$ labels alone attain $M$. Apply \hyperref[th:1]{Theorem 1} to those labels and use the ridge argument, since on $d$ labels every nonzero cycle is full. Coordinate points $E_i=\{e_i\}$ attain $M=1/\sqrt d$ and show sharpness.

\paragraph{Exact checks.}
For point sets $E_i=\{z_i\}$, $M^{-1}$ is the largest norm on $\{x:|z_i^Tx|\le1\}$ when bounded. The script enumerates vertices and compares squared margins with binary elimination in decreasing weight order. All 67 cases in dimensions 2 through 4 agree, including a rank deficient case. For 12 additional segment cases take $E_i=e_i+[-r,r]e_{i+1}$ cyclically. The score is $\max_i(|v_i|-r|v_{i+1}|)$. A largest coordinate gives the lower bound for $r\le1$, and equal coordinates yield $M=(1-r)_+/\sqrt d$ for all $r\ge0$. All 12 agree.

\section{The second support size}\label{sec:4}
Write $q_d=2^{d-1}$. All counts are modulo simultaneous reversal. A full block consists of all sign classes on one set of $d$ labels.
\begin{thm}\label{th:3}
For $m\ge d+1$ the two smallest distinct sizes of detecting cycles are
\[
                 q_d\quad\text{and}\quad q_d+d-1.
\]
For $d\ge4$ every cycle of the second size is obtained from a full block by replacing one face by the $d$ cones over its ridges with a common new signed label. For $m=d$ only the full block occurs.
\end{thm}
\begin{proof}
The proposed replacement adds the boundary of a signed simplex on $d+1$ labels over $\F$. It preserves detection since the cup power is a cocycle on the entire abstract complex. Exactly one face cancels. The lower bound follows for $d=2$ by integrality and for $d=3$ by \hyperref[th:2]{Theorem 2}.

Suppose $d\ge4$ and the result on sizes holds one dimension lower. Consider a detecting cycle $X$ of size $n\le q_d+d-1$. Switch label signs independently and uniformly, transporting $X$ along the switches. For each face with opposite first two signs keep its tail obtained by deleting the first label. Add tails modulo two to form $Y$. This is the cap product with the edge cocycle $b$. Explicitly, deleting a vertex beyond the first two commutes with this operation, and the remaining boundary terms agree by $b_{01}+b_{12}=b_{02}$. Thus $Y$ is a cycle. Evaluating the shorter alternating indicator on $Y$ counts exactly the alternating faces of the switched $X$ modulo two, so $Y$ detects.

Before cancellation each face contributes with probability $1/2$. Some switch therefore gives
\[
 |Y|\le n/2\le q_{d-1}+(d-1)/2 < q_{d-1}+d-2.
\]
By induction and \hyperref[th:2]{Theorem 2} this $Y$ is a full block on a set $T$ of $d-1$ labels. Switch back. Every signed class on $T$ occurs as a ridge of $X$, with even positive multiplicity. Hence at least $2q_{d-1}=q_d$ faces contain $T$.

If every face contains $T$, deleting any label in $T$ forces the opposite sign extension with the same outside label. Indeed no other extension contains $T$. These flips generate a full block for each outside label used. Two blocks exceed the budget. Otherwise a face missing part of $T$ has at least $d-2$ ridges that cannot be extended to contain $T$: if just one label is missing only deletion of one of its two outsiders could help. Each such ridge requires a different companion outside the family containing $T$. Two distinct faces cannot share two signed ridges for $d\ge3$, since the signs agree up to reversal on their nonempty overlap. Thus at least $d-1$ further faces are required.
\end{proof}

\subsection*{Rigidity at the second size}
To finish the classification in \hyperref[th:3]{Theorem 3}, assume $d\ge4$ and equality at the second size. There are exactly $d-1$ exceptional faces missing part of $T$. Each misses exactly one label, since missing two would require $d$ companions. Start with one such face missing $i\in T$ and having outsiders $u,v$. Deleting each $j\in T\setminus\{i\}$ forces a different exceptional companion. That companion must add $i$: adding a new outsider would leave two missing labels. Adding $j$ with reversed sign is also impossible, as detailed below.

Indeed, if two exceptions miss the same $i$ and differ by a flip of $j$, take $k\in T\setminus\{i,j\}$. The companion forced by deleting $k$ from the first face must share a ridge with the second, because each exception needs all the others as neighbors. Orient all signs by $u$. The companion retains the original $j$ and either omits $k$ or reverses it. Thus it differs from the second at both positions, and cannot share a signed ridge. Here a ridge omitting $u$ cannot repair the disagreement, since $v$ also fixes the orientation.

Consequently the exceptions are indexed by their distinct missing labels. All have the same outsiders and consistent signs, by pairwise ridge agreement with $u$ fixed. They are exactly the facets deleting a member of $T$ from one signed simplex on $T\cup\{u,v\}$. Toggle its entire boundary. The resulting detecting cycle has only faces containing $T$ and at most $q_d+2<2q_d$ faces. The block argument forces a single full block. Exactly one of the two remaining facets of the simplex belonged to that block, proving the claimed replacement.\hfill$\square$

\subsection*{The small dimensions}
In dimension two the three edges form a triangle with odd sign-change sum. In dimension three a six-face detecting cycle has at most four labels. Indeed it has no proper nonzero subcycle: one part would detect and require four faces, while even a nondetecting nonzero cycle needs four by the distinct-ridge argument. The supported quotient complex consisting of those triangles and their faces is connected, with second Betti number one and first Betti number at least one since $b^2$ evaluates nontrivially. Its Euler characteristic is at most one. With at most nine edges this gives $V\le1+9-6=4$.

On four fixed labels binary elimination gives 48 six-face supports. Of these 32 arise from the replacement above. The other 16 arise by choosing one apex label and a signed triangle of odd sign-change sum on the other three, then extending each edge by both signs of the apex. The included enumeration constructs both families and checks their disjoint union against the count. This part of the classification uses finite computation.

\section{Realization at the optimal margin}\label{sec:5}
\begin{thm}\label{th:4}
For each $d\ge2$ there are $d+1$ singleton inputs for which the smallest certificate attaining the optimal margin has exactly $q_d+d-1$ faces.
\end{thm}
\begin{proof}
Choose an invertible matrix $A$ with $A^TA=I+\mathbf1\mathbf1^T$. Write $x=Ay$ and take the point inputs $A^{-T}e_i$ and $A^{-T}\mathbf1/(d-1)$. Their polar constraints in $y$ are
\[
 |y_i|\le1,\quad |\textstyle\sum_i y_i|\le d-1,\qquad
 \|x\|^2=\textstyle\sum_i y_i^2+(\sum_i y_i)^2 .
\]
The last slab removes the two constant-sign corners of the cube. Its new vertices are permutations of $(0,1,\ldots,1)$ and their negatives: a vertex on a cutting plane needs at least $d-1$ active coordinate constraints. The surviving cube vertices have squared norm at most $d+(d-2)^2\le d(d-1)$, and the new vertices attain $d(d-1)$. Thus $M=1/\sqrt{d(d-1)}$.

At each vertex the active signed points have inner product one with $x$. Their convex hull has distance at least $1/\|x\|\ge M$ from zero. Modulo reversal the active faces are the full coordinate block with its all-positive face replaced by the $d$ faces using the positive slab label and all but one positive coordinate. They provide the required certificate.

Omitting the slab allows $y=\mathbf1$. Omitting coordinate $i$ allows $y_i=2d-2$ and every other coordinate equal to $-1$. Both have squared norm strictly above $d(d-1)$. Every $d$-label subsystem therefore has smaller margin. Theorems 2 and 3 exclude all smaller optimal certificates.
\end{proof}

\paragraph{Reproduction and scope.}
Run \texttt{python gap.py} for the complete binary spectra on $d+1$ labels for $d=2,3,4$ and integer checks of the constructed supports and vertices through $d=12$. The numbers of detecting cycles in these three spectra are $8,128,32768$ respectively. The counts at the second size are $4,48,80$. Run \texttt{python check.py} for the earlier 79 tests. The general proofs do not rely on sampling. The four-label classification uses the enumeration.

\section{The third size and the role of redundancy}\label{sec:6}
Call a detecting cycle irreducible if no proper subset detects. Equivalently it contains no nonempty proper cycle: if the latter has even evaluation, remove it. Every certificate of smallest size at a fixed threshold is irreducible.
\begin{thm}\label{th:5}
Let $d\ge4$, $m\ge d+1$ and $q=2^{d-1}$. The third distinct size of an irreducible detecting cycle is
\[
                     q+2d-4 .
\]
For all detecting cycles the third distinct size is
\[
 \begin{cases}
 q+2d-4 & m=d+1,\\
 q+\min(2d-4,d+1) & m\ge d+2.
 \end{cases}
\]
Below $q+2d-4$ the only possibilities are a full block, a one-face replacement, and a full block plus a face-disjoint simplex boundary. This last possibility requires $d\ge6$ and $m\ge d+2$ in the strict range.
\end{thm}

\paragraph{A small-cycle lemma.}
In an ordinary simplicial complex a nonempty binary cycle of $k$-element faces, $k\ge2$, with fewer than $2k$ faces is the boundary on $k+1$ vertices. Indeed any face needs $k$ distinct neighbors. Take two neighbors sharing $k-1$ vertices and let $U$ be their union. If $r$ faces lie in $U$, the included and omitted facets of $U$ give $r(k+1-r)$ different ridges with odd internal incidence. Each external face can cover at most one since it contains at most $k-1$ vertices of $U$. For $2\le r\le k$ the total is at least $r(k+2-r)\ge2k$. Otherwise the entire boundary is present. Subtracting it leaves too few faces for another nonempty cycle.

\paragraph{Finding a common set of labels.}
Let $X$ detect and have size $n<q+2d-4$. The switching and cap argument of \hyperref[th:3]{Theorem 3} gives a detecting tail cycle with size at most
\[
               n/2 < 2^{d-2}+d-2.
\]
By \hyperref[th:3]{Theorem 3} in dimension $d-1$ this is a full block. As before, at least $q$ faces contain the same $d-1$ labels $T$. Call all other faces exceptional. Their number $e$ satisfies $e<2(d-2)$. Each has at least two outside labels. If there are none, the block argument gives one full block since $n<2q$.

\subsection*{Local classification below the cutoff}
Choose two outsiders in one exceptional face and fix their relative sign. Denote the resulting signed pair by $P$. Orient each face containing $P$ to agree with the chosen representatives. Deleting $P$ gives an ordinary cycle on signed vertices: every residual ridge has even incidence because its union with $P$ is a ridge of $X$. There is no reversal ambiguity once $P$ is fixed. All its faces came from exceptions. The lemma with $k=d-2$ forces the link to be a simplex boundary on $d-1$ signed vertices. These have distinct labels since any two occur together in a link face. Consequently the faces containing $P$ are exactly the facets containing $P$ of one signed simplex $U$ on $d+1$ labels.

\paragraph{If a face has three outsiders.}
Take three of them $u,v,w$ with signs chosen on that face. The simplex obtained for $uv$ contains $w$. The $d-2$ facets of this simplex containing the triple are present and their union recovers the entire simplex, as $d-2\ge2$. Applying the link argument to $uw$ and $vw$ therefore gives the very same simplex, with signs aligned on the triple. Every facet contains at least one of the three pairs. Hence the whole boundary occurs, entirely among the exceptions. Remove it. The remaining detecting cycle still has the same faces containing $T$ and fewer than $d-1$ exceptions. The companion argument of \hyperref[th:3]{Theorem 3} rules out any remaining exception. The result is a full block, and the removed boundary was face-disjoint from it.

\paragraph{If each exception has exactly two outsiders.}
The signed pairs partition the exceptions, each group having size $d-1$. Only one group fits. The simplex $U$ consists of that pair and the labels of $T$: any further outsider would occur in a facet containing the pair. Toggle the boundary of $U$. All exceptions disappear and at most two other faces are added. The resulting size is at most $q+2<2q$, so the result is one full block.

\paragraph{Consequences.}
A signed simplex boundary and a full block share either one face or none. The former yields the replacement of \hyperref[th:3]{Theorem 3}. The latter gives size $q+d+1$ and contains the original block. Face-disjointness requires at least $d+2$ labels, since on $d+1$ labels the boundary uses every unsigned $d$-subset. Conversely take the block on $1,\ldots,d$ and a boundary on $2,\ldots,d+2$. This proves the asserted classification and the lower bounds. The second size itself is irreducible since a proper detecting subset would be a full block, absent from the replacement.

\subsection*{Attainment by cutting two opposite edges}
Start with the coordinate block on $1,\ldots,d$. Toggle both boundaries on labels $1,\ldots,d+1$ with all signs positive except that label $d$ takes the two possible signs in turn. The two boundaries share exactly the facet omitting $d$. Each removes a distinct coordinate face. The resulting detecting cycle $S$ has
\[
              |S|=q+2(d+1)-2-4=q+2d-4.
\]
It has $q-2$ faces on the coordinate labels and at most two on any other label set. Every smaller detecting cycle in the classification requires at least $q-1$ on one label set. Thus $S$ is irreducible, completing \hyperref[th:5]{Theorem 5}.\hfill$\square$

\begin{thm}\label{th:6}
For every $d\ge4$ the third irreducible size is the smallest size attaining the optimal margin for some $d+1$ point inputs.
\end{thm}
\begin{proof}
Put $h=d-1$, $s=(1,\ldots,1,0)^T$, and choose $A^TA=I+ss^T$. Use $A^{-T}e_i$ for the coordinates and $A^{-T}s/(h-1)$ for the extra point. In $x=Ay$ the polar has constraints $|y_i|\le1$ and $|s^Ty|\le h-1$. It is the product of the truncated cube of \hyperref[th:4]{Theorem 4} in dimension $h$ and an interval. Its maximum squared norm is
\[
                 R=h(h-1)+1=h+(h-1)^2 .
\]
Thus $M=1/\sqrt R$. Its vertex incidences give exactly $S$: the first $h$ coordinates are surviving cube corners or permutations of $\pm(0,1,\ldots,1)$, and the last coordinate is $\pm1$. Each active face has weight at least $M$ by its vertex witness.

Every block has at least two faces of weight strictly below $M$. In the coordinate block take the first $h$ signs positive and either last sign. Averaging the first $h$ points gives squared norm $1/(h+h^2)<1/R$, since $(I+ss^T)^{-1}s=s/(1+h)$. In any other block choose the extra point positive and $h-1$ of the first $h$ coordinates negative, with either sign on the remaining label. If $i$ is the first-group index left out of the average, weighting the extra point by $h-1$ and the negative points by one each yields $A^{-T}e_i/[2(h-1)]$ after normalization. Its squared norm is at most $1/[4(h-1)^2]<1/R$ for $h\ge3$. Hence no smaller detecting support can attain $M$ by \hyperref[th:5]{Theorem 5}.
\end{proof}

\section{Low dimensions and an independent count}\label{sec:7}
For $d=2$ the third size is six on three labels (the entire signed graph), and four on at least four labels (a quadrilateral with odd sign sum). On three labels irreducible cycles have only sizes two and three, since an even-degree graph splits into simple circuits, allowing parallel edges. For $d=3$ the third size is eight on at least four labels by parity and the four-label enumeration. An irreducible example has faces
\[
 123,\ 1\bar2\bar3,\ 12\bar4,\ 1\bar2\bar4,\ 134,\ 1\bar3 4,\ 234,\ 23\bar4 .
\]
Bars indicate negative signs. The script checks the cycle and tests proper subsets. Additional labels can be left unused.

\paragraph{Counting via a cube.}
When $m=d+1$, take a Boolean function $g$ on the vertices of the $m$-cube satisfying $g(\bar v)=1-g(v)$, where the bar complements every bit. The cut edges modulo antipodes are signed $d$-faces: the varying coordinate is the omitted label. A square has even cut parity, exactly the ridge condition. Conversely any cycle lifts to an antipodal edge pattern of even parity on squares. Integrating from the origin gives a vertex function unique up to complement, since paths differ by commuting flips and deleting backtracks. Antipodal differences are constant. They equal the alternating evaluation: start at an alternating sign vector and flip coordinates in increasing order to its antipode. Each omitted coordinate then leaves the unique alternating face on the other labels. Thus detecting cycles correspond bijectively to such functions with $g(0)=0$.

For even $m$, antipodes have the same parity. Assign bits first on antipodal pairs of even vertices, fixing the origin. For each odd representative let $a$ count its neighbors assigned one. Its free bit contributes the factor $z^a+z^{m-a}$ to the size polynomial. Multiplying these factors and summing over even assignments counts every support once. For $m=6$ only $2^{15}$ even assignments are needed.
\[
\begin{array}{c|r|rrr}
(d,m)&\text{all supports}&\text{first size (count)}&\text{second}&\text{third}\\\hline
(3,4)&128&4\ (4)&6\ (48)&8\ (24)\\
(4,5)&32\,768&8\ (5)&11\ (80)&12\ (200)\\
(5,6)&2\,147\,483\,648&16\ (6)&20\ (192)&22\ (480)
\end{array}
\]
Run \texttt{python third.py} to regenerate the last spectrum and check the shared $(3,4)$ case against direct elimination. The middle row uses elimination alone. The script also checks the two constructions through dimension twelve. The higher-dimensional bounds use the proofs above.

\section{Rigidity and the fourth size}\label{sec:8}
Equivalence here allows permutations of labels and independent sign reversals of labels. As above $q=2^{d-1}$, $m\ge d+1$. Put $t=q+2d-4$.
\begin{thm}\label{th:7}
For $d\ge5$ every irreducible detecting cycle of size $t$ is equivalent to the two-edge construction in \hyperref[sec:6]{Section 6}. Its successor among irreducible sizes is $t+2$. For $d=4$ there are two types at $t=12$, and the successor is 13. For all detecting cycles the fourth size is the same as the irreducible fourth size except when $d\ge6$ and $m\ge d+2$, where it is $t$.
\end{thm}
\paragraph{The threshold step.}
We first prove that the full tail block used in \hyperref[sec:6]{Section 6} can still be found at $n=t$ and, for $d\ge5$, at $n=t+1$ if this size occurs. These sizes are strictly between $q$ and $2q$ in the stated ranges. Some signed ridge has two extensions by different labels $i,j$. Otherwise each ridge forces the single-sign flip and we have a union of full blocks.

Order $i,j$ first. For uniform switches, let $N$ count the selected faces before cap cancellation and let $Y$ be the resulting cycle. The chosen extensions give identical tails when both selected, an event $E$ of probability $1/4$ conditional on any fixed switches of the other labels. Thus
\[
 \mathbb E |Y|\le n/2-1/2.
\]
At $n=t$ this is below the second size $L=q/2+d-2$ in dimension $d-1$, as required. For odd $d$, $t+1$ is excluded by parity. Suppose now $d\ge6$ is even and $n=t+1$. If no switch yields a full block, equality holds throughout, for every switch:
\[
               |Y|=L,\qquad N=L+2\mathbf1_E.
\]
There is only one signed ridge with extensions by both $i,j$, and just one extension by each there. Indeed any other ridge with such extensions adds another expected loss of at least $1/2$. With both signs of one label at that ridge exactly one of those signs is always selected, giving expected loss at least one.

Fix all switches except those of $i,j$. The alternating sum of $N$ over their four settings (diagonal minus off-diagonal) is $\pm2$. Only faces containing both contribute, each by $\pm2$. Their number $p$ is therefore odd.

\paragraph{Eliminating the equality case.}
Only faces containing both $i,j$ can yield tails containing $j$. Those selected give distinct such tails: for a given signed tail, selection fixes the relative sign of $i$. The two possible counts as one switches $i$ are the multiplicities of the two relative signs of the pair. Each count, if positive, must be $d-1$ or $q/2+d-3$ by the second-size replacement in dimension $d-1$ (the new label or an original one). Both numbers are odd. Since their sum over the two sign classes is $p$ odd, only one class occurs.

Align the signs on this pair and identify $i$ with $j$. This operation preserves detection. On the signed complex it defines an equivariant simplicial map, since no face has opposite signs on the identified labels. On the quotient it pulls back the new cover class to the old one. Evaluating the cup power on the pushed-forward cycle thus gives one. On chains a face with repeated image vertex maps to zero, and equal image faces cancel in pairs. Exactly $p$ faces degenerate. Each further cancellation requires a shared signed ridge with extensions by $i,j$, so at most two further faces are lost. The image size belongs to $[n-p-2,n-p]$. For $p=q/2+d-3$ this lies below $q$ since $q/2>d$. For $p=d-1$ it lies strictly between $q$ and $q+d-1$, since $d\ge6$. Both contradict Theorems 2 and 3. This proves the threshold step.

\paragraph{A link lemma at equality.}
Let $k\ge3$. Consider a nonempty ordinary binary cycle on $k$-element faces of signed vertices with at most $k+1$ underlying labels and no repeated label per face. With at most $2k+1$ faces it is either a simplex boundary or the sum of two simplex boundaries sharing a facet. In the latter case its $2k$ faces consist of a facet of the boundary on $k$ base vertices together with either of two opposite tips on the remaining label.

To prove this, each used vertex has degree $k$ or at least $2k-2$ by the small-cycle lemma on its link. If some degree is $k$, its link is a boundary. Toggle the boundary on the vertex and those $k$ neighbors. The resulting cycle has at most $k+2<2k$ faces. If nonempty it is another boundary, sharing the facet opposite the chosen vertex with the toggled simplex (otherwise the original size would be $2k+2$). All neighbors have distinct labels because $k\ge3$. The two tips must therefore be opposite signs of the remaining label.

If every degree is at least $2k-2$, the number of vertices is at most $k(2k+1)/(2k-2)$. For $k\ge5$ this is less than $k+2$. For $k=3$ parity improves the face bound to six, giving at most four vertices. On at most $k+1$ vertices only a simplex boundary is possible. For $k=4$ the only outstanding case is six vertices and nine faces, all degrees six. Two vertices then share a label and cannot occur together. Their combined degree twelve exceeds nine, a contradiction. This proves the lemma.

\paragraph{Applying the link lemma.}
Take the common set $T$ from the threshold step. With $k=d-2$, there are at most $2k$ exceptions at $t$, and at most $2k+1$ at $t+1$. If every signed outside pair has link size below $2k$, \hyperref[sec:6]{Section 6} applies unchanged: two groups of size $k+1$ exceed the budget, and after removing a whole simplex boundary there are fewer than $k+1$ exceptions left. This gives only the three earlier forms. Among the sizes considered here a face-disjoint boundary can occur at $t$ for $d=5$, and is reducible.

Otherwise one signed pair $P$ belongs to at least $2k$ exceptions. At most one exception lies outside this group. No face in the group contains a third outside label: deleting either member of $P$ would require two distinct companions outside the group, still exceptional. Hence the entire link uses labels of $T$. There cannot be a lone remaining exception either. It would have at least $k$ distinct exceptional companions, hence share a ridge with a group member. If it has two outsiders, deleting any of its $k$ inside labels forces a companion with its own signed outside pair, impossible. If it has three or more outsiders, deleting an inside label leaves at least three outsiders. If it has no inside label, deleting any label still leaves at least three, again impossible.

For $d\ge5$ the link lemma gives the two-tip configuration on $T$. Adjoin $P$ to each of the two simplices in that lemma and toggle both boundaries. The shared facet cancels. This removes all $2k$ exceptions and toggles four faces containing $T$. Only full blocks remain, at most $q+5<2q$ faces, hence exactly one block. Reversing the operation gives size $q+2d-2r$, where $r$ is the number of block faces toggled. Thus $t+1$ is impossible and at $t$ we have $r=2$. The block uses $T$ and one member of $P$. The two signs of the tip are the only difference between the toggled simplices. This is exactly the construction of \hyperref[sec:6]{Section 6}.

\paragraph{Fourth-size witnesses.}
For $d\ge5$ toggle two signed simplex boundaries on labels $1,\ldots,d+1$ starting from the coordinate block. Take all signs positive in the first and reverse labels 1 and 2 in the second. No facet is shared. Two distinct coordinate faces disappear, giving size $q+2d-2$. The coordinate block retains $q-2$ faces and every other label set has at most two. A proper detecting subset below $t$ is impossible by \hyperref[th:5]{Theorem 5}. One of size at least $t$ would leave a nonempty cycle of at most two faces, impossible. This proves irreducibility. The statement for unrestricted fourth sizes follows by inserting the face-disjoint boundary case of \hyperref[th:5]{Theorem 5}.

\paragraph{Dimension four.}
At $t=12$ the large link above is a four-edge cycle on the signed vertices of the three labels in $T$. It uses at most three labels. To see that no further label is used by the original cycle, note that a face containing $T$ and any outsider not in $P$ would force all flips of $T$, since the exceptional faces use only $P$. This already consumes all eight nonexceptional faces. Yet deleting one member of $P$ from an exceptional face forces a nonexceptional neighbor using the other member (the same link edge occurs only once with $P$). Thus only five labels occur. The small-link case gives no support of size 12. Enumeration on five labels gives two orbits of sizes 160 and 40, with sorted positive counts by label set $(2,2,2,6)$ and $(4,4,4)$. All 200 supports are irreducible. The same calculation finds 480 irreducible supports of size 13, completing \hyperref[th:7]{Theorem 7}.\hfill$\square$

\paragraph{Counting the unique type.}
For $d\ge5$ the number of irreducible supports of size $t$ on $m$ available labels is
\[
                    \binom{m}{d+1}(d+1)d\,2^{d-1}.
\]
Choose the used labels, the extra label, the tip label and the signs of the other $d$ labels up to reversal. The block is recognized by its $q-2$ surviving faces. Its missing pair determines the tip and the common signs up to reversal. A new face containing the extra label then determines its relative sign. This gives 480 at $(d,m)=(5,6)$, agreeing with the independent spectrum in \hyperref[sec:7]{Section 7}.

\section{Small dimensions and verification}\label{sec:9}
In dimension three an irreducible eight-triangle support uses at most five labels. The Euler argument of \hyperref[sec:4]{Section 4} gives at most twelve edges, Euler characteristic at most one, and hence at most five vertices. Enumeration gives the following orbit sizes for a fixed set of used labels:
\[
\begin{array}{c|c|l}
 d&\text{used labels}&\text{irreducible third-size orbits}\\\hline
 3&4&24\\
 3&5&120,480,480,960,960\\
 4&5&40,160
\end{array}
\]
An eight-triangle reducible example must split into a four-face block and a nondetecting four-face cycle, since every nonzero cycle needs at least four faces. The latter must be a signed tetrahedron boundary. Indeed its four triangles must each meet the other three along distinct edges. If all use the same labels they form a detecting block. Otherwise start with two triangles sharing an edge with distinct third labels. The other two must join their third vertices to the respective endpoints of the edge, with consistent signs forced by the shared edges.

For $d=3,m=4$ there is no fourth irreducible size: the full enumeration yields only 4, 6 and 8. The fourth unrestricted size is 10. For $m\ge5$ an irreducible example of size 10 is included in the data, and parity excludes nine. For $d=2$ a third-size irreducible support is a quadrilateral of odd sign sum, unique up to symmetry on four labels. A reducible four-edge support would split into two detecting digons and therefore fail to detect. The fourth irreducible size is five if $m\ge5$ and absent otherwise. The fourth unrestricted size is five for $m\ge4$: one may add a digon to a triangle on an unused pair, choosing the triangle to have even sign sum. For $m=3$ there are only three unrestricted sizes.

\paragraph{Finite checks.}
Run \texttt{python fourth.py}. The test for irreducibility is boundary rank equal to support size minus one. For the five-label triangle search we normalize one face to $(1,2,3)$, choose a ridge of odd incidence and branch over unused incident triangles. Earlier choices at that node are forbidden in later branches. Every completion must use a candidate and has a first such candidate. A closed proper partial support cannot extend irreducibly. Pruning when more than three odd ridges per remaining triangle are required is safe. We identify orbits by applying every label permutation and switch modulo global reversal. The four-dimensional test uses direct elimination on five labels. The file \texttt{orbits.csv} gives representatives, with fourth-size witnesses marked separately. The size formulas beyond these finite checks rely on the proofs above. The next sections address fourth-size structure and realization.

\section{Classification at the fourth irreducible size}\label{sec:10}
Throughout this section we count orbits of irreducible supports under label permutations and label switches. Unused labels are ignored. Put $h=d-1$, $q=2^h$ and $n=q+2h$.
\begin{thm}\label{th:8}
For $d\ge5$ every irreducible support of size $n$ uses $d+1$ or $d+2$ labels. The numbers of types by exact label count are
\[
\begin{array}{c|cc}
 &d+1&d+2\\\hline
 d=5 &6&3\\
 d\ge6&d-2&\lfloor d/2\rfloor+1
\end{array}
\]
In the second column of counts the operations are two separate face replacements with different new labels, or a replacement followed by replacing one of the newly formed faces.
\end{thm}
\paragraph{A large family over a common ridge set.}
Take a signed ridge with extensions by different labels, which exists since the support is not a union of full blocks. Put those labels first and use the cancellation estimate of \hyperref[sec:8]{Section 8}. Some tail has size at most $q/2+h-1$ by integrality. By \hyperref[th:3]{Theorem 3} it is a block or a one-face replacement in dimension $h$. In particular at least $q/2-1$ signed classes on one set $T$ of $h$ labels occur as ridges of the original support $X$. Thus the number $C$ of faces containing $T$ is even and $C\ge q-2$. Write $e=n-C$.

For each label $z$ outside $T$, record the subset $A_z$ of the $h$-cube of signs on $T$ occurring with $+z$. Then $\sum_z|A_z|=C$. No $A_z$ is full by irreducibility. Complementary cube vertices correspond to the same signed ridge of $T$. If $C=q-2$ exactly one such antipodal pair is absent and all other classes have multiplicity two.

\paragraph{Cube estimates.}
A subset with smaller side of size $s>0$ has at least $s(h-\log_2 s)$ boundary edges. Indeed $s$ vertices induce at most $s\log_2(s)/2$ edges: split on one coordinate and use induction, bounding crossing edges by the smaller part. The remaining inequality is binary entropy at $p$ at least $2p$ on $[0,1/2]$, by concavity. Hence a nontrivial cut costs at least $h$, a smaller side of size at least two costs at least $2h-2$, and for $h\ge5$ a side of size at least three costs strictly more than $2h$. These follow by taking the two endpoints of the respective intervals up to $2^{h-1}$. For $h=4$ a side of size at least three costs at least eight by integrality.

\subsection*{When no face has three outsiders}
Group the exceptional faces by their signed outside pair $P$, fixing one representative of the pair. Removing $P$ identifies the remaining signed $(h-1)$-sets with edges of the sign cube (the missing coordinate varies). The edges in a group form a cut. Indeed every square has even parity by the ridge equations retaining $P$, so path integration applies as in \hyperref[sec:7]{Section 7}. Thus there are at most two groups since $e\le2h+2<3h$. An outsider in no group would force a full or empty $A_z$ by ridge parity.

Each group can be removed by toggling signed simplex boundaries on $T\cup P$, one for each vertex of its smaller side. In fact each toggle changes the incident cube edges and the two faces obtained by deleting one of the outsiders. After all toggles only full blocks remain. A single group uses two outsiders, so exactly one block remains by detection. Its two possible labels are the endpoints of the group. Reversing the toggles transfers one face per chosen vertex from one endpoint to the other, so $C=q$. The cut size is $2h$. For $h\ge5$ the side consists of two nonadjacent vertices.

With two groups each cut has size at most $h+2$. Each side is a singleton except possibly for an adjacent pair when $h=4$. The groups must share a label: if disjoint, each would need an initial block or would create a separate nondetecting subcycle (the sum of its toggled boundaries). More explicitly, the total number of toggles is at most three, so the remaining block count is one since $C+6<2q$ for $h\ge4$. Disjoint groups then have disjoint label sets outside $T$, and removing the group away from that block preserves detection.

If there are three outsiders the two pairs form a path. Switch their signs so both pairs are positive. At every cube vertex the parity of the number of positive outsider extensions is unchanged by toggling. Starting from a single block, this implies $C\ge q$, so both cuts have size $h$. If there are only two outsiders and $h\ge5$, both groups already have singleton sides. The case of two outsiders at $h=4$ is counted separately by the cube enumeration. In every other case we have obtained two signed simplex boundaries toggled from a single block.

\paragraph{Why outside labels cannot escape this argument.}
A label used only on faces over $T$ would give a nonempty cube subset with empty edge boundary, hence an entire block. A nonempty group is therefore necessary for each outsider. This also shows that no additional labels are implicit in the count.

\subsection*{When a face has at least three outsiders}
Fix a signed outside triple in such a face. Its link, oriented by the triple, is an ordinary nonempty cycle on $(d-3)$-element faces and hence has at least $h-1$ members. Let $b$ count faces with at least three outsiders. Only faces with exactly two outsiders can contribute to a change in $A_z$ across an edge. Indeed at a ridge consisting of $+z$ and all but one label of $T$, the two possible inside extensions differ in membership precisely when the outside extensions have odd parity. Each two-outsider face contributes to two such incidences. Consequently
\[
 \sum_z |\partial A_z|\le2(e-b)\le 2(q+h+1-C).
\]
Here $\partial$ denotes the cube edge cut. We claim that some block is missing at most two faces.

If $C\ge q+2$ the right side is at most $2h-2$, impossible with two nonempty sets. At $C=q$ at most two sets occur, and their sizes must be $1,q-1$ since $4h-4>2h+2$. At $C=q-2$ one set suffices for the claim. Suppose at least two occur. The budget is $2h+6$. Three or more sets are impossible: four cost $4h$, and three with one nonsingleton cost at least $4h-2$, forcing $h=4$ and two singletons. The remaining size twelve then costs at least eight, exceeding the budget. With two sets, if both have size at least two, the cost is at least $4h-4$, excluding $h\ge6$. For $h=4,5$ the larger set and its complement each have size at least four, so its cut costs at least $4(h-2)$ by the cube estimate. Combined with $2h-2$ this excludes $h=5$. At $h=4$ equality would require sizes two and twelve. The four missing vertices of the latter contain an antipodal pair and cannot form a square, so their cut exceeds eight.

The remaining sizes are $1,q-3$. The missing triple includes antipodes and spans at most one edge. The cuts cost at least $4h-2$, leaving only $h=4$ with equality. Then $b=3$ and all three faces use the same signed triple, with no fourth outsider (the triple link is a triangle; a further outsider would force another triple in all three faces, impossible). Every two-outsider incidence must contribute to a cut, hence both its outsiders have nonempty sets. But deleting one of the two active labels, or any label leaving an inactive one, from a triple face requires a companion with that inactive label. It cannot be another of the three faces since their other-label parts differ. This contradiction proves the claim.

\subsection*{Reducing a near block}
Let $B$ be the block just found. Then $D=X+B$ is a nondetecting cycle of size $2d$ or $2d+2$, according as one or two block faces are missing. It contains those missing faces, and all outsiders of $B$ occur in $D$. In this case at least $d+2$ labels are used.

We use the small-cycle lemma also for signed quotient cycles on $d$-element faces with $d\ge5$. Below $2d$ faces some ridge must have two different extension labels, since otherwise there is a full block. Orient both extensions on the ridge. The counting proof of \hyperref[sec:6]{Section 6} applies to their signed union: any external face covering two different internal ridges would itself lie in the union, as signs agree up to reversal on the nonempty overlap. Thus a nonempty such cycle is a signed simplex boundary.

At each label of $D$, orient by its positive sign and take the ordinary link. Its degree is $d$ or at least $2d-2$. At degree $d$ the link is a simplex boundary on distinct labels. Toggling the corresponding boundary with the label adjoined leaves at most $d+3<2d$ faces, hence another boundary. This gives the claimed two toggles.

Otherwise the average degree is at most $d(2d+2)/(d+2)<2d-1$. At a label of degree $2d-2$, the ordinary link is the sum of two simplex boundaries sharing one facet. For clarity, with $k=d-1\ge4$, a cycle of $2k$ ordinary faces has a vertex of degree $k$: otherwise it has at most $2k^2/(2k-2)<k+2$ vertices. Toggle there as in \hyperref[sec:8]{Section 8}. This proof permits the two tips to have distinct labels. Adjoining the original label to both simplices and toggling leaves at most six faces. If zero remain then $|D|=2d$, impossible here since $(d+2)(2d-2)>2d^2$. Otherwise $d=5$, $|D|=12$ and a six-face simplex boundary remains. It must contain both newly added facets opposite the original label. Thus the two tips have distinct labels. The union of the three simplices has distinct underlying labels: the final simplex is determined by the union of those two facets. No two surviving faces can then have the same unsigned label set, contradicting the two missing faces of $B$. This finishes the reduction.

\subsection*{Counting the operations}
Each signed boundary meets the block in at most one face. Two distinct boundaries share at most one facet. The required size forces exactly two cancellations of pairs, since $q+2(d+1)-n=4$. Thus either both operations replace distinct original faces with no common new face, or the first replaces an original face and the second replaces a new face. In the second case the second simplex must introduce a second new label: on the same $d+1$ labels it would meet the original block as well. A triple occurrence of the same face would yield only one cancellation and cannot occur here.

With one new label orient both simplices by that label. In the first case their block sign vectors have Hamming distance $2,\ldots,d-1$: distance one gives a shared new face, and zero or $d$ gives the same original face. Each distance gives a single type. With different new labels the distance is taken modulo simultaneous reversal of either original face, giving $1,\ldots,\lfloor d/2\rfloor$. The sequential replacement gives one further type. These data can be recovered from the support. The original block is the unique label set with at least $q-2$ faces, all others having at most two. The sequential case misses only one original face. For a common new label the surviving new faces oriented by it recover the two vectors: after deleting a coordinate they give the two restrictions. Normalize one vector to all positive by switches. Equivalently the two missing projective classes are known, and their restrictions are distinct after any single deletion unless they differ projectively in just that coordinate. A deletion with distinct restrictions identifies their relative lift.

Conversely each listed construction detects. A proper detecting subset would have size at most $n-d-1=q+d-3$ since a nonempty difference cycle needs at least $d+1$ faces. Hence it would be a full block, absent from every construction.

For $d=5$ with six labels, the cube algorithm in \hyperref[sec:7]{Section 7} retains exactly the functions of size 24. Branch on the odd bits, pruning when the sum of the current cost and the minimum remaining costs exceeds 24. The 4,880 supports form six irreducible orbits of sizes
\[
                 80,\ 480,\ 480,\ 960,\ 960,\ 1920.
\]
This covers the small case left aside and proves \hyperref[th:8]{Theorem 8}.\hfill$\square$

\paragraph{Verification files.}
The script \texttt{cube.py} enumerates those supports, grouping them by all signed permutations and checking boundary rank on each representative. The two orbits of size 480 are distinct. Full representatives are in \texttt{cube-orbits.csv}.

\section{Exceptional dimensions}\label{sec:11}
In dimension four a label of a 13-face irreducible support has degree four, six or at least eight by the ordinary triangle link and parity. At degree four a boundary toggle gives size eight or ten. Only eight detects and then the resulting block would be contained in the original support, since adding five faces to eight without loss uses disjoint supports. At degree six the link is a triangular bipyramid (the $2k$ argument with $k=3$ gives a degree-three vertex since $18/4<5$). Toggling both boundaries gives a detecting size from five to nine in steps of two, impossible. Hence at most six labels occur by summing degrees. On five labels the 480 supports form one orbit.

On six labels some label has degree eight. Orient it positively. Its link is an ordinary cycle of eight distinct signed triangles. If irreducible as an ordinary cycle it has at most six vertices by Euler characteristic at most two and at most twelve edges. Otherwise it splits into two tetrahedron boundaries with at most two common vertices. Enumerate the ordinary irreducible candidates by the odd-ridge search of \hyperref[sec:9]{Section 9}, without signs or the detection test. Add the tetrahedron pairs. Identify disjoint pairs of nonadjacent vertices as opposite signs, allowing at most five underlying labels. This suffices up to permutation and switches. Project link triangles modulo reversal and solve the boundary equation on the remaining five labels for the other five faces. The homogeneous kernel has dimension 16. Across 167 link presentations (repetitions allowed), no solution passes minimum degree eight, detection and irreducibility. This excludes six labels. See \texttt{link.py}.

In dimension three the Euler argument of \hyperref[sec:9]{Section 9} gives at most six labels for an irreducible ten-face support. The anchored search now continued through all solutions gives 19 types on five labels and 22 on six. In dimension two the five-edge irreducible support is a pentagon with odd sign sum, one type. Thus the fourth irreducible types are exhausted in every dimension. The finite classifications are computer assisted. The file \texttt{low.csv} gives one signed representative per orbit for dimensions three and four.

\paragraph{Scope.}
These counts distinguish the exact number of used labels. For example, the total in dimension five is six when only six labels are available, and nine when seven or more are available. The counts do not require every type to occur as a minimum in a geometric instance.

\section{Geometric realization of the fourth size}\label{sec:12}
\begin{thm}\label{th:9}
For each $d\ge2$ there is a finite family of singleton inputs for which the smallest certificate attaining the optimal margin has the fourth irreducible size. For $d\ge5$ it suffices to use $d+2$ labels.
\end{thm}
\begin{proof}
First let $d\ge5$, $p=\lfloor d/2\rfloor$, $r=d-p$. Take $a$ all ones and $b$ positive one on the first $p$ coordinates and negative one elsewhere. Let
\[
 G=A^TA=I+aa^T+bb^T,\qquad
 Z=A^{-T}\{e_1,\ldots,e_d,a/(d-1),b/(d-1)\}.
\]
In $x=Ay$ coordinates the polar is the cube cut by $|a^Ty|,|b^Ty|\le d-1$. The four cut corners have pairwise Hamming distance at least two. Each cut removes a simplex of edge length one. Two cutting planes cannot meet in the cube since $2\max(p,r)<2(d-1)$. Thus the new vertices have one zero in a cut corner, with other coordinates unchanged.

For group sums $u,v$ the squared norm is $\|y\|^2+2(u^2+v^2)$. A surviving corner loses at least two units from one absolute group sum. The largest new squared norm is obtained by zeroing a coordinate of the smaller group. It exceeds the surviving maximum since $2[(p-1)^2-(p-2)^2]>1$. Therefore
\[
 M=R^{-1/2},\qquad R=d-1+2((p-1)^2+r^2).
\]
The active faces are precisely two replacements with distinct new labels at distance $p$. Each has weight at least $M$.

The two removed coordinate faces have weights strictly below $M$: for either corner $c$, average its signed points with coefficients proportional to $c_i(Gc)_i>0$. The squared norm of that average is $1/(c^TGc)<1/R$. The missing classes are not adjacent even modulo reversal. Thus the coordinate block cannot supply any smaller detecting support: the third type needs adjacent omissions, and lower types need at most one omission.

In any other block, choose a positive extra point $A^{-T}c/(d-1)$ and $d-2$ coordinate points signed opposite to $c$. Weight the extra point by $d-1$ and each chosen coordinate by one. Before applying $A^{-T}$ the normalized sum has two nonzero entries of magnitude $1/(2d-3)$. As $G\succeq I$, its squared norm after transformation is at most $2/(2d-3)^2<1/R$. The last inequality follows by substitution for even and odd $d$, with $2R=48<49$ at $d=5$. A block with one extra point gives at least three bad classes by leaving out each coordinate in turn and reversing its prescribed sign. With both extras, use each as the chosen point and vary the sign of the other. The two resulting pairs have at most one class in common since both extra signs are then prescribed relative to the signed coordinates. Thus no such block can supply the $q-2$ faces needed by any smaller irreducible support. Here we use that the third type is unique for $d\ge5$. This proves minimality.

\paragraph{Dimension four.}
Use the four coordinate points and $a=(4,4,2,2)^T/7$, all transformed by $A^{-T}$ for $A^TA=I+aa^T$. Exact arithmetic gives:
\[
\begin{array}{c|r|c}
\text{size}&\text{irreducible supports}&\text{best squared bottleneck}\\\hline
8&5&49/340\\
11&80&49/260\\
12&200&49/260\\
13&480&16/73
\end{array}
\]
The polar maximum squared norm is $73/16$. The script \texttt{geometry5.py} enumerates independent active constraints and checks feasibility. For face weights it tests all independent subsets with the Gram metric $I-aa^T/(1+a^Ta)$, retaining positive-distance projections satisfying all supporting inequalities. The table proves minimality.

\paragraph{Dimensions two and three.}
In the plane take five antipodal pairs forming a regular unit decagon. The margin is $c=\cos(\pi/10)$. Only consecutive vertices give edges of weight at least $c$, yielding the pentagon modulo reversal. In three dimensions add the two unit poles as one label. The margin is $c/\sqrt{1+c^2}$ by balancing vertical and horizontal scores. A detecting support must use the pole label since the equatorial family alone has zero margin. Its positive pole link is an ordinary nonempty cycle. For an equatorial edge of distance $s$ from zero the triangle with pole has distance $s/\sqrt{1+s^2}$ by minimizing along the join. Hence only consecutive edges qualify, forcing all ten. The ten triangles detect: their boundary cancels modulo reversal, and with the pole last and equatorial representatives ordered over a half-circle exactly the wraparound edge gives an alternating triangle.
\end{proof}

\section{Which fourth-size types occur at the optimum?}\label{sec:13}
Call a support realizable if it attains a positive optimal margin and no smaller support attains that margin. Ties at the same size are allowed. We can restrict attention to the labels used by the support: on deleting all others the support retains its weights and hence the margin by \hyperref[th:1]{Theorem 1}.
\begin{thm}\label{th:10}
For point inputs all fourth irreducible types in dimensions $d\ge2$ are realizable except the nineteen types on five labels in dimension three. In particular, for $d\ge5$ the least label count needed for some fourth-size minimum is $d+1$.
\end{thm}
We first give the uniform constructions for $d\ge5$. They also cover the three ordinary two-replacement types on six labels in dimension five. The remaining three types need separate examples. Dimensions two and four were settled by \hyperref[th:9]{Theorem 9} and the unique types there.

\paragraph{A normalized test.}
Write the input points as $A^{-T}z$, $G=A^TA\succeq I$, where the untransformed list consists of the coordinate vectors and one or two extra vectors. Denote the squared norm $y^TGy$ by $E(y)$. Call a signed face good when $w_f\ge R^{-1/2}$. By projection onto the convex hull this is equivalent to the existence of $y$ with
\[
             E(y)\le R,\qquad z^Ty\ge1
             \quad\text{for every signed vector of the face}.
\]
A polar point satisfying $|z^Ty|\le1$ for all inputs and $E(y)=R$ then proves equality of the margin once a detecting support of good faces is given. To prove a face bad it also suffices to find an average of signed vectors of Euclidean squared norm below $1/R$, since $A^{-T}$ is a contraction.

\paragraph{The exclusion rule.}
By Theorems 3, 5 and 7, any smaller irreducible certificate has a block with at most two missing faces. In the two-missing case their sign classes must be adjacent, and the new faces are precisely those of the two-edge construction. In particular the extra sign is the same over the two corners when they are oriented to differ in a single coordinate. If the differing coordinate is $i$, the replacement uses every deletion except $i$ at each corner. We shall exclude all alternative blocks by three bad classes each. In the coordinate block we shall use either nonadjacency or a direct test of the required extra signs.

\subsection*{Replacing two original faces}
Set $\eta=1/(1000d^4)$ and let $a$ be all positive ones. Let $b$ reverse the first $k$ signs. Write $r=d-k$ and for the two coordinate groups let the group sums be $u,v$. Put
\[
 H_j(s)=\begin{cases}s^2/(j-1)&j>1,\\0&j=1,\end{cases}\qquad
 E(y)=\|y\|^2+\eta[H_k(u)+H_r(v)],\qquad R=E(a)-4\eta.
\]
On the cube, the bracket is bounded by $2d$. Both removed corners and their opposites are bad: increasing signed coordinates beyond absolute value one cannot decrease their energy. Every other corner is good because a mixed group loses at least four in the bracket. A single flip in a nonsingleton group attains $R$.

\paragraph{Different extra labels, $1\le k\le\lfloor d/2\rfloor$.}
Use $a/(d-1/2)$ and $b/(d-1/2)$ over the respective corners. For any deletion shrink that coordinate to three quarters of its signed value. This meets the extra inequality, and the loss in Euclidean squared norm exceeds $2d\eta$. A single flip in the last group at $a$ is polar feasible and attains $R$. If $k=1$ the two omissions are adjacent. With the positive first extra over $b$, deleting any common coordinate still requires $a^Ty\ge d-1/2$ and $y_1\le-1$. Hence
\[
     \|y\|^2\ge 1+(d+1/2)^2/(d-1)>R .
\]
The second extra over $a$ gives the same bound after switching. A negative extra over its own corner fails by the opposite-sign average below. This excludes a third-size substitution.

\paragraph{One extra label, $2\le k\le d-2$.}
Use the indicator of the last group divided by $r-1/2$. The same three-quarter witnesses work, and flipping one last-group sign gives the polar point. Here the missing classes are nonadjacent. In a block omitting a coordinate, fix the extra sign positive and take any signs with nonpositive sum on the retained last-group coordinates. There are at least four choices from the free first-group signs if no first-group coordinate is omitted. Otherwise at least two last-group patterns and two first-group choices are available. The equal average has squared norm at most
\[
        (d-1+r/(r-1/2)^2)/d^2\le(d-1/9)/d^2<1/R .
\]

\subsection*{The near-opposite case and sequential replacement}
\paragraph{One extra label, $k=d-1$.}
Use $\mu=1/(8d)$ and $z=(1+\mu/4)e_d+\mu(e_1-e_2)$. At both $a$ and $b$ delete the last coordinate by replacing its value with $1-\mu/8$. For any other deletion shrink the deleted coordinate to three quarters and raise the last to $1+\mu/4$. In the latter case the tilt costs at most $\mu/4$. Both tests meet the extra inequality and have energy below $R$ since $2d\eta<\mu/8$. Flipping coordinate one at $a$ supplies the polar point.

The two omitted classes become adjacent when $b$ is reversed. An edge replacement must then use the wrong extra sign over one of the corners. The average of $z$ and $-e_d$ has squared norm $33\mu^2/64<1/R$, excluding that sign. This also gives at least three bad classes in any other block retaining coordinate $d$. In the block omitting $d$, fix $+z,-e_1,+e_2$ and choose all other signs freely. The equal average has squared norm
\[
          [d-4\mu+2\mu^2+\mu/2+\mu^2/16]/d^2<1/R.
\]
The tilt is essential to this argument: a stronger parallel copy of $e_d$ would permit a full block.

\paragraph{Sequential replacement.}
Now set $h=d-1$, $L=2h\eta$, $E(y)=\|y\|^2+\eta(a^Ty)^2$ and $R=d+\eta(d-2)^2=E(a)-2L$. Use
\[
 U=\frac{a+e_1}{d+1-7L/4},\qquad V=\frac{a-e_1}{h-3L/4}.
\]
Replace $a$ by $U$, then replace its facet omitting coordinate one by $V$. In the following table decrease the indicated coordinates from one and leave the others fixed. The face contains the indicated extras and the unchanged coordinates.
\[
\begin{array}{c|cc}
 &1&j\ (j>1)\\\hline
 U&0&3L/2\\
 V&2L&0\\
 U,V&11L/20&11L/20
\end{array}
\]
The inequalities follow by substitution. Each total decrease is at least $1.1L$ with squared decreases summing to at most $4L^2$, enough to lose $2L$ in energy. All mixed corners are good and flipping coordinate two at $a$ gives the polar point.

\paragraph{Ruling out a shorter sequence.}
The all-positive face is bad. With $U$ alone over that face, deleting coordinate one requires $2y_1+\sum_{i>1}y_i\ge d+1-7L/4$ and $y_i\ge1$ for $i>1$. Thus $a^Ty\ge d-7L/8$. With $V$ alone, deleting any $j>1$ forces $a^Ty\ge d-3L/4$. Both cases are impossible, since
\[
  E(y)\ge (1/d+\eta)(d-7L/8)^2>E(a)-2L.
\]
For a third-size replacement, $V$ would still have to pass one of its failed tests. For $U$ the only possible neighboring omission flips coordinate one. There $y_1\le-1$ implies $\sum_{i>1}y_i\ge d+3-7L/4$, giving squared norm above $R$. Negative extra signs over $a$ fail by the following bound.

\paragraph{A common bound for the two-extra constructions.}
For either extra $z$ in the different-label or sequential construction, choose $d-2$ coordinate points signed against its entries (either sign at a zero). Average them equally with $z$. The squared norm of the average is
\[
 \frac{d-2+\|z\|^2-2\sum_{i\ \mathrm{chosen}}|z_i|}{(d-1)^2}
 <\frac{d-2}{(d-1)^2}<\frac1R.
\]
Indeed $\|z\|^2<1/2$ and the chosen sum exceeds $1/3$ directly from the formulas for $d\ge5$. The last inequality uses $R\le d+d^2\eta$. This proves the negative-sign exclusions by reversal. With only one extra in a block, fix it positive and vary the remaining free sign and the index left out of the average. There are at least three bad classes. With both extras, each choice of the averaged extra allows two signs on the other. The two pairs overlap in at most one class. Thus every alternative block is excluded, completing the uniform constructions.

\paragraph{Arithmetic checks.}
The script \texttt{general.py} checks all listed parameter choices for $5\le d\le10$ using fractions. It constructs the actual faces from the witnesses, tests their support, rank, polarity and the bad averages on alternative blocks. The analytic exclusions of shorter substitutions on the coordinate block are given above.

\subsection*{The exceptional orbits and the obstruction in dimension three}
\paragraph{Six labels in dimension five.}
Three of the six types have block multiplicities $(14,2,2,2,2,2)$ and correspond to the common extra at distances two, three and four. They are distinct by the reconstruction in \hyperref[sec:10]{Section 10}. For each remaining type take the five coordinate points and $z$ in the metric $G=I+zz^T$. The entries below are verified by exact arithmetic. The last column gives the minimum number of bad faces in any block.
\[
\begin{array}{c|c|c|c}
 z&\text{positive block multiplicities}&M^2&\text{min. bad}\\\hline
 (1,1,2,2,2)/5&(13,3,3,3,1,1)&25/141&3\\
 (1,1,1,0,0)/2&(12,4,4,4)&4/21&4\\
 (2,2,0,0,0)/3&(8,8,8)&4/21&8
\end{array}
\]
For each example the independent polar active sets form the stated irreducible detecting cycle. The code evaluates all 96 weights, checks membership in the listed orbit, and compares with the polar radius. Three bad faces per block suffice to exclude every smaller support.

\paragraph{Why five point labels cannot suffice in dimension three.}
For a positive margin the convex hull of the signed points is a centrally symmetric three-dimensional polytope containing the centered ball of radius $M$. Triangulate its faces in opposite pairs without new vertices, choosing one consistent pair of labels for any duplicated vertices. The resulting antipodal sphere has at most $2m$ vertices and hence at most $4m-4$ triangles. Each triangle has distance at least $M$ by its supporting plane. The quotient is a detecting cycle: the double-cover class on its projective plane has nonzero square, as in \hyperref[sec:2]{Section 2}. Distinct triangles modulo reversal have distinct signed records. Thus a minimum has at most $2m-2$ faces. For $m=5$ this is eight, excluding all nineteen ten-face types on five labels.

\paragraph{Six point labels in dimension three.}
For every one of the 22 types the file \texttt{points3.csv} lists an integer vector for each label. The coordinates were found by numerical search, then rounded and independently evaluated using rational arithmetic. For each row the assigned ten faces have squared weights strictly above $10^8$, and every other face has squared weight strictly below $10^8$. Hence the minimum weight on the assigned support is optimal, and the support is uniquely shortest by irreducibility. An exact polar calculation confirms the same value. This proves \hyperref[th:10]{Theorem 10}.\hfill$\square$

\clearpage
\section{A finite criterion for general compact convex inputs}\label{sec:14}
The point obstruction uses the facets of a polytope of signed points. It does not establish the same exclusion for arbitrary compact convex sets. Here is a general finite reduction for a fixed signed support $S$, with no bound on the input description assumed.
\begin{thm}\label{th:11}
A detecting support $S$ is realizable by compact convex inputs if and only if it is realizable by polytopes having at most
\[
               2^{d-1}\binom{m-1}{d-1}
\]
listed points per label. A finite system of real polynomial inequalities with finite discrete choices suffices to decide the existence question in principle.
\end{thm}
\begin{proof}
Normalize the optimal margin to one by uniform scaling. For each signed face of weight at most one, take a nearest point of its signed convex hull. Group the coefficients of a convex representation by label. Convexity supplies a single point per incident label, with an arbitrary point for a zero coefficient. Retain these points, adding one arbitrary point for any label left empty. Each label belongs to the displayed number of signed faces. Replacing the sets by the convex hulls of retained points only increases weights, and all weights originally at most one are preserved. Thus the three relations below, equal to and above one are unchanged. \hyperref[th:1]{Theorem 1} gives the same optimal margin and shortest support size.

For an explicit feasibility test use the following conditions on the listed points:
\begin{enumerate}
\item For each face of $S$ require a unit vector whose scalar products with every signed point of the face are at least one.
\item Choose a binary cochain $y$ as in \hyperref[th:1]{Theorem 1}. For every face marked by $a+B^Ty$ require a convex combination of its signed points with squared norm at most one.
\item For every detecting support smaller than $S$, select one of its faces and require a convex combination with squared norm strictly below one.
\end{enumerate}
The first condition certifies attainment from below, the second bounds the optimum from above, and the third rules out any shorter certificate. Conversely all three follow from optimality and minimality. The continuous constraints are polynomial in the points, directions and convex coefficients. For point inputs use one point per label.
\end{proof}
This reduction is an existence test and can be very large. The next section settles the nineteen remaining cases by direct constructions and a smaller obstruction test.

\section{What changes when the inputs are convex sets?}\label{sec:15}
In dimension three the signed hull of five point inputs gives a certificate of at most eight faces whenever the optimal margin is positive. The bound fails for convex inputs even when every input is the convex hull of a finite list of integer vectors.

\begin{thm}\label{th:12}
Among the nineteen irreducible ten-face types on five labels, exactly sixteen are realizable by nonempty compact convex sets in $\mathbb R^3$. The three exceptions are types 2, 3 and 5 in the indexing below. Each exception forces a certificate with at most eight faces at the same optimal margin. Consequently exactly 38 of the 41 three-dimensional fourth-size types are realizable by compact convex inputs, compared with 22 by points.
\end{thm}

Here realization has the meaning of \hyperref[sec:13]{Section 13}, including the allowance for ties. Number the rows of \texttt{low.csv} with dimension three and five used labels in their file order, starting at one. For a specification independent of row order, the three excluded representatives are given below. In each list the face indices run from zero through nine in the displayed order. A bar negates one label, and reversing all signs preserves a record.
\[
\begin{array}{c|ccccc}
2&1\bar4 5&1\bar2\bar3&1\bar2 4&12\bar4&12\bar3\\
 &123&125&134&2\bar3 5&34\bar5\\[3pt]
3&1\bar2\bar3&1\bar2 4&12\bar3&123&134\\
 &2\bar3 5&23\bar4&235&3\bar4 5&34\bar5\\[3pt]
5&1\bar3 4&12\bar3&123&134&2\bar4 5\\
 &2\bar3\bar4&234&245&3\bar4 5&345
\end{array}
\]

\paragraph{The two parts of the proof.}
For existence, construct a restricted list of allowable triangles. Force all other weights to zero, and verify the optimum on the resulting short list. For exclusion, suppose all ten required triangles survive a positive threshold. Certain additional triangles then have to be absent if ten is minimal. Four witness directions in three dimensions have a linear dependence. The signs of its coefficients force common directions for more labels. Applying this to several quadruples gives incompatible requirements on shared determinants. Neither step requires solving the full feasibility problem of \hyperref[th:11]{Theorem 11}.

The final count uses \hyperref[th:10]{Theorem 10} for the 22 six-label types and the enumeration of \hyperref[sec:11]{Section 11} for exhaustiveness. The new tests below can also be checked separately on the nineteen displayed or stored representatives.

\subsection*{Integer polytopes and exact positive margins}
Let $S$ be a target support and $H$ a superset of $S$ among the forty signed triangles. For each $f=(i,j,k)$ outside $H$, store two integer vectors $a_f,b_f$ and use $c_f=-a_f-b_f$. Insert
\[
 \operatorname{sgn}(i)a_f,\quad\operatorname{sgn}(j)b_f,\quad
 \operatorname{sgn}(k)c_f
\]
into the lists for $|i|,|j|,|k|$, respectively. Each input is the convex hull of its list. The signed hull for $f$ contains zero by equal averaging. For every $f\in S$ the data include an integer direction having positive scalar product with every point of the signed list. This proves positivity. The directions and defining vectors were found numerically and converted to integers. Only the integer certificates enter the proof.

For each target face take a convex combination $p$ of at most three signed points, with the supplied positive integer weights normalized by their sum. The inequalities $p^Tz\ge p^Tp$ for every point $z$ in its signed list prove exactly $w_f^2=p^Tp$. Write $B=\min_{f\in S} w_f^2$. All detecting subsets of $H$ have size at least ten and meet $\{f\in S:w_f^2=B\}$, as verified by binary elimination and separately by checking every subset. Hence $M^2=B$ and $S$ is shortest. This works even if some weights on $H\setminus S$ are unknown.
\[
\begin{array}{r|rrc@{\qquad}r|rrc}
\text{type}&|H|&N&B&\text{type}&|H|&N&B\\\hline
1&12&2&1/11&12&11&1&20/193\\
4&11&1&1/10&13&11&1&32/235\\
6&10&1&1/26&14&10&1&1/9\\
7&10&1&9/221&15&10&1&1/10\\
8&10&1&1/11&16&10&1&25/209\\
9&11&1&16/77&17&10&1&1/10\\
10&11&1&121/1182&18&11&1&256/1469\\
11&10&1&1/13&19&12&2&1/10
\end{array}
\]
Here $N$ counts detecting subsets of $H$, not necessarily optimal supports. The values of $B$ describe these particular examples and depend on scale. After duplicates are removed no list has more than eighteen points. The files \texttt{inputs.json} and \texttt{points.json} give the defining data and the expanded lists with projection certificates, respectively.

\subsection*{An obstruction from four directions}
Suppose a type $S$ is shortest at $M>0$. Call a signed triangle $g$ forbidden if $S\cup\{g\}$ contains a detecting support smaller than ten. Then $w_g<M$. For each of the finitely many forbidden triangles used in the proof we supply one such support. Take a number $t$ strictly between the largest of their weights and $M$. The open cones
\[
 C_i=\{x:\min_{z\in E_{|i|}}\operatorname{sgn}(i)z^Tx>t\|x\|\}
\]
are convex, contain no zero and satisfy $C_{-i}=-C_i$. For every required face $f_j$ choose $x_j$ in its common cone. Openness permits the choices to be in general position: at each step avoid all spans of at most two previous choices. No forbidden triangle has a common direction. This use of a lower threshold avoids any assumption about genericity at an optimal tangency.

For a quadruple $J=(j_0,j_1,j_2,j_3)$ in increasing order, write $D_l$ for the determinant omitting column $l$ from the matrix of its directions, keeping the other columns in order. Set $s_l=(-1)^l\operatorname{sgn}(D_l)$. The cofactor identity gives
\[
              \sum_{l=0}^3 |D_l|s_l x_{j_l}=0 .
\]
For any nonempty proper subset $P$ of the four positions, form the signed label set
\[
 K(P)=\left(\bigcap_{l\in P}s_l f_{j_l}\right)
 \cup\left(\bigcap_{l\notin P}(-s_l) f_{j_l}\right).
\]
Here multiplication of a face by a sign acts on all its labels. The sum over $P$ equals the negative sum over its complement. By convexity it lies in every cone labeled by $K(P)$. If this set is nonempty the sum cannot be zero. Therefore $K(P)$ cannot contain an opposite pair or a forbidden triangle up to reversal.

For each quadruple retain only the determinant sign rows passing all these tests. A triple of indices appearing in two quadruples has the same determinant sign in both tables. Joint consistency is necessary. We do not assume that a compatible assignment would suffice for realization. The local construction uses only open convexity and antipodal symmetry, so increasing the number of generating points cannot remove the obstruction.

\subsection*{One obstruction by hand}
For type 5 take the following extra faces. Each row gives a shorter support by adjoining the extra face to the listed zero-based indices of the original support. Incidence parity and the alternating count can be checked directly.
\[
\begin{array}{c|l|c}
\text{extra face}&\text{indices}&\text{size}\\\hline
124&0,1,4,5,7,8,9&8\\
23\bar4&0,1,2,3,5&6\\
2\bar3 4&4,5,7,8,9&6\\
235&0,1,2,3,4,5,8&8
\end{array}
\]
Let $d_{ijk}$ denote the sign of the determinant on $x_i,x_j,x_k$ in that order. Up to simultaneous reversal of the row, the tests on $K(P)$ allow these rows in deletion order:
\[
\begin{array}{c|l}
 J& (\operatorname{sgn}D_0,\ldots,\operatorname{sgn}D_3)\\\hline
2789& (++--),\ (+-++)\\
2479& (++++),\ (+-+-),\ (+---)\\
2478& (+++-),\ (+--+)
\end{array}
\]
The first gives $d_{279}=d_{278}$, the second $d_{279}=d_{247}$, and the third $d_{278}=-d_{247}$. This is impossible.

\paragraph{The full finite check.}
For the other two types the same rule gives slightly larger systems. The following counts use only the quadruples in \texttt{obstructions.json}.
\[
\begin{array}{r|rrrrr}
\text{type}&\text{directions}&\text{forbidden faces}&\text{quadruples}&
 \text{sign variables}&\text{conflict leaves}\\\hline
 2&7&5&21&31&130\\
 3&7&4&6&18&2\\
 5&5&4&3&9&2
\end{array}
\]
The first check propagates signs fixed by every surviving row and branches on both values of a free sign. Every leaf has an empty table. The second eliminates one sign at a time by joining all tables containing it and projecting away that sign. It also tests shorter supports directly on the union of forced triangles. Both checks yield a contradiction for each type. The scripts use integer and rational arithmetic and require no external solver. This completes \hyperref[th:12]{Theorem 12}.\hfill$\square$

\section{The sharp maximum for five labels in space}\label{sec:16}
Let $\ell(E)$ be the fewest faces, modulo reversal, in a detecting support whose minimum weight equals $M$. We now fix the number of available labels. A support may omit labels.
\begin{thm}\label{th:13}
For $d=3$, $m=5$ and $M>0$, the possible values of $\ell(E)$ for compact convex inputs are exactly
\[
                     4,\quad 6,\quad 8,\quad 10,\quad 12,\quad 14 .
\]
Five triangles suffice for fourteen. Both twelve and fourteen occur with a unique optimal support and persist under small Hausdorff perturbations. For point inputs the maximum is eight.
\end{thm}

\subsection*{Why a candidate of size sixteen forbids every other face}
The matrix $B$ has 20 rows and 40 columns. Binary elimination gives ranks 15 for $B$ and 16 after appending $a^T$. On a shortest optimal support $S$ the only nonzero dependency is $S$ itself. Indeed a proper nonzero dependency or its complement in $S$ would detect. Thus $|S|\le16$, and summing all ridge equations shows that $|S|$ is even.

Suppose $|S|=16$. Its columns span the column space of $B$. For any $f\notin S$, express $B_f$ as a sum of columns from $S$. Including $f$ gives a cycle. Toggle $S$ if necessary to obtain a detecting cycle containing $f$. Its size is even and at most 17. Size 16 would replace a single column of $S$ by one with the same boundary. This is impossible since the three signed edges recover the labels and all relative signs. Thus this cycle uses at most fourteen faces, so $w_f<M$.

Consequently we can choose a single $t$ with $\max_{f\notin S}w_f<t<M$. At this threshold the open cones of the preceding section have precisely the sixteen required triple intersections modulo reversal. Choose one generic direction per face as there. All twenty-four outside faces are forbidden in the $K(P)$ test.

\subsection*{Finite exclusion}
The detecting solutions form an affine space of dimension 24. To reproduce the enumeration, order three-element subsets lexicographically and append suffix signs in the order $++,+-,-+,--$, with first sign positive. Use bit zero for the first face. Solve the augmented system once and add all binary combinations of a kernel basis. Among $2^{24}$ solutions, $1\,917\,280$ have size sixteen. Exactly $126\,720$ of these have column rank fifteen on $B$. Label permutations and switches modulo global reversal give 66 disjoint orbits of size $1\,920$. The verification expands each orbit and checks equality with the enumerated set. This also checks the reduction without assuming freeness.

For each representative take its faces in increasing bit order, starting at index zero. For each selected quadruple, test all sixteen sign rows on the four ordered minors. Discard a row if some $K(P)$ contains opposite labels or a triangle outside $S$ up to reversal. Identify sign variables on identical ordered triples across tables. The contradictions in the supplied data use the following numbers of tables.
\[
\begin{array}{r|rrrr|r}
\text{tables per representative}&1&3&6&8&\text{total}\\\hline
\text{representatives}&60&3&2&1&66\\
\text{supports}&115200&5760&3840&1920&126720
\end{array}
\]
For example the first mask is $4739475074$ and its quadruple $(0,3,6,14)$ has no surviving row. For the six multi-table checks it suffices to eliminate a sign by joining all tables containing it on their shared variables and projecting it away. A row on the remaining variables survives exactly when one of the two signs extends it to every joined table. Each check yields an empty relation. The table counts describe sufficient contradictions, with no minimality claim.

The file \texttt{cores8.json} lists the mask, orbit size and quadruples for each case. The script \texttt{upper8.py} checks the coverage and uses propagation and branching. The alternative \texttt{audit8.py} uses the elimination just described. A separate Gray code enumeration in C++ checks the counts using the opposite pivot order. This excludes sixteen.

\subsection*{Two integer constructions}
Take the convex hull in each row, separately for each block. A dash denotes an omitted vertex.
\[
\begin{array}{cc|rrr}
\ell&i&v_1&v_2&v_3\\\hline
14&1&(-6,5,-12)&(-4,-1,-4)&(4,-1,-4)\\
&2&(4,-2,3)&(5,-4,-3)&(9,7,-1)\\
&3&(-43,-18,-27)&(-25,-6,18)&(-9,9,-1)\\
&4&(-4,3,-5)&(0,3,1)&(37,23,15)\\
&5&(-5,6,4)&(-1,3,-1)&(23,12,-12)\\\hline
12&1&(-20,-1,0)&(-3,-11,-10)&(-2,-4,-1)\\
&2&(-6,16,-10)&(10,-1,-18)&\text{---}\\
&3&(-2,-9,-3)&(3,-2,2)&(10,1,-11)\\
&4&(-16,-2,4)&(-1,14,-4)&(0,4,5)\\
&5&(-5,2,-6)&(-4,1,-4)&(1,2,7)
\end{array}
\]
Let $H=\{f:w_f>0\}$. In each example the restricted kernel has a single nonzero vector, and it detects. Its support is all of $H$ in the first block and omits exactly $(3,-4,-5)$ in the second.
\[
\begin{array}{c|rrcc}
\ell&|H|&\operatorname{rank} B_H& M^2&\text{limiting face}\\\hline
14&14&13&289/1409&(1,-3,4)\\
12&13&12&20808/110077&(2,4,5)
\end{array}
\]

\subsection*{Checking the distances and uniqueness}
The following table gives the complete positive part for fourteen. Each triple is written with its smallest absolute label positive.
\[
\begin{array}{c|r@{\qquad}c|r}
f&w_f^2&f&w_f^2\\\hline
(1, 2, -3)&48841/73058&(1, -4, -5)&198025/382886\\
(1, -2, 3)&1225/2286&(2, -3, 4)&196/389\\
(1, 2, -4)&2209/2537&(2, -3, -4)&126002/174267\\
(1, -2, 5)&1701/1495&(2, -3, 5)&43/83\\
(1, -3, 4)&289/1409&(2, -3, -5)&1/3\\
(1, 3, -5)&1/3&(2, 4, 5)&3481/11522\\
(1, 4, 5)&121/41&(3, 4, 5)&1371241/192450\\
\end{array}
\]
For each face let $V$ be the union of the signed vertex lists. A certificate gives points $u_j\in V$ and positive integers $c_j$. Form $p=\sum_j c_j u_j/\sum_j c_j$. Verify
\[
               \min_{v\in V}p^Tv=\|p\|^2 .
\]
Then $p$ is a closest point by the supporting inequality, also when $p=0$. For instance the limiting face of the first block uses
\[
 p=\frac{3393(-4,-1,-4)+7440(0,3,1)+1848(9,-9,1)}{12681}.
\]
The file \texttt{weights8.csv} includes all eighty certificates, including the zero distances. Direct subset checks on $H$ test ridge parity and alternation independently of the rank computation. By \hyperref[th:1]{Theorem 1} the sole nonzero cycle on $H$ gives the optimum, and every other detecting support has minimum weight zero.

\paragraph{Stability.}
If each input moves by at most $\delta$ in Hausdorff distance, every signed convex combination has a corresponding combination within $\delta$ in either direction. Thus each weight changes by at most $\delta$. The exhibited support retains minimum weight at least $M-\delta$, while every competitor has minimum weight at most $\delta$. For $\delta<M/2$ the same support remains uniquely optimal. In particular adding a small closed ball to each input gives full-dimensional examples.

\paragraph{Completing the spectrum.}
Three coordinate unit vectors give four, with two zero labels added. For six and eight use the pole construction above with a regular equatorial $2k$-gon for $k=3,4$ and pad with zero if needed. With $c=\cos(\pi/(2k))$ the optimal margin is $c/\sqrt{1+c^2}$. Only adjacent edges qualify in the positive pole link. That link is a nonempty even subgraph of the polygon since the equatorial inputs alone have zero margin. It therefore uses the entire polygon, and the $2k$ triangles detect by the same wraparound argument. This attains the point bound. \hyperref[th:12]{Theorem 12} gives ten. The two blocks give the remaining sizes. If $M=0$, any complete three-label block gives four. \hfill$\square$

\section{Five congruent segments and one translation}\label{sec:17}
In the preceding construction each input could have three vertices. We now impose two endpoints, equal lengths and fixed directions. The only parameter in the main example moves one segment along the first coordinate axis.

\begin{thm}\label{th:14}
For five nondegenerate segments of equal length in $\R^3$ the sharp maximum of $\ell$ is fourteen. There is a fixed list of five segment directions for which translations realize the entire spectrum of \hyperref[th:13]{Theorem 13}. In fact, take the following endpoints.
\[
\begin{array}{c|rr}
 i & A_i & B_i\\\hline
 1&(-20,3,-21)&(20,3,-21)\\
 2&(31,0,-28)&(7,0,4)\\
 3&(t-31,0,-29)&(t-7,0,3)\\
 4&(19,3,30)&(-5,3,-2)\\
 5&(5,3,-2)&(-19,3,30)
\end{array}
\]
All five lengths are 40. Let $\alpha$ be the smaller root of
\[
 190821t^2-4603712t+6005839=0,
\qquad \beta=49/16,\qquad \gamma=83/17 .
\]
For $0\le t\le6$ the margin is positive, and the shortest optimal support is unique with size
\[
\begin{array}{c|cccc}
 t &[0,\alpha)&[\alpha,\beta)&[\beta,\gamma)&[\gamma,6]\\\hline
 \ell&14&12&10&8 .
\end{array}
\]
\end{thm}

\paragraph{Supports.}
Use the face order of \hyperref[sec:16]{Section 16} with indices starting at zero. Write $S_n$ for the following supports. Removing a face from the list of eligible faces need not simply remove it from a shortest certificate. Entire cycles can change.
\[
\begin{array}{c|l}
 n & \text{indices of } S_n\\\hline
14&1,2,5,10,14,17,20,23,26,27,30,31,32,36\\
12&1,5,10,11,14,20,23,26,27,31,32,36\\
10&1,5,10,11,14,20,23,26,32,35\\
8 &4,5,10,11,20,23,32,35
\end{array}
\]
Direct substitution gives $Bx=0$ and $a^Tx=1$ for each. We prove the assertion over whole intervals. The key is to keep track of possible competitors even when the optimum has ties.

\subsection*{Bounding all competitors on a closed interval}
For face $i$ let $v_j(t)$ be its six signed endpoints, in label order with $A$ before $B$. On $I=[l,r]$ choose convex coefficients of a nearest point at the midpoint. Hold them fixed, writing $p(t)$ for the resulting affine combination and $z=p((l+r)/2)$. Put
\[
 U_i=\max_{t=l,r}\|p(t)\|^2,\qquad
 L_i=\frac{\max(0,\min_{t=l,r;\,j} z^Tv_j(t))^2}{\|z\|^2},
\]
with $L_i=0$ for $z=0$. Convexity of the squared norm gives the upper bound and testing on the fixed direction $z$ gives the lower bound. Thus $L_i\le w_i(t)^2\le U_i$ throughout $I$. Any convex coefficients suffice for validity.

For a proposed support $S$ take $h=\min_{i\in S} L_i>0$. Every competitor reaching its value is contained in $H=\{i:U_i\ge h\}$. Enumerate all detecting subsets $Y$ of $H$. For every $Y\ne S$ verify
\[
 |Y|>|S|,\qquad
 \min_{j\in Y} U_j\le L_i\quad\text{for every }i\in S\setminus Y .
\]
Indeed the minimum on $Y$ is already at most every shared weight. The second test handles the remaining weights of $S$. This proves optimality and uniqueness among shortest supports while allowing longer ties.

\paragraph{Subdivision record.}
Isolate three closed windows, with endpoints given by exact terminating decimals. Bisect the intervening closed intervals until the preceding checks succeed.
\[
\begin{array}{c|c|r}
 I& S &\text{accepted intervals}\\\hline
{}[0,1.38]&S_{14}&9\\
{}[1.39,3.06]&S_{12}&13\\
{}[3.07,4.88]&S_{10}&22\\
{}[4.89,6]&S_8&3
\end{array}
\]
Within each window the next table gives two critical indices $u,v$. Set $h=\min(L_u,L_v)>0$. The only detecting subsets of $H$ are the two adjacent supports. For each index in their union except $u,v$, the lower bound exceeds $\max(U_u,U_v)$.
\[
\begin{array}{c|cc|c|c}
 I&u&v&w_v^2&\text{adjacent sizes}\\\hline
{}[1.38,1.39]&31&11&257049/106690&14,12\\
{}[3.06,3.07]&31&35&63504/34429&12,10\\
{}[4.88,4.89]&1&4&40401/22078&10,8
\end{array}
\]
The file \texttt{cover9.csv} records all fifty intervals. Each $H$ has at most fifteen faces. The two checks use binary elimination and direct subset enumeration, respectively.

\subsection*{Exact crossings}
In each window $v$ omits label three. Its constant squared distance is obtained by the projection check of \hyperref[sec:16]{Section 16}. For the moving face the local formulas are
\[
 w_{31}^2=\frac{9(4t-49)^2}{13t^2-336t+7497}
 \quad\text{in I, II},\qquad
 w_1^2=\frac{9(4t+79)^2}{2(317t^2+1659t+8217)}
 \quad\text{in III}.
\]
For face 31 take endpoints numbered $(1,3,4)$ and for face 1 take $(0,3,4)$, starting at zero in each six-point list. Call the three points $a,b,c$. With $N=(b-a)\times(c-a)$ the plane projection is $p=(N^Ta)N/(N^TN)$. The displayed formulas follow by squaring. To certify this projection on each window we check strictly positive barycentric numerators, $N^TN>0$, and
\[
            (N^Ta)N^T(v_j-a)\ge0 \quad\text{for every endpoint}.
\]
The barycentric numerators come from solving the two by two Gram system with columns $b-a,c-a$ by Cramer's rule. Each polynomial tested has degree at most four since all motion is parallel and $N$ is affine. The script \texttt{roots9.py} maps the window to $[0,1]$ and interpolates at $0,1,2,3,4$ in the new variable. For power coefficients $a_j$ the degree-four Bernstein coefficients are
$\sum_{j=0}^i a_j\binom{i}{j}/\binom{4}{j}$. Their signs certify the inequalities because the Bernstein basis is nonnegative and sums to one.

After clearing positive denominators, $w_u^2-w_v^2$ has the sign of the following expressions in order:
\[
\begin{array}{l}
190821t^2-4603712t+6005839,\\
(16t-49)(28696t-607453),\\
-(17t-83)(73317t+385642).
\end{array}
\]
Each changes from positive to negative once in its window. In the first window $S_{14}$ has value $w_u$ and $S_{12}$ has value $\min(w_u,w_v)$. Thus both are optimal from $\alpha$ through $1.39$ and the shorter wins the tie. In each later window the two values are $w_u,w_v$ respectively, so the smaller size also applies at equality.

\paragraph{Four and six by translation.}
Keep the half-segment vectors fixed. Place the centers at a large common multiple of the padded point examples for four and six in \hyperref[sec:16]{Section 16}. After dividing by that multiple the inputs converge to those points. For four the only eligible faces at the optimum are the complete block. For six the only eligible faces are the six consecutive pole triangles, since any equatorial triple has distance at most $1/2$ and the margin is $\sqrt{3/7}$. In either case all other faces have a strict gap, so the support persists by the perturbation argument. \hyperref[th:13]{Theorem 13} gives the upper bound. \hfill$\square$

\clearpage
\section{Parallel segments and the role of length}\label{sec:18}
The effect of fixing a common direction depends on whether the segments have the same length. Keep $d=3$, and allow unused labels as before.
\begin{thm}\label{th:15}
For five parallel segments of positive length with $M>0$, the possible values of $\ell$ are
\[
\begin{array}{l|l}
 \text{common length}&4,6,8\\
 \text{arbitrary lengths}&4,6,8,10,12 .
\end{array}
\]
Even the fixed list of lengths $(1,100,1,100,1)$ realizes the entire second row by translations. For $m\ge3$ parallel segments of a common positive length the sharp maximum is $2m-2$.
\end{thm}

\subsection*{A certificate from an upper surface}
Choose the common direction as vertical. Write centers as $(p_i,z_i)\in\R^2\times\R$ and half-lengths as $h_i$. For a signed label $s=\epsilon i$ put
\[
 q_s=(\epsilon p_i,\epsilon z_i-h_i),\qquad K=\operatorname{conv}\{q_s\}.
\]
For every upper unit normal $v$ with $v_3\ge0$ the signed score equals $v^Tq_s$. Hence every upper supporting plane of $K$ has support value at least $M$. Its incident signed labels cannot contain an opposite pair, since the two scores sum to $-2h_i v_3\le0$.

We may perturb centers into general position while keeping all lengths fixed. We need full dimension, distinct projected points, no three projected points collinear and no four lifted points from distinct labels coplanar. These avoid finitely many proper polynomial zero sets. At positive margin, a bound on $\ell$ for such perturbations passes to the limit by taking a constant support subsequence and using continuity of all weights and of $M$. In particular a putative counterexample to an upper bound persists under small perturbations.

Project the upper surface onto $P=\operatorname{conv}\{\pm p_i\}$. This gives a triangulated disk, since the upper surface is the graph of the maximum height above each point of $P$ and its nonvertical facets are triangles. Each triangle has weight at least $M$ by its upper normal. The polygon has $2k$ boundary vertices in antipodal pairs, $k\ge2$. Write $r$ for the number of interior vertices. Euler's formula gives
\[
                       T=2k+2r-2
\]
triangles. Passing to reversal classes and reducing multiplicities modulo two gives a cycle, since interior edges cancel and boundary edges come in opposite pairs.

\paragraph{Detection directly from the boundary.}
On the signed disk let $u_i$ be the sign bit at a vertex, zero for positive. Assign the bit $u_i(u_i+u_j)$ to an edge ordered by increasing absolute label. On a triangle the sum of the three edge bits is
\[
                (u_1+u_2)(u_2+u_3)
\]
in local label order. This is the alternating indicator. On a pair of opposite boundary edges the sum is the sign change $u_i+u_j$. Taking one half of the boundary from a vertex to its opposite therefore gives total one. The resulting cycle detects, so $\ell\le T$.

\paragraph{Common lengths.}
Translating $K$ vertically by the common half-length makes it centrally symmetric. For a projected interior point the vertical fiber has positive length. Central inversion exchanges upper and lower endpoints, so opposite lifts over interior points cannot both be upper vertices. Thus $r\le m-k$ and $\ell\le2m-2$.

To attain the bound take the regular equatorial $2(m-1)$-gon and one pole label as in \hyperref[sec:16]{Section 16}. At the point optimum every detecting support must use the pole. Its positive pole link must contain the entire polygon, since only consecutive edges can occur and this nonempty link has even degrees. For $m=3$ the same argument uses a square. For any fixed positive lengths, scale the centers far enough apart according to this point example. After rescaling, no shorter support can become optimal by continuity and finiteness. The common-length upper bound gives equality for equal lengths.

In fact for prescribed unequal lengths the same construction still attains $2m-2$. Once the centers are scaled sufficiently, no optimal detecting support can omit the pole or use a nonconsecutive pole triangle. Otherwise a constant subsequence after rescaling would contradict the point example. The entire pole link is therefore forced. Its triangles alone detect and all attain at least the optimum, so extra equatorial triangles are unnecessary. Padding the smaller examples with centers at zero gives four, six and eight on five prescribed lengths. The padded segments contain zero and have zero weight in every incident face.

\paragraph{Arbitrary lengths on five labels.}
Now $r\le10-2k$, so $T\le18-2k\le14$. For fourteen to be shortest, equality throughout is necessary. The rim must be a quadrilateral with labels $\pm a,\pm b$, and all six remaining signed points must be interior vertices. No two triangles can agree modulo reversal, since cancellation would shorten the certificate. The fourteen columns form a minimal dependency by the argument of \hyperref[sec:16]{Section 16}. We next exclude this equality case.

\subsection*{Screening the possible disks}
There are $715\,440$ detecting supports of size fourteen. Of these $245\,760$ have boundary rank thirteen and fall into 141 orbits. The script \texttt{upper10.py} checks these counts and exact orbit coverage by the affine enumeration of \hyperref[sec:16]{Section 16}.

For each representative $S$ choose a lift of every triangle, meaning one of its two simultaneous signs. Fix the first lift to remove global reversal. Each of the $2^{13}$ choices gives a signed edge multiset. For a given $a<b$, require the four edges $(\pm a,\pm b)$ to occur once each and every other used edge twice. Every interior vertex must occur in at least three triangles. Each rim vertex must occur at least twice, since a single incident triangle would contain its two opposite neighbors. These are necessary tests only.

To speed up this check, record the parity of edge occurrences with first sign positive for each edge class. Reversing one triangle toggles exactly its column of $B$. For a fixed rim the required vector has ones just at $(a,b)$ and $(a,-b)$. Rank thirteen makes the lift unique if it exists after fixing the first triangle. The full multiplicity tests give
\[
\begin{array}{c|rrrr}
 \text{lifts passing, over all rims}&0&1&2&3\\\hline
 \text{orbits}&112&21&7&1 .
\end{array}
\]
The remaining 29 orbits will be excluded using their unsigned reversal classes, independently of the particular lift.

\subsection*{Covering the possible extra faces}
Fix one remaining representative $S$. Call a set $H\supseteq S$ admissible if it contains no detecting subset with fewer than fourteen faces. If $S$ were shortest, the set of all faces of weight at least $M$ would be admissible. An obstruction must allow for extra faces outside $S$.

For each $S$ we supply lists $L\supseteq S$ such that every admissible $H$ lies inside at least one list. For 26 representatives one list suffices. It includes every face $f$ for which $S\cup\{f\}$ is admissible. For the other three we separate incompatible extensions. The masks use the order of \hyperref[sec:16]{Section 16}.
\[
\begin{array}{r|rrr}
 \text{representative mask}&929270338&1469417025&5023998732\\\hline
 \text{number of lists}&43&42&40
\end{array}
\]
To verify coverage, start with $S$ and consider additions in increasing index order. At each node discard any addition that already produces a shorter detecting subset. If the current set together with all surviving additions lies in a supplied list, stop on this branch. Otherwise recurse on each possible next addition. This is exhaustive because inadmissibility persists under further additions. The checker also verifies containment of the current set at every node.

\subsection*{Excluding each list}
If the actual good set lies inside $L$, all faces outside $L$ have weight strictly below $M$. Take a positive threshold between their maximum weight and $M$. Choose generic directions for $S$ as in \hyperref[sec:15]{Section 15}. Apply its $K(P)$ test with every face outside $L$ forbidden. Membership in $L\setminus S$ imposes no requirement. Thus the test excludes every admissible set covered by this list if its sign tables contradict one another.

The file \texttt{proof10.json} stores the list masks and the selected quadruples, indexed from zero in increasing bit order within $S$. The 151 contradictions use between one and 44 quadruples each. In 77 cases a single table is empty. The first verifier propagates equalities and oppositions between pairs of determinant signs that hold on every remaining row of a table. It takes their transitive closure and removes inconsistent rows until a table is empty. A second verifier constructs rows using all seven unordered bipartitions, joins on shared signs and eliminates one sign at a time. The largest join uses six variables. Both verifiers give contradictions for all lists. This rules out fourteen. Since every cycle has even size, twelve is an upper bound.

\subsection*{Two examples with the same lengths}
The following table gives the horizontal point and vertical interval of each segment. Translating the third segment horizontally changes the shortest size.
\[
\begin{array}{c|rr}
 i&p_i&[z_i-h_i,z_i+h_i]\\\hline
 1&(-1,-10)&[25,26]\\
 2&(18,-15)&[-95,5]\\
 3&(x,-8)&[-8,-7]\\
 4&(25,10)&[-13,87]\\
 5&(8,-9)&[-6,-5]
\end{array}
\]
For $H=\{f:w_f\ge M\}$ the exact calculation gives the sizes of all detecting subsets of $H$, with multiplicity.
\[
\begin{array}{r|rcrl}
 x&|H|& M^2&\max_{f\notin H}w_f^2&\text{sizes}\\\hline
 -11&12&753424/7211&40005625/389122&12\\
 -15&15&9947716/96035&40921609/410474&10,10,12,12
\end{array}
\]
For each of the eighty distances, \texttt{weights10.csv} gives a convex combination satisfying the projection inequality. The script \texttt{lower10.py} checks all subsets of each $H$. Every listed support uses a face of weight exactly $M$, proving optimality by \hyperref[th:1]{Theorem 1}. In the first example the optimal support is unique. The strict gap to every competitor also gives stability under small perturbations. This completes \hyperref[th:15]{Theorem 15}.\hfill$\square$

\section{One exceptional length}\label{sec:19}
Keep the direction common and vertical. How many lengths must change from a common value before twelve faces can be necessary? Here centers may be chosen freely.
\begin{thm}\label{th:16}
For five parallel segments in $\R^3$ with four equal positive lengths and one different positive length, the possible shortest sizes at $M>0$ are
\[
                             4,\quad 6,\quad 8,\quad 10 .
\]
This holds as a spectrum within each of the two families, one longer and one shorter. The examples for ten use specific ratios. Thus the minimum number of exceptions to a common length needed for twelve is two.
\end{thm}

\subsection*{One shorter segment}
In fact suppose $m-1$ half-lengths equal $h$ and the remaining half-length is smaller. Translate the upper hull construction of \hyperref[sec:18]{Section 18} upward by $h$. Relative to the centrally symmetric hull of the signed centers, both lifts of the exceptional label have moved upward. The projected polygon is unchanged. The maximum height above every projected point can only increase, as is seen by keeping convex coefficients fixed.

Consequently any ordinary vertex on the new upper surface already lay on the old upper surface. Over an interior projected point the old vertical fiber has positive length. Central symmetry therefore rules out having both signs of an ordinary interior label on the new upper surface. Only the exceptional pair can contribute a duplicate. With $2k$ boundary vertices this gives
\[
                r\le m-k+1,\qquad T=2k+2r-2\le 2m .
\]
The perturbation argument of \hyperref[sec:18]{Section 18} applies with the lengths fixed. This proves the required bound for $m=5$.

\subsection*{One longer segment}
Write $c_i$ for the centers. Let the first four half-lengths be $h$ and the last $h+\delta$ with $\delta>0$. By perturbing centers we may take
\[
                      A=\operatorname{conv}\{\pm c_i:1\le i\le4\}
\]
full dimensional and simplicial. Its facet triangles modulo reversal form a detecting support $D$. Indeed the radial projection of its boundary is an antipodal sphere. The quotient fundamental cycle evaluates to one on the square of the sign-change class of \hyperref[sec:2]{Section 2}. Each edge is in two facets and the facet adjacency graph is connected, so no proper nonempty subset is a cycle. The number of facet classes is four or six by Euler's formula.

\subsection*{Replacing triangles by cones}
For a unit direction $v$ put
\[
 R(v)=\max_{i\le4}|c_i^Tv|-h|v_3|,\qquad
 E_s(v)=s c_5^Tv-(h+\delta)|v_3|\quad(s=\pm1).
\]
The largest of these three scores is at least $M$. At each outward facet normal of $A$ mark the facet with $s$ if $E_s>R$. This sign is unique since $A$ contains zero in its interior. Leave ties unmarked. Opposite facets receive opposite marks or both remain unmarked.

Keep each unmarked facet. Replace a marked triangle by the three triangles joining its edges to the signed label $s5$. Work modulo reversal and add modulo two, obtaining $S$. A replacement changes the chain by the boundary of a signed tetrahedron. Thus it preserves the cycle condition and detection, since the alternating indicator is a cocycle. Every unmarked triangle has weight at least $M$.

\paragraph{Why every surviving cone triangle qualifies.}
Fix an actual signed edge of $A$. Its two adjacent facet normals are connected by a spherical arc of supporting normals on which both endpoints attain $R$. For a surviving triangle with apex $s5$, exactly one adjacent facet is marked $s$. At its normal $E_s-R>0$, and at the other normal $E_s-R\le0$. At equality on the arc, $E_{-s}<R$, since $\max_{i\le4}|c_i^Tv|>0$. Hence the two edge endpoints and the apex all score at least $M$. This argument accounts for cancellations before testing weights. A canceled triangle need not qualify.

If $A$ has only three vertex pairs, $S$ uses at most four labels. The four-label boundary matrix has rank eight, so a minimal detecting subset has even size at most eight. Otherwise $D$ has size six. At most two marked classes give at most ten triangles. For the remaining cases we make a finite check.

\paragraph{Enumeration.}
Use the sixteen classes on the first four labels. Enumerate every six-element detecting set with a one-dimensional binary kernel. For each representative triangle choose independently among no mark and the two signs, using the first sign positive for the triangle. Form $S$ as above and test all dependencies on its columns.
\[
\begin{array}{l|r}
\text{six-element starting sets}&48\\
\text{mark patterns including starting set}&34992\\
|S|\ge12&11744\\
\text{no detecting subset smaller than twelve}&3904
\end{array}
\]
In all 3,904 remaining cases $|S|=12$. They lie in twelve orbits under signed permutations. The enumeration uses a superset of the geometric possibilities.

\subsection*{The last twelve orbits}
For eleven orbits the covering argument of \hyperref[sec:18]{Section 18} applies with the cutoff changed to twelve. A list covers a possible set of faces of weight at least $M$ when it contains that set. To verify coverage, extend $S$ in index order, deleting any addition that already gives a detecting subset of size below twelve. Stop a branch when its full surviving tail together with its prefix fits one list. Check the prefix itself at every node.

The 21 lists in \texttt{proof11.json} cover all these extensions. Nine representatives need just one supplied list each. Masks $358721634$ and $4598539974$ use three and nine lists respectively. Each list is impossible by the $K(P)$ test of \hyperref[sec:15]{Section 15} on the twelve required directions, forbidding faces outside the list. Sign propagation and separate table elimination both give a contradiction for every list.

\paragraph{An alternating hexagon.}
The remaining orbit has mask $4967271628$ in \hyperref[sec:16]{Section 16} order. For each of its 64 patterns the checker verifies the following property before relabeling. There is an ordinary label $j$ contained in every triangle of $D$. Lift all six triangles to contain $+j$, reversing marks as necessary. Each of the other six signed vertices then occurs twice, once with mark zero and once with the same fixed nonzero mark $s$ throughout. Hence the six facets around $c_j$ are alternately marked $s$ and unmarked in cyclic order.

To see the obstruction, take the polar $A^\circ=\{y:y^Tx\le1\text{ for all }x\in A\}$. Its face $c_j^Ty=1$ is a convex hexagon. In cyclic order the vertices are the six incident facet normals divided by their respective support values. For a vertex $y$ the exact marking rule is
\[
       s c_5^Ty>1+\delta|y_3|
       \quad\Longleftrightarrow\quad
       (s c_5+\delta e_3)^Ty>1\ \text{ and }\
       (s c_5-\delta e_3)^Ty>1 .
\]
Each open half-plane on the hexagon must contain all three marked vertices. Its closed complement can contain at most one of the three intervening vertices, since the vertices cut off by a half-plane form a consecutive block. Two complements cannot cover all three unmarked vertices. This proves the contradiction, including possible ties in the marking rule.

The file \texttt{patterns11.csv} records the orbit counts. The script \texttt{upper11.py} checks all mark patterns, orbit membership and the hexagon condition. The scripts \texttt{exclude11.py} and \texttt{audit11.py} verify the sign obstructions. This proves the upper bound for one longer segment.

\subsection*{Sharpness in both directions}
Each row below gives a horizontal point and a vertical interval. The first example has one segment of length 24 and four of length one. The second has one segment of length one and four of length 22.
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\text{one longer}}&\multicolumn{2}{c}{\text{one shorter}}\\
 i&p_i&\text{interval}&p_i&\text{interval}\\\hline
1&(-2,8)&[-14,10]&(2,10)&[-8,14]\\
2&(-1,4)&[-1,0]&(2,6)&[0,1]\\
3&(-4,-2)&[-9,-8]&(-4,1)&[15,37]\\
4&(2,2)&[-3,-2]&(5,-1)&[2,24]\\
5&(-3,0)&[3,4]&(-2,3)&[-24,-2]
\end{array}
\]
In each case the ten heaviest faces form a detecting support $S$. Their indices are
\[
\begin{array}{c|l}
\text{one longer}&0,1,4,8,14,16,24,30,37,38\\
\text{one shorter}&0,1,4,8,13,14,22,24,30,37 .
\end{array}
\]
The separation between these ten and the remaining thirty is strict.
\[
\begin{array}{c|rr}
 &\min_{f\in S}w_f^2 & \max_{f\notin S}w_f^2\\\hline
 \text{one longer}&6084/701&756/89\\
 \text{one shorter}&4212/269&760384/51859
\end{array}
\]
For each case \texttt{lower11.py} verifies all forty distances by the convex combination and supporting inequality of \hyperref[sec:16]{Section 16}, then checks each nonempty subset of the ten faces. Only the full set detects. Therefore the first numerical column equals $M^2$ and the support is uniquely optimal. The strict gap also gives an open neighborhood of each construction with the same unique support.

For four, six and eight apply the prescribed-length constructions of \hyperref[sec:18]{Section 18}. Thus both examples give length lists on which every even size from four through ten occurs by translation. Equal lengths give at most eight, one exception gives at most ten and the list $(1,100,1,100,1)$ attains twelve. This completes \hyperref[th:16]{Theorem 16}.\hfill$\square$

\section{Arbitrarily small length differences}\label{sec:20}
For five parallel segments let $M_8$ be the best minimum weight among detecting supports of size at most eight. Write $h_i$ for half-lengths and $\Delta=\max h_i-\min h_i$. Centers may coincide.
\begin{thm}\label{th:17}
For every prescribed nonconstant list of five positive lengths in $\R^3$ there is a placement with a unique optimal support of size ten. For every placement,
\[
                      0\le M-M_8\le\Delta .
\]
The construction gives $M-M_8\ge\Delta/20$. In particular, for four equal lengths and one exceptional length, the maximum of $\ell$ over placements with $M>0$ is ten at every unequal ratio and eight at equality.

For any fixed centers and fixed common direction, however, $\ell\le8$ whenever $\Delta$ is sufficiently small. The allowable bound on $\Delta$ may depend on the centers.
\end{thm}

\paragraph{The upper estimate.}
Replace all half-lengths by the midpoint of their range. Each input moves by at most $\Delta/2$ in Hausdorff distance. Both $M$ and $M_8$ are 1-Lipschitz in the maximum input distance, by the same convex combination argument as in \hyperref[sec:16]{Section 16}. At equality of lengths they coincide by \hyperref[th:15]{Theorem 15}, also at zero margin. This proves the estimate.

\subsection*{A uniform construction}
Relabel so $h_1$ is largest and $h_2$ smallest. Work in units such that $h_1\le1/1000$. All conclusions scale back by a common dilation. Put
\[
 B=5/3,\quad R=4/3,\quad d=1/3,\quad D=(h_1+h_2)/2.
\]
Let $T>0$ be the unique solution of $W+DT=B$ with $W=\sqrt{1+T^2}$. Take vertical segments of half-length $h_i$ with centers
\[
\begin{array}{c|rrr}
 i&x_i&y_i&z_i\\\hline
1&0&B&0\\
2&0&B-\Delta T/2&0\\
3&5/4&0&W/T+h_3\\
4&-1&d&(W-d)/T+h_4\\
5&1&d&-(W-d)/T-h_5 .
\end{array}
\]
Two pairs of directions distinguish the first two labels. Horizontal directions favor the higher center in the second coordinate. In tilted directions the shorter length outweighs that advantage.

\subsection*{Separating the face weights}
Use the face numbering of \hyperref[sec:16]{Section 16}. At the auxiliary limit $h_i=0$ we have $T=R$, $W=B$, and the first two centers coincide. The last three centers are $(5/4,0,5/4)$, $(-1,d,1)$ and $(1,d,-1)$. The forty squared distances split as follows.
\[
\begin{array}{c|l|c}
 &\text{indices}&w_f^2\\\hline
 A&0,1,4,8,37,38&\ge50/41\\
 C&12,14,16,18,24,26,28,30&1\\
 &\text{remaining 26}&\le25/27
\end{array}
\]
The projection checks of \hyperref[sec:16]{Section 16} give these values in \texttt{weights12.csv}. They give strict separation away from $C$. Indeed $1<T\le R$ by substitution, and
\[
 R-T=DT(B+W)/(R+T)< 1/400 .
\]
Since $W/T=B/T-D$, the change of each third coordinate of a center is at most $B(R-T)/(RT)+D+\max h_i<1/200$. The second coordinate changes by at most $\Delta T/2$. Each segment thus lies within Hausdorff distance $1/100$ of the corresponding limit point. Faces in $A$ retain weight greater than one. The remaining 26 have weight below $1-\Delta/20$.

\paragraph{Four exact contacts.}
The supporting directions below are given before unit normalization. Their norms are $B$ for the first pair and $W$ for the second.
\[
\begin{array}{c|c|c}
 i&f&v\\\hline
14&(1,-3,4)&(-R,1,0)\\
16&(1,3,5)&(R,1,0)\\
24&(2,3,4)&(0,1,T)\\
30&(2,-3,5)&(0,1,-T)
\end{array}
\]
All three signed scores equal $\|v\|$ in each row. We show that $u=v/\|v\|$ belongs to the signed hull, with coefficient $\lambda\ge1/5$ on the first listed label. This proves weight one. It suffices to match the first and third coordinates on the supporting plane since $v_2=1$.

For a horizontal direction use signed centers. Interpolate between the last two so their third coordinates cancel. Their first coordinates have the same sign and magnitude at least one. Mixing with center 1 to reach magnitude $4/5$ leaves coefficient at least $1/5$ there.

For a tilted direction take the signed endpoints minimizing the score. Reflect the third coordinate if the tilt is negative. The first and third coordinates of the three resulting points are
\[
 (0,-h_2),\quad (\pm5/4,W/T),\quad (\mp1,(W-d)/T).
\]
The latter two interpolate at first coordinate zero to height $(W-5d/9)/T>1$, since $W=B-DT$ and $T\le4/3$. More precisely this height exceeds $1.10$. Interpolating with $-h_2$ to reach $T/W\le4/5$ leaves coefficient at least $1/5$ on label 2.

\paragraph{The four rejected contacts.}
Replacing label 1 by 2 in the horizontal rows gives indices 26 and 28. Replacing label 2 by 1 in the tilted rows gives 12 and 18. Keep the same coefficients. The displaced point is $u+\lambda b$, where
\[
 b=(0,-\Delta T/2,0)\quad\text{or}\quad
 b=(0,\Delta T/2,-\operatorname{sgn}(v_3)\Delta),
\]
respectively. In both cases $u^Tb\le-3\Delta/10$ and $\|b\|^2\le13\Delta^2/9$. Thus
\[
 w_f^2\le1-3\Delta/25+13\Delta^2/9
             <(1-\Delta/20)^2 .
\]
Consequently precisely the following ten faces have weight at least one:
\[
                      S=\{0,1,4,8,14,16,24,30,37,38\}.
\]
The full set detects and no proper subset does, by the direct parity check on its 1,023 nonempty subsets. Hence $M=1$, the optimum is unique and every competitor loses at least $\Delta/20$. This proves the construction. Theorems 15 and 16 give the asserted maxima. In the one-exception case every fixed unequal ratio also permits four, six and eight by \hyperref[sec:18]{Section 18}.

\paragraph{What happens at equality along this construction?}
If all $h_i$ coincide in the normalized range, both substitutions have $b=0$. All fourteen faces in $A\cup C$ qualify. Their shortest detecting subsets have size six, for instance $\{12,14,16,18,37,38\}$, and $A$ alone contains none. Thus the constructed family itself has $\ell=6$ at equality. The value eight at equality is the maximum over placements.

\subsection*{Why fixed centers behave differently}
Here is a fixed-center argument valid for $m\ge3$. Put the common direction along the third axis. If the centers fail to span space the margin vanishes for all lengths. Otherwise their signed convex hull $K_0$ has interior. Let $P$ be its horizontal projection. For each projected center $p_i$ in the interior of $P$, let $b_i>0$ be the length of the vertical fiber of $K_0$ over $p_i$. The positivity follows by interpolating an interior ball with a point over the boundary along the projected ray. We claim
\[
         2\Delta< b_i\quad\text{for every such }i
         \qquad\Longrightarrow\qquad \ell\le 2m-2 .
\]
If there are no such indices the condition is empty.

Translate the upper hull of \hyperref[sec:18]{Section 18} by the midpoint of the extreme half-lengths. Its lifts differ vertically from the signed centers by at most $\Delta/2$. The upper height above any projected point drops by at most $\Delta/2$, by using the same convex coefficients. The two original upper heights at $p_i,-p_i$ sum to $b_i$ by central symmetry. If both lifts of label $i$ were upper vertices their new heights would sum to at most $\Delta$. This would imply $b_i\le2\Delta$.

\paragraph{Boundary degeneracies.}
To apply the disk count, approximate the projections so every label originally on the boundary gives two extreme projected points. Here are details allowing repeated projections. Let $g$ be the gauge of $P$, so $g(x)=\inf\{a>0:x\in aP\}$. The centrally symmetric sets
\[
                  \{x:g(x)+\eta\|x\|^2\le1\},\qquad\eta>0,
\]
are strictly convex and converge radially to $P$. Choose distinct nearby antipodal pairs on their boundaries for the original boundary labels, separating coincident points by small angular changes. The original interior points stay inside the hull of these pairs for small perturbations. Each chosen boundary point is extreme by strict convexity. These finite strict conditions persist under further generic perturbations.

For an original interior label the strict fiber inequality persists as well. A closed subinterval longer than $2\Delta$ can be taken inside its original fiber with both endpoints interior to $K_0$. Small balls about these endpoints remain inside nearby signed hulls by the support inequalities. Hence the moved fiber still contains an interval of the required length. The generic upper disk now has at most one interior vertex per interior label. \hyperref[sec:18]{Section 18} gives $T\le2m-2$, and passage to a constant support subsequence proves the claim. This completes \hyperref[th:17]{Theorem 17}.\hfill$\square$

\section{Classification for every prescribed list of five lengths}\label{sec:21}
We now fix all five positive lengths and the common direction in $\R^3$. Only the centers vary. Denote the largest multiplicity of a length by $\mu$. The two groups of sizes three and two are included in the last row below, in either length order.
\begin{thm}\label{th:18}
The complete spectrum of shortest sizes at positive margin is
\[
\begin{array}{c|l|r}
\mu&\text{attainable sizes}&\max\ell\\\hline
5&4,6,8&8\\
4&4,6,8,10&10\\
1,2,3&4,6,8,10,12&12 .
\end{array}
\]
In the last row there is a placement with precisely four optimal supports, all of size twelve. The centers can be kept within a universal constant times the largest length of the origin, even as the lengths approach equality.
\end{thm}

\paragraph{Reduction to two pairs.}
Theorems 15--17 give all upper bounds and all sizes through ten where applicable. We need only construct twelve. Take $u=(2,2,1)$ and write each segment as $c_i+[-h_i,h_i]u$. Here $h_i$ is one sixth of its full length, a change of units from \hyperref[sec:20]{Section 20}. A rotation gives any prescribed common direction.

Order the five parameters as $x_1\le\cdots\le x_5$. For $\mu\le3$ take
\[
 (h_1,h_2,h_3,h_4,h_5)=(x_4,x_1,x_5,x_2,x_3),\qquad
 a=h_1-h_2,\quad b=h_3-h_4,\quad g=\min(a,b)>0.
\]
These are two disjoint unequal pairs. Conversely no such pairing exists when four lengths coincide.

\paragraph{The geometric idea.}
Start with two coincident labels on the first coordinate axis, two on the second and one on the third, all at the same distance from zero. A face using one label from each axis has four possible sign classes. Within each class we will retain exactly one of the four choices of labels. The dependence of the vertical penalty on the signs makes both pairs switch their selected member. This forces twelve faces in the binary cycle calculation.

\subsection*{Explicit centers}
Put $H=\max h_i$, $L=10^6 H^2/g$ and
\[
 P=(h_1+h_2+h_3+h_4)/2+h_5,\qquad q=(g-a-b)/4.
\]
Use $c_i=L e_{k(i)}+v_i$ with $k(1)=k(2)=1$, $k(3)=k(4)=2$, $k(5)=3$. The displacements are
\[
\begin{aligned}
 v_{1,2}&=(P/2\ \mathord{\pm}\ a/4)(5,3,1)+q e_1,\\
 v_{3,4}&=(P/2)e_3\ \mathord{\pm}\ (b/4)(3,5,1),\qquad v_5=0 .
\end{aligned}
\]
The first subscript takes the plus sign. Every endpoint is within $B=30H$ of its unperturbed center by the triangle inequality.

Consider a triple $(i,sj,5t)$ with $i\in\{1,2\}$, $j\in\{3,4\}$ and $s,t\in\{\pm1\}$. Write $n=(1,s,t)$ and
\[
 Z=n^T(v_i+s v_j)-(h_i+h_j+h_5)|n^Tu|.
\]
This is the sum of the least signed displacement scores against $n$. Since
\[
 |2+2s+t|=(5+3s+t+st)/2,
\]
substitution gives
\[
 Z=g/4-(a/2)\mathbf1_{i\ne i_*}-(b/2)\mathbf1_{j\ne j_*},
 \quad i_*=1+\mathbf1_{st=1},\qquad j_*=3+\mathbf1_{t=1}.
\]
Thus the selected triple in each sign class has $Z=g/4$, while every other choice has $Z\le-g/4$.

\paragraph{Controlling the squared distances.}
The estimate used here is
\[
 \frac{L^2}{3}+\frac{2L}{9}Z-4B^2
 \ \le\ w_f^2\ \le\
 \frac{L^2}{3}+\frac{2L}{9}Z+B^2 .
\]
For the upper bound average the three minimizing endpoints. For the lower bound take arbitrary points of the three signed segments. Let $D$ have their signed displacements as columns, $Q=\operatorname{diag}(1,s,t)$, and write the vector of convex coefficients as $\lambda=\mathbf1/3+z$. With $r=\|z\|$ we have
\[
 \|Q\lambda\|^2=1/3+r^2,\qquad
 (Q\lambda)^TD\lambda\ge Z/9-2Br .
\]
Indeed $\|D\lambda\|\le B$, $\|Dz\|\le\sqrt3 Br$ and $\|Q\mathbf1/3\|=1/\sqrt3$. Expanding $\|LQ\lambda+D\lambda\|^2$ and using $L^2r^2-4LBr\ge-4B^2$ proves the claim.

\subsection*{Exactly four shortest supports}
Since $4B^2=3600H^2$, the bound separates the selected triples above $L^2/3+Lg/20$ from the rejected ones below $L^2/3-Lg/20$. For triples repeating an axis, opposite signs on that axis give weight at most $B$ by averaging. Equal signs give weight at least $L/\sqrt2-B$ by perturbation of the two-axis distance. In particular all the latter weights exceed every selected weight, which is at most $L/\sqrt3+B$.

In the face order of \hyperref[sec:16]{Section 16} the four selected indices and twelve additional indices above the threshold are respectively
\[
 C=\{17,22,31,32\},\quad
 J=\{0,1,4,5,8,9,12,15,24,27,36,37\}.
\]
The detecting subsets of $C\cup J$ consist precisely of $C$ together with $\{8,9,36,37\}$ and one row from the following table:
\[
\begin{array}{rrrr}
0&1&15&24\\
0&5&15&27\\
1&4&12&24\\
4&5&12&27 .
\end{array}
\]
This is a finite parity check. For each of the $2^{16}$ binary choices toggle its three signed edges per included face and add its alternating bit. Retain exactly the choices with no edge left and odd bit sum. The script \texttt{verify13.py} also checks the same list by kernel elimination.

All four supports have the same minimum weight $\min_{i\in C} w_i$. Every other detecting support contains a face below the threshold. Thus the optimum is positive and the four supports are exactly the optimizers.

\paragraph{Size of the advantage.}
Let $M_{10}$ denote the optimum with at most ten faces. For the displayed placement the squared gap $M^2-M_{10}^2$ is at least $Lg/10$. Since $M\le L$, this gives $M-M_{10}\ge g/20$. Conversely for every placement,
\[
                          M-M_{10}\le3g .
\]
Indeed the narrower of the two four-element windows in the ordered list has width $g$. Replace these four parameters by their midpoint, changing each segment by at most $3g/2$ in Hausdorff distance. Theorems 15 and 16 give equality of the two optima for the changed list. Both optima are 1-Lipschitz. This quantifies the effect of approaching a fourfold equality.

\subsection*{Bounded placements near equality}
The explicit choice of $L$ grows when $g$ tends to zero at fixed $H$. We give a second existence proof with a uniform bound on the centers. Normalize the unperturbed radius to one and let all five $h_i$ be small. Use four free coordinates $y=(y_0,y_1,y_2,y_3)$ in
\[
 v_{1,2}=(y_0,y_1,y_2)\ \mathord{\pm}\ (a/4)(5,3,1),\qquad
 v_{3,4}=y_3 e_3\ \mathord{\pm}\ (b/4)(3,5,1),\qquad v_5=0 .
\]
For each triple on three axes the squared distance has a smooth extension near $(h,y)=0$. To see this, take the signed endpoints obtained by subtracting $\operatorname{sgn}(n^Tu)h_i u$ from each signed center with its own parameter. At zero the plane projection is the centroid, with strictly positive coefficients and normal parallel to $n$. The projection stays interior and its scalar product with $u$ keeps its sign because $n^Tu\ne0$. Thus it supports all three segments for nonnegative parameters. The same plane formula extends smoothly to a neighborhood of zero.

Impose squared distance $1/3$ on the four selected triples. The derivative of a squared distance at zero is $2/9$ times the sum of the three signed endpoint displacements dotted with $n$. This follows by differentiating at the centroid, where the derivative of the convex coefficients contributes zero. Hence the four rows of the derivative in $y$ are
\[
                         (2/9)(1,s,t,st).
\]
They are orthogonal. The implicit function theorem supplies a smooth $y(h)$ with $y(0)=0$ satisfying all four equations.

At this solution, switching only the first pair away from its selected label changes the squared distance by zero whenever $a=0$, as the two segments then coincide. Its derivative in $a$ at zero with the pair means fixed is $-1/9$ by the same sign calculation as above. The common $y$ terms cancel. The corresponding derivative for a second-pair switch is also $-1/9$. For a double switch both partial derivatives are $-1/9$, and the difference vanishes at $a=b=0$ for all nearby means and $h_5$. By continuity these derivatives stay negative in a common neighborhood. Integrating from zero gaps at fixed means gives strict rejection for every wrong choice when $a,b>0$. The repeated-axis inequalities persist by strict separation at zero.

Choose a fixed sufficiently small $\varepsilon>0$ so the argument holds for $0\le h_i\le\varepsilon$ and all centers have norm at most two. Scale any list to $H=\varepsilon$ and then scale back. The bound is independent of the ratios. This completes \hyperref[th:18]{Theorem 18}.\hfill$\square$

\section{A unique twelve-face optimum for prescribed lengths}\label{sec:22}
The four optima of \hyperref[sec:21]{Section 21} share the four faces that determine their value. The other qualifying faces have strictly higher weights. Hence small perturbations of that construction preserve all four optima. To achieve uniqueness we change the geometry of the fifth label.
\begin{thm}\label{th:19}
For five parallel segments of prescribed positive lengths in $\R^3$, a placement with a unique optimal detecting support of size twelve exists if and only if no four lengths agree. In that case such placements contain a nonempty open set in the space of centers.
\end{thm}

Necessity follows from Theorems 15 and 16. For sufficiency, reorder the lengths $h_i$ as in \hyperref[sec:21]{Section 21}, so
\[
 a=h_1-h_2>0,\quad b=h_3-h_4>0,\quad c=h_2+h_4.
\]
Here the $h_i$ are the desired full lengths. We first realize their ratios and then apply a common dilation. Call labels 1 and 2 pair $A$, and 3 and 4 pair $B$. Write $L,S$ for the longer and shorter member within each pair, in that order. Label 5 has no length restriction.

\paragraph{Target.}
At the intermediate scale we seek exactly twelve faces with weight above $1/\sqrt2$, and all others strictly below. In the index order of \hyperref[sec:16]{Section 16} the target set is
\[
                   \mathcal S=\{1,4,8,9,12,15,17,22,31,32,36,37\}.
\]
Its only nonempty binary dependency is the full set, which detects. One can check this by toggling the three ridge bits and the alternating bit for each included face over $2^{12}$ subsets. Thus strict separation proves uniqueness and stability by continuity.

\paragraph{Two directional regions.}
The centers in $A$ approach $e_1$ and those in $B$ approach $e_2$. To see one member of each pair at threshold, an observing direction must approach $(1,s,0)/\sqrt2$ up to reversal, where $s=\pm1$. Within each region we use a real coordinate $t$ for the small vertical tilt. The fifth label separates $t<-1$ from $t>r$ for a small positive $r$. We arrange the following transitions as $t$ increases. Each middle pair can be seen together with either neighboring pair, using one common direction for the three distinct labels in each transition.
\[
\begin{array}{c|ccc|c}
 s&\text{left}&\text{middle}&\text{right}&\text{excluded pair}\\\hline
 +1&LL&LS&SS&SL\\
 -1&SL&LL&LS&SS
\end{array}
\]
The first letter refers to $A$. The second refers to $B$ with sign $s$.

\subsection*{Realizing the directional tests}
Define
\[
 r=\frac{a}{16(a+b+c)},\quad k=\frac{br}{16},\quad
 d=\frac{k}{2},\quad p=\frac{d}{1+d},\quad q=\frac{p^2}{2},
 \quad m=\frac{r-1}{2}.
\]
In particular $0<r<1/16$ and $0<q\le d/8$. For the first four labels use centers
\[
 c_i=e_{\nu(i)}+(\varepsilon^2 x_i,\varepsilon^2 y_i,\varepsilon z_i/p),
 \qquad \nu(1)=\nu(2)=1,\quad \nu(3)=\nu(4)=2 .
\]
Set
\[
 c_5=\left(\frac{1-r}{1+r},0,\frac{2}{(1+r)\varepsilon p}\right),\qquad
 D=(\varepsilon p,\varepsilon p,1),\qquad
 E_i=c_i+[-1,1](\varepsilon h_i/p)D .
\]
The horizontal corrections are specified by $\alpha_i^s=x_i+s y_i$ for $A$ and $\beta_j^s=s x_j+y_j$ for $B$. Each pair of values determines the two coordinates uniquely. Put $U=(2c+d)r+2k$ and choose
\[
\begin{array}{c|cc}
 &s=+1&s=-1\\\hline
 \alpha_2^s&2c-dm-qm^2&-k\\
 \alpha_1^s-\alpha_2^s&2a+q/16+dm&U\\
 \beta_4^s&0&0\\
 \beta_3^s-\beta_4^s&2b-q/16+dm&2k
\end{array}
\]
Finally set $z_2+z_4=c+d+2qm$, $z_2-z_4=-c$,
$z_1-z_2=a-d$ and $z_3-z_4=b-d$.

For bounded $x,t$ write $n=(1+\varepsilon^2 x,s(1-\varepsilon^2 x),\varepsilon p t)$. Subtract $\|n\|/\sqrt2$ from each signed score and divide by $\varepsilon^2$. Uniformly on compact sets, the resulting excesses for $+i$ in $A$ and $sj$ in $B$ converge respectively to
\[
\begin{aligned}
 x+A_i(t)&=x+\alpha_i^s+z_i t-h_i|t+1+s|-qt^2/2,\\
 -x+B_j(t)&=-x+\beta_j^s+s z_j t-h_j|t+1+s|-qt^2/2 .
\end{aligned}
\]
Indeed $n^TD=\varepsilon p(t+1+s+\varepsilon^2 x(1-s))$. For sign $\sigma$ on label 5 the unscaled score tends to $\sigma(1-r+2t)/(1+r)$, with limiting threshold one.

\subsection*{Completeness of the tests}
For both pairs to occur, choose the global sign so the selected $A$ labels are positive. Opposite signs within a pair are impossible for sufficiently small $\varepsilon$, since the average of the two signed centers tends to zero. For a unit witness $v$ involving both pairs, the center inequalities give
\[
 v_1,\ s v_2\ \ge\ 1/\sqrt2-O(\varepsilon^2+\varepsilon |v_3|).
\]
Squaring and adding yields $v_3^2=O(\varepsilon^2+\varepsilon |v_3|)$, hence $v_3=O(\varepsilon)$. Both horizontal magnitudes then equal $1/\sqrt2+O(\varepsilon^2)$. Rescale to $v_1+s v_2=2$. This gives exactly the stated form of $n$ with bounded $x,t$. Constants may depend on the prescribed list.

Write $F_{ij}=A_i+B_j$. For nonempty selections from both pairs the limiting inequalities admit a common $x$ precisely when all cross sums $F_{ij}$ are nonnegative, by intersecting the lower and upper bounds on $x$. Strict positivity gives a strict witness for small $\varepsilon$. If a fifth label is required, also use $t<-1$ for negative sign or $t>r$ for positive sign. Conversely, any sequence of witnesses at or above threshold as $\varepsilon\downarrow0$ has a subsequence satisfying the weak limiting inequalities, including $t\le-1$ or $t\ge r$ where appropriate.

\paragraph{Positive region.}
For $s=1$, set $y=t-m$. On $t\ge-2$ the sums are
\[
\begin{array}{ll}
 F_{LL}=-dy-qy^2,&F_{LS}=q/16-qy^2,\\
 F_{SL}=-q/16-qy^2,&F_{SS}=dy-qy^2 .
\end{array}
\]
For $t<-2$ the same expressions are upper bounds by the absolute value inequality. At $t=-1$ only $LL$ is positive, and at $t=r$ only $SS$ is positive. Every other pair is strictly negative on the corresponding exterior half-line since $|y|\ge(1+r)/2$. By continuity the desired witnesses extend strictly outside the endpoints. At $y=-1/8$ both $LL,LS$ are positive, and at $y=1/8$ both $LS,SS$ are positive. The excluded $SL$ never qualifies.

\paragraph{Negative region.}
For $s=-1$ start with $F_{SS}=-k-ct-c|t|-qt^2<0$. Switching the first or second letter from $S$ to $L$ adds, respectively,
\[
             U+(a-d)t-a|t|,\qquad 2k-(b-d)t-b|t|.
\]
At $t=0$ the other three sums are strictly positive, giving both required transitions.

For $t\le-1$ the two increments are $U+(2a-d)t$ and $2k+dt$. The first is below $-2k$ since $U+2k+d<2a$ by the choice of $r$. Thus $LL,LS$ are negative there, whereas $F_{SL}(-1)=k-d-q>0$. For $t\ge r$ the increments are $U-dt$ and $2k-(2b-d)t$. The second is below $-k$ because $(2b-d)r>3k$. Here $F_{LS}$ decreases from $k-qr^2>0$, so $LL,SL$ are negative throughout. Again the desired strict signs extend beyond the endpoints.

\paragraph{From pairs to faces.}
The four faces with both labels of a pair and either sign of label 5 qualify directly. Use $n=(1,0,\varepsilon p t)$ or $(0,1,\varepsilon p t)$ and a fixed sufficiently large positive or negative $t$. The scores on the doubled pair tend to one, the threshold tends to $1/\sqrt2$ and the signed score on label 5 can exceed one. All other possibilities are covered by the preceding tests. The surviving indices are
\[
\begin{array}{l|r}
 \text{one pair doubled, with label 5}&8,9,36,37\\
 \text{transitions for }s=1&12,4\\
 \text{transitions for }s=-1&1,15\\
 \text{exterior choices for }s=1&17,32\\
 \text{exterior choices for }s=-1&31,22 .
\end{array}
\]
Finiteness gives a common sufficiently small $\varepsilon>0$. Multiply all coordinates by $p/(2\varepsilon\|D\|)$ to obtain the prescribed full lengths. Rotate to the required axis if necessary. This proves \hyperref[th:19]{Theorem 19}.\hfill$\square$

\paragraph{Reproduction and scale.}
For rational inputs one can decrease $\varepsilon$ by a factor of $10^4$ until the exact distance tests pass. The proof guarantees termination. The programs \texttt{verify14.py} and \texttt{audit14.py} produce and recheck rational projection witnesses before dilation. For two or three longer segments at ratio $1+10^{-12}$ the tested $\varepsilon$ is $10^{-30}$. The difference between the smallest squared weight inside $\mathcal S$ and the largest outside is approximately $2.98\times10^{-116}$ before dilation. The proof of strict separation uses exact arithmetic.

\clearpage
\section{What bounded centers cost near equal lengths}\label{sec:23}
Here $h_{in}$ denotes a half-length. A common change of scale makes the limiting half-length one.
\begin{thm}\label{th:20}
Suppose $h_{in}\to1$ for each of five parallel segments in space, with uniformly bounded centers $c_{in}$ and common unit direction $u$. If the unique optimal detecting support always has size twelve, then $M_n\to0$.

More precisely, after passage to a subsequence and the linear changes of coordinates $T_n$ below, the signed center hull tends to the coordinate octahedron $P$. The vector $d=\lim T_nu$ is nonzero and parallel to a facet of $P$. For $G=\lim M_nT_n$ and the closed unit ball $D$,
\[
 Q=GD+[-d,d]\subset P,\qquad Q\text{ meets an edge of }P,\qquad
 \operatorname{rank}G\le2 .
\]
\end{thm}
Start with any subsequence. We have $M_n>0$ since otherwise all detecting supports tie. Take a constant optimal support $S$ and perturb centers by less than $\min(1/n,M_n/2,\Delta_n/3)$, where $\Delta_n$ is the gap to the best competing detecting support. Impose \hyperref[sec:18]{Section 18} general position and independence of every triple of distinct centers (each additional determinant is a nonzero polynomial). Each face weight, hence each bottleneck, is 1-Lipschitz in the maximum center displacement by matching convex combinations. Thus positivity and the winner persist. We use perturbed data throughout. The change in margin is at most the perturbation size. On faces of weight at least $M_n$ the binary kernel has dimension one: another nonzero cycle either detects or can be added to $S$ to give another optimum. In particular four signed labels with distinct indices cannot have all four triangles qualifying, since their boundary is a cycle of even evaluation.

\paragraph{Two doubled labels.}
The disk of \hyperref[sec:18]{Section 18} reduces to $S$ by uniqueness. Each ridge of $S$ thus occurs at most four times, twice for each actual sign choice modulo the fixed ridge class. If $b$ labels supply both signs as interior vertices, then
\[
 12\le 2k+2r-2,\qquad r\le 5-k+b,
\]
so $b\ge2$. Fix these labels and the rim labels along a subsequence.

First send a triple of centers of maximal absolute determinant to the coordinate basis by $A_n$. The centers span by positivity. Cramer's rule bounds their images in the unit cube $[-1,1]^3$, and $A_n^{-1}$ is bounded. For any linear map $A$ the support inequality defining $M_n$ gives
\[
 M_n AD+[-h_{\min,n} Au,h_{\min,n} Au]
 \subset \operatorname{conv}\{\pm Ac_{in}\}.
\]
Thus $A_nu$ stays bounded and away from zero. Take limits of the transformed centers and direction along a subsequence. The limiting hull contains the coordinate octahedron.

\paragraph{Identification of the limiting hull.}
For a doubled label $i$, express its projection along $u$ as a convex combination of projected signed rim centers. The same combination of centers equals $c_{in}+t u$. As the positive lift is uppermost after subtracting the corresponding half-lengths along $u$, we have $t\le h_{\max,n}-h_{\min,n}=\delta_n$. Reflecting the combination and using the negative lift gives $-t\le\delta_n$. Thus after applying $A_n$ both signs of every doubled label lie in the limiting rim hull in the limit. Full dimension requires at least three labels outside the doubled set, since those labels include the rim and their signed limits generate the entire hull. Thus $5-b\ge3$, so $b=2$. More explicitly, in the $A_n$ coordinates the limiting hull contains the coordinate octahedron, so its generating vectors span three dimensions. A doubled label adds no dimension, since both its limits lie in the rim hull. The three remaining limiting vectors therefore form a basis, even when only two of their labels occur on the rim. Since $2\le k\le 5-b$ and $7-k\le r\le5-k+b$, the complete count is
\[
\begin{array}{c|c|c|c|c}
 k&b&r&\text{single interior labels}&2k+2r-2\\\hline
 2&2&5&1&12\\
 3&2&4&0&12
\end{array}
\]
In both rows reduction loses no triangles. In the first row choose the single interior sign as label $+1$ and the rim pairs as $\pm2,\pm3$. In the second row use the three rim labels. In either row call the doubled labels 4 and 5.

\paragraph{A common basis for both counts.}
Take $T_n$ sending centers $1,2,3$ to the coordinate basis. This differs from $A_n$ by left multiplication by a convergent sequence with invertible limit. Write $p_{in}=T_nc_{in}$, $d_n=T_nu$. By the same inclusion, pass to limits $d_n\to d\ne0$, $M_nT_n\to G$, $p_{in}\to p_i$. The limiting hull is $P=\{x:\|x\|_1\le1\}$ and $Q\subset P$. These are affine coordinates for incidences. The ball image retains the metric information.

For $i=4,5$ consider the interval
\[
 I_{in}=\{t:p_{in}+t d_n\in P\}.
\]
The projection of $P$ along $d_n$ is exactly the transformed rim polygon: in the first row the two additional projected basis points are interior by symmetry. The projection of $p_{in}$ is interior. A slight radial expansion of that projection stays in the polygon, so scaling a preimage back toward zero gives a preimage in the interior of $P$. Thus the interval has positive length.

For any $t$ in this interval write $p_{in}+td_n=\sum_j\lambda_j\epsilon_j e_j$ with convex weights and signs. Even when a signed basis point is absent from the upper disk, its shifted lift belongs to the lifted hull. Comparing the upper lift of $+i$ to this combination gives $t\le\sum_j\lambda_j h_{jn}-h_{in}$. Negate the center signs, retaining the same shifts, and compare to the upper lift of $-i$ to obtain the same bound for $-t$. Hence $I_{in}\subset[-\delta_n,\delta_n]$. At its two endpoints choose active facet normals with respectively negative and positive scalar products with $d_n$. Fix these choices on a subsequence. The two distinct facets both contain $p_i$, so $p_i$ is a vertex or lies on an open edge. This argument does not require continuity of fiber length at the boundary.

\paragraph{Two tests for signed triangles.}
The translated lifted hull
\[
 K_n=\operatorname{conv}\{\pm p_{in}+(1-h_{in})d_n\}
\]
tends to $P$. Each face of $S$ has a representative on its upper hull. Taking limits of unit supporting normals and using central symmetry of $P$ shows that the three signed limit points are cofacial. Conversely, if their convex hull misses $Q$, the triangle qualifies eventually. Indeed, its moving center hull then misses
$M_nT_nD+[-h_{\max,n}d_n,h_{\max,n}d_n]$
by compact separation and convergence. The signed segment hull therefore misses the closed ball of radius $M_n$ in original coordinates.

\paragraph{Finite test and edge contact.}
Encode a signed limit point by the vertices of its smallest face in $P$, calling this set its carrier. Reversal negates the carrier. Up to independent sign choices the last two carriers form an unordered pair with repetition from
\[
 \{\,\{i\}:1\le i\le3\,\}\ \cup\
 \{\,\{i,\pm j\}:1\le i<j\le3\,\}.
\]
Here signed indices denote signed basis vectors. Relabeling and sign changes preserve detection by the projective interpretation, or by the invariance of the alternating evaluation on cycles.

Let $H$ consist of signed triples whose combined carriers contain no opposite pair. These are exactly the cofacial triples. For any family $F$ forced to qualify, the following is a reproducible finite test:
\begin{enumerate}
\item Generate the forty triples in increasing index order with first sign positive. Keep those in $H$. For each column toggle its three ridge bits, canonicalizing each ridge separately.
\item Enumerate all nonzero binary dependencies by elimination and all sums of the resulting basis vectors. Retain supports $Y$ of size twelve with odd alternating count and maximum ridge multiplicity at most four.
\item Require $\dim\ker B_{Y\cup F}=1$. A nonzero even cycle already in $F$ suffices to discard the whole case.
\end{enumerate}
If $Q$ misses every closed edge, take $F$ to be the triples whose combined carriers have at most two vertices within $H$. Of the 45 pairs, 24 fail by an even cycle in $F$ and the other 21 have no survivor of the test (\texttt{regular15.py}). Thus $Q$ meets a closed edge. A separate check (\texttt{check\_r01.py}) splits the columns in half and matches subsets by size, boundary and alternating parity. It tests the forced columns first for dependence after adjoining the evaluation row.

At a contact point the two adjacent facet normals must both maximize on the same point of $GD$ in a decomposition of that point of $Q$. If $G$ were invertible, the maximizing unit vectors would be the normalized images of these normals under $G^T$, which are distinct. Hence $G$ is singular. Since $T_n^{-1}$ is bounded, a subsequence with margins bounded below by a positive constant would have invertible $G$. This proves the asserted convergence of the margins, also before perturbation.

\paragraph{Excluding directions transverse to every facet.}
Suppose all facet normals have nonzero product with $d$. The two normals selected at the interval endpoints still have strictly opposite products. Thus the fiber through each extra point in direction $d$ is a singleton in $P$. The same holds on its entire closed carrier: a nonzero step at any point of the carrier would give a step at the extra point by convex combination, since it lies in the relative interior. Such carriers miss $Q$, each point of which admits a nonzero step along $d$ within $Q$.

\paragraph{Cases involving an open edge.}
Force all triples supported on either extra carrier or its negative. For two open edges all 21 unordered pairs fail the finite test. A vertex and an incident open edge force a tetrahedral boundary. For a vertex and a nonincident edge take $p_4=e_1$ and $p_5$ interior to $[e_2,e_3]$ by symmetry. Here $|H|=23$, $F=\{235\}$. Of 362 detecting supports of size twelve, 54 remain after the ridge and kernel tests.

For the facet $(e_1,se_2,te_3)$ let $b$ count triangles of the support covering the full facet, allowing either label 1 or 4. When $s=t$, the point $sp_5$ splits the facet into two triangles with common vertex $e_1$. Let $l,r$ count triangles covering exactly the respective pieces. Set both counts to zero when $s\ne t$. Require
\[
 b+\max(l,r)\le2
\]
for all four sign pairs. Indeed choose an interior point of the piece in question. The ray through it meets each corresponding limiting triangle in its relative interior after choosing signs toward this facet. This persists for large $n$ by strict positivity of the coordinates in the basis of the three triangle vertices. Each actual representative uses this ray or its opposite. Since $0$ is interior to $K_n$ eventually, each ray can meet at most one facet in its relative interior. This excludes all 54 supports. The computations in \texttt{verify15.py} are checked by direct subset enumeration in \texttt{audit15.py}.

\paragraph{Only vertex copies.}
Write $\alpha=|d_1|,\ \beta=|d_2|,\ \gamma=|d_3|$. A singleton fiber at $e_1$ implies $\alpha<\beta+\gamma$ by the one-norm inequality for a small inward step. For copies at distinct vertices $e_1,e_2$, the second inequality gives $|\alpha-\beta|<\gamma$. Choose signs on the first two coordinates to minimize the absolute signed sum. The corresponding edge has adjacent normals of opposite products with $d$, so it misses $Q$ and forces a tetrahedral boundary.

For two copies at $e_1$ order $\beta\ge\gamma$. Every incident edge must meet $Q$ to avoid a tetrahedral boundary using the three labels there and the other endpoint. On the edge toward the signed third vertex minimizing the absolute sum, transversality therefore requires $|\alpha-\gamma|>\beta$. This contradicts $\alpha<\beta+\gamma$ and $\gamma\le\beta$. This proves \hyperref[th:20]{Theorem 20}.\hfill$\square$

\section{Contact in the original coordinates}\label{sec:24}
\paragraph{Scope of Theorems 21--24.}
Throughout Sections 24--27 impose the additional hypothesis that the generic disks chosen in \hyperref[sec:23]{Section 23} have six rim vertices along the sequence under consideration. All limits and convergence statements here refer to that sequence. The proof below needs the strict triangle inequalities for the axis components, which the first row of the count does not supply.

\begin{thm}\label{th:21}
Under the hypotheses of \hyperref[th:20]{Theorem 20} with a hexagonal rim as above, every limiting placement has at least two distinct labels whose segments contain the origin. At least one segment has the origin as an endpoint. In the rim coordinates of \hyperref[sec:23]{Section 23}, $G$ has rank one. If all three coordinates of the limiting direction are nonzero, at least two labels have an endpoint at the origin.
\end{thm}
Take any convergent subsequence of placements and refine it as in \hyperref[sec:23]{Section 23}. Perturbations tending to zero do not change this limit. Write $C_n=T_n^{-1}$ and $C=\lim C_n$ after refinement. Thus
\[
 Cd=u,\qquad CG=0,\qquad \lim c_{in}=Cp_i .
\]
Sign changes of individual labels preserve all conclusions concerning the origin.

\paragraph{The rim fixes the signs.}
In the rim basis all six projected basis points are corners. Hence each absolute component of $d_n$ is strictly less than the sum of the other two: otherwise the corresponding projected basis point is in the convex hull of the other two pairs. Choose signs and order so the components decrease weakly and are positive. By \hyperref[th:20]{Theorem 20},
\[
 d=(a+b,a,b),\qquad a\ge b\ge0,\qquad 0<a+b\le1/2 .
\]
The last bound follows from $d\in P$. At finite $n$ the three facet normals with exactly two plus signs have positive product with $d_n$, as does the all-positive normal. The other four products are negative. The projected rim edges are exactly the six edges between opposite signs on distinct indices, since their two adjacent facet normals give opposite products. The endpoint argument of \hyperref[sec:23]{Section 23} also implies that an extra point on an open edge must be on such an edge: its only two incident facets must have opposite products before passage to the limit. Call these edges mixed.

\paragraph{A disk test.}
There are exactly twelve triangles since $k=3$ and $r=4$. None cancel. For a proposed detecting support $Y$ of size twelve in $H$ require binary nullity one on $Y$. Choose actual signs for its triangles so each of the six signed rim edges occurs once, every other used signed edge occurs twice, and each of $\pm4,\pm5$ occurs at least three times. These are necessary conditions for the disk. They can be tested by trying the $2^{11}$ choices with one sign fixed. Equivalently, first prescribe edge parities as in \hyperref[sec:18]{Section 18} and then test the counts. The parity system has at most one solution up to global reversal by nullity one.

\paragraph{Four small enumerations.}
Use $ij$ with a bar on $j$ to denote the open edge from $e_i$ to $-e_j$. For the last two rows only, define $F_0$ to consist of the triples of $H$ omitting label 1 whose combined carriers contain neither the pair $\{2,3\}$ nor $\{-2,-3\}$. The last column requires nullity one on $Y\cup F_0$ after the disk test.
\[
\begin{array}{c|r|r|r|r}
(p_4,p_5)\text{ carriers}&|H|&\text{detecting size 12}&\text{disk test}&
\text{with }F_0\\ \hline
(1\bar2,1\bar2)&18&31&0&-\\
(1\bar2,1\bar3)&17&7&0&-\\
(2,1\bar2)&21&154&4&0\\
(3,1\bar2)&23&362&6&0
\end{array}
\]
The first two rows exhaust pairs of open mixed edges by permutations, reversal of individual extra labels and exchange of the extras. In those rows no direction inequalities beyond the mixed rim are used. Hence at least one extra point is a vertex copy. The last two rows will be used only when $F_0$ is forced. The program \texttt{verify16.py} uses the binary kernels of \hyperref[sec:23]{Section 23}. The separate \texttt{audit16.py} splits $H$ in two, matches subset boundaries with opposite alternating parity and complementary sizes, and checks the lifts directly.

\paragraph{All facets and a mixed edge.}
Every facet of $P$ meets $Q$. Indeed a vertex copy, with sign chosen toward that facet, gives four labels there together with the three basis labels. Missing the facet would force all four triangles by separation, contradicting uniqueness.

Moreover $Q$ meets a mixed edge. For two vertex copies at different indices, choose opposite signs at the two indices. For copies at the same index choose any incident mixed edge. In either case missing that edge forces a tetrahedral boundary. With one copy and one open edge, $Q$ must meet the latter. For an incident copy this is again the tetrahedral test. For a nonincident copy, missing the edge forces the triple consisting of its two endpoints and the extra edge label. This alone is the forced family used in the nonincident calculation of \hyperref[sec:23]{Section 23}, whose overlap test excludes every survivor.

\paragraph{The ball image.}
Put $x,y,z,w$ equal to the images under $G^T$ of the normals
$(+++),(+-+),(++-),(+--)$ respectively, with signs denoting unit entries. Since each support value of $Q$ on these normals is one,
\[
 x+w=y+z,\qquad
 (\|x\|,\|y\|,\|z\|,\|w\|)=(1-2a-2b,1-2b,1-2a,1).
\]

\paragraph{Equality in the triangle inequality.}
At a common contact of two facets their normal images, if nonzero, must point along the same ray, as both are maximized at the same point of the unit ball. Also their products with $d$ cannot have strictly opposite signs, since the segment summand would have to use both endpoints at once.

For contact on $1\bar2$ we get $y=(1-2b)w$ and $z=x+2bw$. If $b>0$, equality $\|z\|=\|x\|+2b$ forces $x=(1-2a-2b)w$, including the zero case. For $1\bar3$ the argument exchanges $y,z$ and $b,a$, with $a>0$. Contact on $2\bar3$ uses $z,-y$ and requires $b=0$. Then $z=-(1-2a)y$ and $x+w=2ay$. Since $\|w\|=\|x\|+2a$, we get $w=y$ and $x=-(1-2a)w$.

It remains to consider $1\bar2$ with $b=0$. Here $y=w$ and $x=z$, so the range of $G$ lies in the first two coordinate directions. Rank two would put $d$ in this range, impossible since $CG=0$ and $Cd=u$. Thus $x=\pm(1-2a)w$. In either case with the negative choice, exchanging indices 1 and 2 changes the sign of $w$ relative to $x$ and leaves $d$ unchanged. Consequently in all cases, possibly after this exchange,
\[
 G=(e_1-d)w^T,\qquad Q=\operatorname{conv}\{\pm e_1,\ \pm(e_1-2d)\}.
\]
Indeed the displayed matrix gives the specified images on a spanning set of normals. Since $w$ is unit, $C(e_1-d)=0$. Thus $Ce_1=u$, proving the first endpoint assertion in the original frame.

\paragraph{Locating another label.}
If $b=0$ and $a=1/2$, then $Ce_2=u$ as well. In all other cases the only mixed edges meeting $Q$, modulo reversal, are $1\bar2$ and $1\bar3$. To see this, for $b>0$ the third mixed edge is excluded by the strictly opposite products above. For $b=0$, $a<1/2$, the quadrilateral $Q$ lies in the first two coordinates and misses $\pm e_2$.

If there is a copy at index 1, it provides a second endpoint. Otherwise two vertex copies are impossible: whether at the same or different indices among 2 and 3, they require contact with $2\bar3$. There must be one vertex copy and one open edge meeting $Q$. Exchanging 2 and 3 if necessary for the combinatorial table, the last two rows therefore apply.

\paragraph{Forcing the last four triples.}
Suppose first $b>0$. Every boundary point of $P$ in $Q$ other than $\pm e_1$ has second and third coordinates strictly of the same sign. Indeed write a point as $\lambda(e_1-d)+\mu d$ with $|\lambda|,|\mu|\le1$. Its last two coordinates are $(\mu-\lambda)(a,b)$, and equality $\mu=\lambda$ gives only $\pm e_1$ on the boundary. No triangle in $F_0$ can contain either extreme point $\pm e_1$, since label 1 is absent and there is no copy there. Its combined carriers also exclude the indicated same-sign pairs. Its hull lies on the boundary by cofaciality, hence misses $Q$. This forces $F_0$ and contradicts the table. A copy at index 1 is therefore necessary for $b>0$.

Finally let $b=0$, $a<1/2$, using the original ordering. In the plane of the first two coordinates the boundary of $P$ is met by $Q$ precisely along
\[
 [e_1,(1-2a)e_1-2ae_2]\quad\text{and its negative}.
\]
If the extra point is on $1\bar3$, or on $1\bar2$ at
$p_5=(1-t)e_1-te_2$ with $t>2a$, every cofacial triple omitting label 1 misses both intervals. Indeed to meet the first interval a convex combination on the exposed edge $1\bar2$ can use only points of that edge. Apart from the omitted vertex the available points there have edge parameter strictly larger than $2a$. Reversal gives the other interval. Thus $F_0$ is again forced, even if indices 2 and 3 were exchanged in the table.

The only remaining possibility without a copy at index 1 is $0<t\le2a$ on $1\bar2$. Since $a(Ce_1+Ce_2)=u$,
\[
 Cp_5=(1-t/a)u,\qquad |1-t/a|\le1.
\]
Its segment contains the origin, proving \hyperref[th:21]{Theorem 21}.\hfill$\square$

\paragraph{A consequence without subsequence choices.}
The smallest endpoint distance and the second smallest segment distance to the origin both converge to zero. Otherwise boundedness yields a limiting placement contradicting the theorem by continuity. In particular a fixed positive lower bound on the distances of any four segments from the origin precludes bounded centers in the near-equal unique twelve-face regime.

\paragraph{Scope.}
The preceding tests leave open an interior contact in place of the second endpoint. We next use finite-stage normals to treat that possibility.

\section{Two endpoint contacts from finite-stage normals}\label{sec:25}
\begin{thm}\label{th:22}
Under the hypotheses of \hyperref[th:20]{Theorem 20} with a hexagonal rim, every limiting placement has at least two distinct labels with an endpoint at the origin. Equivalently, the second smallest of the five distances
\[
 \min_{\epsilon=\pm1}\|c_{in}+\epsilon h_{in}u\|
\]
tends to zero. In \hyperref[sec:24]{Section 24}'s coordinates a copy of $e_1$ up to sign is necessary unless $d=(1/2,1/2,0)$.
\end{thm}
By \hyperref[sec:24]{Section 24} the only outstanding case without a copy, apart from the stated exception which already gives two endpoints, is
\[
 d=(a,a,0),\quad 0<a<1/2,\qquad
 p_4=e_j,\quad j=2,3,\qquad
 p_5=(1-t)e_1-te_2,\quad 0<t\le2a .
\]
Here and below the labels are arranged after passing to a subsequence as before. In particular $0<t<1$. Write $g=e_1-d$, so $G=gw^T$ with $\|w\|=1$.

\paragraph{A bound on the deficit of a rim label.}
For an actual upper triangle containing signed label $\sigma5$, let $N_n$ be an outward unit normal of its lifted facet and put $z_n=N_n\cdot d_n>0$. Define
\[
 S_{in}(N)=N\cdot p_{in}-h_{|i|n}N\cdot d_n,\qquad
 B_n(N)=\|G_n^TN\|,\qquad G_n=M_n T_n ,
\]
where $p_{-i,n}=-p_{in}$. For $N\cdot d_n>0$, $S_{in}$ is the minimum signed score in the transformed coordinates. Put $L_n=\max_i S_{in}(N_n)$ over signed labels. By the margin formula $L_n\ge B_n(N_n)$, and each actual triangle label attains $L_n$.

As in \hyperref[sec:23]{Section 23}, take a convex combination of the six rim vertices equal to $\sigma p_{5n}+\tau_n d_n$ with $|\tau_n|\le\delta_n$, the spread of half-lengths. Its weights $\lambda_{in}$ converge to $1-t,t$ on $\sigma1,-\sigma2$, respectively, and to zero elsewhere, since the limiting point is interior to that exposed edge. Therefore
\[
 0\le \sum_i\lambda_{in}(L_n-S_{in}(N_n))
 =\left(\sum_i\lambda_{in}h_{|i|n}-h_{5n}-\tau_n\right)z_n
 \le 2\delta_n z_n .
\]
In particular the deficit of either indicated rim label is $o(z_n)$. No lower bound on the rate of decay of $z_n$ is required.

\paragraph{How to add a fourth label.}
Suppose $N_n\to N$, $N\cdot d=0$, $N\cdot g\ne0$. For one of the indicated rim labels outside the triangle let $\Delta_n$ be its deficit. If a fixed vector $v$ satisfies
\[
 v\cdot(p_i-d-\operatorname{sign}(N\cdot g)g)>0
\]
for the triangle and that fourth label, all four qualify together for large $n$. Indeed the displayed quantities are the limits of the directional derivatives of $S_{in}-B_n$ along $v$, since $G_n^TN_n\to w(g\cdot N)\ne0$. The derivatives stay above a common $c>0$ on the step from $N_n$ to $N_n+2\Delta_n v/c$, by continuity and convergence. The step is $o(z_n)$, so the normal remains upper. This removes the deficit without losing any triangle score relative to $B_n$. If the deficit vanishes, the original normal suffices. Returning to the physical normal $T_n^T N'$ for the resulting $N'$ shows all four triples have weight at least $M_n$. Their tetrahedral boundary contradicts uniqueness.

\paragraph{Identifying the actual triangles.}
Use the disk test of \hyperref[sec:24]{Section 24}. For $j=2,3$ additionally force the two cofacial triples on indices $2,3,4$. Their hulls miss $Q$ since they lie on the edges between signed $e_2,e_3$ and $Q$ is in the first two coordinates with $|x_2|\le2a<1$. Require nullity one on their union with the proposed support. The third row, for a supplementary bound below, uses no forced triples.
\[
\begin{array}{c|r|r|r|r|c|c}
 j& |H|&\text{detecting 12}&\text{disk}&\text{retained}&
 \text{orientation anchor}&\text{triangle used}\\\hline
 2&21&154&4&1&(1,3,4)&(3,-4,5)\\
 3&23&362&6&2&(1,2,4)&(3,4,5)\\
 1&21&154&4&4&(2,3,4)&(3,-4,-5)
\end{array}
\]
The last two entries in each row occur together in every retained lift after choosing its global sign. The anchor tends to the positive facet on $e_1,e_2,e_3$. Its negative cannot be upper since $d_1+d_2+d_3>0$. Thus the sign is fixed geometrically. The enumeration uses \texttt{verify17.py} and is checked by subset matching and direct sign search in \texttt{audit17.py}. The complete signed lists are in \texttt{lifts17.csv}.

\paragraph{Excluding the outstanding case.}
For either of the first two rows, the indicated triangle tends to points including $e_3$ and the open edge point $p_5$. The only supporting plane of $P$ containing them has outward normal proportional to $(1,-1,1)$. Hence $N$ is its unit normalization, $N\cdot d=0$, and $N\cdot g>0$. Use the fourth label $-2$ and
\[
 v=(0,-1,1).
\]
Since $d+g=e_1$, the limiting derivatives are simply $v\cdot(p_i-e_1)$. The point of label 3 gives one, that of signed label 4 gives one in both rows, label 5 gives $t$, and label $-2$ gives one. All are positive. The four-label contradiction applies even at $t=2a$. This excludes both rows.

A copy at $e_1$ supplies two endpoints since $Ce_1=u$. In the exceptional case $a=1/2$, $b=0$, \hyperref[sec:24]{Section 24} already gives $Ce_1=Ce_2=u$. The subsequence and continuity argument applies to the second smallest endpoint distance, which is continuous as an order statistic of finitely many continuous functions. This proves \hyperref[th:22]{Theorem 22}.\hfill$\square$

\paragraph{A further restriction when a copy is present.}
Suppose $p_4=e_1$, $p_5=(1-t)e_1-te_2$, $0<t<1$, and
$d=(a+b,a,b)$ with $a,b\ge0$, $0<a+b\le1/2$. We allow exchange of indices 2 and 3 here. Then necessarily
\[
                     t(1-2b)\ \ge\ 2a .
\]
Indeed the last row gives the actual triangle $(3,-4,-5)$ with limiting normal proportional to $(-1,1,1)$. It is perpendicular to $d$ and has negative product with $g$. Use the fourth label $-1$. The derivative test succeeds precisely when a vector $v$ is strictly positive on the differences of the points
\[
 e_3,\quad -e_1,\quad -p_5
\]
from $d-g=2d-e_1$. By strict separation this happens if $2d-e_1$ lies outside their convex hull. Thus it must lie inside. Its barycentric coefficients in the displayed order are
$2b,\ 1-2b-2a/t,\ 2a/t$, proving the bound. In particular for $b=0$ the open edge range $0<t<2a$ is impossible even with this copy present.

\paragraph{Scope.}
This does not exclude additional interior contacts or establish existence. The next section examines the exceptional direction.

\section{A third endpoint in the exceptional direction}\label{sec:26}
\begin{thm}\label{th:23}
In the hexagonal case of \hyperref[th:20]{Theorem 20}, suppose the rim normalization along the chosen subsequence gives $d=(1/2,1/2,0)$ in the coordinates of \hyperref[sec:24]{Section 24}. Then one of the two extra labels limits to a copy of $e_1$ or $e_2$ up to sign. In the original limiting placement at least three distinct segments have an endpoint at the origin. No extra point lies in the open edge $[e_1,-e_2]$ or its negative.
\end{thm}
We have $Ce_1=Ce_2=u$ and $G=gw^T$ with $g=(e_1-e_2)/2$ and $w$ unit. Indices 1 and 2 may be exchanged, changing the sign of $w$. Recall that the two extra points are vertices or points on open mixed edges, with at least one vertex by \hyperref[sec:24]{Section 24}. We first exclude a whole family without enumerating triangle supports.

\paragraph{A quadratic obstruction.}
Suppose both $p_4$ and $p_5$ have nonzero third coordinate. Together with $p_3$ this gives three labels whose scores grow in either direction along the third coordinate, allowing the signs to be chosen separately. Write $N=(r,s,k)$ and use the finite-stage forms
\[
 A_n(N)=r-h_{1n}N\cdot d_n,\qquad
 D_n(N)=A_n(N)^2-\|G_n^TN\|^2 .
\]
The quadratic form $D_n$ is nonzero: it is strictly negative on nonzero vectors of $\ker A_n$ since $G_n$ is invertible. Divide by its positive Euclidean coefficient norm and pass to a coefficient limit $D$ of norm one. Although the unscaled forms tend to zero, signs on fixed vectors constrain this nonzero limit.

Fix $r>s>0$. For all fixed $k$, $N\cdot d_n>0$ eventually and
\[
 A_n(N)\longrightarrow (r-s)/2>0,\qquad
 \|G_n^TN\|\longrightarrow (r-s)/2 .
\]
The limiting score of either sign of any label $i$ reaches the threshold only if its signed center product is at least $r$, because $N\cdot d=(r+s)/2$. When $|k|<r$, only positive label 1 can do so. Indeed every other signed limit point has product strictly below $r$, by the assumed nonzero third coordinates and the octahedron bound, or directly for label 2 and negative label 1. Thus for each such $N$, the margin inequality forces $A_n(N)\ge\|G_n^TN\|$ eventually. Consequently $D(r,s,k)\ge0$.

\paragraph{Two tails and a plane of zeros.}
For each fixed $r>s>0$ and sufficiently large $|k|$, labels $3,4,5$ with appropriate signs all strictly exceed the limiting threshold. This persists for large $n$ at each such fixed $k$. If label 1 also reached the threshold, all four triangles on these signed labels would qualify by a common normal, contradicting uniqueness. Since $A_n(N)$ is eventually positive, this gives
\[
 D(r,s,k)\le0\quad\text{for all sufficiently large }|k|
 \quad\text{at each fixed }r>s>0 .
\]
No uniformity in $k$ is used.

On the plane $r=s$ the limit $D$ is nonpositive. Indeed $A_n$ tends to the nonzero linear form $(r-s)/2$. Each point of its kernel plane in the limit can be approximated by points of $\ker A_n$, where the normalized forms are nonpositive. Coefficient convergence gives the assertion. But continuity from $r>s>0$ gives the reverse inequality when $r=s>0$ and $|k|<r$. The restriction is a polynomial vanishing on an open set of that plane, so
\[
 D(r,s,k)=(r-s)(\alpha r+\beta s+\gamma k).
\]
The two tails imply $\gamma=0$. For each $r>s>0$ the value is then independent of $k$ and must be both nonnegative and nonpositive. This contradicts the unit coefficient norm. Hence at least one extra label has zero third coordinate.

\paragraph{The remaining mixed edge.}
Without a copy at index 1 or 2, the only possibility is now
\[
 p_4=e_3,\qquad p_5=(1-t)e_1-te_2,\qquad 0<t<1,
\]
up to sign and ordering. We cannot force the two triangles on indices $2,3,4$ used in \hyperref[sec:25]{Section 25}, since $Q$ now contains $e_2$. Instead apply the disk test of \hyperref[sec:24]{Section 24} alone. Of 23 eligible triangles, the 362 detecting supports of size twelve give six supports passing that test. Each contains a triangle on indices $3,4,5$. In actual signs write it as
\[
                 (\eta3,\eta4,\sigma5),\qquad \eta,\sigma\in\{1,-1\}.
\]
The signs on 3 and 4 agree by cofaciality. The six supports and all such witnesses are listed in \texttt{supports18.csv}. Binary elimination in \texttt{verify18.py} and a separate split enumeration with direct lift search in \texttt{audit18.py} give identical lists.

\paragraph{Both orientations give a fourth label.}
Fix the actual signs on a subsequence. The limiting facet normal is proportional to $(\sigma,-\sigma,\eta)$, since the triangle contains the open edge point up to sign and the indicated third vertex in the limit. Thus $N\cdot d=0$ and $\operatorname{sign}(N\cdot g)=\sigma$. \hyperref[sec:25]{Section 25} gives a deficit of $o(N_n\cdot d_n)$ for each of the two incident rim labels. Use the following choices in its derivative test:
\[
\begin{array}{c|c|c|c|c}
 \sigma&d+\sigma g&\text{fourth label}&v&
 \text{derivatives in order }3,4,5,\text{ fourth}\\\hline
 +1&e_1&-2&(0,-1,\eta)&1,1,t,1\\
 -1&e_2&-1&(-1,0,\eta)&1,1,1-t,1
\end{array}
\]
Indeed the entries are the products of $v$ with each signed limit point minus the indicated basis vertex. Strict positivity forces a qualifying tetrahedral boundary in either orientation. This excludes the last case without a copy.

If a copy is present and the other extra point lies on this same open edge, exchange indices 1 and 2 and reverse signs as needed to put the copy at $e_1$. The supplementary bound in \hyperref[sec:25]{Section 25} with $a=1/2$, $b=0$ gives $t\ge1$, again impossible. This proves \hyperref[th:23]{Theorem 23}.\hfill$\square$

\paragraph{Remaining possibilities.}
Write $i$ for a vertex copy and $i\bar j$ for an open edge carrier. Among the 21 unordered pairs with repetition from the three vertices and three mixed edges, six edge pairs fail \hyperref[sec:24]{Section 24}. The quadratic test excludes three further pairs. The disk and derivative test excludes one, and the supplementary bound excludes two. The remaining nine pairs reduce under exchange of 1 and 2 to
\[
 (1,1),\quad(1,2),\quad(1,3),\quad(1,1\bar3),\quad(1,2\bar3).
\]
The first two would give at least four endpoints at the origin. The other three give at least three. The table \texttt{carriers18.csv} records the reductions. These are necessary carrier patterns only. They do not prescribe the rates of approach, and none is asserted realizable.

\paragraph{Scope.}
The third endpoint conclusion is conditional on this direction. For a hexagonal rim \hyperref[th:22]{Theorem 22} requires no restriction on the limiting direction.

\section{Only vertex copies in the exceptional direction}\label{sec:27}
\begin{thm}\label{th:24}
Under the hypotheses of \hyperref[th:23]{Theorem 23} both extra points are signed vertices of the limiting octahedron. Up to the symmetries below the only remaining carrier pairs are $(1,1),(1,2),(1,3)$. At most $4,6,8$ upper disk representatives, respectively, pass the following necessary tests.
\end{thm}
Keep $d=(1/2,1/2,0)$ and $g=(e_1-e_2)/2$. In the two open edge cases left in \hyperref[sec:26]{Section 26} exchange coordinates 1 and 2 if necessary and choose signs to give
\[
 p_4=e_j,\quad j\in\{1,2\},\qquad
 p_5=(1-t)e_1-te_3,\quad 0<t<1 .
\]
The vertex copy is at an endpoint in the first case and off the edge in the second.

\paragraph{Upper normals and strict overlap.}
Apply the disk test of \hyperref[sec:24]{Section 24} to the cofacial family $H$. For each surviving support consider both global orientations of its lift. Discard orientations with an actual triangle whose combined carriers include $-e_1$ and $-e_2$. Indeed any supporting plane containing an open edge point contains both endpoints, so every limiting normal of such a triangle has strictly negative product with $d$.

Nondegenerate limiting triangles on the same facet cannot overlap in their relative interiors. A ray through a point of overlap would meet the interiors of both moving triangles relative to their respective planes. This follows from strict positivity of the coordinates of the chosen point in each basis of three vertex columns, which persists under convergence. Yet both triangles are actual facets of $K_n$, a convex body eventually containing zero in its interior. This test compares actual signs within a lift.

Each facet containing the extra edge point or its negative splits into two pieces by joining that point to the opposite vertex. A nondegenerate triangle in this facet covers the whole facet or exactly one piece. Count whole triangles on both pieces and smaller triangles on their own piece. A count above one rules out the lift. On unsplit facets count full triangles only. This decision is independent of $t$ in the open interval.

\[
\begin{array}{c|r|r|r|r|r}
 j&|H|&\text{detecting 12}&\text{disk}&\text{upper}&\text{after overlap}\\\hline
 1&21&154&4&4&1\\
 2&23&362&6&5&0
\end{array}
\]
The disk column counts supports up to reversal. Subsequent columns count actual orientations.

\paragraph{The last open edge lift.}
The sole survivor for $j=1$ contains the actual triangle $(3,-4,-5)$. Its limiting points are $e_3,-e_1,-p_5$. A limiting outward normal is proportional by a positive factor to $(-1,s,1)$ with $-1\le s\le1$. The upper condition gives $(-1+s)/2\ge0$, hence $s=1$. Its unit normalization $N$ satisfies
\[
 N\cdot d=0,\qquad N\cdot g<0,\qquad d-g=e_2 .
\]
Add label $-1$. The rim coefficient on $-e_1$ for the projected point of label $-5$ tends to $1-t>0$. Thus \hyperref[sec:25]{Section 25} gives a deficit of $o(N_n\cdot d_n)$, where $N_n$ are the actual upper unit normals. In its derivative test take $v=-e_2$. All four signed limit points have second coordinate zero, so
\[
 v\cdot(p_i-e_2)=1\qquad(i=3,-4,-5,-1).
\]
Moving the normal at finite stages therefore qualifies all four labels together. Their tetrahedral boundary contradicts uniqueness. This excludes both open edge cases.

\paragraph{Applying the same argument to vertex copies.}
By \hyperref[sec:26]{Section 26} at least one extra point copies coordinate 1 or 2. Set $p_4=e_1$ and $p_5=e_j$ with $j=1,2,3$ after the allowed exchanges and reversals. Apply the same upper and overlap tests, counting only full triangles for overlap.

Suppose the signed limit points of an actual triangle include $-e_k$ for $k=1$ or 2 and include neither $e_1$ nor $e_2$. If some signed vertex of this triangle is represented by a copy and its signed rim label is absent, add that rim label. Its coefficient in the rim combination tends to one by extremality. Thus the deficit estimate still holds by the convex combination argument of \hyperref[sec:25]{Section 25}. The opposite rim sign cannot be present by cofaciality.

Let $l$ be the other index in $\{1,2\}$. The limiting supporting normal scaled to support value one has entries $-1$ at $k$ and $1$ at $l$. Indeed the latter entry is at most one and must compensate the former by the upper condition. Hence
\[
 N\cdot d=0,\qquad N\cdot g\ne0,\qquad
 d+\operatorname{sign}(N\cdot g)g=e_l .
\]
The triangle cannot contain $-e_l$ by the upper condition. Again all four points have zero coordinate at $l$, and $v=-e_l$ gives four derivatives equal to one. The same contradiction applies.

\paragraph{Remaining disks.}
The table gives successive counts. The disk column again counts supports, and starting with the upper test we count oriented lifts.
\[
\begin{array}{c|r|r|r|r|r|r|r}
 j& |H| &\text{detecting 12}&\text{disk}&\text{upper}
 &\text{no overlap}&\text{retained}&\text{representatives}\\\hline
 1&25&1297&36&36&36&8&4\\
 2&28&3672&79&51&12&12&6\\
 3&28&3672&79&72&12&8&8
\end{array}
\]
For $j=1$ exchange labels 4 and 5. For $j=2$ simultaneously exchange labels 1 and 2 and labels 4 and 5. For $j=3$ perform no further identification. These operations preserve the limiting data up to coordinate exchange. The first two involutions have no fixed lift on the retained lists. This proves \hyperref[th:24]{Theorem 24}.\hfill$\square$

\paragraph{Reproduction.}
The program \texttt{verify19.py} uses binary elimination, rim parity equations and the piece counts above. The separate \texttt{audit19.py} matches subsets on two halves of $H$, computes ranks by rows and filters all $2^{12}$ sign choices with bit masks. It sets $t=1/2$ for the overlap audit only, valid by the piece description. For each facet with sign vector $(a,b,c)$ it tests rays through $(2a,b,c)$ and $(a,b,2c)$ by integer determinants. These sample both open pieces on a split facet.

The programs compare the nine upper edge lifts and their overlap decisions, all 28 retained vertex lifts and the grouping into 18 representatives. The file \texttt{lifts19.csv} lists the upper edge lifts. The row numbers in \texttt{orbits19.csv} start at one in \texttt{open19.csv}, excluding the header.

\paragraph{Scope.}
A vertex copy is a coincidence in the normalized limit. It need not be an exact coincidence at any finite stage. The first two rows would give at least four original endpoint contacts, and the third gives at least three. The counts are upper bounds only. No surviving disk has been shown to arise from a bounded sequence with the required uniqueness.

\clearpage
\section{A finite estimate behind Theorem 20}\label{sec:28}
The edge test in \hyperref[sec:23]{Section 23} also gives a bound before taking limits. Work at a generic stage of either row of the count, in the basis of the three labels that are not doubled. Suppress $n$ and put $R=\max_i\|c_i\|_2$, $d=Tu$, $L=MT$ and $\delta=h_{\max}-h_{\min}$. Assign the three basis labels their singleton carriers, and each extra label a vertex or a closed edge of $P$. Reverse the assignment for a negative sign. Require the union of the assigned vertices on each face of the optimizer to contain no opposite pair. Write $E_i$ for the convex hull of the assigned vertices and put
\[
 \varepsilon=\max_i\operatorname{dist}_1(p_i,E_i),\qquad
 \lambda=2\varepsilon+\delta\|d\|_1 .
\]
Here the distance uses the one-norm. For every such assignment,
\[
 \boxed{\quad M^2\le 6 R^2(1+\varepsilon)\lambda .\quad}
\]
This first estimate is conditional on the incidence test. \hyperref[th:25]{Theorem 25} below constructs compatible assignments directly and sharpens the conversion from transformed normals to the original metric.

\paragraph{Proof.}
Form $H$ and the family $F$ of all cofacial triples using at most two assigned vertices, as in the 45-case test. The optimizer lies in $H$ by hypothesis. If all of $F$ qualified, the kernel and degree test would fail for this optimizer. Hence some triple in $F$ has weight strictly below $M$. Its assigned vertices lie on a single closed edge (choose any incident edge for a singleton). Take the two adjacent facet normals $a,b\in\{\pm1\}^3$, each with support value one. A convex combination witnessing the strict weight inequality gives a point $x$ of the corresponding signed center triangle with
\[
 x=Lz+td,\qquad \|z\|_2<1,\quad |t|\le h_{\max}
\]
in transformed coordinates, by separating the axial displacements of the three segments. For $v=a,b$ we have $v\cdot x\ge1-\varepsilon$. The support inclusion in \hyperref[sec:23]{Section 23} and the distance assumption give
\[
 s_v+h_{\min}|v\cdot d|\le1+\varepsilon,\qquad s_v=\|L^Tv\|_2.
\]
Thus $s_v-z\cdot L^Tv\le\lambda$, and
$\|L^Tv-s_v z\|_2^2\le2s_v\lambda\le2(1+\varepsilon)\lambda$.

Choose a unit pair $(\alpha,\beta)$ annihilating $(s_a,s_b)$. Then $y=\alpha a+\beta b$ satisfies $\|y\|_2^2\ge2$ since $a\cdot b=1$. Cauchy--Schwarz gives $\|L^Ty\|_2^2\le4(1+\varepsilon)\lambda$. Now $M y=T^{-T}L^Ty$ and $\|T^{-1}\|_2\le\sqrt3 R$ by the three column norms. This proves the bound.\hfill$\square$

\subsection*{A bound using only the relative spread}
\begin{thm}\label{th:25}
For five parallel segments of positive half-lengths in $\R^3$, suppose the optimum among all detecting families is unique and consists of twelve faces. Put $R=\max_i\|c_i\|_2$, $\delta=h_{\max}-h_{\min}$ and $\tau=\delta/h_{\min}$. Then
\[
 \boxed{\qquad M^2\le 4 R^2\tau .\qquad}
\]
No bound on $R$ or general position is required. At a generic stage with $\tau<1/5$ the basis above exists and one can choose compatible carriers with $\varepsilon\le5\delta\|Tu\|_1\le5\tau/(1-\tau)$.
\end{thm}

\paragraph{Reduction at a single stage.}
We have $0<M\le R$ by uniqueness and the directional formula. The result is immediate for $\tau\ge1/4$. Assume $\tau<1/4$ and first take generic centers as in \hyperref[sec:23]{Section 23}. Write $m=h_{\min}$ and $\rho=M/R$. The disk count gives at least two doubled labels, using only $12\le 2k+2r-2$ and $r\le5-k+b$. For each doubled label, comparison of both upper signs with a projected rim combination gives
\[
 c_i+t_i u\in\operatorname{conv}\{\pm c_j:j\text{ on the rim}\},
 \qquad |t_i|\le h_{\max}-h_i\le\delta .
\]
The labels that are not doubled span space. Otherwise a unit normal $w$ to their span would satisfy
$M+m|w\cdot u|\le\max_i|w\cdot c_i|\le\delta|w\cdot u|$,
which is impossible. Thus exactly three labels are not doubled and both rows of the \hyperref[sec:23]{Section 23} count are covered. Use these three centers as the basis, so $p_i=Tc_i$, $d=Tu$, $L=MT$ and $P$ is the unit one-ball. Set $D=\|d\|_1$ and $\eta=\delta D$.

Every transformed center has one-norm at most $1+\eta$ by the rim combination. For $\|v\|_\infty=1$ the support inequality and the basis columns give
\[
 \rho\le s_v=\|L^Tv\|_2\le 1-(m-\delta)|v\cdot d|\le1 .
\]
Indeed $|(L^Tv)\cdot c_j|=M$ at a basis index with $|v_j|=1$. For the middle inequality use the sharper bound $\max_i |v\cdot p_i|\le1+\delta |v\cdot d|$ from the same combinations. Maximizing $|v\cdot d|$ yields
\[
 (m-\delta)D\le1-\rho,\qquad
 \eta\le \frac{\tau(1-\rho)}{1-\tau}<1/3 .
\]

We may henceforth suppose $\eta<1/4$. Indeed this is automatic for $\tau<1/5$. Otherwise $\eta\ge1/4$ would imply $\rho\le1-(1-\tau)/(4\tau)<1/4$, which already suffices.

\paragraph{A label-dependent assignment.}
Put $k_i=h_{\max}-h_i$ and $\eta_i=k_iD$. For each doubled point $p=p_i$ write $e=\|p\|_1-1$. Its line interval in $P$ has positive length and lies in $[-k_i,k_i]$ by \hyperref[sec:23]{Section 23} with $h_i$ retained. Thus $k_i>0$. Both endpoints have one-norm one, so $|e|\le\eta_i$. There is an interior point of $P$ on the interval. The norm cannot be affine throughout, so at least one coordinate changes sign there. In particular some coordinate satisfies $|p_j|\le k_i|d_j|$.

Order the three magnitudes $x_1\ge x_2\ge x_3$ separately for each doubled label, resolving ties by index. Among the first two keep just those strictly greater than $e+\eta_i$, with their signs. The largest survives: otherwise $1+e\le2(e+\eta_i)+\eta_i$, contrary to $4\eta_i<1$. Also $x_1\ge(1-\eta_i)/3>\eta_i$. Use the convex hull of the retained signed unit vectors. Reverse the set for the negative label. The discarded mass $B$ satisfies $B\le e+2\eta_i$ since $x_3\le\eta_i$. Thus
\[
 \operatorname{dist}_1(p,E_i)=B+|e-B|=\max(e,2B-e)\le5\eta_i .
\]

For each actual upper triangle choose its supporting normal $N$ with $\|N\|_\infty=1$ and $z_0=N\cdot d\ge0$. The maximum lifted score is at least $1-h_{\max}z_0$ by the signed basis points. Each incident signed center $p$ satisfies $N\cdot p\ge1-\eta_i$. For a doubled center,
\[
 \sum_j |p_j|(1-\operatorname{sign}(p_j)N_j)
 =\|p\|_1-N\cdot p\le e+\eta_i .
\]
Each retained sign strictly agrees with $N_j$ since the summands are nonnegative. For a signed basis point agreement follows from $1-\eta_i>0$. This proves compatibility on the optimizer. The fiber comparison and all magnitude tests are invariant under changing the sign of the point.

\paragraph{The midpoint of the two normals.}
Apply the 45-case test as at the start of this section. For the resulting triple of weight below $M$ let $a,b$ be the adjacent normals, differing at coordinate $j$. Define
\[
 v_0=(a+b)/2,\quad D_l=|d_l|\ \text{for coordinate indices }l,
 \quad U=\tfrac12(|a\cdot d|+|b\cdot d|)
 =\max(|v_0\cdot d|,|d_j|).
\]
In this proof $D$ is the scalar one-norm of $d$; subscripts denote individual magnitudes.

For each signed point $p$ in the triple we claim
\[
 1-v_0\cdot p\le k_i(cD+U),\qquad
 c=\begin{cases}2&U<D/2,\\3&U\ge D/2.\end{cases}
\]
Basis points have zero loss. For a doubled point name its largest coordinate $r$ and the remaining index other than $r,j$ by $l$. The largest is retained, so $r\ne j$. Orient coordinate signs locally so that $v_0$ has entries $+1$ at $r,l$. Then $p_r>\eta_i$. If $p_l\ge0$, the loss is $|p_j|-e$. With two retained coordinates $|p_j|=x_3\le\eta_i$; with only one, $|p_j|\le e+\eta_i$. Both give the claim.

Suppose $p_l<0$. Only $r$ was retained, so $|p_j|,|p_l|\le e+\eta_i$. The loss is $2|p_l|+|p_j|-e$. Call a coordinate small when $|p_s|\le k_iD_s$. At least one of $l,j$ is small because $r$ is not.
\begin{enumerate}
\item If both are small, the loss is at most $k_i(2D_l+D_j+D)\le k_i(2D+U)$ since $D_l-D_r\le U$.
\item If only $l$ is small, the loss is at most $k_i(2D_l+D)\le k_i(2D+U)$ by the same inequality.
\item If only $j$ is small, the loss is at most $k_i(3D+U)$. In this case $r,l$ keep their signs throughout the fiber. Its norm function is a constant plus $t(d_r-d_l)+|p_j+td_j|$. It falls and rises, hence $|d_r-d_l|<D_j$. As
$\max(|d_r+d_l|,|d_r-d_l|)=D_r+D_l$,
we get $U\ge D_r+D_l$ and $U\ge D_j$. This forces $U\ge D/2$.
\end{enumerate}

\paragraph{Joint deficit.}
Write $x=\sum_i\theta_i p_i=Lz+td$ for the witness of the triple, using signs oriented toward the assigned edge, $\|z\|_2<1$, and $|t|\le\bar h=\sum_i\theta_i h_i$. For $v=a,b$ put $f_v=s_v-z\cdot L^Tv\ge0$. The support inequality and the midpoint bound give, with $\bar k=h_{\max}-\bar h$,
\[
 \frac{f_a+f_b}{2}
 \le 1-v_0\cdot x+(\bar h-m+\delta)U
 \le \bar k(cD+U)+(2\delta-\bar k)U
 \le\delta(cD+2U).
\]

\paragraph{Cancellation and optimization.}
For $r_v=L^Tv-s_vz$ we have $\|r_v\|_2^2\le2s_v f_v$. Pairing the combination cancelling $z$ with the original basis center at $j$ gives
\[
 M(s_a+s_b)=|c_j\cdot(s_b r_a-s_a r_b)|
 \le R\sqrt{2s_as_b}\big(\sqrt{s_b f_a}+\sqrt{s_a f_b}\big).
\]
By Cauchy--Schwarz and the arithmetic mean bound on the harmonic mean,
\[
 \rho^2\le\frac{2s_as_b}{s_a+s_b}(f_a+f_b)
 \le 2\delta(cD+2U)(1-(m-\delta)U).
\]
Set $X=(m-\delta)D\le1-\rho$ and $Y=(m-\delta)U\in[0,X]$.
Thus $\rho^2\le 2\tau(cX+2Y)(1-Y)/(1-\tau)$. Suppose $\rho^2>4\tau$.
\begin{enumerate}
\item For $c=2$, $(X+Y)(1-Y)\le(1+X)^2/4\le(1-\rho/2)^2\le1-\rho^2/4$.
\item For $c=3$, $Y\ge X/2$. If $X\ge1/2$, $(3X+2Y)(1-Y)$ decreases from $Y=X/2$ onwards, giving at most $4X(1-X/2)\le2(1-\rho^2)$. If $X<1/2$, increase $X$ to $1/2$ keeping $Y/X$ fixed. The expression increases because $Y/X\le1$. Its value there is at most $3/2$.
\end{enumerate}
In every case $(cX+2Y)(1-Y)\le2(1-\tau)$, a contradiction. At a nongeneric input approximate the centers within the strict optimizer gap as in \hyperref[sec:23]{Section 23}, keeping lengths fixed. Continuity of $M$ and $R$ suffices. This proves \hyperref[th:25]{Theorem 25}.\hfill$\square$

\paragraph{Consequences.}
For $\tau>0$, $M\ge M_0>0$ gives $R\ge M_0/(2\sqrt{\tau})$. For generic inputs with $\tau<1/5$, the joint bound also gives $\rho^2\le10\delta D$. For instance, if $mD=O(\tau^\gamma)$ with $\gamma>0$ on generic inputs, then $\rho=O(\tau^{(1+\gamma)/2})$. This needs the stated extra decay. \hyperref[sec:34]{Section 34} determines the exponent using additional incidences.

\subsection*{What the metric comparison alone permits}
The following example tests only the support inequalities and the near-edge metric comparison. It does not construct a twelve-face optimizer.

Let $0<\tau<1/8$, set $m=M=1$, $\delta=\tau$, $B=\sqrt{\tau/4}$, $A=\sqrt{1-B^2}$, $u=e_3$, and define the invertible map by
\[
 T^Tv=\big(A(v_1-v_2)/2,\ Bv_3,\ (v_1+v_2)/8\big).
\]
Then $L=T$, $d=Tu=(1/8,1/8,0)$, $D=1/4$ and $\eta=B^2$. For every $\|v\|_\infty\le1$,
\[
 \|T^Tv\|_2+|v\cdot d|\le1.
\]
Indeed the left side is convex. At cube vertices with opposite first two signs it equals one, and for equal signs it is $\sqrt{B^2+1/16}+1/4$.
The three basis centers have norms $\sqrt{A^{-2}+16},\sqrt{A^{-2}+16},B^{-1}$, with the last largest. Thus $R=B^{-1}$ for this basis.

For $a=(1,-1,1)$ and $b=(1,-1,-1)$ we have $U=0$, $s_a=s_b=1$. Take
\[
 z=(A,0,0),\qquad x=Lz=(1-B^2)(1,-1,0)/2 .
\]
Then $\|z\|_2<1$, both deficits are $B^2$, and $x$ has one-norm distance $B^2$ from the edge joining $e_1$ and $-e_2$. In particular the support and joint deficit inequalities are satisfied with $\rho=M/R=\sqrt{\tau}/2$. Those inequalities alone cannot yield $O(\tau^\alpha)$ for $\alpha>1/2$. This example omits the doubled-label fibers, the full disk and the uniqueness condition. Any improvement for actual configurations must use additional information.

\paragraph{Verification.}
The 45-case test uses \texttt{check\_r01.py}. The script \texttt{check\_r04.py} checks the midpoint cases, scalar optimization and metric example. These checks do not certify the geometric hypotheses.

\section{Beyond the square-root estimate}\label{sec:29}
Normalize the smallest half-length to one and write $t=h_{\max}-1$.
Let $F(t)$ be the supremum of $M/R$ over the inputs of Theorem 25 with this exact spread. Here $R$ is the largest center norm. This differs from taking the reciprocal of a minimum radius, since $M$ varies. Appendices A and B rework the local arguments of \cite{P5} in normalized variables. In particular, their proofs here require no boundedness of the original centers.

\begin{thm}\label{th:26}
There exist $C>0$ and a rational $\alpha>1/2$ such that
\[
                 F(t)\sim C t^\alpha\qquad(t\downarrow0).
\]
In particular $M/R=o(\sqrt t)$ uniformly for unique twelve-face optima. No bound on the centers or lower bound on the margin is imposed.
\end{thm}

\paragraph{Reduction.}
If the uniform little-oh conclusion fails, choose $t\downarrow0$ and inputs with $\rho^2=(M/R)^2\ge c_0t$ for some $c_0>0$. Perturb into general position at fixed lengths as in \hyperref[sec:23]{Section 23}, using continuity of the positive ratio to retain the inequality with $c_0/2$. Rotate to a fixed axis $u$. Pass to subsequences fixing labels and the actual upper disk. Use the finite basis of \hyperref[sec:28]{Section 28} and write
\[
 d_n=T_nu,\quad G_n=M_nT_n,\quad p_{in}=T_nc_{in},\qquad
 c_0/20\le\|d_n\|_1\le 1/(1-t).
\]
The lower bound follows from $\rho^2\le10t\|d_n\|_1$. The transformed centers and $G_n$ are bounded by the support estimates there. Denote limits by $d,G,p_i$. Thus $d\ne0$. Both the signed center hull and the translated lifted hull tend to $P$; $Q=G\mathbb B+[-d,d]\subset P$, where $\mathbb B$ is the Euclidean unit ball.

\paragraph{Which parts of \hyperref[sec:23]{Section 23} survive.}
The fiber, cofaciality and separation arguments apply directly. The 45-case test forces edge contact. The transverse-direction exclusion in the last part of \hyperref[sec:23]{Section 23} uses only the fibers, separation, the disk and overlap, so $d$ is parallel to a facet. We do not infer that $M_n\to0$. In particular there is no assumption that $T_n^{-1}$ has a finite limit.

\paragraph{Quadrilateral transfer.}
Here the single interior sign is $+1$, the rim is $\pm2,\pm3$, and both signs of 4 and 5 are interior. The following reduction supplies the hypotheses of \hyperref[app:A]{Appendix A}.

More explicitly, the projection of 1 is interior to the rim diamond, hence $|d_{1n}|>|d_{2n}|+|d_{3n}|$. Its height relative to that diamond is $1/d_{1n}$, which cannot be negative because its magnitude is bounded below and the shifts differ by at most $t$. Each doubled center has the form
$x_i e_2+y_i e_3+\theta_i d_n$ with $|x_i|+|y_i|<1$ and $|\theta_i|\le t$ by the rim comparison. The limits lie on the diamond boundary by cofaciality. At every $V\ne0$ with $z=V\cdot d_n\ge0$ write
\[
 S_i(V)=V\cdot p_{in}-h_{|i|n}z,\qquad B(V)=\|G_n^TV\|_2
\]
with signed centers. The largest score is at least $B$, and four distinct absolute labels cannot reach $B$ simultaneously by uniqueness. \hyperref[app:A]{Appendix A} excludes the quadrilateral from these conditions and the disk. Its use of the supporting normals requires $d\ne0$, which was obtained from the finite estimate. We retain this notation for scores in the hexagonal case as well.

\paragraph{Hexagonal transfer and a possible extra rank.}
In the hexagon the strict triangle inequalities for the absolute finite axis components and facet parallelism give $d=(a+b,a,b)$, $a\ge b\ge0$, $0<a+b\le1/2$ after signing and sorting. \hyperref[sec:24]{Section 24}'s disk, facet and mixed-edge arguments need no inverse bound. Use its notation $x,y,z,w$ for the four normal images, with $z$ here an image rather than an axial product. The equalities of norms and the contact argument there give the following alternatives:
\begin{enumerate}
\item $G=(e_1-d)w^T$, $\|w\|=1$, allowing exchange of 1 and 2 when $b=0$;
\item $d=(q,q,0)$ with $0<q<1/2$, $y=w$, $x=z$, and $x,w$ independent.
\end{enumerate}
Indeed the only use of the limiting inverse in that rank calculation was to remove the second alternative. We retain it.

\paragraph{Rank one.}
We first recover the normalized copy statement without using the original-frame conclusions of Sections 24--27. For $b>0$ the forced-family test of \hyperref[sec:24]{Section 24} gives a copy at 1. For $b=0$, $a<1/2$, the same test and \hyperref[sec:25]{Section 25}'s lifted-triangle derivative test give that copy: the last open-edge branch there is excluded by the fourth label before any return to original coordinates. At $a=1/2$ the quadratic obstruction and the two orientations in \hyperref[sec:26]{Section 26} supply a copy at 1 or 2, interchangeable in this case. None of these tests requires $C=\lim T_n^{-1}$. Sign and name the copy $p_4=e_1$.

For $b>0$ \hyperref[app:B]{Appendix B} excludes all the remaining carriers. The same appendix excludes a copy at 3 in the rank-one case with $b=0$ once the incidences below are known. The proof bounds the derivative of a horizontal quadratic by its coefficient norm and remains valid for $a=1/2$, $b=0$.

\paragraph{The extra rank-two case.}
In the second alternative $G^Te_3=0$, so $Q$ lies in the first two coordinates. It contains no vertex: at $\pm e_1,\pm e_2$ two incident facets would have nonparallel nonzero images among $\pm x,\pm w$, impossible for a common contact. Consequently every edge involving index 3 misses $Q$. Two copies at the same vertex would require contact on every incident edge by the tetrahedral test; distinct copies must be at 1 and 2 by that test. With a vertex and an open edge, the mixed-edge contact argument of \hyperref[sec:24]{Section 24} leaves only $[e_1,-e_2]$ modulo reversal.

If the copy is at 3 and the other point on this open edge, force the four triples
\[
 (1,3,4),\ (1,-3,-4),\ (2,3,4),\ (2,-3,-4).
\]
Their limiting triangles lie on edges missing $Q$. Among the six disk supports of \hyperref[sec:26]{Section 26} for these carriers, adjoining these four columns gives binary nullity two in four cases and three in two cases. More concretely, each support contains three faces of a tetrahedral boundary whose fourth face is forced. In the row order of \texttt{supports18.csv}, use the signed tetrahedra
\[
\begin{array}{c|c|c}
\text{rows}&\text{vertices}&\text{added face}\\\hline
1&(1,-3,-4,5)&(1,-3,-4)\\
2,3&(1,3,4,5)&(1,3,4)\\
4,5,6&(2,3,4,-5)&(2,3,4)
\end{array}
\]
Toggling leaves a detecting family of ten qualifying faces, contradicting uniqueness. Hence also in rank two we can arrange $p_4=e_1$ by exchange and signing.

\paragraph{A common missing-label test for $d=(q,q,0)$.}
In either rank, $G^Te_3=0$, $w=G^T(1,-1,1)^T$ is unit, and $G w=(\xi,\xi-1,0)$ with $q\le\xi\le1-q$. Indeed the first minus second component equals one, and $Gw\pm d\in P$ forces both points onto the closed edge $[e_1,-e_2]$.

If an actual triangle has $-e_1$ in its carrier union but neither $e_1$ nor $e_2$, its limiting normal in maximum norm is $(-1,1,k)$, $|k|\le1$. Suppose a rim label in the carrier of an incident extra is absent. We can then add it by the following derivative test. Its deficit is $O(t z)$ at the moving upper normal by the positive limiting rim coefficient in \hyperref[sec:25]{Section 25}. The limiting gradient of $B$ is $-Gw$. Since all four points have zero second coordinate, moving along $-e_2$ gives limiting derivative $q+1-\xi\ge2q$ for each score minus $B$. A step of order the deficit stays upper and contradicts uniqueness. For $-e_2$ without either positive vertex use $-e_1$ and derivative $q+\xi\ge2q$. This proves the missing-label test also in rank two.

\paragraph{Lifts at the horizontal edge.}
The upper condition excludes simultaneous $-e_1,-e_2$. For rank one an open edge involving 3 must, after the preceding copy choice, be treated by the two overlap tests of \hyperref[sec:27]{Section 27}: the off-endpoint case has no lift, and the endpoint case has $(3,-4,-5)$ missing $-1$, contrary to the test just proved. Here $q>0$ suffices for both orientation tests. Rank two already excluded these edges. For the remaining cases apply the disk test, the upper and missing-label tests, and the nonoverlap test of \hyperref[sec:27]{Section 27}. The counts are
\[
\begin{array}{c|cccc}
 p_5& (1-\lambda)e_1-\lambda e_2,\ 0<\lambda<1 & e_1 & e_2 &e_3\\\hline
 \text{oriented lifts}&1&8&12&8 .
\end{array}
\]
For $e_3$ we are in rank one and the star and ties of \hyperref[app:B]{Appendix B} hold, so its quadratic argument applies. For $e_1$, exchange 4 and 5 if necessary. Each lift then contains $(2,3,-4)$ and the star of $-5$ has neighbors $-1,2,-4$. At a unit upper normal of $(2,3,-4)$ the limit is proportional to $(-1,1,1)$, so $z\to0$. The deficit of $-1$ is $O(tz)$ by the copy at 1. The same holds for $-5$ by its projected star and upper lift. Move along $-e_2$ for the four labels $-1,3,-4,-5$ as above. This is impossible.

\paragraph{A sharper loss on the last two types.}
Both remaining types contain $(1,2,-3)$. Its projected triangle cuts off $-3$ from the hexagon, and the reflected triangle also contains no interior vertices by symmetry of the projected vertex set. Thus both extras project strictly into the diamond of $\pm1,\pm2$. For either sign of either extra write
\[
 p=x e_1+y e_2+\theta d_n,\qquad |x|+|y|<1,\quad |\theta|\le t
\]
by comparison of the two upper lifts. In each lift both extras occur, possibly with different signs, in full triangles tending to one of the two facets with normals $(1,-1,1)$ or $(-1,1,1)$. For the open point use $(3,-4,-5)$ and $(1,3,5)$. For the two copies use the full triangles containing $-4$ and $-5$ respectively. Their limiting vertices span the corresponding facet, so their unit normals have $z\to0$.

For each such triangle orient the extra as it occurs and write $\sigma=1$ or $-1$ for the sign of the first vertex of the limiting facet. Normalize its upper normal $N$ by maximum score one, possible with bounded scaling because the limiting support is positive. Then
\[
 \sigma N_1=1+h_1z+O(tz),\qquad
 -\sigma N_2=1+h_2z+O(tz).
\]
Indeed the two rim scores equal one if present and have deficits $O(tz)$ otherwise: each missing vertex is represented by an incident extra with positive limiting coefficient there. In the open-point case the split point supplies both coefficients. Substituting in $1=N\cdot p-h_i z$ yields
\[
 (1+z)(1-\sigma(x-y))=O(tz).
\]
Thus, choosing the signs of each extra toward $[e_1,-e_2]$, its product with $v_0=(1,-1,0)$ is $1+o(t)$, since $|\theta|\le t$ and $d_{1n}-d_{2n}\to0$.

Together with $1,-2$ these are four labels. Some triple among them has weight below $M_n$ by uniqueness. Apply the joint-deficit comparison of \hyperref[sec:28]{Section 28} directly to this triple with $a=(1,-1,1)$ and $b=(1,-1,-1)$. Its center witness $x'$ satisfies $v_0\cdot x'=1+o(t)$, and $U=\max(|d_{1n}-d_{2n}|,|d_{3n}|)=o(1)$. The first inequality in that comparison gives
\[
 0\le(f_a+f_b)/2\le 1-v_0\cdot x'+2tU=o(t).
\]
The cancellation estimate now gives $\rho^2=o(t)$, the desired contradiction. In particular this argument bypasses the transverse-distance estimates of the companion papers that use bounded centers.

\paragraph{Verification.}
In \texttt{anc/} restore the tables as described at the end and run \texttt{python3 check\_r05.py}. It uses the binary routines of Sections 23--24 to reproduce the six nullities and the four lift counts. It checks the stated stars and full triangles. Separately, \texttt{audit\_r05.py} searches all subsets of each enlarged support for even cycles and verifies the ten-face alternatives. For Appendices A and B run \texttt{python3 check\_r06.py} and \texttt{python3 algebra\_r06.py}. The enumerations and algebraic checks do not verify the limiting arguments.

\paragraph{From a uniform limit to a strict power improvement.}
For every $t>0$ the five half-lengths $1+it/4$ for $i=0,\ldots,4$ give a nonempty feasible set by Theorem 19. Thus $0<F(t)\le1$. Its graph is semialgebraic by Tarski--Seidenberg \cite[Theorem 2.6]{Coste}. In detail, specify each squared face weight as the minimum squared norm of a convex combination of the six signed endpoints, using existential attainment and a universal lower bound. Use nonnegative roots and the finite list of detecting families to specify the unique optimizer. Require the proposed value to bound every feasible ratio from above and every smaller value to be exceeded. All these conditions are first-order polynomial conditions with $R>0$; the supremum need not be attained.

The infimum of radii in \cite[Section 12]{P5} and our supremum of ratios are different functions. We use the same semialgebraic argument, which we give here for the latter. The graph satisfies a nonzero polynomial relation. Indeed in a quantifier-free description some nonzero polynomial must vanish at each graph point, since otherwise the graph would contain an open set. Take the product of all these nonzero polynomials. Among its $n$ distinct monomials evaluated on the graph, one of largest magnitude and another of magnitude at least $1/(n-1)$ times as large must occur by cancellation. A fixed pair works throughout a sufficiently small initial interval: each pair defines a semialgebraic subset of the line, a finite union of intervals and points. For powers $(i,j),(k,l)$ in this pair, $j\ne l$ by comparability. Hence $F(t)$ is bounded above and below by positive multiples of $t^\alpha$ with $\alpha=(k-i)/(j-l)$. The bounded positive quotient has a positive limit: levels strictly between distinct lower and upper limits would give disjoint semialgebraic sets both containing an initial interval. Since $F(t)=o(\sqrt t)$ we have $\alpha>1/2$. This proves Theorem 26.\hfill$\square$

\paragraph{Scope.}
No exact value of $\alpha$ follows here. The estimate of \hyperref[th:25]{Theorem 25} remains the explicit bound. The metric example after that theorem satisfies only the relaxed inequalities. The strict improvement uses the incidence of actual faces and uniqueness. This envelope concerns the largest margin relative to center radius; it does not determine the least radius at fixed spread.

\section{A quadratic lower bound from five segments}\label{sec:30}
The construction of \hyperref[sec:22]{Section 22} takes a small parameter after fixing the lengths. To control the cost as they coalesce, we instead move all parameters together. Two centers approach each of two vertical lines, while the fifth center escapes at a prescribed rate.

\begin{thm}\label{th:27}
For $0<t\le1/4$ we have
\[
 F(t)>\frac{t^2}{64\sqrt{2}}.
\]
In particular $1/2<\alpha\le2$ in \hyperref[th:26]{Theorem 26}. 
\end{thm}

\paragraph{Placement.}
Set $h=(1+t,1,1+t,1,1)$ and put
\[
 e=t/16,\quad r=7t/16,\quad k=t^2/4,\quad d=t^2/10,\quad
 q=t^2/8,\quad m=(r-1)/2.
\]
Write $z=d/2+qm$, $w=z+2$ and
\[
 L=4-dm-qm^2+6e^2,\quad U=(4+d)r+2k,\qquad
 b_\pm=2t\pm q/16+dm.
\]
The correction $6e^2$ shifts both members of the first pair. Define
\[
 A(l,s,v)=((l+s)/2,(l-s)/2,v),\qquad B(l,s,v)=A(l,-s,v).
\]
Use the following four auxiliary vectors $(x_i,y_i,v_i)$ in order:
\[
\begin{aligned}
 &A(L+b_+,-k+U,z+t-d),&& A(L,-k,z),\\
 &B(b_-,2k,w+t-d),&& B(0,0,w).
\end{aligned}
\]
With $a_1=a_2=(1,0,0)$ and $a_3=a_4=(0,1,0)$ set
\[
 c_i=a_i+(e^2x_i,e^2y_i,v_i/8)\quad(i\le4),\qquad
 c_5=\left(\frac{1-r}{1+r},0,\frac{64}{(1+r)t^2}\right).
\]
Use endpoints $c_i\pm h_iD/8$ with $D=(t^2/32,t^2/32,1)$. We compute $M,R$ in these coordinates. Multiplying all endpoints by $8/\|D\|$ restores the prescribed half-lengths without changing the ratio or the optimizer.

\paragraph{Separation at a fixed threshold.}
Number the increasing triples lexicographically from zero, using four consecutive indices per triple with signs $+++ , ++- , +-+ , +--$ in that order. The faces with weight above $1/\sqrt2$ are exactly
\[
 S=\{1,4,8,9,12,15,17,22,31,32,36,37\}.
\]
All others have strictly smaller weight. Here are details of the finite certificate. Put $H=t^2(16+7t)$ and let $P_0,\ldots,P_5$ be the signed endpoints multiplied by $H$, in label order with the minus endpoint first before reflection. These vectors are polynomial.

For an outside face with opposite signs within either pair $\{1,2\}$ or $\{3,4\}$, sum the four corresponding vectors to obtain $Z$. Check $\|Z\|^2<8H^2$, so their mean after division by $H$ suffices. Otherwise, including for every face in $S$, use the list of indices in \texttt{check\_r07.py}. For selected points $a,a+u_1,\ldots,a+u_j$ with $j\le2$, put $W=\det G$ for $G=(u_i\cdot u_l)$ and take the Cramer numerators of $Gx=(-u_i\cdot a)_i$. Prepend $W$ minus their sum to get weights $B$ (the singleton gives $(1)$). Let $Y$ be the sum of selected points weighted by $B$.

For an outside face check $B_i>0$ and $2\|Y\|^2<W^2H^2$. Then $Y/(WH)$ is a convex combination below threshold. For a face in $S$ check
\[
 W>0,\quad 2\|Y\|^2>W^2H^2,\quad
 W P_i\cdot Y\ge\|Y\|^2\quad(0\le i<6).
\]
Projection on $Y/\|Y\|$ gives the asserted strict lower bound for the entire hull.

\paragraph{Interval check.}
Include the five tests $\|Hc_i\|^2<4096(16+7t)^2$. Of the 173 tests, 33 weak inequalities are identities. For every other difference in the required direction remove the initial power of $t$, leaving $f$ of degree $n\le57$. All coefficients of
\[
 [4(1+x)]^n f\left(\frac{x}{4(1+x)}\right)
\]
are strictly positive by rational arithmetic. This covers the open interval and the leading coefficient gives strict positivity at $1/4$.

\paragraph{Uniqueness and limiting coefficient.}
For each face of $S$ form a binary column recording its three signed edges modulo reversal and its alternating bit. Among the $4096$ subset sums only the full subset gives zero edges and alternating bit one, as checked by the same program. Thus $S$ detects. Every other detecting family includes a face below threshold, so \hyperref[th:1]{Theorem 1} gives uniqueness and $M>1/\sqrt2$. The center tests give $R<64/t^2$, proving the bound.

The leading coefficient for this particular family can also be read off without solving a projection problem. Face 4 has labels $(1,2,4)$ with positive signs. The minus endpoints of labels 1 and 4 tend respectively to $(1,0,-1/8)$ and $(0,1,1/8)$. Their midpoint therefore gives a limiting upper bound $1/\sqrt2$ for the weight of face 4, hence for the bottleneck of $S$. As only the fifth center diverges, we obtain
\[
 M\longrightarrow 1/\sqrt2,\qquad t^2R\longrightarrow64,\qquad
 \frac{M}{Rt^2}\longrightarrow\frac{1}{64\sqrt2}.
\]
Comparison with \hyperref[th:26]{Theorem 26} gives the exponent bound. This proves \hyperref[th:27]{Theorem 27}.\hfill$\square$

\paragraph{Normalization and scope.}
With unit minimum half-length, the same examples have margin tending to $4\sqrt2$ and maximum center norm asymptotic to $512/t^2$. They retain a positive margin by allowing one center to escape. The construction gives no optimality assertion for this escape rate or for the coefficient of the supremum.

\section{Linear scale and stability of the optimizer}\label{sec:31}
We now place the lower endpoints directly. In the coordinates $l=x+y$ and $s=x-y$, the two short segments in the first four labels have lower endpoints whose heights cancel. Their midpoint will control the margin from above. The quadratic and cubic corrections below separate the faces while the axis tilt and the reciprocal height of the last center are both of order $t$.

\begin{thm}\label{th:28}
For $0<t\le1/4$,
\[
 F(t)>\frac{t}{8\sqrt2}.
\]
Thus $1/2<\alpha\le1$ in \hyperref[th:26]{Theorem 26}, and if $\alpha=1$ then $C\ge1/(8\sqrt2)$. There are examples with unit minimum half-length such that $M\to\sqrt2$ and $tR\to16$.
\end{thm}

\paragraph{Construction.}
Write $P(l,s,z)=((l+s)/2,(l-s)/2,z)$ and set
\[
 a=1+t^3/128,\qquad b=1-3t^2/64,\qquad u=1/2+t/16.
\]
Take the following lower endpoints:
\[
\begin{aligned}
 p_1&=P(a,b+13t^2/64-3t^3/32,-1/2-t/4-t^2/32),\\
 p_2&=P(a,b,-u),\\
 p_3&=P(1-t^3/64,-1-3t^3/64,u-t^2/8),\\
 p_4&=P(1,-1,u).
\end{aligned}
\]
For $D=(t/4,t/4,1)$ and $h=(1+t,1,1+t,1,1)$ let the upper endpoints be $p_i+h_iD$ for $i\le4$. Use endpoints $c_5\pm D/2$ with
\[
 r=5t/16-27t^2/128,\qquad
 c_5=\left(\frac{1-r}{1+r},0,\frac{8}{(1+r)t}\right).
\]
The half-lengths are $h_i\|D\|/2$. We keep these coordinates through the separation argument.

\paragraph{Quantitative separation.}
Let $w_f$ be the distance to the signed hull of face $f$, and use the same twelve indices $S$ as in \hyperref[sec:30]{Section 30}. Put $\eta=t^3/4096$. We claim
\[
 \min_{f\in S}w_f^2>1/2+\eta,\qquad
 \max_{f\notin S}w_f^2<1/2-\eta,\qquad R<8/t.
\]

\paragraph{Proof of the three inequalities.}
Apply the polynomial test of \hyperref[sec:30]{Section 30} with $H=t(128+40t-27t^2)>0$. The list of selected endpoints for this placement is in \texttt{check\_r08.py}. For clarity the strict norm tests, with symbols as in \hyperref[sec:30]{Section 30}, are
\[
\begin{array}{ll}
 \|Z\|^2<(8-16\eta)H^2 &\text{outside, four-point mean},\\
 2\|Y\|^2<(1-2\eta)W^2H^2 &\text{outside, positive weights},\\
 2\|Y\|^2>(1+2\eta)W^2H^2 &\text{inside, separating direction}.
\end{array}
\]
Keep the weight and supporting inequalities of \hyperref[sec:30]{Section 30} unchanged. For each center use $\|Hc_i\|^2<64(128+40t-27t^2)^2$. Of the 174 comparisons, 30 supporting inequalities hold identically with equality. The remaining 144 polynomials have degree at most 49 after removing their initial powers of $t$. The substitution of \hyperref[sec:30]{Section 30} gives strictly positive coefficients throughout, including the leading terms for the closed right endpoint. This proves the claim.

\paragraph{The ratio.}
The subset test in \hyperref[sec:30]{Section 30} depends only on $S$. Hence the separation gives the same unique optimizer, and $M/R>t/(8\sqrt2)$. The midpoint of $p_2,p_4$ belongs to the hull for face 4. Since $\|P(l,s,0)\|^2=(l^2+s^2)/2$, we have
\[
 \frac12+\eta<M^2\le w_4^2
 \le\frac12\left[(1+t^3/256)^2+(3t^2/128)^2\right].
\]
Only the fifth center diverges, so $tR\to8$ and $M/(Rt)\to1/(8\sqrt2)$. Dilation by $2/\|D\|$ gives the asserted normalized limits. Comparing the lower bound on $F$ with \hyperref[th:26]{Theorem 26} proves \hyperref[th:28]{Theorem 28}.\hfill$\square$

\paragraph{Endpoint perturbations.}
In the displayed construction, before dilation, each endpoint may move independently by at most $\eta/2$ in Euclidean norm without changing the unique optimal family. Indeed the gap in weights exceeds
\[
 \sqrt{1/2+\eta}-\sqrt{1/2-\eta}
 =\frac{2\eta}{\sqrt{1/2+\eta}+\sqrt{1/2-\eta}}>\eta .
\]
Using identical convex coefficients before and after a move shows that each distance changes by at most $\eta/2$. Thus every outside weight remains below every inside weight. This stability statement allows loss of parallelism. The bound on $F$ uses the original parallel placement.

\section{A linear bound away from a vanishing axis}\label{sec:32}
Keep the minimum half-length one. In the generic basis of \hyperref[sec:28]{Section 28} write $d=Tu$, $G=MT$, $\rho=M/R$, and $\ell=\|d\|_1$. These quantities refer to the current input. The distinction between the length of $d$ and the direction of $d$ matters here.

\begin{thm}\label{th:29}
For each $\epsilon>0$ there is a finite $K_\epsilon$ such that every generic input of \hyperref[th:25]{Theorem 25} with $0<t<1/5$ and $\ell\ge\epsilon$ satisfies $\rho\le K_\epsilon t$. Consequently any generic sequence with $t\downarrow0$ and $\rho/t\to\infty$ must satisfy
\[
                   \ell\to0,\qquad \ell/t\to\infty .
\]
\end{thm}

\paragraph{Reduction.}
Suppose $\rho/t\to\infty$ with $\ell\ge\epsilon$. Then $t\to0$. Section 29 through its lift classification applies verbatim: the only use there of $\rho^2\ge c_0t$ before the last deficit estimate was to keep $\ell$ away from zero. After passing to a subsequence the moving axis is $d=(d_1,d_2,c)\to(q,q,0)$ with $q>0$. Both extras project inside the diamond on 1 and 2. We use the projected gap argument of \cite[Sections 7--10]{P5}, but use an equal-weight midpoint and compare the opposite faces in a moving basis of normals. This avoids a bound on original centers and allows $q=1/2$.

Write $z=d\cdot V$, $B(V)=\|G^TV\|$, $S_i(V)=p_i\cdot V-h_{|i|}z$. These linear scores represent signed segments for $z\ge0$ only. At an upper face the common maximum score dominates $B$. Define
\[
 \delta_+=-d_1+d_2+c,\quad\delta_-=d_1-d_2+c,\qquad
 m=\min(\delta_+,\delta_-),\quad D=\max(\delta_+,\delta_-).
\]
Both gaps are positive. Here $D$ is local to this section. Use normals $N,F$ of the full mixed triangles at $(-1,1,1),(1,-1,1)$ respectively, scaled to maximum score one. Their axial products $p,H$ satisfy $p\sim\delta_+$ and $H\sim\delta_-$. Indeed the first two signed rim scores are $1-O(tz)$ by \hyperref[sec:29]{Section 29} and the third equals one. Taking the product with $d$ gives $z=\delta_\pm+o(1)z$.

\paragraph{The horizontal comparison.}
Write each extra near vertex $i$ as $(1-u_i)e_i+v_i e_j+\tau_i d$ with $\{i,j\}=\{1,2\}$, using separate subscripts for the two extras. Thus $|\tau_i|\le t$, $|v_i|<u_i$ and $U_i=u_i+v_i>0$. For the open edge use $i=1$ for both formulas and index them by labels 4 and 5. At either mixed face where the extra occurs, substitution of the two rim scores gives $(1+h_i z)U_i=O(tz)$ as in \hyperref[sec:29]{Section 29}. At
\[
                V=(HN-pF)/(H+p)
\]
we have $z=0$, $B(V)\le1$ and the products for $-1,2$ are $1+(1+O(t))Z_0$ with $Z_0=2pH/(p+H)$. The two extras oriented towards these signs give $1-U_i+(1+o(1))Z_0$ since $U_i\to0$. Four-label exclusion implies $\max U_i\ge(1-o(1))Z_0$.

In the open case label 5 occurs on both sides, hence $U_5=O(tm)$ and $U_4\ge(1-o(1))m$. The three triangles around $-5$ put its projection inside the triangle of $2,3,-4$. In projected coordinates ordered as $2,1$ this gives
\[
 (-v_5,u_5-1)=(1-b-r)(1,0)+b(-d_2/c,-d_1/c)+r(-v_4,u_4-1)
\]
with positive weights. Therefore
\[
 U_5-(1-u_5)U_4=b(\delta_+-d_1U_4)/c+r u_4U_4>0
\]
since $U_4=O(t\delta_+)$. This contradicts $1-u_5$ tending to a positive number.

For the two copies use subscripts 1 and 2 for labels 4 and 5 respectively. Exchange the two axes and their copies if needed to make $m=\delta_+$. The horizontal comparison implies $m=O(tD)$ and the small side cannot use both copies. Among the twelve lifts this leaves eight. Each contains
\[
 (2,3,-4),\qquad (1,-2,-5),\qquad (1,2,-3).
\]
The large mixed triangle is $(1,3,-5)$ or $(3,4,-5)$. Thus
$U_1=O(tm)$ and $(1-o(1))m\le U_2=O(tD)$.

\paragraph{Controlling the loss at the large face.}
Put $X=S_1$, $Y=S_{-2}$. The linear extensions obey
\[
 S_4-X=-U_1X-v_1(Y-X)+b_1z,\quad
 S_{-5}-Y=-U_2Y-v_2(X-Y)+b_2z,
\]
where $b_i=(1-u_i)h_i-v_i h_j+(-1)^{i+1}\tau_i-h_{i+3}$.
At the normal of $(1,-2,-5)$ with maximum score one and axial product $Z$, we have $b_2 Z=U_2$ and $b_1 Z\le U_1$. Since
$b_2=h_2-h_5-\tau_2-U_2h_2+v_2(h_2-h_1)\le O(t)$,
we get $Z>0$ and $b_1\le O(t^2)$. Also $b_1\ge-O(U_1)$: at an upper normal where 4 attains the maximum, $S_4\ge X,Y$. Writing the maximum as $L\ge B>0$ gives $X,Y\le L$, $Y\ge-L-2h_2z$. Thus for $v_1\le0$ we have $b_1z\ge U_1L$, and for $v_1>0$ we have $b_1z\ge(u_1-v_1)L-2v_1h_2z$. The normal has $z>0$.

At $F$, $D_1=1-X(F)$ is zero if 1 occurs. Otherwise 4 occurs, giving
\[
 (1-u_1)D_1=-U_1+v_1(1-Y(F))+b_1H\le O(t^2D)
\]
as an upper bound since $v_1\le U_1$ and $1-Y(F)=O(tH)$.

\paragraph{A midpoint with a small tilt.}
Let $W$ support $(1,2,-3)$ with $W_1=1$. This scaling is positive since $S_1(W)>0$. Put $s=X(W)\ge B(W)>0$. Then
\[
 W=(1,1+(h_2-h_1)z_W,-1-(h_3-h_1)z_W),\quad z_W=d\cdot W\to2q.
\]
Indeed the product equation has coefficient $1+O(t)$ on the left. For a sufficiently large fixed $k>0$ put
\[
 E=(F-N)/2-ktD W,\qquad z_E\sim D/2.
\]
At $-N$, $X,Y=1+2p+O(tp)$ by linear extension. Hence
$X(E)=1+p-ktD s+O(t^2D)$.

At the untilted midpoint $Y-X=O(tD)$ and $S_{-5}-X=O(tD)$ by the score identities, $0<b_2=O(t)$ and the rim bounds. At $W$ both differences tend to $-2$. Thus both are positive at $E$ and of order at most $tD$. Since $v_1\le U_1$ and $b_1\ge-O(U_1)$, we have $S_4(E)\ge X(E)-O(t^2D)$. Four-label exclusion gives $B(E)\ge X(E)-O(t^2D)$.

Write $e=G^TE/B(E)$, $A=-G^TN$, $B_f=G^TF$, $w=G^TW$ and
\[
 K=2-e\cdot(A+B_f),\qquad J=F+N .
\]
Both images have norm at most one. Comparing $B(E)$ with the preceding lower bound yields
\[
 K/2+p\le ktD(s-e\cdot w)+O(t^2D),\qquad
 \|G^TJ\|^2\le4K,\qquad |e\cdot G^TJ|\le K .
\]
Since $(G^TJ)\cdot c_3=M J_3$ and $J_3\to2$, $\rho^2=O(K)$. Thus $K/t^2\to\infty$, $sD/t\to\infty$ and $K=O(tDs)$.

\paragraph{The opposite face.}
Each surviving lift contains one of $(3,4,5),(2,3,4),(1,3,5)$. Take its upper normal $P$ with maximum coordinate magnitude one, and write $s_P$ for its maximum score. Then $P\to(1,1,1)$ by the limiting full facet. Whenever a copy replaces rim label $i$ here,
\[
 u_i P_i-v_i P_j\le(\tau_i+h_i-h_{i+3})z_P\le 2t z_P .
\]
If $v_i\le0$ this gives $u_i=O(t)$; otherwise $u_i\le U_i=O(tD)$. Hence $|v_i|<u_i=O(t)$ for these copies. Their scores differ from the original scores by $O(t)$ at both $P$ and $W$. In particular
\[
 s_P=X(P)+O(t),\qquad S_1(P)-S_2(P)=O(t),\qquad
 0\le s-\|w\|\le O(t).
\]
Indeed at least one copy occurs at $P$, and at $W$ it must score strictly below $B(W)$ since three other labels already qualify.

\paragraph{Comparison in a moving basis.}
Write $P=\lambda W+\beta N+\gamma F$. The limiting columns are independent and the three coefficients tend to one. Apply the linear form $S_1-S_2$, zero at $W$. At $N,F$ it equals $-2-2h_1p+O(tp)$ and $2+2h_2H+O(tH)$ respectively. Thus
\[
 b:=\beta-\gamma=\gamma h_2 H-\beta h_1p+O(t)\sim D
\]
because $D/t\to\infty$. Applying $X$ instead gives
\[
 s_P=\lambda s-b+O(t)
\]
since $X(N)=-1+O(p)$, $p=O(tD)$ and $X(F)=1-O(t^2D)$.
Let $f=w/\|w\|$, defined by invertibility. As $\|A-e\|,\|B_f-e\|\le\sqrt{2K}$, we obtain
\[
 \lambda\|w\|-b f\cdot e-O(\sqrt K)
 \le f\cdot G^TP\le s_P .
\]
In particular $b(1-f\cdot e)\le O(t+\sqrt K)$. This comparison uses no inverse bound and does not divide by the possibly small limiting score of $W$. It follows that
\[
 D(s-e\cdot w)
 = D(s-\|w\|)+D\|w\|(1-f\cdot e)
 \le O(t+\sqrt K).
\]
The midpoint estimate now gives $K\le O(t^2+t\sqrt K)$. Solving this quadratic inequality in $\sqrt K$ gives $\rho=O(\sqrt K)=O(t)$, a contradiction. For the second conclusion, any subsequence bounded away from zero in $\ell$ has just been excluded, while $\rho^2\le10t\ell$ gives $\ell/t\to\infty$. This proves \hyperref[th:29]{Theorem 29}.\hfill$\square$

\paragraph{Scope of the reduction.}
The local comparison also works if $q=0$ provided the same hexagonal lifts, diamond representations and limiting carriers have already been obtained, with positive finite axis components satisfying the strict triangle inequalities. The mixed products still satisfy $z=\delta_\pm+o(1)z$, and now $s\to1$. The earlier classification in \hyperref[sec:29]{Section 29} does require a nonzero limiting axis. We have not established it for every shrinking axis.

\paragraph{Verification.}
The program \texttt{check\_r09.py} uses \texttt{lifts\_r09.py} to check the edge star, the exchange of the twelve lifts, the eight surviving incidence patterns and selected algebraic identities. The limiting comparisons are analytic.

\section{The direction of a shrinking axis}\label{sec:33}
Consider generic inputs along a putative sequence $\rho/t\to\infty$ as in \hyperref[sec:32]{Section 32}. Write $\ell=\|d\|_1$ and $\eta=t\ell$, so
\[
 \ell\to0,\qquad t=o(\ell),\qquad \sqrt\eta=o(\ell).
\]
We keep the scale $\eta$ in the incidence tests. A carrier below may be an edge even when its point converges to a vertex.

\begin{thm}\label{th:30}
Along such a sequence,
\[
 0\le 2\max_j|d_j|-\ell=O(t\ell)\quad\text{for a quadrilateral rim},
\]
\[
 0\le \ell-2\max_j|d_j|=O(t\ell)\quad\text{for a hexagonal rim}.
\]
For a quadrilateral, sign and order the rim axes so $d_1>0$, $d_2\ge |d_3|$. Then $d_1-d_2+|d_3|=O(t\ell)$, and the extras, up to signing and exchange, satisfy
$p_4=e_2+O(t\ell)$ and $p_5=e_3+O(t\ell)$.
\end{thm}

\paragraph{Carriers at the error scale.}
Pass to subsequences fixing the disk, orders, signs and extended limits of coordinate magnitudes divided by $\eta$. Retain the coordinates with infinite ratio. By \hyperref[sec:28]{Section 28} at least one and at most two survive per extra. They are among the coordinates retained there, so signed carriers are compatible on the disk. Each point is within $O(\eta)$ of the convex hull of its signed vertices, using $\|p_i\|_1=1+O(\eta)$. For two surviving coordinates, normalize their magnitudes to sum to one. Each resulting weight divided by $\eta$ tends to infinity. The fiber endpoints of \hyperref[sec:23]{Section 23} preserve both signs, so the two adjacent facet products have opposite signs. In the hexagon such edges are mixed after making $d_j>0$. In the quadrilateral the diamond representation leaves only rim coordinates.

The overlap tests still apply with one such split edge. In fact replace each lifted point by the assigned vertex or the normalized split point. Errors are $O(\eta)$, including the shifts. In a triangular facet the determinants of the two piece matrices have magnitudes equal to the two split weights. For the barycenter of a piece its coefficients in that piece are all $1/3$, and its coefficients in a full facet are at least one third of the smaller weight. Perturbation changes the former by at most $O(\eta)$ divided by the smaller weight and the latter by $O(\eta)$. Thus all required ray intersections persist, as in \hyperref[sec:23]{Section 23}.

\paragraph{A quantitative edge test.}
Suppose a triple below margin has its assigned vertices on an edge with adjacent cube normals $a,b$ differing at coordinate $j$. Write $B(V)=\|G^TV\|$. As in \hyperref[sec:28]{Section 28} its signed center combination is $Gz+\theta d$, with $\|z\|<1$ and $|\theta|\le1+t$. For $v=a,b$, put $x_v=v\cdot d$. Then
\[
 1-O(\eta)\le z\cdot G^Tv+\theta x_v,\qquad
 B(v)\le1-|x_v|+\eta .
\]
Since $|x_v|-\theta x_v\ge-\eta$, both $B(v)-z\cdot G^Tv$ and $|x_v|-\theta x_v$ are $O(\eta)$, and
\[
 B(v)=1-|x_v|+O(\eta),\qquad
 G^Tv=(1-|x_v|)w+O(\sqrt\eta)
\]
for the same unit vector $w=z/\|z\|$. This follows by squaring the difference from $B(v)w$, since $B(v)\to1$. For opposite products, one has magnitude $O(\eta)$ by considering the sign of $\theta$. Always $\|G^Te_j\|=O(\ell)$ by subtraction.

\paragraph{Application to the hexagon.}
The first two disk tests of \hyperref[sec:24]{Section 24} exclude two edge carriers. For two vertex copies choose the mixed edge between their vertices, or any incident mixed edge if they coincide. The two rim labels and both copies force a triple below margin by the tetrahedral test. The same argument works for a copy incident to the split edge. For a nonincident copy, the triple of the split label and the two endpoints must itself be below margin by the 54-support overlap exclusion of \hyperref[sec:23]{Section 23}, justified above also for a moving split. In all cases the edge test gives a facet product of magnitude $O(\eta)$. The smallest absolute product is $\ell-2\max_j d_j$ by the strict triangle inequalities.

\paragraph{The quadrilateral.}
Here $d_1>|d_2|+|d_3|$ as in \hyperref[app:A]{Appendix A}. The degree and cancellation argument there excludes different nonopposite edge carriers. Orient the extras onto a common rim edge. Its two endpoints and the extras force a triple below margin. Thus, orienting the edge as $[e_2,\sigma e_3]$ with $d_2+\sigma d_3\ge0$, we get
\[
        0<\Delta_\sigma=d_1-d_2-\sigma d_3=O(\eta).
\]
This already proves the first estimate of the theorem.

\paragraph{Two tests along a common edge.}
Set $R_\pm=(\pm1,1,\sigma)$. Subtracting the two estimates in the edge test yields
\[
 G^Te_1=-d_1 w_\sigma+o(\ell),\qquad
 G^T(0,1,\sigma)^T=w_\sigma+o(1),
\]
since $d_1\sim\ell/2$ and $\sqrt\eta=o(\ell)$. Here $w_\sigma$ is the common unit vector for this edge. At $V=(-(d_2+\sigma d_3)/d_1,1,\sigma)$ convexity between $R_\pm$ gives
\[
 B(V)\le 1-(1-t)\frac{2\Delta_\sigma(2d_1-\Delta_\sigma)}{2d_1}
         =1-(2-o(1))\Delta_\sigma .
\]
Indeed use $B(R_\pm)\le1-(1-t)|R_\pm\cdot d|$. Thus at least one projected loss $1-x_i-\sigma y_i$ is at least $(2-o(1))\Delta_\sigma$, writing the oriented extras as $x_i e_2+y_i e_3+\theta_i d$.

For a split point on this edge both weights dominate $\eta$. Formula (A2) still holds at each stage. All numerators except its edge loss dominate $\eta$, and the denominators are at most two. Thus its loss is at most $2t\Delta_\sigma$. This excludes two split points.

\paragraph{One split point.}
Use $\sigma=1$, copy 4 at 2 and split label 5. The two lifts of \hyperref[app:A]{Appendix A} apply by the moving overlap test. The two-tie lift is excluded by \hyperref[app:C]{Appendix C} below, which treats $x_5\to0$ explicitly. In the other lift the normal of $(-3,-4,-5)$ in maximum norm tends to $(1,-1,-1)$ by the upper condition and the presence of $-3,-4$. The missing rim label $-2$ has deficit $O(tz)$ by the copy representation, with $z$ the axial product. Moving along $-e_1$ increases all four scores minus $B$ at rate $(2+o(1))d_1$ by the two image estimates above. Indeed the unit image tends in distance to $-w_1$ and the extra first coordinates are $O(td_1)$. A step $z/(2d_1)=o(1)$ stays upper and gains more than the deficit. This is impossible.

\paragraph{Two vertex assignments.}
Both equatorial edges, up to reversal, are now common edges. Order and sign with $d_2\ge|d_3|$. Their two estimates give $d_1-d_2+|d_3|=O(\eta)$. The unit vectors $w_+,w_-$ differ by $o(1)$ from the first image estimate. Hence $\|G^Te_2\|\to1$ and $G^Te_3\to0$. If both copies are at 3, apply the edge test to $[e_1,e_3]$ with the two copies and endpoints. This gives $\|G^Te_2\|=O(\ell)$, impossible.

Suppose both are at 2. Reflect the third coordinate to make $d_3\ge0$. Use $L=1-x-y$, $J=1-x+y$ and $l=\Delta_+/d_1$, $h=\Delta_-/d_1$, so $0<l\le h=O(t)$. By (A2) each copy has $L\le2t d_1 l$ or $J\le2t d_1 h$. The horizontal tests on the two edges force different alternatives. Denote the points by $P_0,Q_0$ with
\[
 L_P\le2td_1 l,\quad J_P\ge d_1h,\qquad
 L_Q\ge d_1 l,\quad J_Q\le2td_1 h .
\]
In the square of projected coordinates the triangle on $L=0$ and its reflected counterpart can use only the two copies or the corresponding apex $(2-l,2-h)$ or $(l,h)$ as third vertex by compatibility. For $Z$ equal to $Q_0$ or either apex, put $\xi=L_P/L_Z$. Then $\xi=o(1)$ and $\xi J_Z=o(d_1h)$: for the far apex use $l\le h$, for the near one cancel $l$, and for $Q_0$ use $\xi\le2t$. Consequently
\[
 \xi J_Z<J_P<2-\xi(2-J_Z).
\]
Such a triangle would contain $P_0$ strictly. Both triangles must therefore use $P_0$, contradicting noncancellation. This proves \hyperref[th:30]{Theorem 30}.\hfill$\square$

\paragraph{The missing-rim test.}
With the copies at 2 and 3, a face omitting 1 and using the negative second vertex has limiting normal $(1,-1,k)$, $|k|\le1$, by the upper condition after dividing $d$ by $\ell$. Its unit image differs from $-w_+$ by $o(1)$ since $G^Te_3\to0$. The same step along $-e_1$ as for a split point forces the rim labels for incident copies. Thus the 25 lifts in \hyperref[app:A]{Appendix A} apply.

\subsection*{A further restriction on the 22 tie cases}
Reflect 3 and 5 together as in \hyperref[app:A]{Appendix A}, so $(-2,-3,-4)$ occurs, and allow either sign of $d_3$. Write the projected points as $(x_i,y_i)$ near $(1,0),(0,1)$ for $i=4,5$ respectively. Put $U_i=1-x_i-y_i$ and
\[
 \beta_i=\theta_i+h_2-h_i+y_i(h_3-h_2),\qquad
 L=S_3-S_2 .
\]
The negative tie has axial product $O(\Delta_+)$ at score one, since the first coordinate is at most $1+h_1z$. As in \hyperref[app:A]{Appendix A} this gives $U_4=O(t\Delta_+)$, hence $U_5\ge\Delta_+$ by the horizontal test.

Use $(s,r,k)$ for a normal. Then
\[
 S_i-S_2=-U_i r+y_i L+\beta_i z.
\]
At the positive tie $(2,3,5)$ or $(1,2,3)$ with $r=1$, we have $\beta_4 z\le U_4$. In the first case $U_5=\beta_5 z$ with $\beta_5=O(t)$, so $\beta_4\le O(t^2)$. In the second $z\sim2d_1$, giving the same estimate. At a tie of 2 and 4, $-2r-2(h_3-h_2)z\le L\le0$ and $y_4>-U_4/2$ give $\beta_4\ge-tU_4$.

For 22 lifts there is a tie $(2,-3,4)$ or $(2,4,-5)$. At $r=1$ this normal stays bounded by the basis scores and $\ell\to0$, with $L\to-2$. Thus
\[
 |y_4|+|1-x_4|=O(t^2\ell),\qquad
 S_4-S_2=O(t^2\ell)
\]
uniformly on bounded upper normals. The other three lifts have the star at 4 described in \hyperref[app:A]{Appendix A}. We do not use the improved estimate for them.

\paragraph{A necessary separation for label 5.}
For $\sigma=\pm1$ define $J_\sigma=1-\sigma x_5-y_5$ and
\[
 b_\sigma=\sigma\theta_5+h_3-h_5+\sigma x_5(h_2-h_3).
\]
The 22 lifts must satisfy, for each sign,
\[
                (J_\sigma+\ell |b_\sigma|)/t^2\longrightarrow\infty .
\]

\paragraph{Proof.}
Otherwise take a bounded-ratio subsequence and use the affine line of normals
\[
 V_s=(s,1,\sigma(1+(h_3-h_2)z)),\quad
 z=\frac{d_1s+d_2+\sigma d_3}{1-\sigma d_3(h_3-h_2)},\quad |s|\le1/2 .
\]
Here $z>0$ and $S_2=S_{\sigma3}=1-h_2z=:A_s$. Directly
\[
 S_{\sigma5}-S_{\sigma3}=-J_\sigma(1+(h_3-h_2)z)+b_\sigma z .
\]
Thus all four signed scores differ from $A_s$ by $O(t^2)$, and every other score is strictly smaller for small $t$. Coverage and four-label exclusion give $B(V_s)=A_s+O(t^2)$.

Put $a=G^TV_{-1/2}$, $b=G^TV_{1/2}$ and $e=G^TV_0/B(V_0)$. By linearity and the affine approximation,
\[
 (\|a\|-e\cdot a)+(\|b\|-e\cdot b)=O(t^2).
\]
Both summands are nonnegative. Hence $a=\|a\|e+O(t)$ and $b=\|b\|e+O(t)$. Pairing $\|b\|a-\|a\|b$ with $c_1$ gives $M(\|a\|+\|b\|)/2\le O(tR)$. As both norms tend to one, this contradicts $\rho/t\to\infty$.

In six of these lifts $(-2,3,5)$ occurs. The same negative-side tie estimate as for 4 gives $J_-=O(t\Delta_-)=O(t^2\ell)$. At the tie of $-3,-5$, the calculation for the lower bound on $\beta_4$ with the two rim axes exchanged and 3 and 5 reflected gives $b_-\ge-tJ_-$. Thus $\ell b_-/t^2\to+\infty$ in those six cases. A small projected loss alone does not control the axial term.

\paragraph{Scope and checks.}
The program \texttt{check\_r10.py} checks the disk counts, ties, sign changes and selected identities. The file \texttt{cases10.csv} records the 25 oriented cases. These are necessary conditions. They do not exclude every shrinking axis and do not yet imply a linear bound on the full envelope.

\section{The linear law}\label{sec:34}
The two rims require different uses of the error scale from \hyperref[sec:33]{Section 33}. For the quadrilateral we can change two scores appreciably while changing the threshold very little. For the hexagon we recover the incidences needed to compare four normals, even when a split point moves into a vertex.

\begin{thm}\label{th:31}
For the unique twelve-face optima of \hyperref[th:25]{Theorem 25} there is an absolute finite constant $K$ such that $M/R\le Kt$, where $t=h_{\max}/h_{\min}-1$. In particular,
\[
 \boxed{\displaystyle\lim_{t\downarrow0}\frac{F(t)}t=C,\qquad
                 \frac1{8\sqrt2}\le C<\infty .}
\]
Thus the exponent of \hyperref[th:26]{Theorem 26} is exactly one.
\end{thm}

\paragraph{Set-up.}
If the bound fails, normalize the shortest half-length to one and choose $\rho/t\to\infty$. Then $t\to0$ since $\rho\le1$. Perturb at fixed lengths within the strict optimizer gap, keeping at least half the ratio. Use Sections 32 and 33, including their subsequence choices. In particular $\eta=t\ell$, $t=o(\ell)$ and $\ell\to0$. Write $g_j=G^Te_j$ and $B(V)=\|G^TV\|$.

\paragraph{The off-diagonal products.}
For both rims at least one extra is within $O(\eta)$ of a vertex by \hyperref[sec:33]{Section 33}. For every cube vertex $v$ the three signed basis labels and this extra with matching sign score at least $1-|v\cdot d|-O(\eta)$, using absolute axial loss. By four-label exclusion and \hyperref[sec:28]{Section 28},
\[
                         B(v)=1-|v\cdot d|+O(\eta).
\]
For $i\ne j$, sum $v_i v_j B(v)^2$ over the eight vertices and divide by 16 to obtain $g_i\cdot g_j$. For the quadrilateral $|v\cdot d|=v_1(v\cdot d)$, giving
\[
 g_1\cdot g_j=-d_j+d_1d_j+O(\eta)\ (j=2,3),\qquad
 g_2\cdot g_3=d_2d_3+O(\eta).
\]
For the hexagon make all components positive. The majority sign gives the sign of $v\cdot d$ by the strict triangle inequalities. For $\{i,j,k\}=\{1,2,3\}$ this gives
\[
 g_i\cdot g_j=-(d_i+d_j-d_k)/2+d_i d_j+O(\eta).
\]

\paragraph{Quadrilateral: the cost of changing the third score.}
For each $\sigma=\pm1$ \hyperref[sec:33]{Section 33} gives the same unit direction $w_\sigma$ at the two ends of the edge test, with errors $O(\sqrt\eta)$. In particular
\[
 g_1=-d_1w_\sigma+O(\sqrt\eta),\qquad
 g_2+\sigma g_3=(1-d_1)w_\sigma+O(\sqrt\eta).
\]
Here we used $\Delta_\sigma=O(\eta)$. Subtracting first the two formulas for $g_1$ and then those for $g_2+\sigma g_3$ gives
$\|g_3\|=O(\sqrt\eta/\ell)$. Since $d_3=O(\eta)$, both off-diagonal products with $g_3$ are $O(\eta)$. On bounded normals where $B$ is bounded away from zero,
\[
 \left|\partial_k B(s,r,k)\right|
 =\frac{|s g_1\cdot g_3+r g_2\cdot g_3+k\|g_3\|^2|}{B(s,r,k)}
 =O(t/\ell).
\]
A change of order $\eta$ in $k$ therefore costs only $O(t^2)$.

\paragraph{Testing both sides of a tie.}
Use the orientation of \hyperref[sec:33]{Section 33} with $(-2,-3,-4)$ present. In all 25 lifts the estimates before the split into 22 and three cases give $U_4=O(t\Delta_+)$ and $|\beta_4|=O(t^2)$. Also $y_4=O(\eta)$ by \hyperref[th:30]{Theorem 30}. On the line $V_s$ of \hyperref[sec:33]{Section 33} with $\sigma=1$, $|s|\le1/2$, consider $V_s\pm L_0\eta e_3$ for a large fixed $L_0$. The axial product stays positive and changes by $O(\eta^2)$. Throughout this interval $B\to1$ uniformly by the image estimates. The second score is $A_s+O(\eta^2)$, and
\[
 S_4-S_2=-U_4+y_4(S_3-S_2)+\beta_4 z=O(t^2).
\]
At $V_s$, $S_3=A_s$ and $S_5=A_s+O(\eta)$ by the vertex estimate. Their slopes in $k$ tend to one. Thus at the lower end both score below $A_s$ and coverage gives $B\le A_s+O(t^2)$. At the upper end both exceed $A_s$ and four-label exclusion gives $B\ge A_s-O(t^2)$. All other signed labels stay below threshold by a fixed gap. Transporting the two bounds back gives $B(V_s)=A_s+O(t^2)$. The midpoint argument of \hyperref[sec:33]{Section 33} contradicts $\rho/t\to\infty$. No bound on $b_-$ beyond the original coordinate estimates was needed.

\paragraph{Hexagon: the comparison we shall use.}
We spell out the input to \hyperref[sec:32]{Section 32} to distinguish it from the classification at a nonzero limiting axis. Relabel the two copies as $4,5$ near $1,2$ with
\[
 p_{i+3}=(1-u_i)e_i+v_i e_j+\tau_i d,\quad
 |v_i|<u_i,\quad |\tau_i|\le t,\quad U_i=u_i+v_i,\quad j=3-i .
\]
The triangle $W=(1,2,-3)$ ensures this representation whenever the copies have the indicated limits and their projected coordinates approach those vertices. In our applications these coordinates are known directly: the projection is in the open diamond by the corner cut of \hyperref[sec:29]{Section 29}, and both upper lifts give $|\tau_i|\le t$. Thus the two coordinates differ from the original transformed ones by $O(\eta)$.

Use the gap and normal notation of \hyperref[sec:32]{Section 32}. The required triangles are
\[
\begin{array}{c|l}
 W &(1,2,-3)\\
 N &(2,3,-4)\\
 F &(1,3,-5)\ \text{or}\ (3,4,-5)\\
 P &(3,4,5),\ (2,3,4)\ \text{or}\ (1,3,5)\\
 \text{tie} &(1,-2,-5).
\end{array}
\]
Here $\delta_+=m\le D=\delta_-$, $U_1=O(tm)$ and $(1-o(1))m\le U_2=O(tD)$. At $N,F$ the first two oriented rim deficits at score one are $O(tz)$ by the copy weights, and $p\sim m,H\sim D$. Under these conditions \hyperref[sec:32]{Section 32} from the large-face loss through the moving basis proves a contradiction. In particular $s\to1$ here. No relative lower bound on any component of $d$ enters that comparison.

We also allow the tie $(1,4,-5)$ when $|v_1|=O(t)$. At its normal scaled to score one let $Z$ be the axial product and $\delta=1-Y\ge0$. The two identities of \hyperref[sec:32]{Section 32} now give
\[
 b_2 Z=U_2+(1-u_2)\delta,\qquad b_1 Z=U_1-v_1\delta .
\]
Thus $b_2>0$, $Z>0$, $\delta=O(tZ)$ and $m/Z=O(t)$. Again $b_1\le O(t^2)$. The lower bound on $b_1$ and all later estimates are unchanged.

\paragraph{Hexagon: two vertex assignments.}
Initially sort $d_1\ge d_2\ge d_3>0$. \hyperref[th:30]{Theorem 30} gives $d_1=d_2+d_3+O(\eta)$. After taking limits of $d/\ell$ there are either three positive components or just the first two. If all three are positive in this limit, the two copies cannot both be assigned among 2 and 3: a triple below margin on $[e_2,-e_3]$ would give a facet product $O(\eta)$ there, impossible. If just two are positive, both copies cannot be at 3. Indeed each edge $[e_1,\pm e_3]$ and $[e_2,e_3]$ would supply a triple below margin. The edge test gives $g_1,g_2=O(\ell)$, so $\|g_3\|\to1$. On the first two edges the common directions tend in distance to $\pm g_3$, but subtracting the two adjacent images on each edge gives $g_2=-d_2w_\pm+o(\ell)$, impossible. Here $d_1\pm d_3=d_2+o(\ell)$.

Hence take one copy at 1, exchanging the two large coordinates if necessary in the two-component case. For any two indices $i,j$ with positive limiting normalized components, simultaneous negative carriers are impossible if $d_i+d_j-d_k$ is comparable with $\ell$: a limiting upper normal has both entries $-1$, contradicting the upper condition after division by $\ell$.

Use the following ordered pairs $(i,j)$:
\[
 \begin{array}{c|c}
 \text{three positive components}&(1,2),(1,3)\\
 \text{two positive components}&(1,2),(2,1).
 \end{array}
\]
If $-i$ is in the carrier union and coordinate $j$ is absent, every incident copy must have its signed rim label present. Indeed at the face normal in maximum norm $V_i\to-1$, $V_j\to1$ by the upper condition. For the remaining index $k$ the Gram formulas give
$g_i\cdot g_j=-d_j+o(\ell)$ and $g_k\cdot g_j=o(\ell)$.
Thus the derivative of $B$ in coordinate $j$ is at least $d_j+o(\ell)$ since $B\to1$ and $V_j\|g_j\|^2\ge0$.

All four centers, including a putative missing label, have $j$-coordinate $O(\eta)$. Moving along $-e_j$ raises their scores minus threshold at rate at least $d_j$ eventually. The rim deficit is $O(tz)$ by the copy coefficient tending to one in the fiber combination. A step $z/(2d_j)=o(1)$ suffices because the limiting normalized axial product is zero. This gives the forbidden fourth label.

Apply the signed disk test with these rules and full-facet nonoverlap. With 4 at 1 and 5 at the indicated index the lift counts are
\[
 \begin{array}{c|rrr}
 &1&2&3\\\hline
 \text{three positive components}&0&8&8\\
 \text{two positive components}&8&12&8
 \end{array}
\]
In the first column of the second row exchange copies if needed. The face $(2,3,-4)$ and the three neighbors $-1,2,-4$ of $-5$ give the contradiction of \hyperref[sec:29]{Section 29}: both $-1$ and $-5$ have deficit $O(tz)$ there. For $-5$ use the projected star and its upper lift. The derivative just computed along $-e_2$ applies to $-1,3,-4,-5$, dropping 2 from the test.

In the remaining columns rename the second copied vertex 2 by exchanging 2 and 3 if needed. Every lift contains $W$ and the mixed faces at $(-1,1,1),(1,-1,1)$ use $-4,-5$ respectively. Each such face uses 3 and either the other oriented rim label or its copy. The horizontal comparison in \hyperref[sec:32]{Section 32} gives $m=O(tD)$ and the smaller side cannot use both copies. In the eight-lift columns $\delta_+$ is the smaller gap since the new third component is comparable with $\ell$ and the original dominant component is at 1 up to $o(\ell)$. In the twelve-lift column exchange 1 and 2 and their copies if necessary. The list is invariant under this operation. Discarding a small face with both copies leaves the required $N,F,P$ and ordinary tie in every case. The gap bounds on $U_i$ follow as in \hyperref[sec:32]{Section 32}. This excludes the vertex cases.

\paragraph{Hexagon: one moving split.}
\hyperref[sec:33]{Section 33} excludes two splits. A copy off the split edge has no lift even without an upper test, by the piece test. Otherwise label the copy 4 at 1 and orient 5 on $[e_1,-e_2]$. At least one pair of negative vertices is forbidden by the upper condition: choose the two largest components. For each of the three choices the overlap and disk tests leave the same single lift. In particular it contains $W$ and
\[
 (3,-4,-5),\ (1,3,5),\ (2,3,-5),\ (-2,3,5),\
 (2,3,4),\ (2,-4,-5).
\]
Use the diamond projection from $W$ and write
\[
 p_4=(1-u)e_1+v e_2+\tau_4 d,\qquad p_5=a e_1-b e_2+\tau_5 d.
\]
Here $u,|v|=O(\eta)$, $|v|<u$, $|\tau_i|\le t$, $a,b>0$, $a+b<1$ and $\min(a,b)/\eta\to\infty$. Set $U_4=u+v$, $U_5=1-a-b$.

At a mixed triangle in the first four displayed positions normalize the maximum score to one. This is possible with bounded scaling since the signed basis supplies at least $1-O(\ell)$ at maximum coordinate magnitude one. The oriented rim scores are $1-D_1,1-D_2$ and the third score is one. Label 5 gives
\[
 (1+z)U_5+aD_1+bD_2=O(tz).
\]
Thus $D_i=o(1)$ and $\ell D_i=o(z)$ since $z=O(\ell)$. Taking the product with $d$ in the three coordinate equations gives $z\sim\delta_+$ on the negative-first side and $z\sim\delta_-$ on the other. In particular $U_5=O(tm)$. At $(3,-4,-5)$ we also have
\[
 (1+z)U_4+(1-u)D_1-vD_2=O(tz).
\]
As $|v|=O(\eta)$ and $b/\eta\to\infty$, this gives $U_4=O(t\delta_+)$ and $D_1=O(tz)$.

For the horizontal comparison choose the last two of the four mixed triangles if $a\ge1/2$, so $D_2=0$ and $D_1=O(tz)$. Otherwise choose the first two: $b$ is bounded below, and $D_1=0$ at $(1,3,5)$. In either case \hyperref[sec:32]{Section 32} gives $U_4\ge(1-o(1))m$. Therefore $m=\delta_-$, $D=\delta_+$ and $m=O(tD)$.

The star of $-5$ has neighbors $2,3,-4$. As in the projected identity of \hyperref[sec:32]{Section 32}, with positive weights $B_0,R_0$ at $3,-4$,
\[
 U_5-aU_4=B_0(\delta_+-d_1U_4)/d_3+R_0 uU_4>0 .
\]
It follows that $a=O(t)$. This is the case in which treating the split as fixed would lose information.

Exchange axes 1 and 2, take new 4 to be old $-5$ and new 5 to be old 4. The new first copy has $v_1=-a=O(t)$ and $U_1=U_5$ in the old notation. The new second has $U_2=U_4$. The smaller gap is now $\delta_+$. The old faces $(1,3,5),(3,-4,-5),(2,3,4),(2,-4,-5)$ become respectively
\[
 (2,3,-4),\qquad(3,4,-5),\qquad(1,3,5),\qquad(1,4,-5).
\]
These are precisely $N,F,P$ and the alternative tie. The preceding estimates give the required rim deficits. Hence the moving-basis comparison excludes this last lift as well.

\paragraph{Conclusion.}
Both possible rims lead to contradictions. Thus $F(t)=O(t)$ at zero, and $\rho\le1$ covers spreads away from zero. \hyperref[th:28]{Theorem 28} gives the reverse order and \hyperref[th:26]{Theorem 26} gives the limiting coefficient. This proves \hyperref[th:31]{Theorem 31}.\hfill$\square$

\paragraph{Verification and scope.}
The program \texttt{check\_r11.py} filters binary cycles and lifts. The program \texttt{audit\_r11.py} solves the signed boundary equations directly and compares all retained signed sets. The program \texttt{algebra\_r11.py} checks the Gram formulas and the split and tie identities. These checks do not certify the analytic reductions. The argument gives no numerical upper bound on $C$ and does not compute the exponent of the least radius.

\clearpage
\section{Checks at the two scales}\label{sec:35}
We give explicit estimates at the moving split in \hyperref[sec:34]{Section 34} and determine what changing the fifth height alone can achieve in \hyperref[sec:31]{Section 31}. The first calculation concerns the proof of the upper bound. The second concerns only the particular family giving the lower bound.

\subsection*{Uniformity at a vanishing split weight}
Use \hyperref[sec:34]{Section 34} before the exchange. The following inequalities hold eventually on the putative counterexample sequence:
\[
 t\le1/128,\quad \ell\le1/32,\quad \min(a,b)\ge128\eta,\quad
 |v|\le b/8,\quad 0<u\le1/8 .
\]
Indeed $|v|=O(\eta)$ while $b/\eta\to\infty$. The two mixed gaps may have arbitrarily different sizes.

At any of the four indicated mixed normals with score one, direct substitution gives
\[
 0\le (1+z)U_5+aD_1+bD_2\le 2tz .
\]
For the upper bound the coefficient of $z$ is
$a(h_1-1)+b(h_2-1)+1-h_5\pm\tau_5$. The first two terms together lie in $[0,t]$ and $|\tau_5|\le t$. The product equation at a normal with rim signs $\epsilon,-\epsilon,1$ gives, for the corresponding gap $\delta=\epsilon(d_1-d_2)+d_3$,
\[
 |z-\delta|\le (1+t)\ell z+\ell\max(D_1,D_2)
 \le [(1+t)\ell+2/128]z<z/16 .
\]
In particular $16\delta/17\le z\le16\delta/15$. At $(3,-4,-5)$ the analogous coefficient for 4 has absolute value at most $(2+|v|)t$, since its first two weights are $1-u,-v$. More precisely, the term
$(1-u)(h_1-1)-v(h_2-1)+1-h_4$ lies between $-(1+|v|)t$ and $t$. Thus
\[
 (1+z)U_4+(1-u)D_1
 \le (2+|v|)tz+|v|D_2\le(19/8)tz .
\]
Here $|v|\le1/8$ and $|v|D_2\le tz/4$. Consequently $D_1\le3tz$, $U_4\le(16/5)t\delta_+$ and $U_5\le(32/15)tm$.

\paragraph{The paired normals.}
If $a\ge1/2$, use the two normals with $D_2=0$. Otherwise $b=1-U_5-a>1/3$, and use the two specified in \hyperref[sec:34]{Section 34} with $D_1=0$ or $D_1\le3tz$. In either case both deficits are at most $6tz$. At the horizontal combination of \hyperref[sec:32]{Section 32} the rim products differ from $1+Z_0$ by at most $7tZ_0$. The absolute coefficient sums for the two extras are at most $5/4$, so their products are at least
\[
 (1-U_i)(1+Z_0)-(5/4)7t Z_0
 \ge 1-U_i+Z_0/2,\quad i=4,5.
\]
We used $m,D\le2\ell$. Since $Z_0\ge16m/17$ and the threshold is at most one, four-label exclusion and the bound on $U_5$ imply
\[
 U_4\ge 8m/17,\qquad m=\delta_-,\qquad
 m\le7tD,\qquad 0<a<U_5/U_4\le5t.
\]
For the strict inequality use the star identity of \hyperref[sec:34]{Section 34} and
$d_1 U_4/\delta_+\le (16/5)\ell t<1$. No lower bound on $m/D$ or on the projected barycentric weights was used.

\paragraph{After the exchange.}
The map on old signed labels is $1\mapsto2$, $2\mapsto1$, $3\mapsto3$, $4\mapsto5$, $5\mapsto-4$, extended by oddness. Thus $v_1=-a$, $U_1=U_5$ and $U_2=U_4$ with the old subscripts on the right. At the alternative tie of \hyperref[sec:34]{Section 34}, eventually $1-u_2\ge1/2$ and $0<b_2\le3t$ by its formula. Then
\[
 m/Z\le(17/8)3t,\qquad \delta/Z\le6t,\qquad
 b_1\le(32/15)t\,m/Z+5t\,\delta/Z\le44t^2 .
\]
Here $\delta=1-Y$ is the tie deficit. This verifies the small upper loss used at $F$ without replacing a small positive weight by zero. These constants pertain to the local estimates only.

\paragraph{Uniformity in the vertex case.}
For the separate derivative test of \hyperref[sec:34]{Section 34}, write $V_s=V-se_j$ for $0\le s\le z/(2d_j)=o(1)$. Throughout this interval $V_{s,j}>0$ and $B(V_s)=1+o(1)$ since $\|g_j\|$ is bounded. The off-diagonal terms of $B(V_s)\partial_j B(V_s)$ are unchanged and sum to $d_j+o(\ell)$, while the diagonal term stays nonnegative. Thus the gain rate for each tested score minus $B$ is at least $2d_j+o(\ell)-O(\eta)\ge d_j$. The gain $z/2$ exceeds the $O(tz)$ deficit and the axial product stays positive.

\subsection*{The height of the fifth center}
Keep the coordinates of \hyperref[sec:31]{Section 31} before dilation. Change only the third coordinate of $c_5$ to $8f/[(1+r)t]$, $f\ge0$. Use $F_5(t)$ for the supremal ratio over this restricted family with a unique twelve-face optimum.

\begin{thm}\label{th:32}
For $0<t\le1/4$, uniqueness in this family requires $f>1-t$. Moreover
\[
                    \lim_{t\downarrow0} F_5(t)/t=1/(8\sqrt2).
\]
\end{thm}

\paragraph{Proof.}
Put $q=1-t^3/64$. Projection on $(1,1,0)/\sqrt2$ gives at least $q/\sqrt2$ everywhere on the first four positive segments, by their lower endpoints and the positive projection of $D$. Thus the four positive triples have weights at least this large.

Suppose $0\le f\le1-t$. Consider
\[
 x=-15t^2/128+t^3/16,\qquad
 n=(1+x,-1+x,(5+t)t^2/64).
\]
Take the lower endpoints of 1 and 2, the upper endpoints of 3 and 4, and the center of 5. For each selected point $p$,
\[
                              |n\cdot p|<q .
\]
For the center it suffices to check $f=0,1-t$ by affinity. For transparency, the smallest-order cancellations include
\[
 q+n\cdot(p_4+D)=t^3(17+33t)/1024,
\]
\[
 (1+r)(q-n\cdot c_5)\big|_{f=1-t}
 =t^2(3200+168t+645t^2-162t^3)/16384 .
\]
The twelve signed differences, clearing $1+r$ for the center, all pass the positive-coefficient test of \hyperref[sec:30]{Section 30} in \texttt{check\_r12.py}. Hence $M<q/\sqrt2$ since $\|n\|\ge\sqrt2$. All four positive triples qualify. Their tetrahedral boundary toggles any optimum to a distinct optimum, proving the necessity.

For the upper bound on $F_5$ test the same horizontal direction $(1,1,0)/\sqrt2$. The first four distances are given by the lower endpoints, and the fifth distance is at most the absolute projection of its center. Therefore $M\le(1+t^3/128)/\sqrt2$. Since $R\ge8f/[(1+r)t]$, we obtain
\[
 \frac{F_5(t)}{t}\le
 \frac{(1+t^3/128)(1+r)}{8\sqrt2(1-t)} .
\]
The original choice $f=1$ gives the matching limit by \hyperref[sec:31]{Section 31}. This proves \hyperref[th:32]{Theorem 32}.\hfill$\square$

\paragraph{Locating the original family.}
For $f=1$ the lifted points are $\pm c_i-h_iD/2$ in the notation of \hyperref[sec:31]{Section 31}. The upper triangles are
\[
\begin{array}{rrrr}
 (1,2,4)&(1,2,5)&(1,3,4)&(1,3,-5)\\
 (1,-3,-4)&(1,-4,5)&(-1,-2,3)&(-1,-2,5)\\
 (2,4,5)&(-2,3,5)&(3,4,5)&(-3,-4,5).
\end{array}
\]
For each triangle the program orients a cross product toward $D$ and checks strict separation from each of the other seven lifted points. This gives 96 strict polynomial comparisons after scaling the points by $t(1+r)$. The listed disk has six boundary edges, forming the cycle on $\pm1,\pm3,\pm5$. Each boundary edge joins two of these labels, and the cycle is centrally symmetric in projection. To see completeness, the projected boundary is the outer boundary of the union of the twelve triangles. All ten projected points occur in this union. The six boundary vertices form a convex hexagon: in the projection $(x,y,z)\mapsto(x-tz/4,y-tz/4)$ their order is $1,-3,5,-1,3,-5$, as verified against the eight remaining points per edge in \texttt{check\_r12.py}. Projection is injective on the upper graph, so the triangulated disk fills this hexagon.

In the ordered basis of centers $3,1,5$, the normalized axis is $d=[c_3,c_1,c_5]^{-1}D/2$, since the minimum half-length before dilation is $\|D\|/2$. Expansion gives
\[
 d=t(1/8,1/16,1/16)+O(t^2),\qquad
 d_2+d_3-d_1=5t^2/128+O(t^3).
\]
In particular $\ell/t\to1/4$. The original lower-bound family lies outside the regime $\ell/t\to\infty$ used in \hyperref[sec:34]{Section 34}. The restricted coefficient does not bound the full coefficient from above.

\section{Free placement of the fifth center}\label{sec:36}
Retain $D,h$ and the first four segments of \hyperref[sec:31]{Section 31} before dilation. Place $c_5$ anywhere in $\R^3$, keeping its endpoints $c_5\pm D/2$. Denote the supremum of $M/R$ for a unique optimum of size twelve in this family by $F_{\rm free}(t)$. No support is prescribed.

\begin{thm}\label{th:33}
We have
\[
 \lim_{t\downarrow0}F_{\rm free}(t)/t=1/(8\sqrt2).
\]
More precisely, along any such sequence with $tR$ bounded, orient the fifth center so that $s(c_5)\ge0$. Then
\[
 c_{5,x}\to1,\quad c_{5,y}\to0,\quad
 \liminf t c_{5,z}\ge8,\qquad \sqrt2 M=1+o(t^2).
\]
These necessary conditions persist if each of the first four segments is translated by $o(t^2)$ along the sequence.
\end{thm}

\paragraph{Pinning the margin.}
Write $\mu=\sqrt2 M$. We allow the indicated translations throughout. The four positive segments have $l\ge 1-o(t^2)$, so the tetrahedron exclusion of \hyperref[sec:35]{Section 35} gives $\mu\ge1-o(t^2)$.

The twelve optimal columns augmented by the alternating bit must be independent over $\F$: a dependence could be removed without changing detection. The sixteen columns avoiding 2 have augmented rank nine. Adding $(1,2,\pm5)$ gives rank eleven. A face containing $1,-2$ has weight $O(t)$ by averaging their signed centers. Hence some optimal face contains 2 and a signed $j$ for $j=3$ or 4, after simultaneous reversal if necessary.

For relative sign $\sigma=\pm1$ take $v$ to be the convex combination with weights $1/2+At,1/2-At$ of the endpoint of 2 (lower for $+$, upper for $-$) and $\sigma$ times the lower endpoint of $j$. In either choice of $j$,
\[
 \mu^2\le 2\|v\|^2=1+6\big(A+\mathbf1_{\{\sigma=-1\}}/16\big)^2t^2+o(t^2).
\]
Cancel the square. Thus $\mu=1+o(t^2)$ independently of the fifth center. With no translations the error is $O(t^3)$.

\paragraph{Directional tests.}
Represent a functional by $n=(a,b,c)$ acting as $al+bs+cz$. Its threshold is $T=\mu\sqrt{a^2+b^2+c^2/2}$. A label qualifies if its entire interval is above or at $T$, or below or at $-T$. At least one qualifies by the margin formula. Four cannot qualify by uniqueness. Write
\[
 L=l(c_5),\qquad S=s(c_5)\ge0,\qquad Z=c_{5,z}.
\]
Changing the sign of the center reflects the whole segment and preserves the problem. The exact fifth-label test is
\[
 |aL+bS+cZ|\ \ge\ T+|at/2+c|/2.                         \tag{*}
\]
For a sequence with bounded $tR$, pass to a subsequence with $tZ\to H$. Initially $L,S=O(1/t)$.

First test $n=(-t^2/16,1,0)$. The minimum signed values on $1,-3,-4$ are one plus $t^2$ times $3/32,1/16,1/16$, respectively, up to $o(t^2)$. The threshold is $1+o(t^2)$, so label 5 fails (*). Hence $S\le1+t^2L/16+o(t^2)$ and $S$ is bounded.

Next use $n=(1,-kt/2+At^2,-kt)$ for fixed $0<k<1/4$. The axial product is positive. At the lower endpoints the values are one plus $t^2$ times
\[
 A+k/4,\qquad A+k/16,\qquad -A-k/16,\qquad -A-k/16
\]
up to $o(t^2)$. The threshold coefficient is $3k^2/8$. Taking $A=-5k/32$ gives $3k/32>3k^2/8$ for labels $1,3,4$. Thus 5 fails (*) again. This bounds $L$ and gives $S\le1+o(t^2)$. Pass to limits $L_*,S_*$. For every such fixed $k$ we get $|L_*-kH|\le1$, so $|L_*|\le1$ by sending $k$ to zero.

\paragraph{The positive tilt.}
For $n=(0,1,kt)$, $k>0$ fixed, the minimum values on $1,2,-3,-4$ have linear coefficients $-k/2,-k/2,-3k/2,-3k/2$ at constant term one. The opposite signs cannot qualify either. Hence
\[
 |S+ktZ|\ge1+kt/2+O(t^2).
\]
It follows that $|S_*+kH|\ge1$ for every $k>0$, giving $S_*=1$ and $H\ge0$. The sign is therefore eventually positive for fixed $k$, and $S\le1+o(t^2)$ yields $\liminf Z\ge1/2$.

With $n=(1,kt/2+At^2,kt)$, the lower endpoints have quadratic coefficients $A-k/4,A-k/16,-A+k/16,-A+k/16$ and zero linear coefficients. Set $A=k/16$. All four fall short of the positive threshold coefficient $3k^2/8$, so
\[
                         |L_*+kH|\ge1\qquad(k>0).
\]

\paragraph{The negative tilt.}
Fix $k>1/4$ and use $n=(kt/2+At^2,1,-kt)$. Now the axial product is negative. The upper endpoints of 1 and 2 and the reflected lower endpoints of 3 and 4 have zero linear coefficients and quadratic coefficients
\[
 A+5/32-k/2,\quad A-3/64+5k/16,\quad -A+k/16,\quad -A+k/16 .
\]
Choose $A$ so the larger of the first two equals the last. The common maximum is strictly below $3k^2/8$: adding the last coefficient to each of the first two and subtracting $3k^2/4$ gives
\[
 -\frac{(4k-1)(6k+5)}{32},\qquad
 -\frac34(k-1/4)^2.
\]
Thus the fifth label must qualify for every fixed $k>1/4$ eventually. The double zero in the second comparison is why the argument takes the limit in $t$ first.

\paragraph{Determining the sign.}
If the fifth label qualifies with positive sign on a subsequence, (*) gives
\[
 S+(kt/2+At^2)L-ktZ\ge1+kt/2+O(t^2).
\]
Using $S\le1+o(t^2)$ yields $\limsup Z\le (L_*-1)/2\le0$ there, contradicting $\liminf Z\ge1/2$. The qualifying sign must be negative. Consequently
\[
 1-kH\le-1\qquad(k>1/4),\qquad H\ge8 .
\]
Since $|L_*+kH|\ge1$ for all $k>0$ and $|L_*|\le1$, we have $L_*=1$. Inverting $l,s$ gives the asserted horizontal limit. The same argument applies to every convergent subsequence of the bounded scaled data.

\paragraph{Passing to the supremum.}
The bound on $\mu$ did not use bounded $tR$. If $tR\to\infty$, then $M/(tR)\to0$. Otherwise any subsequence on which this ratio stays bounded away from zero has bounded $tR$, and $\liminf tR\ge8$ there. This proves the upper bound by taking placements within $t^2$ of the supremum. \hyperref[sec:31]{Section 31} gives the reverse bound. This proves \hyperref[th:33]{Theorem 33}.\hfill$\square$

\paragraph{What remains free.}
The estimate covers arbitrary fifth centers, including centers whose horizontal coordinates depend on $t$ without any a priori bound. It also allows the optimal support to change. The proof uses the first four segments through their endpoint expansions up to order two. In particular the second comparison at the negative tilt vanishes quadratically at $k=1/4$. Changes of order $t^2$ to the first four centers can alter that comparison. The result leaves the unrestricted coefficient $C$ open.

\paragraph{Verification.}
The script \texttt{check\_r13.py} computes the binary ranks and expands the four pair bounds and five directional tests from the endpoints in \hyperref[sec:31]{Section 31}. It records the coefficients in \texttt{jets13.csv}. The limiting and sign arguments above are analytic and do not require \hyperref[th:31]{Theorem 31}.

\section{A sharp coefficient for quadratic translations}\label{sec:37}
Keep the direction and lengths of \hyperref[sec:31]{Section 31}. Translate each of its first four segments by $O(t^2)$ before dilation, and allow an arbitrary fifth center. As before, require a unique optimum with twelve faces. The constants implicit in the translations may depend on the sequence.

\begin{thm}\label{th:34}
For every such sequence as $t\downarrow0$,
\[
 \limsup\frac{M}{tR}\le\frac1{4\sqrt2}.
\]
There is a family on $0<t\le 2^{-20}$ attaining this limit. In particular the unrestricted coefficient satisfies
\[
                         \boxed{1/(4\sqrt2)\le C<\infty.}
\]
\end{thm}

\paragraph{Construction.}
Write $p=\sqrt t$, $q=1/2-p$, $H=2/q$ and $z=1/2+t/16$. Put
\[
 A=7p/16+3p^2/4,\quad B=-3q/8+3q^2/4,\qquad
 u=7/1536-59p/128,\quad w=-2u-3p/32.
\]
In the $(l,s,z)$ coordinates of \hyperref[sec:31]{Section 31} use lower endpoints
\[
\begin{aligned}
 &(1+t^2/128,\ 1+At^2+ut^3,\ -1/2-t/4),\\
 &(1+(3/64-p/8)t^2,\ 1+Bt^2-t^3/256,\ -z),\\
 &(1,\ -1-pt^3/5,\ z-t^2/8),\\
 &(1-t^2/8,\ -1,\ z).
\end{aligned}
\]
The fifth center in these coordinates is
\[
                     (H/4-1,\ 1-HAt/2+wt^2,\ H/t).
\]
As in \hyperref[sec:31]{Section 31} the endpoint increments in Cartesian coordinates are $h_iD$, with $D=(t/4,t/4,1)$ and $h=(1+t,1,1+t,1,1)$. In particular the first four translations have the required order.

\paragraph{Separation and detection.}
In the zero-based indexing of \hyperref[sec:30]{Section 30} take
\[
                   J=\{0,1,8,9,15,17,22,27,28,35,36,37\}.
\]
For $\epsilon=p^7/1024$ the following tests hold:
\[
       2w_f^2>1+\epsilon\ (f\in J),\qquad
       2w_f^2<1-\epsilon\ (f\notin J).
\]
Here are the details of the finite certificate in \texttt{check\_r14.py}. Multiply all signed Cartesian endpoints by $K=t(1-2p)$. For the selected points of each face use the projection numerators of \hyperref[sec:30]{Section 30}, with sum $W$ and corresponding weighted vector $Y$. On an inside face check $W>0$,
\[
 2\|Y\|^2>(1+\epsilon)W^2K^2,\qquad
 W X\cdot Y\ge\|Y\|^2
\]
for every scaled endpoint $X$ of that face. On an outside face check positive numerators and $2\|Y\|^2<(1-\epsilon)W^2K^2$, or use the four-endpoint sum $Z$ with $\|Z\|^2<8(1-\epsilon)K^2$.

Of 169 comparisons, 30 are supporting identities. In the other 139 remove the initial power of $p$, substitute $p=x/[1024(1+x)]$ and clear the denominator to the reduced degree, at most 68. All coefficients are strictly positive, including the leading coefficient for the right endpoint. Of the 4096 subsets of $J$ only $J$ detects. This proves uniqueness by \hyperref[th:1]{Theorem 1}.

We have $tR\to4$ and $M\to1/\sqrt2$, the latter by separation and the midpoint of lower endpoints 1 and 3 on face 0. This proves attainment and the improved lower bound without the upper-bound argument below. In contrast to \hyperref[sec:31]{Section 31}, face 27 now qualifies and face 31 does not.

\paragraph{Two squares for the upper bound.}
For an arbitrary sequence as in the theorem, \hyperref[sec:36]{Section 36} gives $\mu=\sqrt2 M=1+O(t^2)$: its tetrahedron and pair tests change by $O(t^2)$ under the translations. Opposite signs within either group $\{1,2\}$ or $\{3,4\}$ cannot occur together on a qualifying face, by the signed center midpoint bound $O(t)$.

For each $\sigma=\pm1$ use a square with vertices $(i,\sigma j)$ for $i=1,2$ and $j=3,4$. A qualifying triple with 5 gives a mark at its cross pair, signed according to 5 after orienting $i$ positively. A qualifying triple without 5 gives an edge joining its two cross pairs. The remaining possible triples are the four internal faces $(1,2,\pm5),(3,4,\pm5)$.

In a detecting cycle the positive marks of the negative square are odd in number: these are exactly its alternating triples. In each square the total mark count is even by summing the cross-pair boundary equations. The positive marks of the two squares together are even by summing the two positive relative-sign ridges from the first group to 5. Hence each sign occurs oddly in each square. In particular we can choose a positive and a negative mark in each.

Suppose all four internal faces qualify. If we join opposite marks in each square by simple paths of lengths $d_+,d_-$, the paths, their four marks and at most four internal faces give a detecting cycle of size at most
\[
                             8+d_++d_- .
\]
Indeed the cross ridges cancel. For each relative sign to 5, each group has two marked ends counting multiplicity. Add the associated internal face if those ends differ within the group. This cancels the ridges to 5. The ridge within each group now cancels by parity of the changes of that group along the paths. Exactly one alternating face occurs. Zero-length paths are allowed. Thus $d_++d_-\le3$ is impossible.

\paragraph{Normal coordinates at a mark.}
Suppose along a subsequence $tR$ has limit less than 4. Normalize a witnessing functional to dual norm one in the convention $\sqrt{a^2+b^2+c^2/2}=1$ of \hyperref[sec:36]{Section 36}. For a positive-square pair take the midpoint of the two lower endpoints. For a negative-square pair take the midpoint of the first upper and reflected second lower endpoint. In $(l,s,\sqrt2 z)$ these points are respectively $(1+O(t^2),O(t),O(t))$ and $(O(t),1+O(t^2),O(t))$. Their dot products with $(a,b,c/\sqrt2)$ are at least $\mu$. The squared distance formula gives an $O(t)$ angular error. Normalize the dominant coefficient to one.

Write $(L,S,Z)$ for the fifth center in $(l,s,z)$, reflecting it so $Z\ge0$. At the two opposite marks in each square the fifth product is respectively at least one and at most minus one up to $O(t^2)$. Its difference from $L$ or $S$ is $O(tR)$. Thus $L,S$ are bounded and $tR$ stays away from zero. Pass to limits $L\to L_*$, $S\to S_*$ and $tZ\to H$, with $0<H<4$. The four internal faces now qualify: use the Cartesian coordinate directions for the two groups with either sign of a sufficiently small fixed vertical component. The first group tends horizontally to $(1,0)$ and the second to $(0,1)$, while $Z\to\infty$.

Write the axial coefficient as $-kt$ with bounded moving $k$. The two normal forms are
\[
 (1,-kt/2+At^2,-kt),\qquad (kt/2+At^2,1,-kt).
\]
Indeed the selected endpoint inequalities at the two labels force these transverse coefficients with bounded $A$. The true minima subtract a common loss, times the respective $h_i$, from the selected endpoint values. The losses are $(k-1/2)_+t$ and $(n(D))_+$ respectively, with $n(D)=-kt+(kt/2+At^2)t/2$ in the second case. Both are $O(t^2)$ by summing the two inequalities. Thus limiting $k$ satisfies $k\le1/2$ or $k\ge0$, respectively.

\paragraph{Pair surpluses.}
Pass to limits of all translation coefficients divided by $t^2$, of $(\mu-1)/t^2$, and of the chosen marks and their tilt parameters. For each square separately there are row and column constants $r_i,c_j$ such that the sum of the two selected endpoint products minus twice the threshold, divided by $t^2$, tends to
\[
 P_{ij}(k)=r_i+c_j+\beta_i k-3k^2/4,\qquad
 \begin{array}{c|rr}
 &\beta_1&\beta_2\\\hline
 +&3/16&0\\
 -&-7/16&3/8
 \end{array}
\]
by the expansions of \hyperref[sec:36]{Section 36}. In each individual difference the free coefficient is $+A$ in the row and $-A$ in the column. The constants include the translations and the threshold correction. At an actual mark $P_{ij}\ge0$, even at the boundary where the common loss was omitted.

At fixed interior $k$ the loss is zero. Strict positivity gives a simultaneous pair witness by choosing $A$. If both rows have positive surplus with a common column, all three labels qualify together by the same interval argument for $A$; the analogous statement holds for both columns. Strict positivity on all four cells would give four labels, impossible. At a mark one may always replace a strictly inferior column by the better one, since their actual products differ by $(c_j-c_{j'})t^2+o(t^2)$ for columns $j$ and $j'$. This uses $h_3-h_4=t$ and the loss bound. We therefore use maximal columns at both marks, allowing either in a tie.

In either square let $x,y$ denote the limiting $k$ at a positive and a negative mark respectively. With $U=L_*$ or $S_*$,
\[
 x\le (U-1)/H,\qquad y\ge(U+1)/H,\qquad y-x>1/2.
\]
In particular a strict pair at an interior tilt just below $x$ gives a positive mark, and one just above $y$ gives a negative mark whenever that tilt is interior.

\paragraph{The positive square needs at most one edge.}
If $x+y>1/4$, both parabolas have strictly larger value at $x$ than at $y$, since their axes are $1/8$ and 0. The ending pair thus has a positive mark just below $x$, giving length zero. If $x+y<0$ and $y<1/2$, the starting pair similarly has a negative mark just above $y$.

Otherwise $x<-1/8$ and $y>1/4$: this follows from the gap when $0\le x+y\le1/4$, and also holds in the remaining case $y=1/2$, $x+y<0$. At $k=1/8$ both marked pairs have strictly positive surplus by comparison with their respective ends. If their rows and columns both differ, maximality of both columns gives four strict cells, impossible. Thus they coincide or share an edge, as required.

\paragraph{The negative square needs at most two edges.}
Here $x\ge0$, so $x+y>1/2$. Both parabolas are strictly higher at $x$ than at $y$. If $x>0$ use the ending pair just below $x$ for length zero. If $x=0$, the ending row has strict surplus with every maximal column at zero and at sufficiently small fixed positive tilts. This connects the two columns in that row if they differ.

It remains to change rows at the starting column when the rows differ. If the starting surplus at zero is positive, both rows qualify with this column at small positive tilt. If it is zero, use the actual starting witness: the ending row has strictly higher product there, since the column cancels in the comparison and the row loss difference is $o(t^2)$. This again supplies the required edge. The resulting total length is at most three, a contradiction. Thus $\liminf tR\ge4$, proving \hyperref[th:34]{Theorem 34}.\hfill$\square$

\paragraph{Checks and scope.}
The script \texttt{audit\_r14.py} checks all 784 pairs of simple paths and independently tests five rational placements. The analytic argument allows arbitrary bounded quadratic corrections, with no condition on the support beyond size and uniqueness. It does not vary the first-order terms or the common direction. The unrestricted upper coefficient remains open.

\section{First-order changes in height}\label{sec:38}
Keep the axis $D=(t/4,t/4,1)$ and increments $h_iD$ of \hyperref[sec:31]{Section 31}. Before dilation let the first four lower endpoints have their original horizontal coordinates up to $O(t^2)$ and heights
\[
 -1/2-a_1t,\quad -1/2-a_2t,\quad 1/2+c_3t,\quad 1/2+c_4t,
\]
where the four coefficients are bounded and can depend on $t$. Place the fifth center freely. Define
\[
 d=a_1-a_2,\qquad
 \Lambda=\max\{|d|,|1-d|,|c_3-c_4|\}.
\]
These three differences will measure changes of slope between adjacent vertices of the two squares. In particular $\Lambda\ge1/2$.

\begin{thm}\label{th:35}
Along every such sequence with a unique optimum of size twelve,
\[
 \limsup_{t\downarrow0}\frac{M}{tR\Lambda}\le\frac{\sqrt2}{3}.
\]
There is a family for $0<t\le 2^{-18}$ with $\Lambda\to1$, $\Lambda\le1$ and $M/(tR)\to\sqrt2/3$. Consequently the optimal limiting coefficient under $\limsup\Lambda\le1$ is $\sqrt2/3$, and the unrestricted coefficient satisfies
\[
                         \boxed{\sqrt2/3\le C<\infty.}
\]
\end{thm}

\paragraph{Choice of the two tilts.}
Write $t=p^3$, $q=4/3-4p$, $H=2/q$, $L=H/4-1$. Then $0<p\le1/64$. Put
\[
 a=(1+18p)/16,\quad b=(1+2p)/16,\quad c=(11-38p)/16 .
\]
In the negative square the two linear coefficients against column 4 are $a+c-3/4=-5p/4$ and $b+c+1/4=3(p+q)/4$. Thus choosing $A=2p^2$, $B=-3pq/4$ gives
\[
 A-5pk/4-3k^2/4=0\quad(k=p),\qquad
 B+3(p+q)k/4-3k^2/4=-3(k-p)(k-q)/4 .
\]
This separates the two roots while the fifth height scale $H$ tends to $3/2$.

\paragraph{Exact placement.}
Set $m=1/4-q/2$, $\lambda_1=3(q-1/4)/16-mp/2$ and $\lambda_2=\lambda_1+mp$. For the higher-order corrections use
\[
 T(k,\lambda)=k(\lambda+1)/2+(1/2-k)(ck-3k^2/8),\qquad
 g=3(q-p)/4,\qquad e=11p/(4g).
\]
Define
\[
\begin{aligned}
 v&=p/3-T(q,\lambda_2)+g(q/8-A/2),\\
 u&=-T(p,\lambda_1)-p/4-e(v+T(p,\lambda_2))-(1+e)p^2/8,\\
 w&=3AL/4+A/4-H\big(u+3A/8-(a+c)A/2-p^2/8\big)/2.
\end{aligned}
\]
In $(l,s,z)$ coordinates take $z_0=1/2+ct$ and lower endpoints
\[
\begin{aligned}
 &(1+\lambda_1t^2,\ 1+At^2+ut^3,\ -1/2-at),\\
 &(1+\lambda_2t^2,\ 1+Bt^2+vt^3,\ -1/2-bt),\\
 &(1,\ -1-3p^2t^3/4,\ z_0+(1-p)t^2/2),\\
 &(1-t^2,\ -1,\ z_0).
\end{aligned}
\]
Use fifth center $(L,1-HAt/2+wt^2,H/t)$. Here $d=p$ and $c_3-c_4=(1-p)t/2$, so $\Lambda=1-p$.

\paragraph{Finite certificate.}
Use exactly $J$ of \hyperref[sec:37]{Section 37}, now with $\epsilon=p^{11}/32$ and $K=t(1-3p)(4-15p)$. The program \texttt{check\_r15.py} checks the same separation inequalities using the endpoint lists for this placement. Of 170 tests, 31 are supporting identities. The other 139 have strictly positive coefficients after initial powers are removed and $p=x/[64(1+x)]$ is substituted with denominators cleared. The maximum reduced degree is 115. This includes $p=1/64$ by the leading coefficients. The subset test again gives only $J$. Face 0 gives the same limiting midpoint bound as before. Thus $M\to1/\sqrt2$ and $tR\to3/2$, proving the asserted lower bound.

\paragraph{Upper bound: varying slopes.}
Suppose the asserted bound fails. Pass to a subsequence on which the height coefficients converge and $tR$ is bounded. The four positive segments give $\mu=\sqrt2 M\ge1-O(t^2)$ by tetrahedron exclusion. A qualifying cross pair exists by the rank argument of \hyperref[sec:36]{Section 36}. Its selected midpoint as in \hyperref[sec:37]{Section 37} has norm $1+O(t^2)$ in $(l,s,\sqrt2 z)$, still valid for these heights. Hence $\mu=1+O(t^2)$.

Use the two squares, marks and normal coordinates of \hyperref[sec:37]{Section 37}. The angular estimate, the $O(t^2)$ loss bounds and qualification of all internal faces apply unchanged: the selected midpoints have transverse error $O(t)$ and the changes of height contribute only $O(t^2)$ to products at these normals. Reflect label 5 toward positive height. Write $H_*$ for the positive limit of $tR$ and of $tZ$ after extraction, and $\Lambda_*$ for the limit of $\Lambda$. Failure with a fixed strict gap implies $H_*\Lambda_*<3/2$.

After extracting horizontal and threshold coefficients as before, the selected pair surpluses have the form
\[
 P_{ij}(k)=r_i+s_j+\beta_{ij} k-3k^2/4,\qquad
 \begin{array}{c|c}
 \text{square}&\beta_{ij}\\\hline
 + &a_i-c_j\\
 - &a_i+c_j+1/4-\mathbf1_{\{i=1\}} .
 \end{array}
\]
Here the coefficients on the right denote limits. Indeed in the positive square both lower endpoints enter. In the negative square the upper endpoint in row $i$ contributes the additional $k/4$ from the transverse tilt and $-k$ for the longer first segment. Adjacent slopes therefore differ by at most $\Lambda_*$.

Choose a positive mark at a cell $U$ and a negative one at $V$ in either square. Denote their limiting tilts by $x,y$. The fifth-label test gives
\[
                   y-x\ge2/H_*>4\Lambda_*/3.
\]
The marked row and column each dominate the alternative at their own tilt in the limiting coefficient comparison. Indeed if the other label had higher product, four would qualify at the actual witness. The unequal endpoint losses differ by only $O(t^3)$ within each group.

\paragraph{Overlap for adjacent cells.}
If $U,V$ are adjacent, $P_U(x)\ge P_V(x)$ and $P_V(y)\ge P_U(y)$ by dominance. Also $P_U(x),P_V(y)\ge0$. Set
\[
 r=4\beta_U/3-x,\qquad s=4\beta_V/3-y.
\]
Then $r-s\ge y-x-4\Lambda_*/3>0$. For $x<k<y$,
\[
 P_U(k)=P_U(x)+3(k-x)(r-k)/4,\quad
 P_V(k)=P_V(y)+3(y-k)(k-s)/4 .
\]
If $r\le x$, then $s<x$ and the second identity gives $P_U(x)\ge P_V(x)>0$. Both remain positive just to the right of $x$. Likewise $s\ge y$ gives strict positivity of both near $y$. Otherwise choose $k$ strictly between $\max(x,s)$ and $\min(y,r)$. In every case the two cells have strict surplus at a common interior tilt. The interval argument of \hyperref[sec:37]{Section 37} supplies their edge.

\paragraph{Paths in the two squares.}
In each square some connected component of qualifying edges contains marks of both signs. To see this, use the edges and marks of the detecting support. In each component the total number of marks is even by the cross-ridge equations. The positive marks are odd in total. Choose opposite marks in such a component. Coincident cells need no edge. Adjacent ones need only one by the preceding argument. Opposite corners in a connected subgraph of the square have a simple path of length two. The closing argument of \hyperref[sec:37]{Section 37} now forces two paths of length two and all four internal faces, since fewer than twelve faces are impossible.

In particular the starting columns of the two paths must agree in absolute label, and the ending columns must agree as well. Indeed the positive relative sign at the second group pairs the positive-square start with the negative-square end. These must differ to use the corresponding internal face. Each path changes column, giving the assertion.

\paragraph{The common column change.}
Write $j$ for the common starting column and $j'$ for the other. In each square the limiting preference for $j'$ over $j$ is affine in $k$, independent of the row. It is nonpositive at the start and nonnegative at the end. Its slope is $c_j-c_{j'}$ in the positive square and $c_{j'}-c_j$ in the negative square. Both must be nonnegative since $x<y$ in each square. Consequently the slopes vanish and the two columns tie identically within each square.

In the positive square replace the ending column by the starting column in the limiting polynomials alone. This leaves all their values unchanged and produces adjacent cells. The marked row preferences at $x,y$ are unchanged as well. The overlap argument therefore gives an interior tilt with strict surplus in both rows. The columns tie, so all four cells are strict. A single transverse coefficient works for all four labels: the larger lower bound from the two rows is less than the smaller upper bound from the two columns, by the four strict inequalities. This contradicts uniqueness and proves \hyperref[th:35]{Theorem 35}.\hfill$\square$

\paragraph{What the bound controls.}
The height coefficients need not be constant or even converge along the original sequence. When $0\le d\le1$ and $|c_3-c_4|\le1$, the bound applies with $\Lambda\le1$. Outside that region it scales with $\Lambda$. For instance, a larger limiting ratio in the present horizontal class would require a subsequence with $\Lambda$ bounded away from one on the high side. The argument does not give an unrestricted numerical upper bound.

\paragraph{Reproduction.}
The interval certificate is recorded in \texttt{interval15.csv}. The separate program \texttt{audit\_r15.py} uses expanded rational coordinates and direct projections at six parameter values. It checks the path closure for all 784 pairs and the endpoint conditions for the shorter paths. These finite checks supplement the analytic proof.

\section{Removing the height contrast restriction}\label{sec:39}
The factor $\Lambda$ in \hyperref[sec:38]{Section 38} can exceed one. We now remove it from the upper bound without changing the horizontal hypotheses. The difficulty is that two adjacent marked cells may be connected only by the other three edges of their square.

\begin{thm}\label{th:36}
Under the hypotheses of \hyperref[sec:38]{Section 38}, with arbitrary bounded height coefficients and no additional condition on $\Lambda$,
\[
                     \limsup_{t\downarrow0}\frac{M}{tR}\le\frac{\sqrt2}{3}.
\]
The constant is sharp in this class.
\end{thm}

\paragraph{Reduction to paths.}
Suppose a sequence exceeds the bound by a fixed positive amount. Use Sections 37 and 38, including the subsequence choices and orientation of label 5. We have $\mu\to1$, bounded horizontal coordinates of center 5 and
\[
                  tR,\ tZ\longrightarrow H_*\in(0,3/2).
\]
Write $d,E$ for the limits of $a_1-a_2,c_3-c_4$. In each square choose a shortest qualifying path connecting opposite marks, starting at a positive mark. Such paths exist by the component argument of \hyperref[sec:38]{Section 38}. Fix their combinatorial types along a subsequence. The closure of \hyperref[sec:37]{Section 37} is optimal and must have exactly twelve faces. In particular neither path has length zero, since the other has length at most three.

Write $i,j$ for the changes of row and absolute column indices from start to end. In square $\sigma$ the slopes of the preferences for row 2 over 1 and column 4 over 3 are
\[
       R_+=-d,\quad R_-=1-d,\qquad C_\sigma=\sigma E.
\]
Dominance at the marks gives $iR_\sigma,jC_\sigma\ge0$. If the path has length three, the marked cells are adjacent and
\[
                      iR_\sigma+jC_\sigma>1 .
\]
Indeed the tilt gap is at least $2/H_*>4/3$. If the slope increment were at most one, \hyperref[sec:38]{Section 38} would give $r-s>0$ and hence the direct edge. We next control the coordinate that changes twice on this path.

\paragraph{Ordering three actual witnesses.}
The coordinate common to the two marked cells is called the returning coordinate. Take a witness for each mark and one for the middle edge. At the middle witness the returning coordinate uses the other label, and both labels of the remaining group qualify. No fourth label qualifies at any witness. These assertions concern the actual placements, even if two limiting tilts agree.

Use Cartesian functionals normalized as
\[
 n=(1,\sigma u,w-t(1+\sigma u)/4),\qquad w=n(D).
\]
All three witnesses have $u=1+O(t)$ and $w=O(t)$ by the midpoint argument. Also $w\ge-O(t^2)$ in the positive square and $-w\ge-O(t^2)$ in the negative square by the endpoint loss bounds. Use the row labels positively and the columns with sign $\sigma$.

Compare the middle witness with either mark. At the middle, one new row and one new column qualify that were absent at the mark. At fixed $w$ the derivatives in $u$ of the signed minimum products minus $M\|n\|$ tend uniformly to $-1/2$ in the row group and $1/2$ in the column group. Indeed the endpoint choice depends only on $w$, the product derivatives tend to zero and one respectively, and the threshold derivative tends to $1/2$. The differences are uniformly Lipschitz in $w$ for these four labels. The two changes of qualification thus imply
\[
                         |\Delta u|\le K_0|\Delta w|
\]
with fixed $K_0$, using each derivative to bound one sign of $\Delta u$. In particular $\Delta w\ne0$.

For either sign of label 5 the score minus threshold has the form $\pm Zw$ plus a uniformly Lipschitz function of $(u,w)$, since $tZ$ and the horizontal center coordinates are bounded. Neither sign qualifies at the middle. As $Z\to\infty$, the positive mark therefore has larger $w$ than the middle, and the negative mark smaller. The outer gap is at least a fixed multiple of $t$ by the opposite fifth products and $Z=O(1/t)$.

\paragraph{Exact contrast at the three witnesses.}
In the returning group subtract the lower endpoint of the short segment from that of the long one, in Cartesian coordinates $(X,Y,V)$. Thus $X,Y=O(t^2)$. Write $\xi=\sigma w$. In increasing order let the three values be $\xi_l<\xi_m<\xi_r$, with the middle edge at $\xi_m$. They lie in $[-O(t^2),O(t)]$ and $\xi_r\ge c_0t$ for some $c_0>0$.

The signed minimum product of the long label minus that of the short label is exactly
\[
 G_\sigma=A_\sigma+\sigma u B+\xi V_\sigma+t\min(\xi,0),
\]
where the entries are
\[
\begin{array}{c|ccc}
 &A_\sigma&B&V_\sigma\\\hline
 \text{row},+&X-tV/4&Y-tV/4&V\\
 \text{row},-&X-tV/4&Y-tV/4&-V-t\\
 \text{column},\sigma&\sigma(X-tV/4)&\sigma(Y-tV/4)&V .
\end{array}
\]
For column returns $B$ depends on $\sigma$ through its sign. For rows in the negative square use $\min(-\xi,0)=\min(\xi,0)-\xi$. These formulas keep the endpoint change at zero.

For a return to the short label the signs of $G_\sigma$ are $-,+,-$. The two consecutive secant slopes have the form
\[
             V_\sigma+t f+O(|B|),\qquad 0\le f\le1,
\]
where $f$ is the fraction of the interval below zero. Hence every limit of $V_\sigma/t$ lies in $[-1,0]$. This requires $0\le d\le1$ for a row return, and $-1\le E\le0$ for a column return.

\paragraph{Return to the long label.}
Now the signs are $+,-,+$. If $\xi_m\le0$, the left fraction is one and the right fraction is $O(t)$ since $\xi_r\ge c_0t$. The negative left and positive right secants would require $V_\sigma\le-t+O(t^2)$ and $V_\sigma\ge-O(t^2)$, impossible. Thus $\xi_m>0$, and the same secants give
\[
                   |V_\sigma|\le K_1|B| .
\]
This requires $R_\sigma=0$ for a row return and $E=0$ for a column return. Moreover the opposite signs at $\xi_m,\xi_r$, both positive arguments, give
\[
            |A_\sigma+\sigma B|\le K_2 t|B|,\qquad B\ne0 .
\]
If $B=0$ the contrast would be constant there.

\paragraph{Finite classification.}
Each square has 28 oriented simple paths including four of length zero. The closure rule retains 144 ordered pairs of size twelve out of 784. Applying the endpoint slope inequalities and the return conditions gives
\[
\begin{array}{lr}
 \text{inconsistent slope requirements}&128\\
 \text{both lengths two, }0\le d\le1,\ E=0&8\\
 \text{both lengths three, opposite returns in the same group}&8 .
\end{array}
\]
The middle line contradicts \hyperref[th:35]{Theorem 35} since $\lim\Lambda\le1$. In the last line the two paths return to different labels of the same group, one long and one short.

For reproducibility, \texttt{check\_r16.py} grows each path without revisiting a cell and verifies closure and odd evaluation. The tests are constant on the 63 products of points and complementary intervals cut out by $-1,0,1,2$ for $d$ and $-1,0,1$ for $E$. The program \texttt{audit\_r16.py} instead uses permutations, solves the internal boundary by subset sums and intersects open and closed half-lines directly. Both give the same classification for every retained pair.

\paragraph{Excluding opposite returns.}
Denote the square returning to the long label by $\sigma$ and the other by $-\sigma$. Use the same endpoint difference $(X,Y,V)$ in both. Set $A=X-tV/4$ and $B_0=Y-tV/4$. The long return gives $B_0\ne0$ and, for either group,
\[
                        |A+\sigma B_0|=O(t|B_0|).
\]
We show that $|A-\sigma B_0|=O(t|B_0|)$ as well.

For column returns both vertical coefficients are $V=O(|B_0|)$. In the short square the middle contrast is positive. Dropping the nonpositive term $t\min(\xi_m,0)$ yields a lower bound $-O(t|B_0|)$ on $(-\sigma)A+B_0$. The negative right contrast gives the corresponding upper bound since $\xi_r>0$. This proves the required estimate.

For row returns the short square has vertical coefficient $-t-V_\sigma$. Its contrast is therefore
\[
            A-\sigma u B_0-\xi V_\sigma-t\max(\xi,0).
\]
The middle sign again gives the lower bound on $A-\sigma B_0$. If $\xi_l\ge0$ in this square, the left secant is $-t+O(|B_0|)<0$, contrary to its increase from negative to positive. Hence $\xi_l<0$, and the negative left contrast gives the upper bound.

Subtracting the two estimates gives $2|B_0|=O(t|B_0|)$, impossible. This eliminates the last eight pairs. The family of \hyperref[sec:38]{Section 38} supplies equality in the limit, proving \hyperref[th:36]{Theorem 36}.\hfill$\square$

\paragraph{Scope.}
The conclusion is uniform in the sense of a limiting bound on every sequence with bounded first-order height coefficients. It permits arbitrary fifth centers and changing optimal supports. The $O(t^2)$ horizontal control, prescribed increments and prescribed axis remain in force. The unrestricted numerical value of $C$ is still unknown.

\section{First-order perturbations of the four segments}\label{sec:40}
Work in Cartesian coordinates. The limiting lower endpoints in the preceding examples are $P=(1,0,-1/2)$ and $Q=(0,1,1/2)$, each with multiplicity two. We allow all first-order changes in these four points, the common tilt and the length pattern. The location of the fifth center remains free.

\begin{thm}\label{th:37}
Let $t\downarrow0$ and take five parallel segments with increments
\[
 h_iD,\qquad D=(t\gamma_x,t\gamma_y,1),\qquad
 h_i=1+t\lambda_i,\quad \min_i\lambda_i=0,\quad\max_i\lambda_i=1,
\]
where $\gamma_x,\gamma_y$ are bounded. Suppose the first two lower endpoints are $P+O(t)$ and the next two are $Q+O(t)$. For a unique optimum of size twelve,
\[
                    \limsup\frac{M}{tR}\le\frac{\sqrt2}{3}.
\]
Equality in the limit is attainable in this class.
\end{thm}

\paragraph{Initial localization.}
Assume a fixed strict excess. Then $R=O(1/t)$ since a qualifying face meeting the first group gives $M=O(1)$ (any twelve-face optimum must use all labels by the four-label rank bound). Order each group long first, breaking ties arbitrarily. The positive tetrahedron test gives $\mu=\sqrt2 M\ge1-O(t)$. Opposite signs in one group cannot occur together, by their signed center midpoint. The two squares of \hyperref[sec:37]{Section 37} therefore apply. Their parity argument supplies both signs of marks in each square.

Write a functional as $n=(1,z,w)$ or $(z,1,w)$ in the $(l,s,z_{\rm height})$ system for the positive or negative square, respectively. Select lower endpoints for the positive square and the upper row and reflected lower column for the negative square. Each selected midpoint differs by $O(t)$ from the corresponding unit coordinate vector in $(l,s,\sqrt2 z_{\rm height})$. Thus $\mu=1+O(t)$ and the squared distance argument of \hyperref[sec:37]{Section 37} first gives $|z|+|w|=O(\sqrt t)$ at every cross-pair witness. This justifies the normalization of $n$.

\paragraph{Horizontal coordinates of center 5.}
Let them be $L,S$ in the $l,s$ system, and reflect center 5 toward positive height $Z$. Opposite marks give $|L|+|S|=O(\sqrt t R)$ by comparison with the dominant coordinate, and $R\gtrsim1/\sqrt t$ by subtracting the two fifth products. Hence $Z/R\to1$ and all four internal faces qualify as in \hyperref[sec:37]{Section 37}. Choose shortest paths between opposite marks in each square. Their closure must have size twelve. Thus neither length is zero, and at least one length is two or three. Pass to fixed paths and convergent bounded coefficients throughout.

\paragraph{Recovering the smaller angular scale.}
Consider a square with path length at least two. Let $\delta$ be the maximum of $|z|+|w|$ over witnesses of the two marks and path edges, choosing one witness for each. At zero transverse and vertical coefficients write $r_i,s_j$ for the selected row and column products. For a cross pair witnessed at $(z,w)$ the selected product sum is
\[
 r_i+s_j+O(t)(|z|+|w|),
\]
because both transverse and vertical terms cancel at the limiting endpoints. The threshold is $\mu\sqrt{1+z^2+w^2/2}$. Hence at the largest deviation some pair satisfies
\[
              r_i+s_j-2\mu\ge c\delta^2-O(t\delta),\qquad c>0.
\]
Both rows and both columns attain dominance somewhere among the witnesses. For opposite corners use the two marks; for a three-edge path use also the middle edge. At these witnesses the unused alternative cannot qualify. The within-group product differences vary from their selected values at zero by $O(t\delta+t^2)$, since endpoint differences within a group are $O(t)$ and the unequal losses are bounded by $t|n(D)|$. Thus both within-group spreads are $O(t\delta+t^2)$.

If $\delta/t$ were unbounded, all four sums would exceed $2\mu$ by much more than $t^2$ along a subsequence. Choose $w=\sigma Kt$ for fixed sufficiently large $K$ so the selected endpoints minimize the signed products. Adjust $z=O(t)$ to equalize the least row and least column products, using their slopes $1+O(t)$ and $-1+O(t)$. This gives four qualifying labels, impossible.

\paragraph{Consequences of localization.}
We have $\delta=O(t)$, and the same equalization test gives
\[
 r_i+s_j=2\mu+O(t^2),\quad r_1-r_2,\ s_3-s_4=O(t^2).
\]
The lower estimate follows from the witnessed pair and the spreads. The selected sum estimate now gives $O(t)$ localization for every cross witness in this square and forces each endpoint loss to be $O(t^2)$. In particular $\sigma n(D)\ge-O(t^2)$. The two marks in this square imply that $tZ$ has a positive limit $H_*<3/2$ after extraction, and that the dominant horizontal coordinate of center 5 is bounded. If both paths have length at least two, both horizontal coordinates are bounded.

Write the heights as in \hyperref[sec:38]{Section 38} and put $d=\lim(a_1-a_2)$, $E=\lim(c_3-c_4)$, $\alpha=\lim(\lambda_1-\lambda_2)$, $\beta=\lim(\lambda_3-\lambda_4)$. If a group changes at least once on each path, including a change followed by a return, then its horizontal lower endpoints differ by $o(t)$: dominance of both alternatives in each square gives $O(t^{3/2})$ differences in both horizontal projections by the preceding spread argument with the initial angular estimate. For paths both of length at least two these differences are $O(t^2)$. Selection of the upper row in the negative square changes the horizontal difference only by $O(t^2)$.

\paragraph{The shifted transverse coefficient.}
In a localized square let the selected transverse products be $1+tU_i,-1+tW_j$ and let $b=(s_3-r_1)/(2t)$. Set $w=-kt$. Individual qualification and the product sum give
\[
                  z=t(b-\sigma k/2)+At^2,\qquad A=O(1).
\]
The limiting allowed half-line is $\sigma(k_0-k)\ge0$, where $k_0=\lim(\gamma_x+\sigma\gamma_y)$. At fixed interior $k$ there is no endpoint loss. The limiting marked tilts $x,y$ at the positive and negative marks satisfy $y-x\ge2/H_*>4/3$: the transverse contribution of center 5 is $O(t\sqrt t R)=o(1)$.

\paragraph{Slopes after recentering.}
Subtract twice the threshold from the selected sum, divide by $t^2$ and pass to limits. The result has the form
\[
 P_{ij}(k)=r'_i+s'_j+B_{ij}k-3k^2/4,\qquad
 B_{ij}=a_i-\mathbf1_{\{\sigma=-1\}}\lambda_i-\sigma c_j
              -\sigma(U_i+W_j)/2+\sigma b .
\]
Coefficients on the right denote limits. Indeed the transverse contribution is $(U_i+W_j)(b-\sigma k/2)$ and the squared norm correction subtracts $(b-\sigma k/2)^2+k^2/2$. The bounded constant terms separate by group, using $r_i-r_1,s_j-s_3,r_1+s_3-2\mu=O(t^2)$. In the separate inequalities the free coefficient $A$ enters with opposite unit signs. The strict overlap test of \hyperref[sec:38]{Section 38} therefore still applies.

For a group changing on both paths the corresponding transverse differences tend to zero. Thus the slopes of the preferences for row 2 over 1 and column 4 over 3, whenever that comparison is needed in both squares, are
\[
              R_+=-d,\quad R_-=\alpha-d,\qquad C_\sigma=\sigma E .
\]
At the marks the chosen labels dominate. Hence each change of index has nonnegative product with its preference slope. For a three-edge path, the single index differing between its ends must gain slope strictly greater than one, provided this group changes also in the other square. Otherwise the adjacent-cell argument gives a direct edge, since $y-x>4/3$.

\paragraph{Two diagonals.}
If both lengths are two, closure requires opposite row changes and identical column changes. This forces $0\le d\le\alpha$ and $E=0$. As in \hyperref[sec:38]{Section 38} the columns tie throughout each square by the endpoint preferences. Replacing the ending column by the starting column in the limiting comparison gives a row slope gain at most one. Strict overlap then yields four labels, impossible.

\paragraph{One and three edges.}
Closure requires a change of the same group between marks in both squares, in opposite directions for rows or identical directions for columns. In the three-edge square a row change thus requires $d<0$ or $d>1$, and a column change requires $|E|>1$. We must check the short path without assuming the stronger localization there.

In the one-edge square use Cartesian normals
\[
             (1,\sigma u,v-t(\gamma_x+\sigma u\gamma_y)),
             \qquad v=n(D).
\]
Here $u=1+O(\sqrt t)$, $v=O(\sqrt t)$, and $u=1+O(t+|v|)$ by the individual product inequalities. For the two marks one needs the difference bound
\[
                     |\Delta u|=O(t+|\Delta v|).
\]
Indeed the two selected products are at least the threshold. Their sum is $1+u+O(t)$, twice the threshold up to $O(t)$ by Taylor expansion at $u=1,v=0$. Each selected product is therefore within $O(t)$ of the threshold. Subtracting the selected row and column gives $1-u-\sigma v=O(t)$, as claimed.

Write differences from the negative to the positive mark. Subtracting the fifth products gives
\[
            2-o(1)\le Z\Delta v+O(\sqrt t R)(t+|\Delta v|).
\]
Hence $\Delta v\ge c t$ for some $c>0$. For the changing group the horizontal difference is $o(t)$, so its transverse contribution to the change of long-minus-short product is $o(t\Delta v)$. Dividing this change by $t\Delta v$ gives, up to $o(1)$,
\[
                 -d+\alpha f\quad\text{or}\quad
                 \sigma(E+\beta f),\qquad 0\le f\le1 ,
\]
for rows or columns respectively, by taking the secant of the endpoint minimum. The signs for $d\notin[0,1]$ or $|E|>1$ contradict the required directions of change.

\paragraph{Two paths of at least two edges, one of length three.}
Both groups now have $O(t^2)$ horizontal differences. \hyperref[sec:39]{Section 39} applies with $v=n(D)$, $\xi=\sigma v$ and
\[
 A_0=X-t\gamma_x V,\qquad B_0=Y-t\gamma_y V ,
\]
where $(X,Y,V)$ is the lower endpoint difference in the returning group. Write $g=t(\lambda_{\rm long}-\lambda_{\rm short})$. With $0\le g\le t$, the exact long-minus-short contrast becomes
\[
 \begin{cases}
 A_0+\sigma u B_0+\xi V_\sigma+g\min(\xi,0)&\text{rows},\\
 \sigma A_0+u B_0+\xi V+g\min(\xi,0)&\text{columns},
 \end{cases}
 \qquad V_+=V,\quad V_-=-V-g .
\]
The ordering proof is unchanged: at fixed $v$ the two derivatives still tend to $-1/2,1/2$, and the horizontal fifth coordinates are bounded. The consecutive secants have opposite signs. Their correction to the vertical coefficient lies between zero and $g$, up to $O(|B_0|)$. Thus a row return requires $0\le d\le\alpha$ and a column return requires $-\beta\le E\le0$.

If the three-edge path changes row between marks, then $d\notin[0,1]$ since its gain exceeds one. The other path cannot return to a row or change row oppositely. For a change of column, $|E|>1$ likewise rules out a column return or the same column change. By closure only two three-edge paths returning to different labels of the same group remain. In detail, of the 144 pairs closing to twelve faces, 16 are two diagonals, 88 have incompatible change directions, 32 violate the return conditions and 8 remain. These tests are implemented in \texttt{check\_r17.py}.

\paragraph{Vanishing length gaps.}
We finish the opposite-return argument allowing even $g=0$. In the square returning to the long label let $V'$ be its vertical coefficient. The three signs are $+,-,+$. The secants show $|V'|=O(|B_0|)$ if $\xi_m>0$, since the second secant has zero correction. Otherwise the two fractions below zero are one and $O(t)$, giving
\[
 V'+g\le O(|B_0|),\qquad V'+O(t)g\ge-O(|B_0|).
\]
Then $g=O(|B_0|)$ and again $|V'|=O(|B_0|)$. In both cases the middle and right signs imply
\[
                  |A_0+\sigma B_0|=O(t|B_0|),\qquad B_0\ne0.
\]
Here $\sigma$ denotes the long-return square. For $B_0=0$ the contrast could not increase from the middle to the right.

In the other square the column case is exactly as in \hyperref[sec:39]{Section 39}: at the middle the correction is nonpositive and at the right it vanishes. For a row return the other contrast is
\[
                  A_0-\sigma uB_0-\xi V'-g\max(\xi,0).
\]
The positive middle sign gives the lower bound on $A_0-\sigma B_0$. For the upper bound use the negative left sign. If $\xi_l>0$, the increasing left secant forces $g=O(|B_0|)$, so its contribution there is still $O(t|B_0|)$. Thus in either group $|A_0-\sigma B_0|=O(t|B_0|)$, contradicting the long-return estimate. The example of \hyperref[sec:38]{Section 38} proves sharpness. This proves \hyperref[th:37]{Theorem 37}.\hfill$\square$

\paragraph{Verification and scope.}
The program \texttt{audit\_r17.py} checks path closure by a second enumeration and verifies the endpoint contrasts and the two surplus expansions. The limiting two-group placement at $P,Q$ and the rate of approach remain hypotheses. The theorem does not classify arbitrary limiting configurations.

\clearpage
\section{A rate-free bound and the horizontal scale}\label{sec:41}
The coefficient in \hyperref[sec:40]{Section 40} depends on the horizontal distance of the two limiting groups from the axis. We vary that distance while keeping the limiting vertical increment one. We also remove all rates of convergence from the first four lower endpoints and the common tilt.

\begin{thm}\label{th:38}
Let $r>0$ be fixed. Use increments $(1+t\lambda_i)D$ with $\min\lambda_i=0$, $\max\lambda_i=1$ and $D=(d_x,d_y,1)\to(0,0,1)$. Suppose two lower endpoints converge to $(r,0,-1/2)$ and two to $(0,r,1/2)$. The fifth center is arbitrary. For a unique optimum of size twelve,
\[
 \liminf_{t\downarrow0} tR\ \ge\ r^2+1/2,\qquad
 \limsup_{t\downarrow0}\frac{M}{tR}
 \ \le\ \frac{r}{\sqrt2(r^2+1/2)}\ \le\ \frac12 .
\]
There is equality in the last two bounds for a family with $r=1/\sqrt2$. In particular, for the unrestricted problem,
\[
                         \boxed{1/2\le C<\infty.}
\]
\end{thm}

\paragraph{Initial reduction.}
Suppose $tR$ tends to a limit strictly less than $r^2+1/2$ along a subsequence. Order the two groups long first. The four positive segments give $M\ge r/\sqrt2-o(1)$ by the tetrahedron test. The selected midpoints of \hyperref[sec:40]{Section 40} give the reverse limiting bound and force all cross witnesses to approach the corresponding diagonal direction. Indeed each selected midpoint tends to $(r/2,\sigma r/2,0)$ of norm $r/\sqrt2$. The cross pairs exist by the same rank and parity arguments, since opposite signs in a group are excluded by their signed center midpoint.

Use the squares of \hyperref[sec:37]{Section 37}. Choose Cartesian normals
\[
 n=(1,\sigma u,v-d_x-\sigma u d_y),\qquad v=n(D).
\]
At every cross witness $u\to1$, $v\to0$. Opposite marks in each square imply $R\to\infty$ and that the horizontal part of center 5 is $o(R)$, by dividing its products by $R$ in the two diagonal directions. Reflect it so $Z/R\to1$. The internal faces qualify as before.

\paragraph{Measuring the distance between marks.}
Order each group long first. Choose shortest paths as in \hyperref[sec:39]{Section 39}. Closure gives twelve faces, so neither path has length zero. At the start and end marks, at least one group changes label. For a signed label let its score be its minimum signed product minus $M\|n\|$. At fixed $v$ the score derivatives in $u$ tend uniformly to $-r/2$ on rows and $r/2$ on columns. The scores are uniformly Lipschitz in $v$ for the first four labels. In the changing group each marked label is absent at the other end by four-label exclusion. The opposite changes in qualification therefore give
\[
                         |u_+-u_-|\le K|v_+-v_-|.
\]
Here the subscripts distinguish positive and negative marks in one square. The fifth center products differ by at least $2r-o(1)$. Their difference equals $Z(v_+-v_-)+o(R)|v_+-v_-|$. Consequently
\[
                 \Delta=v_+-v_->0,\qquad R\Delta\ge2r-o(1).
\]
For a path of length three the middle edge witness lies strictly between the marks in $v$. Indeed at that witness a new row and a new column qualify compared with either mark. Thus the same Lipschitz comparison holds on both subintervals. Neither sign of 5 qualifies there, and each fifth score has leading slope $\pm Z$ between the witnesses.

\paragraph{Within-group differences.}
For a group changing on both paths (returns included), let $(X,Y,V)$ denote the lower endpoint difference, long minus short. Write $g$ for the increment difference in units of $D$, $0\le g\le t$. Set
\[
 A=X-d_x V,\qquad B=Y-d_y V .
\]
The contrasts in \hyperref[sec:40]{Section 40} remain exact with these definitions. Each square exhibits both signs of the contrast, using the middle witness for a return. Since $u=1+o(1)$ and $v=o(1)$, this gives
\[
 |A+\sigma B|\le o(1)(|B|+|V|+t),\qquad
 |A|+|B|=o(|V|+t).
\]
The first estimate uses multiplication by $\sigma$ for a column contrast. The second follows by combining the two squares and absorbing the $o(|B|)$ term.

\paragraph{Curvature of the qualifying boundaries.}
Near $(u,v)=(1,0)$ the row score vanishes at a graph $u=U_i(v)$ and the column score at $u=L_j(v)$. A row qualifies below its graph and a column above its graph. These graphs exist on a common small interval by the derivative bounds and convergence of the scores at $(1,0)$. Each is smooth on each side of zero. The row graph is the minimum of its two endpoint graphs and the column graph is the maximum. Thus derivative jumps only improve concavity for the former and convexity for the latter.

Put $K_r=1+1/(2r^2)$. On intervals shrinking to zero,
\[
            U_i''\le-K_r+o(1),\qquad L_j''\ge K_r-o(1)
\]
on each smooth piece. To verify this, the limiting threshold is
$T=(r/\sqrt2)\sqrt{1+u^2+v^2}$. At $(1,0)$ its second derivative in direction $(b,1)$ equals $r(1+b^2/2)/2$. The endpoint products are affine. Implicit differentiation gives limiting graph second derivatives $\mp(1+b^2/2)$, with $b$ the respective limiting first derivative. For $\sigma v>0$ both first derivatives tend to $-\sigma/r$. For $\sigma v<0$ they tend to $\sigma/r$ on rows and $-3\sigma/r$ on columns. These formulas use the signed endpoints, including the upper endpoint of a reflected segment when appropriate.

For $F_{ij}=U_i-L_j$ and $v_s=(1-s)v_++sv_-$ it follows that
\[
 F_{ij}(v_s)\ge (1-s)F_{ij}(v_+)+sF_{ij}(v_-)
              +(K_r-o(1))s(1-s)\Delta^2 .
\]
The estimates are uniform in $s\in[0,1]$. By the strict failure assumed at the beginning, for some fixed $\eta>0$,
\[
                     K_r\Delta\ge (2/r+\eta)t .
\]
This comparison uses $R\Delta\ge2r-o(1)$ and $r^2 K_r=r^2+1/2$.

\paragraph{A crossing criterion.}
Suppose a group changes between the marks. Write $G_+,G_-$ for its long-minus-short contrasts at the two witnesses. The signs are opposite. At either end the gap between its two graph values is at most $(2/r+o(1))|G_\pm|$, since the actual $u$ lies between the roots and the score derivatives have magnitude $r/2+o(1)$.

Suppose the two marked cells share the other coordinate and
\[
                |G_+|+|G_-|\le(t+o(t))\Delta .             \tag{41a}
\]
Call the graph gaps $a$ at the start and $b$ at the end. Then $a+b\le (K_r-\epsilon)\Delta^2$ for some fixed $\epsilon>0$, by the preceding strict comparison. The starting cell has endpoint surpluses at least $0,-b$ and the ending cell at least $-a,0$. Choose $s$ so that
\[
          K_rs>a/\Delta^2,\qquad K_r(1-s)>b/\Delta^2
\]
with both inequalities separated from equality by a fixed positive amount, for example by dividing the remaining slack equally. The curvature inequality gives both cells positive surplus of order at least $\Delta^2$ at a common tilt. They thus have a direct edge. If the other coordinate also changes but its two graph gaps at the ends are $o(\Delta^2)$, the same argument gives all four cells strict surplus, by subtracting those errors at the endpoints. Then $\min_i U_i>\max_j L_j$ gives four qualifying labels, impossible.

\paragraph{Secants and the length gap.}
When the group changes on both paths, subtraction of its exact contrasts gives
\[
 \frac{G_+-G_-}{\Delta}=
 \begin{cases}
 V+g f+o(|V|+t)&\text{rows},\\
 \sigma(V+g f)+o(|V|+t)&\text{columns},
 \end{cases}                                                \tag{41b}
\]
where $0\le f\le1$ is the fraction below zero in the argument of the endpoint minimum ($v$ on rows, $\sigma v$ on columns). This uses the estimate on $B$ and the Lipschitz comparison for $u$.

\paragraph{Three-edge paths.}
The group differing between the two marks of a three-edge path changes on the other path as well. This follows from closure if the other path has one edge, and is automatic otherwise. If the other path changes that group oppositely on rows or identically on columns, (41b) has to reverse sign after removing the displayed orientation factor. Hence
\[
               -g-o(t)\le V\le o(t).
\]
Indeed the two secants first give $|V|\le g+o(|V|+t)$, then the stated interval. If the other path returns to that group, apply the same subtraction to its two consecutive subintervals. Their secants have opposite signs, yielding the same interval. Thus (41a) holds, contradicting shortest length three.

By the closure count of \hyperref[sec:40]{Section 40} this excludes 88 direction conflicts and 32 returns. The eight remaining pairs involving a three-edge path are opposite returns. We give a rate-free version of their exclusion.

In the square returning to the long label, the contrast has form
\[
       G=D_0+D_1u+\min\{Vv,(V+g)v\}
\]
for rows, with $D_0=A,D_1=\sigma B$. For columns take $D_0=\sigma A,D_1=B$ and replace $v$ in the minimum by $\sigma v$. Select the affine branch active at the middle witness. Its value is negative there and positive at both outer witnesses, since the minimum is positive at both. The two secant estimates for $u$ imply that the chosen coefficient $W\in\{V,V+g\}$ satisfies $|W|\le K|B|$. Hence $|A+\sigma B|=o(|B|)$, with $B\ne0$ since a single affine function of $v$ cannot have these three signs.

In the other square the same branch has value $D_0+D_1+o(|B|)$ with the new sign of the square. It is positive at the middle. If it is nonpositive at either end, this gives $|A-\sigma B|=o(|B|)$. Otherwise the other branch is negative at both ends and positive at the middle. Its coefficient is then also $O(|B|)$ by the same secant argument, giving the same estimate. This contradicts $B\ne0$.

\paragraph{Two diagonals.}
There are 16 such closures. Both groups change at each pair of marks, with opposite row changes and identical column changes. Thus (41b) puts $V$ in $[-g-o(t),o(t)]$ for each group, and (41a) holds for the rows. We show that the column gaps at both ends are $o(t\Delta)$.

For any cell the endpoint values of $F_{ij}$ are $O(t\Delta)$ in absolute value. Indeed at each mark the actual $u$ lies between the two roots of each group, whose gaps have that bound by (41b). On $\sigma v>0$ the derivative of $F_{ij}$ is $o(1)$. On $\sigma v<0$ it is $4\sigma/r+o(1)$. Integrating between the marks shows that the portion with $\sigma v<0$ has length $o(\Delta)$. This holds in both squares, so the column fraction $f$ in (41b) tends to zero in both. The identical column changes now require opposite signs of $V+o(t)$, hence $V=o(t)$. The column gaps are therefore $o(t\Delta)=o(\Delta^2)$. The four-cell crossing criterion gives the final contradiction.

This proves the lower bound on $tR$. As $M\to r/\sqrt2$ for the sequences under consideration, the ratio bound follows, with
\[
 \frac12-\frac{r}{\sqrt2(r^2+1/2)}
      =\frac{(\sqrt2 r-1)^2}{4r^2+2}.
\]
The upper envelope has a unique maximizing radius $1/\sqrt2$. At $r=1$ we recover \hyperref[sec:40]{Section 40} without a rate assumption. Sharpness for each intermediate radius is not needed here.

\paragraph{Verification.}
The script \texttt{audit\_r18.py} differentiates the eight limiting endpoint graphs and checks the radius identity. The closure partition used above is unchanged from \texttt{check\_r17.py}. Neither calculation substitutes for the secant or limiting arguments.

\paragraph{Attaining the envelope.}
Take $0<t\le2^{-18}$, $p=t^{1/3}$ and use the physical Cartesian map
\[
        P_*(l,s,z)=\left(\frac{l+s}{2\sqrt2},
                         \frac{l-s}{2\sqrt2},z\right).
\]
Put $a=(1+18p)/16$, $b=(1+2p)/16$, $c=(11-38p)/16$, $z_0=1/2+ct$ and
\[
\begin{aligned}
 H&=1/(1-3p),& L&=3H/8-1,\\
 \lambda_1'&=(39-104p-192p^2)/128,&
 \lambda_2'&=(39-184p+192p^2)/128.
\end{aligned}
\]
Use the corrections
\[
\begin{aligned}
 u&=\frac{p(14760p^3-17508p^2+3097p+36)}{64(4-15p)},\\
 v&=-\frac{2736p^3-2820p^2+223p+111}{128},\\
 w&=-\frac{p(21600p^3-20412p^2+3385p+36)}
                 {128(1-3p)(4-15p)}.
\end{aligned}
\]
The first four lower endpoints are the images under $P_*$ of
\[
\begin{aligned}
 &(1+\lambda_1't^2,\ 1+3p^8+ut^3,\ -1/2-at),\\
 &(1+\lambda_2't^2,\ 1+3(3p-1)p^7/2+vt^3,\ -1/2-bt),\\
 &(1,\ -1-9p^{11}/8,\ z_0+(3/2-p)t^2/2),\\
 &(1-3t^2/2,\ -1,\ z_0).
\end{aligned}
\]
Take fifth center $P_*(L,1-3Hp^5/2+wt^2,H/t)$. The increments are $h_iP_*(t/2,0,1)$, with $h=(1+t,1,1+t,1,1)$. Thus the limiting horizontal radius is $1/\sqrt2$ and $tR\to1$. The shape differs from \hyperref[sec:38]{Section 38} because the horizontal scale changes relative to the height.

\paragraph{Interval certificate in rotated coordinates.}
An orthogonal change of horizontal coordinates followed by dilation by two sends $P_*(l,s,z)$ to $(l,s,2z)$. The program \texttt{check\_r18.py} uses these coordinates. With $w_f$ measured in the original physical units, the separation is
\[
 \begin{aligned}
 4w_f^2&>1+p^{11}/32 &&(f\in J),\\
 4w_f^2&<1-p^{11}/32 &&(f\notin J),
 \end{aligned}
\]
where $J=\{0,1,8,9,15,17,22,27,28,35,36,37\}$ as in \hyperref[sec:37]{Section 37}.

For clarity, in the certificate conventions of \hyperref[sec:37]{Section 37}, set
$K=t(1-3p)(4-15p)$, $\epsilon=p^{11}/32$. Multiply the rotated, doubled endpoints by $K$. Inside, the norm test becomes
\[
                  \|Y\|^2>(1+\epsilon)W^2K^2 .
\]
Outside, the two possible norm tests are
\[
 \|Y\|^2<(1-\epsilon)W^2K^2,\qquad
 \|Z\|^2<16(1-\epsilon)K^2
\]
for the weighted point and the four-point sum respectively. The supporting and positivity tests are unchanged. Of 170 comparisons, 31 are supporting identities. For the other 139 the positive-coefficient test with $p=x/[64(1+x)]$ succeeds through reduced degree 115, including the right endpoint by the leading coefficients.

Only the full subset of $J$ detects among its 4096 subsets. Therefore the optimal support is unique. The midpoint bound on face 0 gives $M\to1/2$, proving attainment and completing \hyperref[th:38]{Theorem 38}.\hfill$\square$

\paragraph{Scope.}
The construction improves the unrestricted lower bound independently of the upper-bound proof. The two limiting horizontal directions in that proof are orthogonal with equal radii. \hyperref[sec:49]{Section 49} removes the restrictions on limiting placements.

\section{Unequal radii and the angle between the groups}\label{sec:42}
Keep the normalization of \hyperref[sec:41]{Section 41}. Suppose the two limiting lower endpoints, each of multiplicity two, are $(A,-1/2)$ and $(B,1/2)$ with $A,B\in\R^2$ nonzero. Put $a=\|A\|$, $b=\|B\|$. The fifth center is free. We make no assumption on the angle between the two horizontal vectors or the rate of approach.

\begin{thm}\label{th:39}
For a sequence with a unique optimum of size twelve, necessarily
\[
              A\cdot B=0,\qquad a\ge b,\qquad
              \limsup_{t\downarrow0} M/(tR)\le1/2 .
\]
Equality in the last bound requires $a=b=1/\sqrt2$ and is attained by the construction of \hyperref[sec:41]{Section 41}.
\end{thm}

\paragraph{Why the angle is forced.}
In square $\sigma=\pm1$, let $m_\sigma$ be the distance to the hull of the limiting row segment and the signed limiting column segment. At row weight $s$, the vertical interval has distance $(1/2-s)_+$ from zero, for either sign. Thus
\[
 m_\sigma^2=\min_{0\le s\le1}
 \big\{s^2a^2+(1-s)^2b^2+2\sigma s(1-s)A\cdot B
                           +(1/2-s)_+^2\big\}.
\]
Each of the four triples of the signed tetrahedron on the first four labels has weight tending to $m_\sigma$. Thus $\liminf M\ge\max_\sigma m_\sigma$ by uniqueness. This maximum is positive, using the sign giving a nonnegative cross term.

Opposite signs within a group are therefore excluded. The parity argument of \hyperref[sec:37]{Section 37} gives marks in both squares, hence $\limsup M\le\min_\sigma m_\sigma$. If $A\cdot B\ne0$, the smaller objective has negative derivative at zero and positive derivative at one. Its minimum is strictly below both endpoint values. The larger objective is strictly above that minimum everywhere, including at the endpoints. This contradicts equality of the distances. Rotate so $A=(a,0)$ and $B=(0,b)$.

\paragraph{The two contact regimes.}
Write $m=\lim M$. The minimizing row weight $\lambda$ is
\[
 \lambda=\begin{cases}
 b^2/(a^2+b^2),&a\le b,\\
 (b^2+1/2)/(a^2+b^2+1),&a>b .
 \end{cases}
\]
Set $h=(1/2-\lambda)_+$. The two limiting unit normals are
\[
 n_\sigma=(x,\sigma y,\sigma z)
   =(\lambda a,\sigma(1-\lambda)b,\sigma h)/m .
\]
Indeed a unit witness for a cross pair has product at least $M$ with its closest hull point, which converges to the displayed numerator by uniqueness of projection. This forces the limiting direction.

Marks of opposite signs yield $R\to\infty$, and the normalized fifth center must be perpendicular in the limit to both normals. Reflect it so that its limiting direction is
\[
                   f=(0,-z,y)/\sqrt{1-x^2}.
\]
The case $a=b$ is \hyperref[th:38]{Theorem 38}. For $a\ne b$ we use local functionals $n_\sigma+u q_\sigma+v e_\sigma$ with $u,v=o(1)$, allowing a vanishing correction in the horizontal-contact case below. Choose $q_\sigma$ pointing from the signed column toward the row. The derivatives of row and column scores in $u$ tend to $\rho>0$ and $-\kappa<0$, respectively.

All four internal faces qualify. Indeed a small displacement in the appropriate $u$ direction puts the two copies of a group strictly above threshold. One can simultaneously prescribe either strict sign toward $f$ by the $v$ displacement: in the smooth case $e_\sigma\cdot f>0$ and the score derivative in $v$ is zero at the limit. In the horizontal case $f$ is vertical and one chooses a much smaller nonzero vertical displacement. These fixed strict tests persist and the fifth product diverges with the prescribed sign. We can therefore close shortest paths as in \hyperref[sec:37]{Section 37}.

\paragraph{Horizontal contact with $a<b$.}
Here $\lambda>1/2$, $z=0$. Put $D_0=\sqrt{a^2+b^2}$ and take $q_\sigma=(a,-\sigma b,0)/D_0$. Correct the vertical component of $n_\sigma+u q_\sigma$ so that the product with the current axis $D$ is exactly $v$. The correction to the expression with $e_\sigma=(0,0,1)$ tends to zero together with its $u$ derivative. We have $\rho=(1-\lambda)D_0$ and $\kappa=\lambda D_0$.

Write the row condition as $u\ge U_i(v)$ and the column condition as $u\le L_j(v)$. For $F_{ij}=L_j-U_i$ the limiting derivative on each side of zero is
\[
 \frac{z_r}{\rho}+\frac{z_c}{\kappa},\qquad
 z_r=-\operatorname{sgn}(v)/2,\quad
 z_c=\sigma(1/2+\mathbf1_{\{\sigma v<0\}}).
\]
It is strictly positive on the left and strictly negative on the right, uniformly bounded away from zero on shrinking intervals. This uses $\rho<\kappa$.

Some shortest path has at least two edges. At its two marks the change of qualification gives $|\Delta u|=O(|\Delta v|)$, as in \hyperref[sec:41]{Section 41}. The positive mark has the larger $v$ by the fifth products. Write $\Delta>0$ for their difference. For three edges, include the middle edge witness, again strictly between the marks with the same comparison to each: one new row and one new column qualify and both signs of 5 are absent.

For each group both signs of its long-minus-short contrast occur among these witnesses. Each contrast has Lipschitz constant $o(1)$ in the local coordinates, since the two segments coalesce with vanishing length difference. Thus at each mark both contrasts are $o(\Delta)$. One label of each group qualifies and the other fails, so all four graph values are within $o(\Delta)$ of the actual $u$. In particular $F_{ij}=o(\Delta)$ at both ends for every cell. The derivative signs force the interval to straddle zero, and the more distant end gives $F_{ij}(0)\ge c\Delta$ for all cells with fixed $c>0$. Four labels qualify, a contradiction.

\paragraph{Smooth contact with $a>b$.}
The active points are now fixed endpoints locally. Put
\[
 P_\sigma=(a,0,-\sigma/2),\quad Q_\sigma=(0,\sigma b,\sigma/2),
 \quad D_0=\sqrt{a^2+b^2+1},\quad N=\sqrt{a^2b^2+(a^2+b^2)/4}.
\]
Then $m=N/D_0$. Use the orthonormal frame consisting of $n_\sigma$ and
\[
 q_\sigma=(P_\sigma-Q_\sigma)/D_0,\qquad
 e_\sigma=(\sigma b/2,-a/2,ab)/N .
\]
The two score derivatives in $u$ are again $\rho=(1-\lambda)D_0$ and $-\kappa=-\lambda D_0$ at the limit. Both derivatives in $v$ vanish. Write
\[
                  \tau=e_\sigma\cdot f=\frac{a}{D_0\sqrt{1-x^2}}>0 .
\]
Thus $|\Delta u|=o(|\Delta v|)$ between opposite marks, by the two opposing changes of qualification. This also holds on comparisons with the middle edge of a three-edge path. The fifth product changes by $R(\tau+o(1))\Delta v$ on these comparisons. In particular the middle witness lies strictly between the marks and
\[
            \Delta=v_+-v_->0,\qquad R\Delta\ge2m/\tau-o(1).
\]

The limiting threshold in these coordinates is $m\sqrt{1+u^2+v^2}$. Implicit differentiation at the limiting witness gives $U_i''\to m/\rho$ and $L_j''\to-m/\kappa$ uniformly on shrinking intervals, since the first derivatives vanish. Thus the chord inequality of \hyperref[sec:41]{Section 41} for $F_{ij}=L_j-U_i$ has coefficient
\[
                   K=\frac{m}{2D_0\lambda(1-\lambda)}.
\]
The change of graph orientation does not affect that inequality. At a mark the gap in a changing group is bounded by its absolute score contrast times $1/\rho+o(1)$ for rows or $1/\kappa+o(1)$ for columns.

\paragraph{Transfer of the two slope comparisons.}
Consider a group changing on both paths, counting a return. Let $T$ be the difference of its lower endpoints, long minus short, and $g\in[0,t]$ the difference of increments in units of $D$. For rows divide by $s=\|T\|+g$; for columns take $s=\|T\|$ since the signed lower endpoints are active in both squares. Zero scale cannot give opposing strict preferences. Pass to limits $T/s\to W$, and for rows $g/s\to G$. Write $e_z=(0,0,1)$.

For rows the normalized active differences are
\[
                 W_+=W,\qquad W_-=W+G e_z.
\]
For columns they are $\sigma W$. The two preferences occur in each square, so in the row case $n_\sigma\cdot W_\sigma=0$, and in the column case $n_\sigma\cdot W=0$. If $s_\sigma$ denotes the limiting contrast secant in $v$ divided by $s$, then
\[
 s_\sigma=e_\sigma\cdot W_\sigma\quad\text{or}\quad
 s_\sigma=\sigma e_\sigma\cdot W
\]
respectively, because the transverse displacement is $o(|\Delta v|)$. For a return use the two consecutive secants. They have the same limit but opposite signs, so $s_\sigma=0$.

For columns $W=\pm f$ and the secants are nonzero with opposite signs. Hence columns cannot return or change in identical directions in the two squares. For rows, adding the two normal equations gives $2x W_x=zG$. Consequently
\[
 s_+-s_-=-GS,\qquad
 S=\frac{b}{N}\left(a-\frac{z}{2x}\right)
   =\frac{b m^2}{\lambda a N}>0 .
\]
If row changes are opposite, or one square returns to its row, $s_+s_-\le0$. Then $G>0$: otherwise $W=\pm f$ and the secants have the same nonzero sign. Thus $s=O(t)$ and each absolute secant before normalization is at most $gS+o(t)$. Two row returns are impossible by the same identity.

\paragraph{Closing the smooth case.}
Use the purely combinatorial partition of \hyperref[sec:40]{Section 40}. Two diagonals require identical column changes. When a three-edge path changes column between marks, the other path must either change column identically or return to a column, except for the paired row returns. All these cases were excluded above. Likewise paired column returns are impossible. The remaining possibility is a three-edge path changing row, with opposite row change or a row return in the other square.

The two marked cells are adjacent. Since their row contrasts have opposite signs, the sum of the endpoint graph gaps is at most $(S/\rho+o(1))t\Delta$. If
\[
                 \liminf tR<\frac{2mK\rho}{S\tau}
                           =\frac{m^2}{\lambda S\tau},
\]
take the subsequence attaining the smaller limit. The chord inequality then gives a direct edge by the crossing criterion of \hyperref[sec:41]{Section 41}, contradicting shortest length three. It follows that
\[
 \limsup\frac{M}{tR}\le\frac{\lambda S\tau}{m}
                    =\frac{b}{D_0^2\sqrt{1-x^2}}<\frac12.
\]
For the strict inequality put $u=b^2$, $v=a^2-b^2>0$ and
$J=(a^2+1/2)^2b^2+v^2/4=D_0^4m^2(1-x^2)$. Direct expansion gives
\[
\begin{aligned}
 4(D_0^2J-4b^2N^2)
 &=u(2u+1)(2u-1)^2+vu(20u^2+4u+1)\\
 &\quad+v^2(16u^2+10u+1)+v^3(4u+1)>0 .
\end{aligned}
\]
This proves \hyperref[th:39]{Theorem 39}.\hfill$\square$

\paragraph{Verification and scope.}
The script \texttt{check\_r19.py} verifies the identities, and \texttt{audit\_r19.py} checks rational examples independently. We have not proved existence for unequal radii. Other vertical limits, a vanishing radius and more general arrangements of the five segments are not covered by this theorem.

\section{Free heights and two nonhorizontal contacts}\label{sec:43}
Use the increments of \hyperref[sec:41]{Section 41}. Suppose the first four centers converge in pairs to $(A,p)$ and $(B,q)$, with $a=\|A\|>0$, $b=\|B\|>0$. Reorient entire groups to have $p,q\ge0$ (negation interchanges the endpoints after reordering). Set $c=A\cdot B$, $\lambda_0=b^2/(a^2+b^2)$ and $H=\lambda_0p+(1-\lambda_0)q$. The fifth center is unrestricted.

\begin{thm}\label{th:40}
For a unique optimum of size twelve along such a sequence, the two signed limiting hull distances agree. Necessarily
\[
 c\le0,\qquad c=0\ \Longleftrightarrow\
         (pq=0\ \text{or}\ H\le1/2),\qquad H\ge1/2 .
\]
If both closest hull points have nonzero vertical component, then
\[
                      \limsup M/(tR)<1/2 .
\]
The strict bound is for fixed limiting centers.
\end{thm}

\paragraph{Distance test.}
With row weight $s$ and column sign $\sigma$ the objective is
\[
 d_\sigma(s)=s^2a^2+(1-s)^2b^2+2\sigma s(1-s)c
                 +(|sp+\sigma(1-s)q|-1/2)_+^2 .
\]
Indeed the vertical interval has half-length $1/2$. The tetrahedron and mark tests of \hyperref[sec:42]{Section 42} apply verbatim, since the sign with nonnegative cross term gives positive distance. Thus
\[
                  M\longrightarrow m,\qquad
                  m^2=\min_{[0,1]}d_+=\min_{[0,1]}d_->0 .
\]
A minimizing endpoint for either sign would minimize both. But the sum of derivatives at zero is $-4b^2-4q(q-1/2)_+<0$, and at one it is $4a^2+4p(p-1/2)_+>0$. All minimizers are interior. As before the limiting unit normals $n_\sigma$ are the closest points divided by $m$.

\paragraph{The sign and the horizontal case.}
Positive $c$ would give $d_+>d_-$ throughout the interior. At $c=0$ the minima agree if $pq=0$ or $H\le1/2$, by symmetry or by testing $\lambda_0$ in both objectives. If $pq>0$ and $H>1/2$, the plus minimizer at $c=0$ must have positive vertical residual, since otherwise stationarity forces $s=\lambda_0$. There the minus objective is strictly smaller. Finally, when the minima agree at zero, negative $c$ strictly lowers the plus minimum and strictly raises the minus minimum, by interiority at equality. This proves the angle criterion.

For example $a=b=p=q=1$, $c=-1/4$ gives common squared distance $5/8$ at $s=1/2$ by convexity and symmetry. This example concerns the distance test alone. If $c<0$, the plus residual at its minimum must be positive: otherwise the horizontal quadratic alone is stationary there and its minimum is strictly below the minus value at any interior minus minimizer.

Suppose $H<1/2$. Then $c=0$ and both closest points are horizontal. In the horizontal frame of \hyperref[sec:42]{Section 42} put $D_0=\sqrt{a^2+b^2}$, $\rho=(1-\lambda_0)D_0$, $\kappa=\lambda_0 D_0$. Both normals are independent and opposite marks force the fifth center to escape vertically up to sign. Internal faces qualify by a displacement toward the group followed by a smaller vertical displacement of either sign, as in \hyperref[sec:42]{Section 42}.

With $v$ the product with the current axis, the one-sided limiting derivatives of $L_j-U_i$ are
\[
 \frac{\lambda_0 p+\sigma(1-\lambda_0)q-\operatorname{sgn}(v)/2}
 {D_0\lambda_0(1-\lambda_0)} .
\]
They are strictly positive on the left and negative on the right for both signs. The horizontal argument of \hyperref[sec:42]{Section 42} now gives the same contradiction: a path of length at least two gives all four surpluses $o(\Delta)$ at both marks, hence strictly positive at zero. This proves $H\ge1/2$.

\paragraph{A common active endpoint.}
Now both normals have nonzero vertical component. Write $k$ for the original upward unit vector. Then $n_+\cdot k>0$ and, by exchanging groups if necessary, $n_-\cdot k<0$ (exchange negates the minus normal). Thus the active endpoints are
\[
 P_+=(A,p-1/2),\quad P_-=P_++k,\quad \sigma Q=\sigma(B,q-1/2).
\]
In particular $n_\sigma\cdot P_\sigma=n_\sigma\cdot(\sigma Q)=m$ by interiority. The normals cannot coincide by their products with $Q$, nor be opposite since that would give $n_+\cdot k=-2m$. Opposite fifth marks approaching each normal force $R\to\infty$ and the limiting fifth direction perpendicular to both, passing to a subsequence.

Use orthonormal coordinates with $n_\sigma=(x,\sigma y,0)$, $x,y>0$, $x^2+y^2=1$, and third vector $f$ the limiting fifth direction. Write
\[
 Q=(0,m/y,w),\quad \kappa=\sqrt{(mx/y)^2+w^2},\quad
 \tau=mx/(y\kappa),\quad \eta=w/\kappa .
\]
An orthonormal tangent frame is
\[
 T_\sigma=(y\tau,-\sigma x\tau,-\sigma\eta),\qquad
 E_\sigma=(\sigma y\eta,-x\eta,\tau).
\]
Then $\sigma Q=mn_\sigma-\kappa T_\sigma$ and by interior projection
$P_\sigma=mn_\sigma+\rho_\sigma T_\sigma$, $\rho_\sigma>0$.
Neither endpoint can be the closest point. Taking products with $k=P_--P_+$ gives
\[
 \sigma n_\sigma\cdot k=2xy\tau\rho_{-\sigma}-2my^2>0 .
\]
Consequently, for either sign,
\[
 \rho_\sigma>my/(x\tau),\qquad
 \lambda_\sigma=\kappa/(\kappa+\rho_\sigma)<x^2 .
\]

\paragraph{Local comparisons.}
Use functionals $n_\sigma+uT_\sigma+vE_\sigma$. Row and column derivatives in $u$ tend to $\rho_\sigma,-\kappa$ and both $v$ derivatives vanish at the limit. Since $E_\sigma\cdot f=\tau>0$, either internal pair can qualify with either fifth sign by first prescribing a suitable small $u$ and taking $v$ a fixed multiple of $u$ to control the fifth sign. The linear gain dominates the quadratic normalization cost. This gives the internal faces needed for path closure.

As in the smooth case of \hyperref[sec:42]{Section 42}, on paths of length at least two the comparisons of marks and any middle witness have $|\Delta u|=o(|\Delta v|)$. Thus in increasing $v$ the negative mark comes first, then any middle witness, then the positive mark, with total separation
\[
                 R\Delta\ge 2m/\tau-o(1).
\]
With $U_i,L_j$ the row and column threshold graphs, implicit differentiation gives $U_i''\to m/\rho_\sigma$, $L_j''\to-m/\kappa$. The chord coefficient for $L_j-U_i$ is therefore
\[
                 K_\sigma=m/(2\lambda_\sigma\rho_\sigma).
\]

For a group changing in both squares, count a return as two changes. Let $B_0$ be the long-minus-short lower endpoint difference and $g\in[0,t]$ the increment gap. Divide by $h=\|B_0\|+g$ for rows and $h=\|B_0\|$ for columns, taking $B_0/h\to W$ and, for rows, $g/h\to G$. A zero divisor precludes strict changes. The limiting normalized active differences for columns are $\sigma W$ and for rows are
\[
                   W_+=W,\qquad W_-=W+Gk .
\]
Both preferences occur in each square, so each difference is perpendicular to its normal. The normalized contrast secants in $v$ tend to the products of these differences with $E_\sigma$. On a return the two consecutive secants have opposite signs, forcing this limit to vanish.

\paragraph{Transfer and the exceptional planar case.}
For columns $W=\pm f$, so the secants have nonzero opposite limits. For rows put $J=(m/x,0,0)$. Since $n_\sigma\cdot J=m$ and $P_--P_+=k$, the vector $W_\sigma-G(P_\sigma-J)$ is independent of sign and perpendicular to both normals. Hence for some $d$ the limiting secants are
\[
 s_\sigma=E_\sigma\cdot W_\sigma=d\tau-\sigma Gmy\eta/x .
\]
Opposite row changes or a return imply $s_+s_-\le0$, so $G>0$ (otherwise $W=\pm f$). Thus $h=O(t)$ and the absolute unnormalized secants are bounded by
\[
              gS+o(t),\qquad S=2my|\eta|/x .
\]

Two row returns would force $\eta=d=0$. In this case $\tau=1$ and
\[
              T_\sigma\cdot W_\sigma
                =G(\rho_\sigma-my/x)>0 .
\]
Thus for large indices the actual row contrast, long minus short, is affine with strictly positive $u$ coefficient in each square. Evaluate it at $u=U_{\rm short}(v)$. This gives a strictly convex function of $v$, since $U_{\rm short}''>0$. Its sign at each comparison witness agrees with the preference there: both scores increase in $u$, so qualification of just one fixes the strict order of their roots. A return to the short label would require signs $-,+,-$ in increasing $v$, impossible by convexity. The paired returns in the closure list of \hyperref[sec:40]{Section 40} require returns to different labels, excluding this final case.

\paragraph{Remaining paths.}
By the partition used in \hyperref[sec:42]{Section 42}, equal column changes and column returns being excluded, only a three-edge path changing row with opposite row change or a row return in the other square remains. The estimates on secants thus apply to its two marks.

\paragraph{The coefficient.}
Fix this path and sign along a subsequence. The two cells share their column. Opposite preferences bound the sum of the two row graph gaps by
\[
                (S/\rho_\sigma+o(1))t\Delta .
\]
If $M/(tR)$ has a subsequential limit strictly above
$\lambda_\sigma S\tau/m$ (including infinity), the separation estimate yields
\[
 \liminf\frac{K_\sigma\Delta}{t}
 \ \ge\ \frac{2K_\sigma}{\tau}\liminf\frac{M}{tR}
 \ >\ \frac{S}{\rho_\sigma}
\]
on that subsequence. The graph gaps then sum to at most
$(K_\sigma-\epsilon)\Delta^2$ for some fixed $\epsilon>0$. The crossing criterion of \hyperref[sec:41]{Section 41} produces a direct edge, contrary to shortest length three. This argument includes $S=0$ without division by $S$.

Taking the larger of the two possible bounds gives
\[
 \limsup\frac{M}{tR}
 \le 2\max_\sigma\lambda_\sigma\,\frac yx\,|\eta|\tau
 \le\frac12 .
\]
Indeed if $\eta=0$ the bound is zero. Otherwise $\max\lambda_\sigma<x^2$ gives a strict bound below $2xy|\eta|\tau\le1/2$ by the two unit-circle identities. Reflection of $f$ leaves the estimate unchanged. This proves \hyperref[th:40]{Theorem 40}.\hfill$\square$

\paragraph{Scope and checks.}
The angle test is necessary and does not construct a family for a prescribed angle. At $H=1/2$ the plus contact is horizontal. For $H>1/2$ the minus contact can still be horizontal, as in the distance example above. These cases need separate boundary estimates beyond the special heights already treated. \hyperref[sec:41]{Section 41} still supplies the unrestricted lower bound.

The scripts \texttt{check\_r20.py} and \texttt{audit\_r20.py} check the frame algebra and rational instances of the distance comparison. The path partition is replayed separately. These checks do not certify the limiting arguments.

\section{Two horizontal contacts and the short path}\label{sec:44}
Keep the hypotheses of \hyperref[sec:43]{Section 43} and suppose both closest points are horizontal. Then $c=0$ by the plus residual argument there, and $H=1/2$ by stationarity and \hyperref[th:40]{Theorem 40}. Write
\[
 D_0=\sqrt{a^2+b^2},\quad x=b/D_0,\quad y=a/D_0,\quad
 \lambda=x^2,\quad m=xyD_0,\quad
 \rho=(1-\lambda)D_0,\quad\kappa=\lambda D_0 .
\]
Here $p,q$ are center heights, so $\lambda p+(1-\lambda)q=1/2$.

\begin{thm}\label{th:41}
If $pq=0$, then $\limsup M/(tR)\le1/2$. Equality requires $a=b=1/\sqrt2$, and is attained for these radii and center heights $0,1$ up to exchange.

If $pq>0$, the shortest paths have lengths three in the plus square and one in the minus square. Along a subsequence with fixed paths call the group changing between the plus marks the row group, exchanging the group parameters above if necessary. Put
\[
 d=(1/2-p)/\rho=(q-1/2)/\kappa,\qquad
 B=\frac{\lambda}{m(1+d^2)} .
\]
Then on that subsequence
\[
 \limsup\frac{M}{tR}\le
 \min\left\{B,\sqrt{\frac{\lambda(1-\lambda)}{2p(1+d^2)}}\right\}.
\]
\end{thm}

\paragraph{Coordinates.}
Rotate the horizontal groups to $(a,0),(0,b)$. Use unit normals $n_\sigma=(x,\sigma y,0)$ and tangents $T_\sigma=(y,-\sigma x,0)$. The functional is $n_\sigma+uT_\sigma$ with its vertical coordinate adjusted to give product $v$ with $D$. The adjustment is affine and tends in first derivatives and value to the addition of $v e_z$. As in \hyperref[sec:42]{Section 42}, the fifth center escapes vertically, upwards after reflection, and the internal faces qualify.

\paragraph{One-sided derivatives.}
At fixed $v$, the limiting score derivatives in $u$ are $\rho,-\kappa$. Use the graphs $u\ge U_i(v)$ and $u\le L_j(v)$, respectively. For $F_{ij}=L_j-U_i$, the limiting one-sided derivative is
\[
 \frac{\lambda p+\sigma(1-\lambda)q-\operatorname{sgn}(v)/2}
 {D_0\lambda(1-\lambda)} .
\]
The comparisons of \hyperref[sec:41]{Section 41} give $|\delta u|=O(|\delta v|)$ between marks and on each consecutive interval including a middle witness. Indeed a changing label in each direction of preference bounds the displacement by the score derivatives. Hence the negative mark precedes the positive one, the middle witness when present is interior, and the total span satisfies $R\Delta\ge2m-o(1)$ in each square.

For paths of length at least two, every $F_{ij}$ is $o(\Delta)$ at both marks. Both preferences in each group occur among the witnesses and contrasts have Lipschitz constants $o(1)$, so all four roots are within $o(\Delta)$ of the actual $u$ at each mark. Thus a strictly peaked square cannot have such a path, by \hyperref[sec:42]{Section 42}. This applies to the minus square when $pq>0$, forcing the stated lengths by closure.

For a boundary square, meaning absolute weighted signed height $1/2$, the side where the displayed derivative vanishes is called preferred. The other side occupies $o(\Delta)$ of any mark interval of a path of length at least two, by integration. In the plus square the preferred side is positive. There $U_i',L_j'\to d$, and the limiting second derivative of the threshold along either graph, with the tangent held fixed, is $m(1+d^2)$. Thus the chord coefficient for the surplus is
\[
                    K=\frac{m(1+d^2)}{2\lambda\rho}.
\]
On the other side all second derivatives remain bounded. At zero the derivative of $F_{ij}$ jumps down, as the row graph is a maximum and the column graph a minimum.

\paragraph{Uniform chord estimate.}
The coefficient $K-o(1)$ applies over the entire interval, even near its ends. Indeed after scaling the interval to $[0,1]$ the kernel for the excess above the chord at $s$ is
\[
       G(s,z)=\min(s,z)(1-\max(s,z)).
\]
Integrating against the negative second derivative gives the excess, by two integrations on the smooth pieces with the derivative jump included as an atom. The kernel integrates to $s(1-s)/2$ and is bounded by $s(1-s)$. The exceptional part of relative length $o(1)$ therefore costs only $o(s(1-s)\Delta^2)$. The jump helps. This proves the required estimate uniformly.

\paragraph{Contrast transfer.}
For a group changing on both paths, including returns, write its lower endpoint difference long minus short as $(X,Y,V)$ and its increment gap as $g\in[0,t]$. Set $A_0=X-d_xV$, $B_0=Y-d_yV$. With $\epsilon=1$ for rows and $\epsilon=\sigma$ for columns, its contrast is
\[
 \epsilon[(x+yu)A_0+\sigma(y-xu)B_0+Vv]
                       +g\min(\epsilon v,0).
\]
Opposing preferences in each square imply $|A_0|+|B_0|=o(|V|+t)$ by inversion of the two independent limiting normals. The consecutive contrast secants divided by $\epsilon$ are therefore
\[
                    V+gf+o(|V|+t),
\]
where $f$ is the fraction with $\epsilon v<0$. For opposite row changes, identical column changes or a return, two such oriented secants have opposite signs. Thus $-g-o(t)\le V\le o(t)$ and each absolute secant is at most $t+o(t)$.

Paired returns to different labels are excluded by the affine branch argument of \hyperref[sec:41]{Section 41}. Explicitly, let $N$ be the norm of $(A_0,B_0)$. In the long return the branch negative in the middle is positive at both ends, so its vertical coefficient is $O(N)$ by the consecutive comparisons and $N>0$.

In the short return this branch is positive in the middle. If it stays positive at both ends the other branch has signs $-,+,-$ and coefficient $O(N)$. Otherwise the first branch changes sign or reaches zero. Thus in both squares a branch of slope $O(N)$ has a zero between witnesses. This forces $(x,\sigma y)\cdot(A_0,B_0)=o(N)$ for both signs, a contradiction.

\paragraph{Selecting the change.}
For a three-edge path use the group changing between marks as rows. When both paths have three edges and change different groups we may select either, since the other path returns in the chosen group. When they change the same group the closure list of \hyperref[sec:40]{Section 40} gives a direction conflict or paired returns. With a shorter second path the change conflicts. These statements use positive-to-negative mark order in each square. Exchanging groups reverses this order in the minus square, converting identical column changes to opposite row changes.

Take the selected square as plus. For $pq=0$ this is possible by negating the zero-height group if necessary, keeping the weighted plus height positive. Negating rows reverses both mark orders, preserving the conflict. For $pq>0$ the selected square is already plus. We can therefore apply the row estimate above. If the absolute row secant is at most $(h+o(1))t$, the two endpoint row gaps sum to at most $(h/\rho+o(1))t\Delta$. The crossing criterion of \hyperref[sec:41]{Section 41} and the chord estimate imply for a subsequential limit $L$ of $M/(tR)$
\[
                  L\le Bh .
\]
Indeed $L>Bh$ would give $\liminf K\Delta/t\ge2KL>h/\rho$, yielding a direct edge. In particular $h=1$ works.

If $p=0$, then
\[
              B=\frac{xy\rho}{\rho^2+1/4}\le\frac12 ,
\]
with equality only for $x=y$ and $\rho=1/2$. For $pq=0$ and two three-edge paths changing different groups, choose the zero-height group as rows. If $q=0$ and the second path is a diagonal or also changes row on three edges, both preferred sides are positive. Both row fractions tend to zero, so the conflict forces $V=o(t)$ and $L=0$.

\paragraph{Two diagonals.}
Here $pq=0$. Choose $p=0$, so the preferred sides are $\sigma v>0$. The diagonal closure has opposite row changes and identical column changes. Column fractions are $o(1)$ in both squares and hence the column coefficient $V=o(t)$. Both column gaps are $o(t\Delta)$ in the plus square. If $L>B$, these are $o(\Delta^2)$, while the row gaps satisfy the strict crossing estimate with $h=1$. The four-cell criterion of \hyperref[sec:41]{Section 41} yields four qualifying labels. Thus again $L\le B$.

\paragraph{A three-edge path and a single edge.}
It remains to consider $p>0$ with these lengths. Write $\Delta_-$ for the minus span and $w$ for the limiting fraction of that span below zero, passing to a subsequence. The plus row fraction tends to zero. The opposite row secants imply $-gw-o(t)\le V\le o(t)$, so
\[
                           L\le Bw .
\]
Suppose $w,L>0$. The column at the two minus marks is precisely the column absent at the two plus marks, by the twelve-face closure (the two internal column faces are needed). Call this column $j$ and the other $i$. The middle edge of the plus path uses $j$.

At the left minus mark both rows have surplus with $j$ at least $-O(t\Delta_-)$ since the row preferences reverse. Move to the right end of the negative portion of the interval. There both surpluses with $j$ are at least
\[
            \left(\frac{2\lambda p\, w}{D_0\lambda(1-\lambda)}
                       +o(1)\right)\Delta_-
\]
by the minus left derivative. At $u=\max U_{\rm row}$ both rows qualify and $j$ qualifies with score at least $\kappa+o(1)$ times this lower bound. Column $i$ must fail by four-label exclusion. Thus the signed column score difference $j-i$ there is at least
\[
                         (2\lambda p\,w/(1-\lambda)+o(1))\Delta_- .
\]

\paragraph{Transferring the gain across the two squares.}
For the lower endpoint difference $j-i$ use the adjusted horizontal vector $P=(A_0,B_0)$ as above and vertical coefficient $V_c$. Let $b_0=T_+\cdot(P,0)$ and $a_0=n_+\cdot(P,0)$. In the plus square the contrast is exactly
\[
           a_0+b_0u+V_cv+\delta\min(v,0),\qquad |\delta|\le t ,
\]
where $\delta$ is the signed increment difference. Its signs are $-,+,-$ at the consecutive witnesses. Thus $|V_c|=O(|b_0|+t)$ and $a_0=o(|b_0|+t)$. At the minus test point the signed difference consequently equals
\[
                   -2xy b_0+o(|b_0|+t)
\]
since $n_-\cdot T_+=2xy$.

We claim $-b_0\le(\kappa+o(1))t$. Only $b_0<0$ needs proof. Evaluate the plus contrast at $u=L_i(v)$. Its signs are still $-,+,-$ by strict root order. On each side it is convex because $L_i$ is concave. At zero its derivative jump is
\[
                 (-b_0)(1/\kappa+o(1))-\delta ,
\]
using the unit limiting increment. A nonnegative jump would give convexity throughout, impossible. This proves the claim. The positive minus gain also rules out $b_0/t\to+\infty$, so the error above is $o(t)$.

Combining the gain with $\liminf\Delta_-/t\ge2L$ gives
\[
 2\lambda p\,wL\le xy\kappa(1-\lambda),\qquad
 L^2\le\frac{\lambda(1-\lambda)}{2p(1+d^2)} .
\]
For $q=0$ this is at most $\lambda^2(1-\lambda)\le4/27<1/4$. Together with \hyperref[sec:41]{Section 41} for attainment this proves \hyperref[th:41]{Theorem 41}.\hfill$\square$

\section{A common crossing for the two horizontal contacts}\label{sec:45}
Use the notation and hypotheses of \hyperref[sec:44]{Section 44}. For $pq>0$ keep a subsequence with fixed paths and use the changing group of the three-edge path as rows. In particular $p$ refers to this group. We combine the jump in the column contrast and the curvature of a row surplus at the same argument.

\begin{thm}\label{th:42}
For $pq>0$, write $w=1-2\lambda p=2(1-\lambda)q$. Then
\[
 \limsup\frac{M}{tR}
 \ \le\ \frac{xy\rho w}{\rho^2+(1/2-p)^2+2pw^2}
 \ \le\ \frac{xy}{1+2p}<\frac12 .
\]
Consequently, for two horizontal contacts the upper bound is $1/2$. Attainment requires center heights $0,1$ up to exchange and $a=b=1/\sqrt2$, and \hyperref[sec:41]{Section 41} realizes it.
\end{thm}

\paragraph{The short interval.}
Take a subsequence realizing a positive limit $L$ of $M/(tR)$, finite by \hyperref[sec:44]{Section 44}. Retain the columns $i,j$ of that section: $i$ occurs at both plus marks, $j$ at both minus marks and on the middle plus edge. In the minus square the two row roots at either mark differ by $O(t\Delta_-)$ by the secant comparison of \hyperref[sec:44]{Section 44}. We claim both surpluses with $j$ are $o(\Delta_-)$ at both marks.

Indeed they are bounded below by $-O(t\Delta_-)$. If either exceeds a fixed positive multiple of $\Delta_-$, both rows and $j$ can be made strict at that same $v$ by changing $u$ by $O(\Delta_-)$, with slack of order $\Delta_-$. Choose the midpoint between the higher row root and the column root if the available interval is small, or move only the required distance into the interval from the original witness. This works since the original witness lies between the row roots and the score derivatives in $u$ are bounded away from zero.

The loss in the marked fifth score from this change is $o(R\Delta_-)$ since the fifth center escapes vertically. A further displacement of $v$ outwards (toward the sign of the mark) by a sufficiently small fixed multiple of $\Delta_-$ preserves the three strict scores and recovers the fifth score, whose derivative in that direction is $R(1+o(1))$ on either piece. This contradicts four-label exclusion. Integrating the minus derivative now gives, for the limiting fraction $w$ below zero,
\[
      2\lambda p\,w-2(1-\lambda)q(1-w)=0 .
\]
Thus $w$ has the asserted value and lies strictly between zero and one.

\paragraph{The coefficient of the column contrast.}
In the plus square set
\[
 h(v)=a_0+b_0L_i(v)+V_cv+\delta\min(v,0).
\]
This is the score difference $j-i$ evaluated at the threshold of $i$. \hyperref[sec:44]{Section 44} gives, after extraction,
\[
 \frac{-b_0}{\kappa t}\longrightarrow\beta,\qquad
 1\ge\beta\ge \frac{2\lambda p\,wL}{xy\kappa(1-\lambda)}
                =\frac{2p\,wL}{m(1-\lambda)}>0 .
\]
In fact the signed minus gain is at least
$(2\lambda p\,w/(1-\lambda)+o(1))\Delta_-$ and equals
$-2xy b_0+o(t)$, with $\liminf\Delta_-/t\ge2L$.
Hence $h$ is convex on either side of zero for large indices. Its signs at the left mark, middle witness and right mark are $-,+,-$. The plus marks must therefore straddle zero. Write them as $-\ell,z$ with $\ell,z>0$. \hyperref[sec:44]{Section 44} gives
\[
             \ell=o(z),\qquad \liminf z/t\ge2L .
\]

\paragraph{Locating a crossing.}
Call the marked rows $A$ on the left and $B_1$ on the right. We need a point $r$ strictly between the marks with
\[
                   L_i(r)<U_A(r)=U_{B_1}(r)\le L_j(r).
\]
Work on a common shrinking interval containing all path witnesses and zero. All cross witnesses converge to the same plus normal. For each row $X$ and column $k$ the feasible set $I_{Xk}=\{v:U_X(v)\le L_k(v)\}$ is an interval by convexity of the row graph and concavity of the column graph.

The intervals $I_{Ai},I_{B_1i}$ are disjoint, since intersection gives a direct edge with $i$. The first lies to the left by the marks. Let $v_a,v_b$ witness the mixed-column edges with rows $A,B_1$ respectively. Thus $v_a\in I_{Ai}\cap I_{Aj}$ and $v_b\in I_{B_1i}\cap I_{B_1j}$. The middle witness belongs to both intervals with $j$. Consequently $[v_a,v_b]$ is covered by their union.

At $v_a$ the lower row root is strictly $U_A$, since $i$ is feasible with $A$ alone. At $v_b$ it is strictly $U_{B_1}$. Any equality between these points is therefore feasible with $j$ and cannot be feasible with $i$. It lies in the gap between the two intervals with $i$, hence strictly between the marks. This proves the assertion.

Put $F=L_i-U_A$. It is nonnegative at $-\ell$ and strictly increasing up to zero, with derivative $1/(\lambda\rho)+o(1)$ on the negative piece. Since $F(r)<0$, we have
\[
                 0<r<z,\quad h(r)>0,\qquad
                 F(0)\ge(1/(\lambda\rho)+o(1))\ell .
\]

\paragraph{The two curvature costs.}
Put $C_0=m(1+d^2)/2$, so the surplus chord coefficient on $[0,z]$ is $K=C_0/(\lambda\rho)$. At $z$ the row gap is at most
\[
                       (w+o(1))t(z-r)/\rho .
\]
Indeed the row contrast vanishes at the common root at $r$. Along $U_{B_1}$ on the positive side its derivative has absolute value at most $(w+o(1))t$ by the bound on $V$ in \hyperref[sec:44]{Section 44}, the $o(t)$ horizontal difference and the bounded graph derivative. Convert the score to a root gap by the mean value theorem. Since $B_1$ qualifies with $i$ at $z$, the negative of this gap is a lower bound on $F(z)$.

Use the chord of $F$ from zero to $z$ at $r$. The strict inequality $F(r)<0$ gives
\[
 0>\frac{z-r}{z}F(0)-\frac rz(w+o(1))t(z-r)/\rho
                       +(K-o(1))r(z-r).
\]
In particular $z=O(t)$ and
\[
               \frac{\ell}{r}\le\lambda wt-C_0z+o(t).
\]
The common factor $z-r$ was cancelled before estimating errors.

On the positive side $h''=(2\beta C_0+o(1))t$, since $L_i''\to-2C_0/\kappa$. Its chord with $h(z)<0<h(r)$ yields
\[
                    h(0)\ge(\beta C_0+o(1))t r z .
\]
Convexity on $[0,z]$ gives $h'(0+)<0$. The derivative drops at zero by $\delta+b_0(1/\kappa+o(1))\le(1-\beta+o(1))t$. Convexity on $[-\ell,0]$ and $h(-\ell)<0$ thus give
\[
                    h(0)\le (1-\beta+o(1))t\ell .
\]

\paragraph{Elimination.}
Dividing the two bounds for $h(0)$ by $tr$ and inserting the estimate on $\ell/r$ gives
\[
 \beta C_0z\le (1-\beta)(\lambda wt-C_0z)+o(t).
\]
No lower bound on $r/z$ or $1-r/z$ was used. Thus
\[
  2C_0 L\le(1-\beta)\lambda w,\qquad
  L\le Bw(1-\beta).
\]
Inserting the lower bound on $\beta$ gives
\[
 \frac1L\ge \frac{1}{Bw}+\frac{2pw}{m(1-\lambda)}
     =\frac{\rho^2+(1/2-p)^2+2pw^2}{xy\rho w}.
\]
The denominator of the resulting upper bound for $L$ satisfies
\[
 \rho^2+(1/2-p)^2+2pw^2-(1+2p)\rho w
       =(\rho-(1/2+p)w)^2+(1/2-p)^2(1-w^2)\ge0 .
\]
This proves the strict estimate. The $pq=0$ case and sharpness follow from \hyperref[sec:44]{Section 44}. There are finitely many choices of the changing group, so the strict conclusion for $pq>0$ also holds before path extraction.\hfill$\square$

\paragraph{Example and scope.}
With $a=b=1/\sqrt2$, $p=1/4$, $q=3/4$ and the first group changing, $w=3/4$. The two bounds of \hyperref[sec:44]{Section 44} were $4/5$ and $\sqrt{2/5}$. The combined bound is $6/19$. This is an upper estimate, with no existence assertion for these data.

Sections 43--45 leave only the case of exactly one horizontal contact within the two-group hypotheses with positive radii. They do not cover arbitrary limiting configurations. The scripts \texttt{check\_r22.py} and \texttt{audit\_r22.py} check the algebra and finite interval tests separately from the asymptotic proof.

\section{One horizontal contact}\label{sec:46}
We finish the upper bound under the two-group hypotheses of \hyperref[sec:43]{Section 43}. Use $k$ for the upward unit vector and keep the nonnegative center heights of that section.

\begin{thm}\label{th:43}
Suppose exactly one of the two closest points is horizontal. Then
\[
                         \limsup M/(tR)\le 1/2 .
\]
The limit is zero if $A+B=0$. Otherwise let $\mu$ minimize
$\|sA-(1-s)B\|^2$ on $[0,1]$. The limit is also zero if
$|\mu p-(1-\mu)q|<1/2$.
\end{thm}

\paragraph{Geometry.}
By \hyperref[sec:43]{Section 43} and the stationary horizontal quadratic, a horizontal plus contact would force $c=0$, $H=1/2$ and two horizontal contacts. Thus $n_+\cdot k>0$ and $n_-\cdot k=0$. Write
\[
 P=(A,p-1/2),\quad Q=(B,q-1/2),\qquad
 T_+=(P-Q)/\|P-Q\|.
\]
The lower endpoints are active in the plus square. Interiority gives
\[
 n_-\cdot P=m,\quad n_-\cdot Q=-m,\qquad
 n_-\cdot T_+=2m/\|P-Q\|>0.
\]
In particular the normals are independent. The limiting fifth direction $f$ is perpendicular to both, with $R\to\infty$ as before. In the plus tangent plane the unit vector $E_+$ perpendicular to $T_+$ can be oriented with $E_+\cdot f>0$, by the last strict inequality. Thus both signs of the fifth label can be prescribed with either internal pair in the plus chart alone, by \hyperref[sec:43]{Section 43}. All path closures apply.

Pass to fixed paths and a subsequential limit $L>0$ of $M/(tR)$, if one exists. Then $1/R$ is bounded below by a positive multiple of $t$. We use the smooth plus chart of \hyperref[sec:43]{Section 43} throughout.

\paragraph{Distinct horizontal locations in the minus square.}
First take $D_h=\|A+B\|>0$. The minimizing weight is interior and equals $\mu$ by stationarity. Let $H_-=\mu p-(1-\mu)q$, so $|H_-|\le1/2$. Use the horizontal unit tangent $T_h=(A+B,0)/D_h$ and functionals $n_-+uT_h$ with vertical coordinate adjusted to have product $v$ with the current axis $D$. The row and column derivatives in $u$ tend to $(1-\mu)D_h,-\mu D_h$. As in \hyperref[sec:44]{Section 44} the surplus derivative on either side tends to
\[
                (H_--\operatorname{sgn}(v)/2)/(D_h\mu(1-\mu)).
\]
We do not assume that the fifth score orders the marks in $v$.

Between the marks, and from either to the middle edge witness for length three, $|\delta u|=O(|\delta v|)$ by opposing changes of qualification. The absolute mark separation in $v$ is therefore at least a fixed multiple of $1/R$ by the fifth scores. For length at least two take the span of all these witnesses, including the middle when present. Both preferences occur in each group. Thus at the two marks all root gaps are little-oh of the span by the vanishing contrast Lipschitz constants. At the middle the returning group has one label qualifying and one failing. Both its scores are therefore little-oh of the span. In the other group both labels qualify and their scores differ by little-oh of the span. If either has slack comparable to the span, so does the other. Moving $u$ toward qualification of the returning group by a sufficiently small fixed fraction of the span would then give all four labels. Thus every score at the middle is little-oh of the span, and so is each root distance from the witness by the derivative bounds.

Thus at the two extremes of the span all surpluses are little-oh of its length. When $|H_-|<1/2$ the strict peak argument of \hyperref[sec:42]{Section 42} is impossible for such a path. When $|H_-|=1/2$ the fraction on the nonpreferred side is $o(1)$ by integration. In particular this last estimate holds on the mark interval itself by using the two marks once their span is comparable to the full span.

\paragraph{Comparability and curvature at the boundary.}
For $|H_-|=1/2$ exchange groups to make $H_-=-1/2$. The preferred side is $v<0$. Set $P_+=P$, $P_-=P+k$. The signed active endpoints on the preferred side are $P_-,-Q$. All frame formulas of \hyperref[sec:43]{Section 43} apply, now with
\[
 \rho_+=my/(x\tau),\quad \rho_->my/(x\tau),\qquad
             \lambda_+=x^2,\quad\lambda_-<x^2 .
\]
Here $x,y$ are the half-sum and half-difference coordinates of the two normals as in \hyperref[sec:43]{Section 43}, not the radii ratios of \hyperref[sec:44]{Section 44}.

The preferred tangent line of simultaneous zero first variations is spanned by $E_-$. It has nonzero vertical component since $P_-+Q$ has nonzero horizontal component perpendicular to $n_-$. Rescale $v$ by writing $s=v/(E_-\cdot k)$. Along the limiting common graph tangent the derivative of the functional in $s$ is exactly $E_-$. Indeed it is tangent to the sphere, perpendicular to $P_-+Q$, and has vertical component $E_-\cdot k$.

Over the full witness span the functionals therefore differ by $E_-\delta s$ up to little-oh of that span: all witnesses are within that error of the graphs, whose derivatives converge on the preferred side and stay bounded elsewhere. Fifth scores divided by $R$ have corresponding increments $\tau\delta s$ up to the same error. The middle witness, if present, has neither fifth sign and lies between the two marks in normalized fifth scores up to $O(1/R)$, since the fifth increment is bounded. As the mark separation dominates $1/R$, the full span is comparable to the mark separation. Hence for $\Delta=s_{\rm positive}-s_{\rm negative}$,
\[
                    \Delta>0,\qquad R\Delta\ge2m/\tau-o(1).
\]
This reasoning needs no ordering of the two shorter subintervals.

\paragraph{Graph units.}
For the minus chart change the transverse coordinate from $u$ to $U$ by multiplying by $T_h\cdot T_-=D_h/\|P_-+Q\|>0$ and subtracting an affine function of $s$ so the limiting preferred common slope is zero. The limiting transverse score derivatives are then $\rho_-,-\kappa$. On the preferred side the threshold second derivative along the common tangent is $m$ since the tangent is the unit vector $E_-$. The graph second derivatives tend to $m/\rho_-,-m/\kappa$. On the other side they stay bounded and the surplus derivative jumps down. By the kernel argument of \hyperref[sec:44]{Section 44} the chord coefficient is
\[
               K_- -o(1),\qquad K_-=\frac{m}{2\lambda_-\rho_-}.
\]
The plus chart has the analogous coefficient $K_+$ and separation as in \hyperref[sec:43]{Section 43}. In either chart an endpoint contrast with absolute secant $o(t)$ gives gaps summing to $o(\Delta^2)$ when preferences differ, since $\Delta$ dominates $t$.

\paragraph{A restriction from a smooth return.}
Suppose the plus path returns to a label $i$ and uses $j$ of the same group at its middle edge. Let $\epsilon=1$ for rows and $-1$ for columns, the sign of the group in the minus square. Write $B_0$ for the difference of lower endpoints $j-i$, and $\delta$ for the signed increment difference. In the smooth chart the contrast is affine with coefficients along $n_+,T_+,E_+$ denoted by $a,b,e$. At the root of $i$ its signs are $-,+,-$ by root order. The row root is strictly convex and the column root strictly concave. Hence $\epsilon b<0$. Comparing consecutive witnesses as in \hyperref[sec:43]{Section 43} yields $e=o(|b|)$ and $a=o(|b|)$: the transverse displacements are little-oh of the corresponding longitudinal displacements and the two contrast secants have opposite signs. In particular $B_0=bT_++o(|b|)$.

Thus throughout the shrinking minus chart the signed contrast is
\[
       -(n_-\cdot T_++o(1))|b|+\delta\min(\epsilon v,0).
                                                        \tag{46a}
\]
The first term is the signed lower endpoint product and has derivatives $O(|b|)$. Here and below $v$ denotes the product with $D$. Preference for $j$ requires $\delta<0$, $\epsilon v<0$ and $|b|=o(|\delta|)$.

\paragraph{Paired returns.}
The paired returns of \hyperref[sec:40]{Section 40} require preference for $j$ at both minus marks and for $i$ on the middle edge. By the interval argument of \hyperref[sec:45]{Section 45} there is a point strictly between the marks in the graph parameter where $i$ is preferred: the two changing roots agree there and only $i$ can qualify with them. The argument uses only convex feasible intervals and also works with the roles of rows and columns exchanged. For $D_h>0$ both marks lie on $\epsilon v<0$. On that entire interval (46a) evaluated at the root of $j$ is strictly monotone, since its derivative is $\epsilon\delta+O(|b|)$ and the graph has bounded slopes. This excludes the required signs.

\paragraph{A one-edge minus path.}
In this case the plus path has length three and the minus marks both use $j$ by closure. Thus (46a) is positive but $o(t)$ at both marks. The other group changes in the minus square, so its root gap at the marks is little-oh of their separation, by the vanishing contrast Lipschitz constant and reversal. The returning group's gap is also little-oh of the separation by (46a). All four surpluses at both marks are therefore little-oh of the separation. The strict peak case is impossible, completing the assertion for $|H_-|<1/2$.

At the boundary the mark interval must be on the preferred side since it lies entirely on $\epsilon v<0$ and the other side has vanishing relative length. The same tangent, separation and ordering conclusions now hold for these two marks. Thus all boundary path lengths are covered.

\paragraph{Endpoint changes at the boundary.}
For a group changing between marks in both squares, divide its long-minus-short lower difference and increment gap $g$ by $h=\|\text{lower difference}\|+t$. Write $W,G$ for the limits. Opposite preferences force $W$ perpendicular to both normals because $n_-\cdot k=0$ and the plus endpoints are lower. Thus $W=df$ for some scalar $d$. In the minus chart the nonpreferred fraction is $o(1)$, so the limiting endpoint secants divided by $h$ are
\[
 \begin{array}{c|cc}
   &+&-\\ \hline
  \text{row}&d\tau&d\tau+G E_-\cdot k\\
  \text{column}&d\tau&-d\tau .
 \end{array}
\]
This follows by subtracting the signed products, including $g\min(\epsilon v,0)$. Also $E_-\cdot k=2my\eta/x$ by $k=P_--P_+$ and the frame in \hyperref[sec:43]{Section 43}.

For opposite row changes or identical column changes one must have $h=O(t)$, since otherwise $G=0$, $|d|=1$ along a further subsequence, contradicting the signs. Thus identical column changes have secants $o(t)$, and opposite row changes have absolute secants at most $(S+o(1))t$, $S=2my|\eta|/x$.

If instead the plus path returns and the minus path changes that group between marks, (46a) and preference for $j$ somewhere give $\|B_0\|=o(t)$. The minus endpoint secant is then $o(t)$ for columns and at most $(S+o(1))t$ in magnitude for rows. This uses only the endpoint comparison in the minus square, even when it has a middle witness.

\paragraph{Closing the list.}
Two diagonals have opposite row and identical column changes. The column gaps are negligible. A three-edge path with a conflicting change in the other square uses the corresponding estimate just proved. If one path changes a group and the other returns to it, both paths have length three and change different groups, so use the minus path and the smooth plus return. Paired returns were excluded above.

Thus a selected three-edge path changing column would have a direct edge. For a selected row change, including the plus diagonal in the two-diagonal case, the \hyperref[sec:41]{Section 41} crossing criterion gives
\[
 L\le\frac{\lambda_\sigma S\tau}{m}
       \le 2xy|\eta|\tau\le\frac12 .
\]
Indeed the graph gaps sum to at most $(S/\rho_\sigma+o(1))t\Delta$, and a strict excess makes this strictly smaller than the curvature allowance by a fixed multiple of $\Delta^2$. This finishes the boundary case.

\paragraph{Coincident horizontal locations.}
It remains to treat $A=-B$. The horizontal minus objective is constant. Since a horizontal contact occurs, its distance is $m=a=b$. Neither weight endpoint minimizes by \hyperref[sec:43]{Section 43}, so $p,q>1/2$. The normals $n_-$ and $k$ span the plane of the plus active endpoints, and $f$ is horizontal. Use functionals $n_-+sf$ with vertical coordinate adjusted to give product $v$ with $D$. Now $v$ is the transverse variable.

The signed row scores have both limiting $v$ derivatives positive and the column scores both negative, bounded away from zero. Each threshold is a graph in $s$, a maximum for rows and minimum for columns. Its smooth branches have slopes $o(1)$ and second derivatives uniformly positive for rows and uniformly negative for columns, by implicit differentiation of the norm threshold along the limiting tangent $f$. Thus the surplus chord coefficient has a fixed positive lower bound, including across branch switches. The mark comparisons give $|\delta v|=o(|\delta s|)$ and the fifth scores give $R\Delta\ge2m-o(1)$ in increasing $s$. We can take $E_+=f$ in the plus square.

For changes between marks in both squares use the same divisor $h$ as above. Again $W=df$ and the normalized secants are $d,\epsilon d$, since the increment term costs at most $t|\delta v|$. Conflicting changes thus have secants $o(t)$ in both squares. A smooth plus return with a minus change likewise gives $o(t)$ in the minus square by (46a).

\paragraph{The remaining paired returns.}
Formula (46a) still applies with the transverse variable $v$. At both minus marks preference for $j$ requires $\epsilon v<0$. Evaluate the contrast at the graph $v_j(s)$ of $j$. Its sign there is the same by root order, so $\epsilon v_j<0$ at both marks. The function $\epsilon v_j$ is convex and hence negative throughout the interval. On this branch the contrast on the graph is affine in $s$ plus
\[
                     (\delta+O(|b|))\,\epsilon v_j(s),
\]
where the coefficient is constant in $s$ and strictly negative. This is concave, contradicting a negative value between positive ends. Such a value is required by the same feasible interval argument as before. This excludes paired returns also in the coincident case.

The preceding path list now gives a direct edge or four qualifying labels, since every required endpoint gap is negligible compared with the positive curvature allowance. This contradicts $L>0$ and proves \hyperref[th:43]{Theorem 43}.\hfill$\square$

\paragraph{Consequence for two limiting groups.}
Combining Sections 43--46 gives the following sharp statement.
\begin{thm}\label{th:44}
Under the normalization of \hyperref[sec:41]{Section 41}, let the first four centers converge in pairs to $(A,p)$ and $(B,q)$ with nonzero horizontal vectors, finite heights and no restriction on the fifth center or convergence rates. Along sequences with a unique optimum of size twelve,
\[
                          \limsup M/(tR)\le 1/2 .
\]
The constant is attained.
\end{thm}
\begin{proof}
Reorient the groups to nonnegative heights. The two nonhorizontal, two horizontal and mixed alternatives are covered by Theorems 40, 41--42 and 43, respectively. \hyperref[sec:41]{Section 41} gives attainment.
\end{proof}
The checks in \texttt{check\_r23.py} and \texttt{audit\_r23.py} concern identities and path choices. The reduction at positive linear scale is proved separately in \hyperref[sec:49]{Section 49}. \hyperref[app:E]{Appendix E} excludes equality in the mixed case.

\section{One vanishing horizontal radius}\label{sec:47}
In \hyperref[sec:46]{Section 46} both limiting groups had a positive distance from the vertical axis. We now allow one of the groups to lie on the axis. The case of zero limiting margin requires a different argument since opposite signs within a group can no longer be discarded by a limiting midpoint.

\begin{thm}\label{th:45}
Use the normalization of \hyperref[sec:41]{Section 41}. Suppose four centers converge in pairs to $(0,p)$ and $(B,q)$, where the first horizontal vector is zero, $B\in\R^2$ is nonzero and both heights are finite. There is no restriction on the fifth center. For unique optima of size twelve,
\[
                              \lim M/(tR)=0 .
\]
If $|p|>1/2$, necessarily $q=0$.
\end{thm}

\paragraph{Positive limiting distance.}
Reorient the two groups to make $p,q\ge0$. Suppose $p>1/2$. The plus objective of \hyperref[sec:43]{Section 43} is
\[
           (1-s)^2\|B\|^2+(sp+(1-s)q-1/2)_+^2 .
\]
Its minimum is positive. The tetrahedron test therefore excludes opposite signs within a group, and the mark test gives equality with the minus minimum as in \hyperref[sec:43]{Section 43}. Both minima are interior: the summed derivatives at zero and one are strictly negative and strictly positive, respectively, using $p>1/2$ at one. At the plus minimum the vertical residual is positive, since otherwise the derivative is $-2(1-s)\|B\|^2<0$. If $q>0$, replacing $q$ by $-q$ strictly reduces the squared residual there, a contradiction.

Thus $q=0$, and both contacts are nonhorizontal. The smooth proof in \hyperref[sec:43]{Section 43} from the common active endpoint onward uses only positive distance, interiority and the two strict vertical signs after exchange. All hold here. Both normals and the active endpoints lie in the plane generated by the axis and $(B,0)$. Hence the parameter $\eta$ of that frame is zero and its coefficient bound gives the asserted limit.

\paragraph{A change of scale.}
For $0\le p\le1/2$ the first limiting segment contains the origin. Each label is used by an optimum of shortest size twelve by the four-label bound. Thus $M$ tends to zero by the distance of that segment to the origin.

Suppose along a subsequence that $M/(tR)$ stays bounded below by a positive constant. By \hyperref[th:31]{Theorem 31} it is also bounded above. Perturb the centers at fixed lengths into general position within the strict optimizer gap, retaining these comparisons and all finite center limits. Rotate the current axis to a fixed unit vector $u$ by rotations tending to the identity, then dilate to shortest half-length one as in \hyperref[sec:32]{Section 32}. The dilation tends to two. In these units
\[
            M\asymp tR,\qquad tR\to0,\qquad R\ge c>0 .
\]
Use the moving basis of \hyperref[sec:28]{Section 28}, with centers denoted by $c_i$ after signing and relabeling. Put $d=Tu$, $\ell=\|d\|_1$, $G=MT$, $g_i=G^Te_i$, $\eta=t\ell$, and $B(V)=\|G^TV\|$ as in \hyperref[sec:34]{Section 34}. We have
\[
           1/R\le\ell\le1/(1-t),\qquad t=o(\ell).
\]
The lower estimate follows from $u=\sum_{i=1}^3d_ic_i$.

\paragraph{One physical plane.}
Fix one of the original centers $c_*$ tending off axis. Let $\Pi$ be orthogonal projection onto $\operatorname{span}(u,c_*)$. For every bounded moving normal $V$,
\[
                  \|\Pi G^TV\|=O(M).
\]
Indeed the products with the two spanning vectors are $M V\cdot d$ and $M V\cdot Tc_*$. The transformed centers are bounded by \hyperref[sec:28]{Section 28}, and the plane basis stays uniformly independent. The orthogonal complement has dimension one. This observation will improve the error in both rim comparisons.

\paragraph{Where the earlier reductions enter.}
Take a limit of $\ell$. For a positive limit, \hyperref[sec:29]{Section 29} through the lift classification and \hyperref[sec:32]{Section 32} through the horizontal comparison apply. As explained at the start of \hyperref[sec:32]{Section 32}, those steps need only the lower bound on $\ell$. The quadrilateral and the fixed open-edge case are excluded. We obtain the two-copy hexagon with $d\to(q_0,q_0,0)$, $q_0>0$.

For $\ell\to0$, the carrier and edge arguments through \hyperref[th:30]{Theorem 30} and the missing-rim test in \hyperref[sec:33]{Section 33} use $\eta=t\ell$ and $\sqrt\eta=o(\ell)$, both available here. We do not invoke the later necessary separation for the 22 lifts, whose proof uses a diverging ratio. In \hyperref[sec:34]{Section 34} we use the off-diagonal products and the two-sided tie test before its midpoint contradiction. For the hexagon we use the vertex and moving-split classifications there up to the specified incidences and tie estimates, stopping before the moving-basis contradiction in each case. Those classifications use the normalized component limits, the carrier errors, the Gram formulas and the horizontal comparison. They do not need $M/(tR)\to\infty$. We give the new metric comparisons below.

\paragraph{Quadrilateral rim.}
Here $\ell\to0$. \hyperref[sec:34]{Section 34} gives $\|g_2\|\to1$, $d_3=O(\eta)$ and
\[
        g_1\cdot g_3=O(\eta),\qquad g_2\cdot g_3=O(\eta).
\]
Since $\Pi g_2,\Pi g_3=O(M)$ and the perpendicular component of $g_2$ has norm tending to one, it follows that $\|g_3\|=O(M+\eta)$. Moreover $M=O(t/\ell)$: the fifth original center must be unbounded, since $\ell\to0$. It is a basis center, as all transformed centers are bounded. Its coefficient in $u=\sum d_i c_i$ has magnitude comparable to $1/R$ since all other centers are bounded.

This unbounded basis label cannot be 3, as $d_3=O(t\ell)=o(1/R)$. The other two coefficients $d_1,d_2$ are comparable to $\ell$ by \hyperref[th:30]{Theorem 30}. This proves the claimed scale, in particular
\[
             \eta(\eta+M^2)=O(t^2\ell^2+t^3/\ell)=o(t^2).
\]

On the line $V_s$ of \hyperref[sec:33]{Section 33} with $\sigma=1$, repeat the displacements $\pm L_0\eta e_3$ of \hyperref[sec:34]{Section 34}. The derivative of $B$ in coordinate three along them is $O(\eta+M^2)$ by the products above and $B\to1$. Thus the norm changes by $o(t^2)$. The change of $S_2$ is $O(\eta^2)$. For clarity, at the displaced points the same tie identity gives
\[
 S_4-S_2=-U_4 r+y_4(S_3-S_2)+\beta_4 z
           =O(t\eta+\eta^2+t^2\ell)=o(t^2).
\]
Here $r=1$, $U_4=O(t\Delta_+)$, $\Delta_+=O(\eta)$, $y_4=O(\eta)$, $|\beta_4|=O(t^2)$ and $z=O(\ell)$. As in \hyperref[sec:34]{Section 34}, at the lower displacement labels 3 and 5 score strictly below 2, and at the upper both exceed 2. Coverage at the former and four-label exclusion at the latter imply
\[
                         B(V_s)=A_s+o(t^2).
\]
The midpoint computation in \hyperref[sec:33]{Section 33} now has norm deficits $o(t^2)$, so its two endpoint images differ from their lengths times the common unit direction by $o(t)$. Pairing their length-weighted difference with $c_1$ gives $M(1+o(1))\le o(t)R$, impossible. This sharpened argument uses all 25 lifts.

\paragraph{Hexagon: identifying the large center.}
Use the final labeling of Sections 32 and 34. The two extras are
\[
 c_{i+3}=(1-u_i)c_i+v_i c_j+\tau_i u,\quad
 \{i,j\}=\{1,2\},\quad u_i,v_i\to0,\quad |\tau_i|\le t.
\]
This includes the exchanged moving split. At most one center is unbounded after taking subsequences. Neither 1 nor 2 can be unbounded, since its copy would also be unbounded. Hence both copies converge to their respective originals.

The two limiting pairs here must be the axial and the off-axis pair, up to signs and exchange. Indeed among the five original labels each of those two distinct classes modulo sign has multiplicity two or three, with at most one remaining singleton. Two disjoint equal pairs cannot both come from the same class. Consequently the horizontal part of $u-d_1c_1-d_2c_2$ has a nonzero limit when $q_0>0$. When $\ell\to0$ the whole vector tends to $u$. In either case $d_3\to0$ and
\[
        d_3c_3=u-d_1c_1-d_2c_2,\qquad d_3\asymp1/R .
\]
Here $d_3>0$ by the hexagon convention. In particular the bounded-radius case is already impossible.

\paragraph{The two gaps.}
Use $m_0,D$ for the smaller and larger mixed gaps of \hyperref[sec:32]{Section 32}, to distinguish $m_0$ from the margin. The horizontal comparison gives $m_0=O(tD)$, and $m_0+D=2d_3$. Therefore
\[
              D\asymp1/R,\qquad D\to0,\qquad D/t\to\infty,
              \qquad DM\asymp t .
\]
In particular the large-gap asymptotic of the moving-basis argument holds here independently of any contradiction about the size of $K/t^2$.

\paragraph{Hexagon: sharpening the moving-basis estimate.}
Retain $K,e,W,w,s$ from \hyperref[sec:32]{Section 32}, in particular $w=G^TW$, $e=G^TE/B(E)$. Write $f=w/\|w\|$. The midpoint estimate, opposite-face test and moving-basis comparison give, with a fixed constant $C_1$,
\[
 \begin{aligned}
 (M/R)^2&=O(K),\qquad K\le C_1 tD(s-e\cdot w)+O(t^2D),\\
 0&\le s-\|w\|\le O(t),\qquad D(1-f\cdot e)=O(t+\sqrt K).
 \end{aligned}
\]
Indeed the first line drops a nonnegative small-face product. For the second line the comparison coefficient $b\sim D$ follows from $D/t\to\infty$. Neither line uses $K/t^2\to\infty$. The alternative tie of \hyperref[sec:34]{Section 34} gives the same large-face loss. As $s$ is bounded, these estimates first imply $K=O(t^2+t\sqrt K)$ and hence $K=O(t^2)$.

We now show $D(s-e\cdot w)=o(t)$. The part $D(s-\|w\|)$ is $O(Dt)=o(t)$. If $\|w\|\to0$, the other part $\|w\|D(1-f\cdot e)$ is $o(t)$ immediately. Otherwise pass to a subsequence bounded away from zero. The image $B(E)$ tends to one by the midpoint estimates, and $E,W$ stay bounded. Thus $\Pi e,\Pi f=O(M)$. Since $1-f\cdot e=O(t/D)=o(1)$, their components on the common perpendicular line have the same sign. Hence $\|f-e\|=O(M)$ and
\[
            D(1-f\cdot e)=O(DM^2)=O(tM)=o(t).
\]
This proves the claim on every subsequence. Now $K=o(t^2)$, contradicting $(M/R)^2=O(K)$ and $M\asymp tR$. This proves \hyperref[th:45]{Theorem 45}.\hfill$\square$

\paragraph{Combined statement.}
\begin{thm}\label{th:46}
Use the normalization of \hyperref[sec:41]{Section 41}. Suppose four centers converge in pairs to $(A,p)$ and $(B,q)$ with finite heights and at least one nonzero horizontal vector. The fifth center and convergence rates are free. For unique optima of size twelve,
\[
                         \limsup M/(tR)\le1/2 .
\]
The constant is sharp. A positive limit requires both horizontal radii to be nonzero.
\end{thm}
\begin{proof}
Theorems 44 and 45 give the two cases. \hyperref[sec:41]{Section 41} supplies the sharp example.
\end{proof}

\paragraph{What was used in the zero-margin argument.}
The quadrilateral estimate only needed one bounded center separated from the axis, and four bounded centers in total. In the hexagon the same physical plane suffices after establishing $d_3\asymp1/R$. The distinct limiting classes ensure this last comparison by preventing cancellation in the horizontal components at positive limiting $\ell$. Neither argument assumes the two horizontal projections are independent.

The case in which both pairs approach the axis does not supply that physical plane. Also the proof gives no general reduction to two limiting groups. In particular the sharp constant in \hyperref[th:46]{Theorem 46} remains a lower bound for the unrestricted coefficient.

\paragraph{Checks.}
The scripts \texttt{check\_r24.py} and \texttt{audit\_r24.py} check algebraic identities and model estimates for the two metric improvements. The earlier disk and lift tests are replayed separately. These checks do not formalize the compactness arguments.

\section{Excluding a vanishing margin at linear scale}\label{sec:48}
The physical plane of \hyperref[sec:47]{Section 47} may collapse when both pairs approach the axis. We replace it by two comparisons in the moving basis. The resulting margin statement does not require limiting pairs.

\begin{thm}\label{th:47}
Normalize the minimum half-length to one and put $t=h_{\max}-1$. Along any sequence of unique twelve-face optima of five parallel segments with $t\downarrow0$,
\[
                  M\to0\quad\Longrightarrow\quad M/(tR)\to0 .
\]
Equivalently, for each $\epsilon>0$ there are $m_\epsilon,t_\epsilon>0$ such that $0<t<t_\epsilon$ and $M/(tR)\ge\epsilon$ imply $M\ge m_\epsilon$.
\end{thm}

\paragraph{Reduction.}
Suppose otherwise. As in \hyperref[sec:47]{Section 47} perturb at fixed lengths into general position, taking changes small enough to preserve $M\to0$ and a strictly positive lower bound for the ratio. \hyperref[th:31]{Theorem 31} gives
\[
                M\asymp tR,\qquad tR\to0 .
\]
Use $T,d=Tu,\ell=\|d\|_1,G=MT,g_j=G^Te_j$ and $\eta=t\ell$ as in Sections 32--34. Again $\ell\ge1/R$ gives $t=o(\ell)$. Pass to fixed incidences and a limit of $\ell$.

The reductions listed in \hyperref[sec:47]{Section 47} under \emph{Where the earlier reductions enter} are independent of the physical plane and of the number of bounded centers. We use exactly those reductions. A quadrilateral requires $\ell\to0$. For a hexagon we obtain the two copies and the mixed and opposite faces of \hyperref[sec:32]{Section 32}, allowing the exchanged split and alternative tie of \hyperref[sec:34]{Section 34}. In the final labeling $d_3\to0$, either from $\ell\to0$ or from the limit $(q_0,q_0,0)$ of \hyperref[sec:32]{Section 32}. We will not assume $d_3\asymp1/R$.

\paragraph{Quadrilateral: a second use of the midpoint.}
Write $B(V)=\|G^TV\|$. The all-lift comparison of \hyperref[sec:34]{Section 34} before its midpoint contradiction gives
\[
 B(V_s)=A_s+O(t^2),\quad
 V_s=(s,1,1+(h_3-h_2)z_s),\quad A_s=1-h_2z_s,\quad
 z_s=\frac{d_1s+d_2+d_3}{1-d_3(h_3-h_2)}
\]
for $|s|\le1/2$. Here $d_1\sim\ell/2$, $d_3=O(\eta)$,
$g_1\cdot g_3,g_2\cdot g_3=O(\eta)$ and $B(V_0)\to1$. Put $e=G^TV_0/B(V_0)$. The two endpoint images have deficits from their projections on $e$ summing to $O(t^2)$ by affinity of $A_s$. They are therefore $A_{\pm1/2}e+O(t)$.

Set $\zeta=d_1/(1-d_3(h_3-h_2))$. Subtraction gives
\[
        g_1+(h_3-h_2)\zeta g_3=-h_2\zeta e+O(t).
\]
Since $\|g_3\|$ stays bounded and $h_2\zeta\asymp\ell$, taking the product with $g_3$ yields
\[
 |e\cdot g_3|=O((\eta+t\|g_3\|)/\ell).
\]
But $B(V_0)e=g_2+(1+O(t\ell))g_3$. Consequently
\[
 \|g_3\|^2=O(t+(t/\ell)\|g_3\|)=O(t+(t/\ell)^2)
                                      =o(t/\ell).
\]
Here the middle estimate follows by absorbing half the square. This improves the derivative estimate without using an off-axis center.

On displacements $\pm L_0\eta e_3$ the threshold derivative in coordinate three is now $O(\eta)+o(t/\ell)$ by the two off-diagonal products. Its total effect is $o(t^2)$. The displaced score errors for labels 2 and 4 are $O(t\eta+\eta^2+t^2\ell)=o(t^2)$ as in \hyperref[sec:47]{Section 47}. Applying the same upper and lower tests again gives $B(V_s)=A_s+o(t^2)$. The second midpoint comparison now yields $M=o(tR)$ exactly as in \hyperref[sec:47]{Section 47}, a contradiction.

\paragraph{Hexagon: the scale before the angle estimate.}
Use the notation of \hyperref[sec:32]{Section 32}, with $m_0,D$ the smaller and larger mixed gaps. The horizontal comparison gives $m_0=O(tD)$ and $m_0+D=2d_3$, hence $D\to0$. Recall $w=G^TW$, $s=X(W)$, $e=G^TE/B(E)$ and $K=2-e\cdot(-G^TN+G^TF)$. The midpoint estimates give
\[
 c t^2\le K\le C tD(s-e\cdot w)+O(t^2D),\qquad
             0<\|w\|\le s\le1
\]
with fixed positive $c,C$. The lower bound uses $J=F+N$, $J_3\to2$ and $\|G^TJ\|^2\le4K$. In particular $D\ge c' t$ for some $c'>0$. We allow $D/t$ to stay bounded.

\paragraph{Comparing the same copy at two faces.}
Use $P$ for the opposite face normal of \hyperref[sec:32]{Section 32}, $s_P$ its maximum score. Recall $P\to(1,1,1)$ and $W\to(1,1,-1)$. For each copy replacing $i$ at $P$ use the linear form
\[
 L_i(V)=S_{i+3}(V)-S_i(V)
       =-u_i V_i+v_i V_j+(\tau_i+h_i-h_{i+3})d\cdot V .
\]
The estimate at $P$ of \hyperref[sec:32]{Section 32} gives $u_i,|v_i|=O(t)$ for these copies. The first two coordinates of $P-W$ tend to zero and $d\cdot(P-W)\to0$ since $d_3\to0$. Hence $L_i(P)-L_i(W)=o(t)$. At $P$ the copy is maximal, whereas at $W$ it is strictly below $B(W)$ by four-label exclusion. Both originals have score $s$ at $W$. Thus
\[
 0\le L_i(P)=o(t),\quad 0\le s-\|w\|=o(t),\quad
 s_P=X(P)+o(t),\quad (S_1-S_2)(P)=o(t).
\]
At least one copy occurs at $P$, and an original present there has zero deficit.

Write $P=\lambda W+\beta N+\gamma F$ as in \hyperref[sec:32]{Section 32}, with all coefficients tending to one. Let $p\sim m_0,H\sim D$ be the axial products at $N,F$. The same two linear forms now give
\[
 b=\beta-\gamma=\gamma h_2H-\beta h_1p+o(t)+O(tD)\sim D,
 \qquad s_P=\lambda s-b+o(t).
\]
Indeed $p=O(tD)$, and $D\ge c't$ suffices for the equivalence. This is why the comparison of copy deficits matters at bounded $D/t$.

\paragraph{Only the transverse error matters.}
Put $f=w/\|w\|$, $a=e\cdot f$ and $r=\sqrt{1-a^2}$. The two images $A=-G^TN$ and $B_f=G^TF$ have norms at most one. Each differs from $e$ by $O(\sqrt K)$, but its error in the $e$ direction has magnitude at most $K$, since the two nonnegative deficits sum to $K$. Thus
\[
 f\cdot G^TP=\lambda\|w\|-ba+O(K+r\sqrt K)\le s_P .
\]
It follows that
\[
 D(1-a)\le o(t)+O(K+r\sqrt K).
\]
Substitute $s-e\cdot w=(s-\|w\|)+\|w\|(1-a)$ into the midpoint inequality. Boundedness of $\|w\|$ gives $K\le o(t^2)+O(tK+t\sqrt K)$, hence $K=O(t^2)$. The lower bound on $K$ now implies
\[
      \|w\|D(1-a)\ge c''t,\qquad
      D(1-a)\le o(t)+O(rt)
\]
for some $c''>0$ eventually. Thus $\|w\|$ and $r$ are bounded below by positive constants. In particular $1-a$ stays positive and bounded away from zero, so $D=O(t)$.

\paragraph{The third center.}
Both $e$ and $f$ are images under $G^T$ of bounded normals divided by lengths bounded away from zero, since $B(E)\to1$ and $\|w\|$ stays positive. Consequently
\[
  e\cdot u,\ f\cdot u,\ e\cdot c_3,\ f\cdot c_3=O(M).
\]
Here $Tc_3=e_3$ and $Tu=d$. As $M\to0$ and $r$ stays positive, the projections of $e,f$ onto $u^\perp$ form a uniformly independent pair. Indeed their Gram determinant is
\[
 1-a^2-(e\cdot u)^2-(f\cdot u)^2+2a(e\cdot u)(f\cdot u)
 =r^2+O(M^2).
\]
Write $c_3=c_\parallel u+c_\perp$. Solving the two projected equations gives
\[
                   \|c_\perp\|=O(M(1+R)).
\]
On the other hand $\|G^TJ\|=O(t)$ and $u\cdot G^TJ=M(p+H)=O(Mt)$. Therefore
\[
 M|J_3|=|c_3\cdot G^TJ|
          \le O(MtR)+O(tM(1+R))=o(M)
\]
by $tR\to0$. This contradicts $J_3\to2$. Both rims are excluded, proving \hyperref[th:47]{Theorem 47}.\hfill$\square$

\paragraph{Uniform interpretation.}
Failure of the stated uniform version would allow choices with $t<1/n$, $M<1/n$ and $M/(tR)\ge\epsilon$ for each $n$, contradicting the sequential assertion. Conversely any violation along a sequence contradicts the uniform bound after extraction. No numerical value for $m_\epsilon$ is obtained.

\paragraph{Both groups on the axis.}
The consequence for the limiting problem uses only a single test direction.

\begin{thm}\label{th:48}
Use the normalization of \hyperref[sec:41]{Section 41}, and let $u$ denote the current unit axis. If four centers have distances to the axis tending to zero, then $M/(tR)\to0$ for unique optima of size twelve. Their axial coordinates need not be bounded or grouped in pairs.
\end{thm}
\begin{proof}
Take a unit vector perpendicular to $u$ and the fifth center. The fifth projection is zero, and the absolute projected values on the other four segments are bounded by their largest center distance to the axis. The directional formula gives $M\to0$. The change to shortest half-length one has bounded dilation tending to two. Apply \hyperref[th:47]{Theorem 47}.
\end{proof}

\begin{thm}\label{th:49}
Use increments $(1+t\lambda_i)D$ with $\min\lambda_i=0$, $\max\lambda_i=1$ and $D=(d_x,d_y,1)\to(0,0,1)$. Suppose four centers converge in pairs to arbitrary finite limits $(A,p)$ and $(B,q)$. For unique optima of size twelve, with the fifth center unrestricted,
\[
                       \boxed{\limsup M/(tR)\le1/2.}
\]
The constant is attained. A positive limiting coefficient requires both horizontal vectors to be nonzero.
\end{thm}
\begin{proof}
\hyperref[th:46]{Theorem 46} covers at least one positive radius. With both radii zero, the bounded centers in question have distances to the current axis tending to zero, so \hyperref[th:48]{Theorem 48} applies. Attainment is given by \hyperref[sec:41]{Section 41}.
\end{proof}

\paragraph{Scope.}
The unrestricted conclusion so far is that a positive linear coefficient requires a margin bounded away from zero in minimum half-length units. The next section establishes the required paired subsequence. The scripts \texttt{check\_r25.py} and \texttt{audit\_r25.py} check algebra and finite examples of the estimates.

\clearpage
\section{Compactness at positive linear scale}\label{sec:49}
We now remove the limiting-pair hypothesis. Use shortest half-length one, and write $\rho=M/R$. Sign changes of centers, with the endpoints reordered in the common direction, just relabel the signed tests.

\begin{thm}\label{th:50}
Suppose $t\downarrow0$ and the unique optimum has size twelve with $\rho\ge c t$ for some fixed $c>0$. After rotation to a fixed axis, signing, relabeling and passage to a subsequence, four centers converge in two pairs to finite limits with positive horizontal radii. The remaining center has norm comparable to $1/t$, and $M$ stays bounded above and away from zero.
\end{thm}

\paragraph{Set-up.}
Perturb to generic centers at fixed lengths within the strict gap as in \hyperref[sec:23]{Section 23}, with displacements $o(1)$ and relative ratio change $o(1)$. This suffices for the conclusion for the original sequence by continuity with the same displacement bound for $M,R$. Take subsequences fixing the disk and all combinatorial choices. For example choose the maximum displacement below $\min\{1,M,R,\Delta/3\}/n$ at index $n$, with $\Delta$ the positive gap between the winning and next best detecting values. The Lipschitz estimate in Section 23 then controls both relative errors, even for a vanishing margin. Write $c>0$ for a possibly reduced constant after perturbation. From the hypothesis and \hyperref[sec:28]{Section 28} alone,
\[
 \rho\ge ct,\qquad
 \rho^2\le10t\ell,\qquad t=O(\ell).
\]
Retain $G=MT$, $d=Tu$, $\ell=\|d\|_1$, $\eta=t\ell$, $g_i=G^Te_i$. We derive the two margin bounds here without invoking the conclusion of \hyperref[th:47]{Theorem 47}. In particular $tR\to0$ is not assumed. Pass to a limit of $t/\ell$.

\paragraph{Exhaustion of scales.}
The bound $\ell\le 1/(1-t)$ from the basis estimates permits a further limit of $\ell$. If that limit is positive, the first reduction in \hyperref[sec:47]{Section 47} leaves only the two-copy hexagon. If $\ell\to0$, the finite limit of $t/\ell$ is either zero or strictly positive. In the former case $\sqrt\eta=o(\ell)$, whereas in the latter only $\sqrt\eta=O(\ell)$ is available. Thus no lower bound on $\ell$ independent of $t$ is needed. The two quadrilateral alternatives below concern the latter case. The last hexagon argument is common to all surviving scales.

If $t=o(\ell)$, the reductions in \hyperref[sec:47]{Section 47} apply, including \hyperref[app:C]{Appendix C} for the moving two-tie case. The quadrilateral contradiction is the first midpoint improvement of \hyperref[sec:48]{Section 48} followed by its second midpoint test: these require $t=o(\ell)$ and $\rho\ge ct$, with no assumption on $M$. For the hexagon keep the reductions up to the third-center paragraph of \hyperref[sec:48]{Section 48}. We explain first how to reach the required alternatives when $\ell\asymp t$.

\paragraph{The comparable scale.}
Here $\eta\asymp t^2$. The carrier, moving overlap and quantitative edge tests of \hyperref[sec:33]{Section 33} through the first gap estimate for each rim still apply. Indeed the retained weights dominate $\eta$ and $\sqrt\eta=O(\ell)$ still gives $g_j=O(\ell)$ on subtraction across an edge missing index $j$. We do not use an $o(\ell)$ error in that subtraction. The horizontal interpolation and the two-split exclusion for the quadrilateral use only the upper support bound and (A2). The hexagon excludes two splits by the disk tests. Thus at least one extra is a vertex copy within $O(\eta)$.

Consequently the cube products of \hyperref[sec:34]{Section 34} hold. In particular the off-diagonal products are $O(t)$ and the sum of the three squared norms tends to one. We use these products for the steps where \hyperref[sec:33]{Section 33} used a smaller angular error.

\paragraph{Quadrilateral with one split.}
Keep the signing of \hyperref[app:C]{Appendix C}, so $d_1=d_2+d_3+O(\eta)$ and $d_2,d_3\ge-O(\eta)$. For the lift with $(-3,-4,-5)$, its normal in maximum norm tends to $(1,-1,-1)$ by compatibility and the upper condition. Indeed the copy at 2 supplies the negative second coordinate. The missing $-2$ has deficit $O(tz)$, with $z=d\cdot V=o(\ell)$ by the displayed gap. From $\|g_1\|=O(t)$ and the cube products,
\[
        \partial_1 B(V)=-V_2d_2-V_3d_3+o(t)=d_1+o(t)
\]
along the step $-z e_1/(2d_1)$, since $B\to1$. The signed labels have first coordinate $O(\eta)$. Hence reducing the first coordinate increases all four scores minus threshold at rate $2d_1+o(t)$, a contradiction. The other lift is exactly \hyperref[app:C]{Appendix C}. It gives $x_5=O(t)$ and both $\|g_2\|,\|g_3\|$ bounded below.

\paragraph{Quadrilateral with two copies.}
The two edge estimates give $d_1-d_2+|d_3|=O(\eta)$ after ordering and signing. We have $\|g_1\|=O(t)$ and $g_1\cdot g_2=-d_2+O(t^2)$, hence $\|g_2\|$ is bounded below. Two copies at 3 would give $g_2=O(t)$ by the edge through 1 and 3, impossible. Two at 2 are excluded by the square-coordinate triangle test of \hyperref[sec:33]{Section 33}: it only uses the horizontal and apex bounds, $l\le h=O(t)$ in its notation, and noncancellation.

For a copy at each vertex the missing-rim test is valid without $g_3\to0$. In fact $V_2\to-1$ forces $V_1\to1$ for an upper face omitting 1 and using the negative second vertex. The same derivative calculation works uniformly for $|V_3|\le1$ since $d_3=O(\eta)$. Indeed a missing rim label has deficit $O(tz)$, so four-label exclusion forces $B\to1$ at the face and hence throughout the shrinking step. This uses the dominant copy weight, even if the other rim coefficient vanishes. Thus the 25 lifts apply. If $g_3\to0$, then on the displacements of \hyperref[sec:34]{Section 34} the derivative in coordinate three is $o(1)$ by the cube products. Since $\eta=O(t^2)$ its cost is $o(t^2)$. The displaced score errors are $O(t\eta+\eta^2+t^2\ell)=o(t^2)$ as in \hyperref[sec:47]{Section 47}. The midpoint test gives $\rho=o(t)$, impossible.

\paragraph{Quadrilateral compactness.}
For either surviving alternative, $g_2,g_3$ have independent limits after extraction by the norm bounds and their vanishing product. We have $M d_1=g_1\cdot u=O(t)$ and $d_1\asymp t$, so $M=O(1)$. The vector $g_1/t$ is bounded and has distance at least $\rho/t$ from the span of $g_2,g_3$: pair with $c_1/R$. Hence the rows $g_1/t,g_2,g_3$ form a uniformly invertible matrix. Their products with $c_2,c_3$ are $O(M)$ by duality. Their products with $u$ are $M(d_1/t,d_2,d_3)$, also $O(M)$. Applying the inverse gives $1=\|u\|\le O(M)$ and bounded $c_2,c_3$.

The diamond representation $c_i=x_i c_2+y_i c_3+\theta_i u$, $|\theta_i|\le t$, now supplies two converging pairs after extraction. This includes the split with $x_5=O(t)$, $y_5\to1$. Only $c_1$ can carry $R\asymp1/t$.

\paragraph{Hexagon at comparable scale.}
Sort the positive components initially. \hyperref[sec:33]{Section 33} through the first gap estimate gives $d_1=d_2+d_3+O(\eta)$. The only use of $o(\ell)$ angular errors in the initial vertex choices of \hyperref[sec:34]{Section 34} that needs replacement is when only two components have positive normalized limits and both copies are at 3. The incident edges then give $g_1,g_2=O(t)$, contradicting
\[
                     g_1\cdot g_2=-d_2+o(t),\qquad d_2\asymp t .
\]
For three positive normalized components the excluded edge still has all facet products bounded away from zero in units of $\ell$.

For clarity, the remaining missing-label step uses, for the ordered pairs of \hyperref[sec:34]{Section 34}, $g_i\cdot g_j=-d_j+o(\ell)$ and $g_k\cdot g_j=o(\ell)$ with $d_j\asymp\ell$. These follow directly from the cube products since $\eta=o(\ell)$. Hence the derivative step there works unchanged. The same vertex lift counts, pinning of the smaller gap and tie alternatives follow. For one split the moving overlap and projected-star tests use $\min(a,b)/\eta\to\infty$ for the split weights, and give the exchanged copies with the alternative tie exactly as in \hyperref[sec:34]{Section 34}. In particular $\ell\asymp t$ is allowed in the estimate $\ell D_i=o(z)$ of that argument, since $D_i=O(tz/\min(a,b))$.

This gives the same data as at $t=o(\ell)$: the two copies, the five face requirements of \hyperref[sec:34]{Section 34}, and $d_3\to0$ in the final labeling. No estimate of $D/t$ has been imposed here.

\paragraph{Hexagon compactness at both scales.}
The comparison of the two copy deficits and the transverse error calculation of \hyperref[sec:48]{Section 48} precede the use of $M\to0$. For clarity, the lower estimate $ct^2\le K$ there uses only $4K\ge\|G^TJ\|^2\ge \rho^2 J_3^2$ with $J_3\to2$. The opposite-face comparison uses $D\ge c't$, a consequence of that estimate. The subsequent scalar bounds up to and including $D=O(t)$ use neither an upper estimate on $\rho/t$ nor a vanishing margin. They give
\[
 D\asymp t,\quad K=O(t^2),\qquad
 \|w\|\ge c_1,\quad 1-(e\cdot f)^2\ge c_1
\]
for some $c_1>0$. Recall $J=F+N$, $p\sim m_0=O(tD)$, $H\sim D$. Thus
\[
 \|G^TJ\|=O(t),\qquad u\cdot G^TJ=M(p+H),\qquad M=O(1).
\]
Here the last assertion follows since $p+H\asymp t$.

It follows also that $\rho=O(t)$ by the lower estimate on $K$. The unit vectors $e,f$ are uniformly independent. Since $E,W$ are bounded and $B(E),\|w\|$ stay away from zero, their normalized images $e,f$ have products $O(M)$ with $u$ and every basis center. Set $v=G^TJ/t$. This bounded vector has product $M J_3/(tR)$ with $c_3/R$, bounded away from zero since $J_3\to2$. The products of $e,f$ with the same vector are $O(\rho)=o(1)$. Thus $v$ stays a positive distance from their span: its projection onto that span has bounded coefficients by uniform independence. The matrix with rows $e,f,v$ is uniformly invertible.

At $N,F$ the first two oriented rim deficits are $O(tz)$ at score one. Their opposite signs imply $J_1,J_2=O(p+H)=O(t)$. Hence $v\cdot c_i=M J_i/t$ is bounded for $i=1,2$. All three row products with $u$ are $O(M)$ since $(p+H)/t=O(1)$. Applying the inverse gives $1\le O(M)$ and bounded $c_1,c_2$. The copy formulas of \hyperref[sec:47]{Section 47} yield two converging pairs. Only $c_3$ can carry $R\asymp1/t$.

To make the order of the hexagon estimates explicit, write $a=e\cdot f$ and $r=\sqrt{1-a^2}$. After $K=O(t^2)$ the two inequalities of \hyperref[sec:48]{Section 48} imply
\[
 0<c_0\le \|w\|D(1-a)/t\le \|w\|(o(1)+C r).
\]
Since $\|w\|,r\le1$, neither factor can vanish along a subsequence. In particular $1-a\ge r^2/2$, so $D=O(t)$ even when $a$ initially has no prescribed sign. The projection onto $u^\perp$ in the third-center argument of that section is unnecessary.

\paragraph{Passing to the limit.}
In either rim rotate the axis to the vertical and dilate by $1/2$ to use the normalization of \hyperref[sec:41]{Section 41}. Both horizontal radii must be positive. If both vanish, the direction perpendicular to the axis and remaining center gives $M\to0$. If only one vanishes, the corresponding limiting segment cannot contain zero by $M\ge m_*>0$ in the undilated units and use of every label. The positive-distance paragraph of \hyperref[sec:47]{Section 47} gives a contradiction, without its zero-margin case. Their copies may have been signed, which preserves all segment tests and norms. The perturbations vanish in physical coordinates, so the same conclusions hold before perturbation. This proves \hyperref[th:50]{Theorem 50}.\hfill$\square$

\begin{thm}\label{th:51}
For the unrestricted supremum $F(t)$ of \hyperref[sec:29]{Section 29},
\[
                      \boxed{\displaystyle\lim_{t\downarrow0}
                                      \frac{F(t)}{t}=\frac12 .}
\]
\end{thm}
\begin{proof}
Suppose $\limsup_{t\downarrow0}F(t)/t>1/2$. Choose $\epsilon>0$ and $t_n\downarrow0$ with $F(t_n)/t_n>1/2+2\epsilon$. By the definition of the supremum take a feasible input at each exact spread with $M_n/R_n>F(t_n)-t_n^2$. On a tail $M_n/(t_nR_n)>1/2+\epsilon$. Normalize to shortest half-length one. By \hyperref[th:50]{Theorem 50} a subsequence has two finite limiting pairs with positive horizontal radii. After the common dilation by $1/2$, the increments have the form $(1+t_n\lambda_{in})e_3$ with $0\le\lambda_{in}\le1$ and both extremes present. The ratio and uniqueness are unchanged. Thus \hyperref[th:44]{Theorem 44} contradicts the strict excess.

Conversely the construction in \hyperref[sec:41]{Section 41} exists at every $0<t\le2^{-18}$ and has $M\to1/2$ and $tR\to1$ in its physical units. Hence $\liminf F(t)/t\ge1/2$. Neither direction assumes a maximizer for $F(t)$.
\end{proof}

\paragraph{Scope and verification.}
The conclusion determines the leading coefficient. \hyperref[app:E]{Appendix E} determines the necessary limiting shape at equality. The exact formula at positive $t$ remains open. The finite checks in \texttt{check\_r26.py} and \texttt{audit\_r26.py} supplement the previous lift and path tests. In particular the two-tie branch uses the additional incidences in \hyperref[app:C]{Appendix C}. The moving-split argument treats the case where the splitting coordinate itself tends to zero. \hyperref[app:D]{Appendix D} records the checks and the order of the estimates used here. These computations do not certify the analytic argument.

\clearpage
\section*{Endpoint consequence for bounded centers}\addcontentsline{toc}{section}{Endpoint consequence for bounded centers}
The proofs of Theorems 20--24 above use neither a quadrilateral exclusion nor a conclusion of the companion paper. The extra hypothesis in Sections 24--27 is a condition on the chosen generic disks. The following implication is separate.

\paragraph{Corollary.}
Under the original hypotheses of \hyperref[th:20]{Theorem 20} the second smallest endpoint distance in \hyperref[th:22]{Theorem 22} tends to zero, without specifying a rim.

\paragraph{Proof.}
Use a single perturbation sequence as in \hyperref[sec:23]{Section 23}. The stagewise perturbation bound preserves positivity and the unique optimizer, and all triples of centers can be taken independent. The count leaves two rows. Infinitely many four-vertex disks would give a subsequence satisfying the initial conditions of \hyperref[app:A]{Appendix A}: \hyperref[sec:23]{Section 23} supplies the nonzero limiting axis here because the original centers are bounded. This contradicts that appendix. On the remaining tail \hyperref[th:22]{Theorem 22} applies. Each endpoint distance changes by at most the maximum center displacement, as does its second order statistic. This transfers the conclusion to the unperturbed placements without transferring any normalized coordinates.\hfill$\square$

\paragraph{Order of use.}
\hyperref[app:A]{Appendix A} uses the disk of \hyperref[sec:18]{Section 18}, the two-sign comparison and the normalized data. For this corollary the nonzero axis comes from bounded centers. For \hyperref[th:26]{Theorem 26} it comes from \hyperref[sec:28]{Section 28} under the hypothetical failure of the little-oh estimate. Neither application requires an endpoint conclusion as input.

\clearpage
\section*{Appendix A. The four-vertex disk at nonzero limiting axis}\label{app:A}\addcontentsline{toc}{section}{Appendix A. The four-vertex disk at nonzero limiting axis}
We prove the local exclusion used in Section 29, adapting the diamond argument of \cite[Appendix C]{P5}. The only stage data are the normalized hulls, the score tests, the generic disk with no cancellation and $d\ne0$ from Section 29. For clarity use $d,G,p_i$ for moving data in both appendices and stars for limits. Set $z=d\cdot V$ and $B(V)=\|G^TV\|$. The spread is $t$. Signed labels have the same half-length as their absolute labels.

\paragraph{Contact and the horizontal bound.}
Write $V=(s,r,k)$ and $p_i=x_i e_2+y_i e_3+\theta_i d$ for signed extras, with $|\theta_i|\le t$. Their limiting points lie on the rim diamond boundary. Two points on different nonopposite open edges cannot occur together in an actual triangle by cofaciality, for either sign choice. Each sign of 4 then needs a triangle using both endpoints of its own edge: its degree is at least three and at most two triangles use the edge to apex 1. These two triangles cancel, impossible. We can therefore sign the extras onto one closed edge. Every such edge meets $Q$, since otherwise the endpoints and extras give a qualifying tetrahedral boundary by separation.

Sign and order the rim so a common edge is $[e_2,e_3]$ and $d_2^*+d_3^*\ge0$. Opposite strict signs of the two adjacent normal products with $d^*$ would require both ends of the axial summand in the same contact decomposition. Since $d_1>|d_2|+|d_3|$, this gives $d^*=(q,a,b)$, $q=a+b>0$, $a,b\ge0$, $q\le1/2$. For any common edge $[e_2,\sigma e_3]$ oriented with $d_2^*+\sigma d_3^*=q$, put
\[
 \Delta=d_1-d_2-\sigma d_3,\quad V_k=(-(d_2+kd_3)/d_1,1,k),\quad
 R=(1,-1,-\sigma).
\]
At the negative edge the normals $R$ and $R'=(-1,-1,-\sigma)$ have axial products zero and $-2q$ in the limit. The contact equals $G^*w-d^*$ with $w=(G^*)^TR$ unit. Thus $(G^*w)_1=q$; the first derivative of $B$ near $R$ tends to $q$.

Tie $1,-2,-\sigma3$ at score one by
$N=(1+h_1z,-1-h_2z,-\sigma(1+h_3z))$,
where $z=\Delta/(1-h_1d_1+h_2d_2+\sigma h_3d_3)\sim\Delta$.
All basis scores are at most one. The diamond representation bounds every extra score by $1+2tz$, so $B(N)\le1+2tz$. Directly,
\[
 N+(1+h_2z)V_\sigma=(z/d_1)e_1+O(tz).
\]
The mean value formula from $-(1+h_2z)V_\sigma$ to $N$ now gives
\[
 B(V_\sigma)\le 1-(2-o(1))\Delta . \tag{A1}
\]
Thus the two losses $1-x_i-\sigma y_i$ cannot both be $o(\Delta)$, since the rim pair already scores one.

\paragraph{Apex weights.}
For the opposite projected point $(-x_i,-y_i)$ the largest weight of apex 1 in a combination with the rim is
\[
 \min\left(1,\min_{\epsilon,\nu=\pm1}
 \frac{1-\epsilon x_i-\nu y_i}{1-(\epsilon d_2+\nu d_3)/d_1}\right)
 \le 2td_1 . \tag{A2}
\]
Indeed subtract the weight times the projected apex $(-d_2/d_1,-d_3/d_1)$ in the four diamond inequalities. A weight $\lambda$ has height $\lambda/d_1$ before the half-length shifts, hence $\lambda/d_1\le-\theta_i+t$ by the opposite upper lift. For a point limiting to the open edge only its edge numerator tends to zero, so its loss is $O(t\Delta)$. This excludes two open points by (A1).

\paragraph{One open point.}
Let $p_4^*=e_2$ and $p_5^*=(1-\lambda)e_2+\lambda e_3$, $0<\lambda<1$. Use $\sigma=1$ and $U_i=1-x_i-y_i$. Then $U_5=O(t\Delta)$ and $U_4\ge(2-o(1))\Delta$. The two lifts in the enumeration below give two tests. If $(-3,-4,-5)$ occurs, its limiting normal is proportional to $R$ by the edge and upper condition. The deficit of $-2$ is $O(tz)$ by the rim coefficient tending to one at $-2$ in a representation of $-4$. Along $-e_1$ all four score differences from $B$ have limiting derivative $2q$. The step of \hyperref[sec:25]{Section 25} contradicts uniqueness.

Otherwise both $(2,3,4)$ and $(3,4,5)$ occur. Write
$S_i=x_iS_2+y_iS_3+b_i z$ with
$b_i=x_i h_2+y_i h_3+\theta_i-h_i$.
At maximum score one, the first tie gives $b_4 z_A=U_4$ and $b_5z_A<U_5$. The second gives $b_i z_B=U_i+x_i D$ for $i=4,5$ where $D=1-S_2>0$. Both strict inequalities follow from the four-label test. Taking ratios yields $x_5U_4<x_4U_5$, impossible.

\paragraph{Vertex pairs.}
Both equatorial edge directions now give contact by choosing signs of the copies. Thus $|d_2^*+d_3^*|=|d_2^*-d_3^*|=q$, giving $d^*=(q,q,0)$ after signing and ordering. For both choices of $\sigma$, $(G^*)^TR'=(1-2q)w$ by the common maximizer, including when $2q=1$. Subtraction gives $(G^*)^Te_1=qw$, so the two unit vectors $w$ agree. Hence $G^*=(q,q-1,0)^Tw^T$.

If both copies tend to $e_2$, use the square coordinates $L=1-x-y$, $J=1-x+y$ and let $l=(d_1-d_2-d_3)/d_1$, $h=(d_1-d_2+d_3)/d_1$, with $l\le h$ by reflection. By (A2) each copy satisfies $L=O(tl)$ or $J=O(th)$; by (A1) the alternatives must differ. Call them $P_0,Q_0$ with
\[
 L_P=o(l),\ J_P\ge qh,\qquad L_Q\ge ql,\ J_Q=o(h).
\]
Consider the triangle on side $L=0$ in the disk and its central reflection. Cofaciality leaves the two copies and the respective apex $(2-l,2-h)$ or $(l,h)$ as possible third vertices. For $Z$ equal to $Q_0$ or either apex, $\xi=L_P/L_Z=o(1)$ and $\xi J_Z=o(h)$, since $l\le h$. Thus $\xi J_Z<J_P<2-\xi(2-J_Z)$: the triangle would strictly contain $P_0$. Both disks must choose $P_0$, causing cancellation.

\paragraph{A common quadratic test.}
Let $A=r-h_2 z$, $F=A^2-B^2$, and let $\mu$ be the Euclidean norm of its six coefficients. It is positive since $G^T$ is invertible and $F<0$ on nonzero vectors of the kernel of $A$. Pass to $F/\mu\to P_0$ of unit coefficient norm. Suppose either both copies tend to $e_3$, or $p_4^*=e_2,p_5^*=e_3$ and $S_4-S_2=o(\mu)$ at fixed normals.

For $r>|s|$, $z^*=q(s+r)>0$ and $A,B\to r-z^*>0$. If $|k|<r$, only the labels at $e_2$ can meet threshold eventually; hence $P_0\ge0$. For $|k|>r$, all labels at the signed third vertex strictly exceed threshold. If $P_0>0$, factoring $F$ gives a positive gap of order $\mu$ for 2, hence all labels at $e_2$ qualify too, giving four. Thus $P_0\le0$ there. The two linear forms $k-r$ and $k+r$ divide this quadratic, so $P_0=\lambda(r^2-k^2)$, $\lambda\ge0$. But $P_0\le0$ on $r=q(s+r)$ by approximating each vector by vectors of $\ker A$ (solve for $s$). At $r=1,k=0$ this forces $\lambda=0$, impossible.

\paragraph{One copy at each vertex.}
An actual triangle omitting 1 and containing a point limiting to $-e_2$ has limiting normal $(1,-1,k)$ in maximum norm by the upper condition. Its missing rim labels for copies have deficit $O(tz)$ as above; moving along $-e_1$ gives derivative $2q$ since $(G^*)^Te_3=0$. Thus each such copy needs its rim label. The finite test below gives 25 lifts. Reverse 3 and 5 together if needed. All contain $(-2,-3,-4)$ and one of $(2,3,5),(1,2,3)$. No sign is assumed for $d_3$.

Put $\Delta=d_1-d_2-d_3$, $U_i=1-x_i-y_i$. At the negative tie of maximum score one, $r=-1-h_2z$, $k=-1-h_3z$ and $s\le1+h_1z$. Thus $z\le(1+o(1))\Delta$ and
\[
 U_4=(x_4h_2+y_4h_3-\theta_4-h_4)z=O(t\Delta),
\]
by moving $-h_2U_4z$ to the left. Also $y_4>-U_4/2$ by the diamond.

Set $H(k)=F(V_k)=1-B(V_k)^2$. On $[1,2]$ its derivative is $O(\mu)$ by bounded substitution. By (A1), $H(1)\ge(4-o(1))\Delta$. At $k=1+U_5/y_5$, labels $2,3,5$ score at least one while 4 scores at least $1-U_4(1+U_5/(2y_5))$. Four-label exclusion gives $H(k)\le O(U_4)$. Subtraction yields $\Delta=O(U_5\mu)$ and $U_4=o(U_5\mu)$.

Write $L=S_3-S_2$ and $\beta_i=\theta_i+h_2-h_i+y_i(h_3-h_2)$. Then
\[
 S_i-S_2=-U_i r+y_iL+\beta_i z .
\]
At the specified positive tie with $r=1$, $L=0$ and $\beta_4z\le U_4$. Here either $U_5/z=\beta_5=o(1)$ or $z\to2q$ by the full facet. Thus $\beta_4\le o(\mu)$. At a tie of 4 with 2, $r>0$ and $-2r-2(h_3-h_2)z\le L\le0$. Using $y_4>-U_4/2$ gives $\beta_4\ge-tU_4$, so $\beta_4=o(\mu)$.

In 22 lifts $(2,-3,4)$ or $(2,4,-5)$ occurs. With $r=1$ its normal stays bounded and $k\to-1$ by cofaciality, so $L\to-2$ and $y_4=o(\mu)$. In the other three the star at 4 has neighbors $1,2,5$. The affine loss $1-x-y$ at these neighbors tends to two at 1, equals zero at 2 and equals $U_5$ at 5. The weights of 1 and 5 are thus $O(U_4)$ and at most $U_4/U_5$, giving the same conclusion. This proves the required score estimate for the quadratic test.

\paragraph{Disk checks.}
For the open and mixed cases use the signs $1,\pm2,\pm3,\pm4,\pm5$, imposing the missing-rim test only in the mixed case. The signed boundary consists of the four rim edges. Apply the tests of \hyperref[app:B]{Appendix B} with interior vertices $1,\pm4,\pm5$. Of 26 and 32 eligible triangles the tests give respectively two and 25 lifts. The script checks the face and star alternatives above.

\clearpage
\section*{Appendix B. The rank-one hexagon without an inverse bound}\label{app:B}\addcontentsline{toc}{section}{Appendix B. The rank-one hexagon without an inverse bound}
Use the moving notation of \hyperref[app:A]{Appendix A}, now $V=(r,s,k)$. Suppose
\[
 d^*=(\sigma,A_2,A_3),\quad A_2>0,\quad A_3\ge0,\quad
 \sigma=A_2+A_3\le1/2,\quad G^*=gw^T,\quad g=e_1-d^*
\]
with $w$ unit and $p_4^*=e_1$. We adapt \cite[Sections 3--5]{P5}, using a coefficient norm for both horizontal estimates.

\paragraph{Finite reduction.}
When $A_3>0$, a triangle with $-e_1$ in its carrier union has limiting normal $(-1,1,1)$ in maximum norm by the upper condition. If coordinate $l=2$ or 3 is absent, each rim label of an incident extra must be present. Otherwise its deficit is $O(tz)$ by \hyperref[sec:25]{Section 25} and moving along $-e_l$ raises all four differences with limiting derivative $2A_l>0$ since the gradient of $B$ tends to $-g$.

An open edge must meet $Q$ by \hyperref[sec:24]{Section 24} and therefore involves index 1: in $Q$ the last two components have the same weak sign and neither $e_2$ nor $e_3$ occurs up to sign. Exchange 2 and 3 to give the carrier $\{1,-2\}$ for label 5. The upper and overlap tests of \hyperref[sec:27]{Section 27}, exchanging 2 and 3 there, leave one lift. It contains $(2,-4,-5)$, missing $-1$ with coordinate 3 absent. This contradicts the preceding test. For vertex copies $p_5^*=e_j$, $j=1,2,3$, impose cofaciality, the above upper and missing-rim rules and nonoverlap. The eligible counts are $33,37,37$ and the lift counts are $0,8,8$. Exchange 2 and 3 for $j=2$.

In these sixteen lifts and the eight lifts for $A_3=0$, $j=3$ in \hyperref[sec:29]{Section 29}, the star of $-4$ consists of
\[
 (-1,2,-4),\quad(-1,3,-4),\quad(2,3,-4).
\]
There are also $(1,-2,3),(1,-3,-5)$ and a tie of 1 and 4. The triple $(-1,2,3)$ cannot qualify, by the tetrahedral boundary. We exclude this pattern including $A_3=0,\sigma=1/2$.

\paragraph{One horizontal line.}
Let $c=d_3>0$, $\Delta=d_2+c-d_1>0$, and use
\[
 N(k)=(-1,1-(\Delta+c(k-1))/d_2,k),\qquad d\cdot N(k)=0.
\]
The projected star gives $-p_4=-\alpha e_1+\beta e_2+\gamma e_3+\theta d$ with positive barycentric weights summing to one and $|\theta|\le t$ by the two lifts. Thus $\alpha\to1$. Put $b=\beta/d_2$, $J=\gamma-bc$.

At the normal tying $-1,2,3$ with $r=-1$ the other entries are $1+(h_i-h_1)z$, $i=2,3$, so $z\sim\Delta$. The missing triple gives $B>1-h_1z$. At the actual normal for $(2,3,-4)$, also with $r=-1$ by the limiting full facet, the other entries are $1+(h_i-h_1)z+E$, where $0\le\alpha E\le2tz$ by the star. Again $z\sim\Delta$, and $B\le1-h_1z+E$. Both normals are within $o(\Delta)$ of $R=(-1,1,1)$, so $B(R)=1-\Delta+o(\Delta)$. The gradient of $B$ tends uniformly to $-g$ on the shrinking segment to $N(1)$ because $(G^*)^TR\ne0$. Its second component tends to $A_2$, so the displacement $-(\Delta/d_2)e_2$ yields
\[
 B(N(1))=1-2\Delta+o(\Delta),\quad H(1)=(4+o(1))\Delta,
 \qquad H(k)=1-B(N(k))^2 .
\]
The triangle $(1,-2,3)$ cuts off $-2$ in projection. The horizontal functional $(1,-(d_1+c)/d_2,1)$ equals one at 1 and 3, exceeds one at $-2$, and is strictly below one at 4. Substitution gives $J>-b\Delta/2$.

Write $\ell(k)=p_5\cdot N(k)$, $m=\ell'\to1$, $p=(1-\ell(1))/m\to0$. If $p\le0$, the scores of $-1,3,5,-4$ at $N(1)$ are at least $1-b\Delta$, contradicting the bound on $B$. Thus $p>0$.

\paragraph{Coefficient control.}
Let $F=S_1^2-B^2$ using the linear expression $S_1=r-h_1z$ everywhere. Its coefficient norm $\mu$ is positive since $F$ is negative on nonzero vectors of $\ker S_1$. As $H=F\circ N$, $|H'|=O(\mu)$ on $[-2,2]$. At $k=1+p$ the labels $-1,3,5$ score at least one, and $-4$ scores $1-b\Delta+Jp\ge1-b\Delta(1+p/2)$. Thus $H(1+p)\le o(\Delta)$, giving
\[
 \Delta=O(p\mu)=o(\mu).
\]
For $v=\max(0,(1+\ell(-1))/m)=o(1)$ at $k=-1-v$ the labels $-1,2,-3,-5$ score at least one; for 2 use $d_1+c>d_2$. Hence $H(-1-v)<0$ and $H(-1)\le o(\mu)$.

Set $W=S_1-S_{-3}=r+k+(h_3-h_1)z$ and $A=h_1-h_4-\theta-b+J(h_3-h_1)$. Substitution gives
\[
 S_4-S_1=Az-b\Delta r-JW .
\]
At $(1,-3,-5)$ set $r=1$. On the tie line $W=0$ we have $k=-1+(h_1-h_3)z$ and $s=(z-d_1-ck)/d_2$. At zero this is $-N(1)$, where $S_{-5}-S_1=-mp$. Its slope tends to zero since the direction tends to $(0,1/A_2,0)$ and $p_5^*=e_3$. Thus at the tie $z_5>0$ we have $p/z_5=o(1)$ and $A\le b\Delta/z_5=o(\mu)$. At an actual tie of 1 and 4, $r>0$ and $0\le W\le2r+2(h_3-h_1)z$. Hence $Az=b\Delta r+JW\ge-b\Delta t z$. This proves $A=o(\mu)$ and $J\ge-o(\mu)$. At fixed $z^*>0$ we conclude
\[
 S_4\le S_1+o(\mu)\quad(k>-r),\qquad
 S_4\ge S_1-o(\mu)\quad(k<-r).
\]

\paragraph{The kernel-plane argument.}
Pass to $F/\mu\to P_0$ of unit coefficient norm. Write $L=r-d^*\cdot V$. For $r>|s|$, $|k|<r$ and $z^*>0$, $L>0$ since $2\sigma\le1$ and $A_2>0$. Only 1 and 4 can meet threshold eventually. The first score estimate implies $P_0\ge0$. For $r>|s|$, $k<-r$, $z^*>0$ we still have $L>0$ and both $-3,-5$ strictly exceed threshold. If $P_0>0$, then $S_1-B$ is at least a positive multiple of $\mu$ and 4 also qualifies, impossible. Thus $P_0\le0$. On $k=-r$ the axial product is $A_2(r+s)>0$ on this wedge. Hence $P_0=(r+k)D$ with $D$ linear.

The restriction to $\ker L$ is nonpositive since vectors there can be approximated by vectors in $\ker S_1$, where $F\le0$. The form $r+k$ does not vanish identically on this plane because the coefficient of $s$ in $L$ is $-A_2\ne0$. Two independent linear forms on the plane could both take value one. Therefore $D$ restricts to a nonpositive multiple of $r+k$, and
\[
 P_0=(r+k)(\lambda L-\kappa(r+k)),\qquad \kappa\ge0.
\]
At the limit of $-N(-1)$, $r=k=1$ and $L=1$, so $H(-1)\le o(\mu)$ implies $\lambda-2\kappa\le0$. At $(1,1,1)$ continuity from the positive wedge gives $(1-2\sigma)\lambda-2\kappa\ge0$. Subtracting $1-2\sigma$ times the first expression gives $-4\sigma\kappa\ge0$. Thus $\kappa=0$ even at $\sigma=1/2$. Nonnegativity at $(1,0,0)$ gives $\lambda\ge0$, while $\lambda-2\kappa\le0$ gives the reverse. The contradiction proves the exclusion.

\paragraph{Finite verification for both appendices.}
The program \texttt{check\_r06.py} forms a column of actual signed edges per eligible triangle and solves the rim boundary equation over the binary field. Enumerate its affine solutions of weight twelve. Require distinct reversal classes, odd alternating count, no edge multiplicity above two, interior degree at least three, and boundary rank eleven modulo reversal. Use \hyperref[sec:27]{Section 27}'s piece test on split facets. In the order of the two quadrilateral and three hexagonal cases the affine dimensions are $10,12,14,16,16$. This computation reads no companion tables.

\clearpage
\section*{Appendix C. A split approaching the other vertex}\label{app:C}\addcontentsline{toc}{section}{Appendix C. A split approaching the other vertex}
This argument completes the moving two-tie test of \hyperref[sec:33]{Section 33}. It uses neither \hyperref[th:30]{Theorem 30} nor the linear law. Let $\ell\to0$, $t=O(\ell)$, $\eta=t\ell$, $\rho=M/R\ge c t$ with fixed $c>0$. Use a quadrilateral with the signed edge $[e_2,e_3]$, $d_1>|d_2|+|d_3|$, copy 4 at 2 within $O(\eta)$, and split 5. Write
\[
 a=d_1,\qquad \Delta=a-d_2-d_3=O(\eta),\quad
 U_i=1-x_i-y_i,\qquad J_i=1-x_i+y_i .
\]
Here $a\sim\ell/2$. We show that the two-tie lift requires $\ell=O(t)$ and both $\|g_2\|,\|g_3\|$ bounded away from zero, where $g_i=G^Te_i$.

\paragraph{Incidences and losses.}
In addition to $(2,3,4),(3,4,5)$ this lift has
\[
                  (-2,-3,-5),\quad (-2,3,-4),\quad (1,2,-3).
\]
These are checked by \texttt{check\_r26.py} using the two edge lifts of \hyperref[app:A]{Appendix A}. The horizontal comparison of \hyperref[sec:33]{Section 33} and (A2) give
\[
 U_4\ge(2-o(1))\Delta,\quad U_4=O(\eta),\quad
 U_5\le2t\Delta,\quad x_5U_4<x_4U_5 .
\]
The last inequality follows by the two ratios in \hyperref[app:A]{Appendix A}. Therefore $x_5=O(t)$ and $y_5\to1$. This alone is consistent with $x_5/\eta\to\infty$.

For every cube vertex $v$, the three signed basis labels and copy 4 oriented to agree with 2 give
$B(v)=1-|v\cdot d|+O(\eta)$ by four-label exclusion and the support bound. Squaring and averaging against $v_i v_j$ gives
\[
 g_1\cdot g_j=-d_j+ad_j+O(\eta)\ (j=2,3),\qquad
 g_2\cdot g_3=d_2d_3+O(\eta).
\]

\paragraph{Two horizontal tests.}
The common-edge estimate gives $\|g_1\|=O(\ell)$ since $\sqrt\eta=O(\ell)$. Thus $\|g_2\|^2+\|g_3\|^2\to1$. On horizontal normals
\[
 V(r,k)=(-(d_2r+d_3k)/a,r,k)
\]
near $(1,\pm1)$ in the $(r,k)$ plane, $B$ tends uniformly to one on shrinking neighborhoods. Its two partial derivatives in absolute value are bounded respectively by $C(\|g_2\|^2+\ell)$ and $C(\|g_3\|^2+\ell)$ by the products above.

At $(1,1)$ the deficit $1-B$ is at least $(2-o(1))\Delta$. Increase $r$ by $2U_4$ and $k$ by $2U_5$. Both extras now score at least one since $x_4,y_5\to1$, $x_5>0$, $y_4=O(\eta)$ and $U_5=o(U_4)$. Four-label exclusion forces $B>1$. Absorbing the $O(U_5)$ term gives
\[
 \Delta\le C U_4(\|g_2\|^2+\ell),\qquad
 x_5\le C t(\|g_2\|^2+\ell).                                \tag{C1}
\]
At $(1,-1)$ put $l=a-|d_2-d_3|>0$. Interpolation between the two cube vertices as in \hyperref[sec:33]{Section 33} gives $1-B\ge(1-t)l(2a-l)/a$. Increase $r$ by $C_2\eta$ and decrease $k$ by $4x_5$, with fixed $C_2$ large. Copy 4 has initial loss $J_4=O(\eta)$ and the loss for $-5$ is $2x_5+U_5$. Both losses are covered since $x_5/\eta\to\infty$. Hence
\[
          l\le C(\eta+x_5(\|g_3\|^2+\ell)).
                                                               \tag{C2}
\]
In particular $\min(d_2,d_3)=(l-\Delta)/2=O(t)$ in absolute value.

\paragraph{If $t=o(\ell)$.}
The edge comparison gives $g_1=-a w+o(\ell)$ and $g_2+g_3=w+o(1)$ for a unit vector $w$. Taking products yields $\|g_j\|^2=d_j/a+o(1)$ for $j=2,3$. Thus one of these norms tends to zero after extraction. It remains to exclude a vanishing norm at either scale.

\paragraph{If $g_3\to0$.}
The product with $g_1$ gives $d_3=o(\ell)$ and $d_2\sim a$. By (C2), $l=a-d_2+d_3=o(t)$. At the tie $(-2,3,-4)$ the axial product at maximum score one is $O(l)$ by the first basis score. Substitution of the two basis scores into the copy gives $J_4=O(tl)$, moving the term proportional to $J_4 z$ to the left. At $(1,2,-3)$ the axial product at score one is asymptotic to $2a$. Write
\[
 b_i=x_i h_2+y_i h_3+\theta_i-h_i,\qquad
 b'_4=x_4h_2-y_4h_3+\theta_4-h_4 .
\]
There $b'_4 z\le J_4$, while $b_4>0$ by $(2,3,4)$. As $y_4=(J_4-U_4)/2$ and $b_4-b'_4=2y_4 h_3$, we get
\[
 U_4\le O(\ell)b_4=O(J_4)=o(t^2).
\]
Here the first inequality uses $(2,3,4)$, whose normal at score one is bounded by the basis scores. That tie also gives $b_5 z<U_5$, and $(3,4,5)$ gives $b_5>0$. Hence $b_5/b_4<U_5/U_4=O(t)$.

On the line $V_s$ below, both extras differ from the common score by $o(t^2)$ since $b_4\ell=O(J_4)$ and $S_i=x_i S_2+y_i S_3+b_i z$. This is impossible by the midpoint test below.

\paragraph{If $g_2\to0$.}
Now $d_2=o(\ell)$ and $d_3\sim a$. From (C1)--(C2), $x_5=o(t)$ and $d_2=o(t)$. Use
\[
 V_s=(s,1,1+(h_3-h_2)z_s),\qquad
 z_s=(as+d_2+d_3)/(1-d_3(h_3-h_2)),\quad |s|\le1/2 .
\]
Write $A_s=1-h_2z_s=S_2=S_3$ on this line. Here $b_4=O(t)$ by $U_4=O(\eta)$ and the diamond formula, and $0<b_5=O(t^2)$ by the same two ties as above.

Displace by $\pm C_3\eta e_2$. Then $S_3=A_s+o(t^2)$ and
\[
 S_5-S_3=-U_5 S_3+x_5(S_2-S_3)+b_5z=o(t^2).
\]
For fixed $C_3$ large, 2 and 4 lie strictly below these two scores at the lower displacement and strictly above at the upper one. This follows from their initial errors $O(\eta)$ and slopes tending to one. The norm derivative in coordinate two is $O(\|g_2\|^2+|d_2|+\eta)$ by the exact cube products. Thus coverage and four-label exclusion give
\[
              B(V_s)=A_s+O(\eta\|g_2\|^2)+o(t^2).
\]
If $\ell=O(t)$ this is already $A_s+o(t^2)$. Otherwise extract $t=o(\ell)$. The edge estimate with error $O(\sqrt\eta)$ yields
\[
 a\|g_2\|^2\le |d_2|+O(\eta+\ell^2\|g_2\|^2+\sqrt\eta\,\|g_2\|).
\]
Indeed subtract the two adjacent images and use their average to replace the common unit direction by $(g_2+g_3)/(1-a)$ up to $O(\sqrt\eta)$, using $\Delta=O(\eta)$.

Absorption gives $\|g_2\|^2=O(t/\ell)$ and hence $B(V_s)=A_s+O(t^2)$. The two endpoint images at $s=\pm1/2$ are $A_s e+O(t)$ where $e=G^TV_0/B(V_0)$, since their nonnegative norm deficits in direction $e$ sum to $O(t^2)$ by affinity. Subtracting and taking the product with $g_2$ gives
\[
 a|e\cdot g_2|\le O(|d_2|+\eta+t\|g_2\|)=o(t).
\]
Here the change in the third coordinate is $O(t\ell)$. Since
$B(V_0)e=g_2+(1+O(t\ell))g_3$, this gives $\ell\|g_2\|^2=o(t)$, improving the line estimate to $A_s+o(t^2)$.

\paragraph{Midpoint test.}
In the case $g_3\to0$ all four scores on this line are $A_s+o(t^2)$ and the remaining label is strictly below by a fixed gap. Thus the same norm estimate holds by coverage and four-label exclusion. Whenever $B(V_s)=A_s+o(t^2)$, the two endpoint images $a_-,a_+$ have deficits from their projections on $e$ summing to $o(t^2)$. Thus
\[
               \|\|a_+\|a_--\|a_-\|a_+\|=o(t).
\]
Pairing with $c_1$ gives $M(\|a_+\|+\|a_-\|)/2\le o(t)R$, contradicting $\rho\ge ct$. This completes the moving two-tie argument.

\paragraph{Order of use.}
For \hyperref[sec:33]{Section 33} we have $t=o(\ell)$, so the entire two-tie branch is excluded. For \hyperref[sec:49]{Section 49} only the case $\ell\asymp t$ and two nonvanishing norms can survive. The estimates in this appendix use the elementary cube products and midpoint identities directly, without the linear law or the later theorems on limiting pairs.

\clearpage
\section*{Appendix D. Checks on the compactness argument}\label{app:D}\addcontentsline{toc}{section}{Appendix D. Checks on the compactness argument}
\paragraph{Horizontal losses in \hyperref[app:C]{Appendix C}.}
At zero axial product the signed scores are just the signed projected center products. At the positive corner, after the displacements in (C1), the surpluses of 4 and 5 above one are respectively
\[
 (2x_4-1)U_4+2y_4 U_5,\qquad
 (2y_5-1)U_5+2x_5 U_4.
\]
The first is positive even for negative $y_4$ because $U_5/U_4=O(t)$ and $y_4=O(\eta)$. At the other corner the labels are $4,-5$. The surpluses in (C2) are
\[
 C_2\eta x_4-4x_5 y_4-J_4,\qquad
 (4y_5-2-C_2\eta)x_5-U_5 .
\]
Choose $C_2$ larger than twice a fixed bound for $J_4/\eta$ plus two. Since $x_4,y_5\to1$, $x_5=O(t)$, $x_5/\eta\to\infty$ and $U_5=O(t\eta)$, both surpluses are eventually positive. The first coordinate of $V(r,k)$ need not stay in the unit cube during the displacement. Only the initial interpolation uses the cube.

At $(-2,3,-4)$, substitution at score one gives
\[
 J_4(1+h_2z)=
       (h_2-h_4-\theta_4+y_4(h_2-h_3))z.
\]
At $(1,2,-3)$ the score of 4 is $1-J_4+b'_4 z$. In particular the coefficient of the signed third score is $-y_4$. The bound on $b_4$ follows from $b_4=b'_4+(J_4-U_4)h_3$, using $U_4\ge0$. These tests do not infer a contradiction merely from $x_5 U_4<x_4 U_5$ when $x_5$ can vanish.

\paragraph{Uniformity of the missing-label step.}
For the comparable-scale quadrilateral in \hyperref[sec:49]{Section 49} put $a=d_1$. On the upper normal in question $z=o(a)$ and $z>0$. When a fourth label is missing by $O(tz)$, $B\to1$ by the three active labels and four-label exclusion. Throughout the step of length $z/(2a)$ in direction $-e_1$ the axial product remains positive and the normal changes by $o(1)$. For each of the four labels the gain per unit step in score less threshold is
\[
 -p_{i1}+h_{|i|}a+\frac{V_1\|g_1\|^2+
          V_2 g_1\cdot g_2+V_3g_1\cdot g_3}{B(V)}
                      =2a+o(a).
\]
Here $p_{i1}=O(\eta)$ for these signed labels and $V_2d_2+V_3d_3=-a+o(a)$ in both applications. Thus the gain is $(1+o(1))z$ even for arbitrarily small positive $z$. The step uses no assumption that $\sqrt\eta=o(\ell)$.

\paragraph{The inverse bound.}
For either triple of rows used in \hyperref[sec:49]{Section 49}, call the two uniformly independent rows $b_1,b_2$ and the remaining row $b_3$. Their norms stay bounded. With $y$ the exceptional center divided by $R$, one has $\|y\|\le1$, $|b_3\cdot y|\ge c>0$ and $b_i\cdot y=o(1)$ for $i=1,2$. The projection of $b_3$ onto the first two rows has bounded coefficients by the lower Gram bound, hence has product $o(1)$ with $y$. Therefore
\[
 |\det(b_1,b_2,b_3)|\ge
       \|b_1\times b_2\|(c-o(1)).
\]
Inverting on $u$, not only on the bounded-center candidates, gives the lower bound for $M$. The third-center contradiction of \hyperref[sec:48]{Section 48}, which assumes $M\to0$, is not used in \hyperref[th:50]{Theorem 50}.

\paragraph{Finite stress test.}
In the physical coordinates of \texttt{audit\_r18.py} take the construction of \hyperref[sec:41]{Section 41} at $p=1/n$, $t=p^3$, $n=64,128,256,1024$. Multiply the fifth center height by $1+kp$, leaving its increment fixed. Then transform all endpoints by the diagonal map with entries $1+ip,1+jp,1$. This preserves parallelism and the length ratio. The grid in \texttt{search\_r27.py} includes both order-$p$ displacements and perturbations of orders $p^5,p^8$. No fixed optimal support is assumed.

For each placement compute all forty squared hull distances in rational arithmetic. Test projections onto vertices, open edges and triangle interiors by the supporting inequality. If none succeeds the distance is zero, since a nonzero closest point lies on an exposed face of dimension at most two. Process entire equal-weight blocks in descending order. The first block making the target (zero boundary, odd alternating parity) reachable gives the squared margin. The dimension of the kernel of the augmented columns at that threshold determines the number of optimal subsets, including ties.

\[
\begin{array}{c|r|r|r|c}
 n & \text{tested}&\text{unique twelve}&
 \text{multiple, ratio above }1/2&\text{largest eligible ratio}\\ \hline
 64&489&215&58&0.476563\\
 128&489&245&58&0.488281\\
 256&489&245&58&0.494141\\
 1024&489&245&58&0.498535
\end{array}
\]
The ratio is $M/(tR)$. Comparisons use its exact square, with rounding only in the last column. All 232 above-half cases had multiple optima. The script \texttt{audit\_r27.py} cross-checks 24 placements against the earlier projector and explicit binary cycles. The finite grid neither proves the limit nor rules out larger values at fixed positive spread. Even an isolated eligible value above one half would not refute the asymptotic theorem.

\clearpage
\section*{Appendix E. Rigidity at the leading coefficient}\label{app:E}\addcontentsline{toc}{section}{Appendix E. Rigidity at the leading coefficient}
\paragraph{Strictness for one horizontal contact.}
Under \hyperref[th:43]{Theorem 43} the limsup is strictly less than $1/2$ for each fixed pair of limiting centers. It suffices to consider a positive subsequential limit $L$ in the distinct-location boundary case of \hyperref[sec:46]{Section 46}. Use its orientation $H_-=-1/2$, so the preferred side is $v<0$. Fix paths on this subsequence. We show that
\[
 L\le \lambda_- S\tau/m=2\lambda_- (y/x)|\eta|\tau<1/2.
\]
Indeed $\lambda_-<x^2$ and $2xy|\eta|\tau\le1/2$, with zero right hand side if $\eta=0$.

Suppose first that the minus path has three edges. Except for the excluded paired returns, the group changing between its marks has a conflicting change or a smooth return in the plus square. Thus the minus endpoint estimates of \hyperref[sec:46]{Section 46} apply. If this group is a column, its gaps sum to $o(t\Delta)=o(\Delta^2)$, forcing a direct edge. For rows the sum is at most $(S/\rho_-+o(1))t\Delta$.

If the minus path is diagonal, each of its two changes separately has a conflict or a smooth plus return. Thus the same row estimate holds and both column gaps are negligible. In both cases
\[
 \liminf K_-\Delta/t\ge 2K_- L/\tau .
\]
A strict violation of the claimed bound would make this larger than $S/\rho_-$. The crossing criterion of \hyperref[sec:41]{Section 41}, with rows qualifying above and columns below their roots, then gives a direct edge or all four labels. In particular the diagonal test can be made in the minus square even when the plus path has three edges.

\paragraph{The remaining short path.}
If the minus path has one edge, the plus path has three. Its returning group has the other label $j$ at both minus marks. By (46a) both marks satisfy $\epsilon v<0$. Since the nonpreferred fraction tends to zero, this is impossible for $\epsilon=-1$. Hence the return is in the rows. The column changes conflict (identical directions in the two squares), giving negligible column gaps on the three-edge plus path and a direct edge. This completes the strictness proof.

\paragraph{Order of the estimates.}
The strict preferences here hold at finite indices. First extract the discrete paths and use the signs at the actual witnesses. For a smooth return, the two transverse errors are little-oh of their respective longitudinal lengths, so no ratio of those lengths is needed. In the horizontal chart with a middle witness use the full span first, as in \hyperref[sec:46]{Section 46}. More explicitly, if $D_s$ is that span in the rescaled variable and $d_s$ the absolute mark separation, the normalized fifth products have range at least $\tau D_s-o(D_s)$ and at most $\tau d_s+o(D_s)+O(1/R)$. Since $1/R=O(d_s)$ and $\tau>0$, this gives $D_s=O(d_s)$. Only the endpoint secant is used for the minus test. For the single edge the estimates at the two marks precede the preferred-side test. Coincident horizontal locations use the separate transverse graph in \hyperref[sec:46]{Section 46}.

\paragraph{Finite audit.}
The script \texttt{check\_r28.py} walks all 28 simple oriented paths including single vertices. Of 784 ordered pairs, the closure rule retains 144. The minus diagonal accounts for 48. A minus path of length three gives 40 row tests, 40 column tests and eight paired returns. The remaining eight split equally between the wrong side and the plus column test. The script also checks 4224 rational frame parameters. These computations check the choices and algebra only.

\paragraph{Consequence for arbitrary maximizing sequences.}
Consider unique optima of size twelve with $t\downarrow0$ and $M/(tR)\to1/2$. Use shortest half-length one. After signing, permutation and rotation to a fixed vertical axis, with choices allowed to vary with the index, the centers satisfy
\[
\begin{aligned}
 c_1,c_2&\longrightarrow(\sqrt2,0,0),\\
 c_3,c_4&\longrightarrow(0,\sqrt2,2),\\
 t c_5&\longrightarrow(0,0,2),\qquad
 M\longrightarrow1,\qquad tR\longrightarrow2 .
\end{aligned}
\]

\paragraph{Proof.}
From any subsequence apply \hyperref[th:50]{Theorem 50} and dilate by $1/2$ as in \hyperref[sec:49]{Section 49}. Reorient to nonnegative heights. \hyperref[th:40]{Theorem 40} excludes two nonhorizontal contacts, and the strict estimate above excludes exactly one. By \hyperref[th:42]{Theorem 42} the two radii are $1/\sqrt2$ and the heights are zero and one up to exchange. The horizontal directions are orthogonal by \hyperref[sec:44]{Section 44}. Signing the zero-height pair if needed permits the indicated orientation by a rotation. The limiting distance test of \hyperref[sec:43]{Section 43} gives $m=1/2$ in these dilated units. The fifth direction is perpendicular to both independent horizontal normals by the two opposite marks in each square, hence vertical up to sign. Undoing the dilation gives $M\to1$, and the assumed ratio gives $tR\to2$.

For precision, minimize the maximum Euclidean error in the displayed five center targets (scaling only the last center by $t$) over the finite choices and rotations aligning the axis. This minimum exists by compactness. A subsequence with error bounded away from zero would contradict the extraction just proved. The scalar limits hold by the same subsequence argument.\hfill$\square$

This is a necessary limiting shape. It gives no convergence rate and does not guarantee uniqueness or attainment for arbitrary perturbations of the shape. From the verification root (the outer \texttt{anc/} directory) run \texttt{python3 audit/replay28.py} to reproduce the path table.

\clearpage
\section*{Appendix F. Which length differences must be maximal?}\label{app:F}\addcontentsline{toc}{section}{Appendix F. Which length differences must be maximal?}
Use the maximizing sequences of \hyperref[app:E]{Appendix E}. Rotate the axis to the vertical and use shortest full length one as in \hyperref[sec:41]{Section 41}. Call the pairs at limiting heights zero and one the low and high pairs. Index them as rows and columns respectively. For each pair write $g$ for its absolute length difference and $V$ for the vertical difference of lower endpoints, long minus short. Thus $0\le g\le t$.

\paragraph{Necessary conditions.}
For the low pair
\[
 g/t\longrightarrow 1,\qquad
 \min\{|V|,|V+g|\}=o(t).
\]
The horizontal difference of its endpoints is $o(t)$. In particular one pair of corresponding endpoints coincides to first order. The longer and shorter lengths are $1+t-o(t)$ and $1+o(t)$. For the high pair, oriented to positive height, whenever both shortest paths have at least two edges, we also have
\[
 g/t\longrightarrow1,\qquad V+g=o(t)
\]
and horizontal difference $o(t)$. This latter statement is along any such subsequence. A single edge on one side allows a smaller high gap.

\paragraph{The local cost.}
Fix discrete choices on a subsequence and extract all bounded normalized quantities as needed. In \hyperref[sec:44]{Section 44} we have $m=\lambda=\rho=\kappa=1/2$, with preferred sides $\sigma v>0$. The common preferred slope has magnitude one, so $K=2$ in either square. For a mark span $\Delta$, the fifth comparison gives $\liminf\Delta/t\ge1$ since $tR\to1$. Write $s$ for the absolute endpoint contrast secant of a changing group, measured per unit $v$. The sum of its two endpoint root gaps is at most $(2+o(1))s\Delta$. This follows from the opposite signs and the transverse derivatives at the roots.

For a three-edge path the changing group must have
\[
                 \liminf s/t\ge1.
\]
Otherwise the sum is less than $(2-\epsilon)\Delta^2$ on a subsequence, giving a direct edge by \hyperref[sec:41]{Section 41}. The same lower bound holds on a diagonal if the other group's endpoint secant is $o(t)$, since all four cells then qualify at a common tilt under the same strict inequality. If $s\le t+o(t)$ in either test, necessarily $s/t\to1$ and $\Delta/t\to1$ by that argument.

\paragraph{Two paths of length at least two.}
Exclude paired returns by \hyperref[sec:44]{Section 44}. In every group tested below there is a direction conflict or a return, so \hyperref[sec:44]{Section 44} gives
\[
 -g-o(t)\le V\le o(t)
\]
and the horizontal difference is $o(t)$. The nonpreferred fraction tends to zero on each full mark interval. Therefore, removing the column orientation factor, the signed endpoint secants for changes are
\[
\begin{array}{c|cc}
 &+&-\\ \hline
 \text{low}& V+o(t)&V+g+o(t)\\
 \text{high}& V+o(t)&V+o(t).
\end{array}
\]
Each row uses its own pair's parameters. A low change on a three-edge path thus forces $g/t\to1$ and either $V=o(t)$ or $V+g=o(t)$. A high change on such a path forces $g/t\to1$ and $V+g=o(t)$.

Two conflicting high changes have negligible secants because the oriented signs oppose. Two conflicting low changes have absolute secants summing to at most $t+o(t)$. Thus two diagonals are impossible by applying the diagonal test to the low group in both squares. Two three-edge paths changing the same group are likewise impossible. If they change different groups, both necessary estimates follow immediately.

With a diagonal and a three-edge path, the three-edge change conflicts with the corresponding diagonal change, so it must be low. Its saturation leaves the low diagonal secant $o(t)$. The high diagonal change faces a return in the other square. The diagonal test now forces its saturation too. These arguments use preferred fractions only over whole mark intervals. The two short pieces of a return need no such estimate.

\paragraph{One short path.}
The other path has three edges. By signing the low group if needed, make the long path plus. Temporarily use its changing group as rows, as in \hyperref[sec:44]{Section 44}. This exchange preserves the plus square. In the minus square orient again by positive rows and order the marks by increasing $v$. The row changes conflict. If the changing group is low, its plus secant is $V+o(t)$ and the same saturation proof applies, using the conflict bound for $V$ even though the other interval is short.

Suppose instead that the changing group is high. In the temporary notation $p=1,q=0$. Let $w$ be the limiting fraction of the minus mark interval below zero. The plus fraction tends to zero, so the conflicting secants force $-gw-o(t)\le V\le o(t)$. Saturation requires $w=1$.

But the short-interval argument of \hyperref[sec:45]{Section 45} gives $w=0$. To check its use at zero height, the two row roots differ at the marks by $O(t\Delta_-)$ by the conflict estimate. The common marked column therefore has both surpluses at least $-O(t\Delta_-)$. A positive slack comparable to $\Delta_-$ would allow both rows and this column to be made strict with slack of that order. The $O(\Delta_-)$ transverse move costs $o(R\Delta_-)$ in fifth score, recovered by moving outward a small fixed fraction of $\Delta_-$ in $v$, contradicting four-label exclusion. Hence both endpoint surpluses are $o(\Delta_-)$. The limiting minus surplus derivatives are now $4$ below zero and zero above, giving $4w=0$ by integration. This excludes a high change. Undoing the signing can interchange upper and lower alignment for the low pair. Subsequence extraction proves the stated necessary conditions.

\paragraph{A continuous range for the high gap.}
Keep the lower endpoints, fifth center and direction of \hyperref[sec:41]{Section 41}. Replace the increment factors by
\[
             (1+t,1,1+\alpha t,1,1),\qquad
             4/5\le\alpha\le1,\quad 0<t\le2^{-18}.
\]
Then the optimum is unique with twelve faces and $M/(tR)\to1/2$, uniformly in $\alpha$. The common direction length tends to one, so normalization gives high gap exactly $\alpha t$.

Indeed segment 3 grows by inclusion with $\alpha$. Every signed hull distance is therefore nonincreasing. With $p=t^{1/3}$ the certificate verifies
\[
 \begin{aligned}
 4w_f(1)^2&>1+3p^{11}/20 &&(f\in J),\\
 4w_f(4/5)^2&<1+3p^{11}/20 &&(f\notin J).
 \end{aligned}
\]
Here $J$ is the twelve-face set in \hyperref[sec:41]{Section 41}. Thus the same strict separation holds throughout the interval. In the doubled coordinates the program uses the new common threshold in the inside norm and outside weighted tests. For outside midpoint tests it retains the stronger original upper bound. Substitution as in \hyperref[sec:41]{Section 41} gives 139 positive coefficient tests and 31 supporting identities. Only the full set detects among the 4096 subsets. The midpoint on face zero and the fifth center give the same uniform limits as in \hyperref[sec:41]{Section 41}.

\paragraph{Audit and scope.}
Run \texttt{python3 audit/replay29.py} from the verification root with SymPy and assertions enabled. Among 144 closures the path tests leave eight low changes opposite a single edge, 32 low changes opposite a diagonal and 32 pairs of different three-edge changes. These are counts before any existence test. \hyperref[app:G]{Appendix G} gives the exact transition for this construction. Neither the finite enumeration nor the certificate checks the limiting necessity proof.

\clearpage
\section*{Appendix G. The exact transition in the one-parameter family}\label{app:G}\addcontentsline{toc}{section}{Appendix G. The exact transition in the one-parameter family}
Extend the construction at the end of \hyperref[app:F]{Appendix F} to $0\le\alpha\le1$, holding the lower endpoints fixed. Write $p=t^{1/3}$, $0<p\le1/64$. In the zero-based face order of \hyperref[sec:41]{Section 41} put
\[
 J'=(J\setminus\{15,22,37\})\cup\{18\}.
\]
There is a unique transition $\alpha_*(p)$, determined by equality of the distances on faces 18 and 22, with
\[
 \frac34-\frac{p^2}{16}<\alpha_*(p)<\frac34-\frac{p^2}{32},
 \qquad
 \alpha_*(p)=\frac34-\frac9{256}p^2+O(p^3).
\]
The complete list of maximizing detecting subsets is
\[
\begin{array}{c|ccc}
 &\alpha<\alpha_*&\alpha=\alpha_*&\alpha>\alpha_*\\ \hline
 \text{supports}&J'&J',\,J&J\\
 \text{sizes}&10&10,\,12&12
\end{array}
\]
In particular $3/4$ works for every allowed spread and is the least fixed fraction that works for all sufficiently small spreads in this family. At a given spread the lower threshold is open. No universal lower bound on the high gap follows.

\paragraph{Reduction to two faces.}
Write $d_i=4w_i^2$ in the physical units of \hyperref[sec:41]{Section 41}. The certificate below gives $d_{22}>1$ independently of $\alpha$. The other eleven faces of $J$ have $d_i(1)>d_{22}$, while all faces outside $J\cup\{18\}$ have $d_i(0)<1$. Inclusion of segment 3 makes every distance nonincreasing in $\alpha$. Among all $8192$ subsets of these thirteen faces the binary tests accept exactly $J$ and $J'$. Thus comparison with $d_{22}$ suffices, including equality. For the twelve-face regime the margin is exactly $w_{22}$, and the limits in \hyperref[app:F]{Appendix F} persist since the fifth center is unchanged.

\paragraph{Certificate for the transition.}
Multiply the doubled, rotated endpoints of \hyperref[sec:41]{Section 41} by $K=t(1-3p)(4-15p)$. For each of faces $(1,-3,5)$ and $(1,-4,5)$ take $A,B,C$ to be the lower endpoint of 1, the negative of the upper endpoint of 3 or 4 respectively, and the lower endpoint of 5, in these scaled coordinates. Put
\[
 N=(B-A)\times(C-A),\qquad h=N\cdot A.
\]
Use $(R,T)=(h^2,N\cdot N)$ for face 18 and $(r,s)$ for face 22. On $7/10\le\alpha\le3/4$ both projections have positive barycentric weights. The test $h(N\cdot X-h)\ge0$ for each signed endpoint $X$ proves support. Therefore
\[
 d_{18}-d_{22}=\frac{F}{TsK^2},\qquad F=Rs-rT.
\]
The program verifies $RT_\alpha-R_\alpha T>0$, as well as $F>0$ at the proposed lower bracket and $F<0$ at the upper one. This proves a single crossing on this strip. Monotonicity extends the strict signs to its exterior. In the polynomial normalization just specified,
\[
\begin{aligned}
 F(p,\alpha)&=402653184(3/4-\alpha)p^{29}+O(p^{30}),\\
 F(p,3/4)&=-14155776p^{31}+O(p^{32}),\\
 TsK^2&=268435456p^{18}+O(p^{19}).
\end{aligned}
\]
Apply the mean value theorem in $\alpha$ to $F/p^{29}$, a polynomial whose derivative tends uniformly to $-402653184$. This gives the expansion above. At $3/4$ the separation $d_{22}-d_{18}$ starts at order $p^{13}$, explaining why a fixed separation on the $p^{11}$ scale loses this case.

\paragraph{Remaining faces and exact sign checks.}
For the other inside faces the perpendicular projection to the indicated affine span provides a supporting lower bound. Its membership in the hull is unnecessary for this direction. For each outside face other than 18 the code uses either a midpoint of two signed centers or a convex combination on a segment or triangle. The weights and the upper bound are checked after clearing positive denominators. The endpoint choices are in \texttt{check\_r29.py}, with the new comparisons in \texttt{check\_r30.py}.

For each polynomial on the strip substitute
\[
 \alpha=\frac{14+15z}{20(1+z)},\qquad
 p=\frac{x}{64(1+x)}.
\]
Clear the first denominator to the degree in $\alpha$. For each coefficient of $z$, remove its initial power of $p$ and clear the second denominator to its remaining degree. All coefficients of the resulting univariate polynomials are strictly positive. The extreme coefficients include both closed ends in $\alpha$ and the upper endpoint in $p$. The ledger contains 176 positive rows and 34 supporting identities.

\paragraph{Numerical cross-check.}
A separate rational hull projector brackets the root by 48 bisections within the proved interval, then solves the binary optimization at both resulting endpoints and at $0,3/4,1$.
\[
\begin{array}{r|c|c}
 1/p&\alpha_* \text{ (rounded)}&(3/4-\alpha_*)/p^2\\ \hline
 64&0.749987744704&0.050198\\
 128&0.749997374938&0.043009\\
 256&0.749999402398&0.039164\\
 1024&0.749999965502&0.036174\\
 65536&0.749999999992&0.035172
\end{array}
\]
Run \texttt{python3 audit/replay30.py} from the verification root with SymPy and assertions enabled. Exact rational brackets are in \texttt{audit/roots30.csv}. The samples supplement the polynomial proof.

\clearpage
\section*{Appendix H. Moving the third lower endpoint}\label{app:H}\addcontentsline{toc}{section}{Appendix H. Moving the third lower endpoint}
The fraction $3/4$ in \hyperref[app:G]{Appendix G} depends on fixing the lower endpoint. We now lower the limiting threshold to $1/2$ and determine its first correction for a class of translations retaining the same support $J$.

\paragraph{Construction.}
Keep $p=t^{1/3}$, $0<p\le1/64$, and the increment factors of \hyperref[app:G]{Appendix G}, including $1+\alpha t$ on segment 3, $0\le\alpha\le1$. Use the rotated, doubled coordinates $(l,s,2z)$ of \hyperref[sec:41]{Section 41}. Translate both endpoints of segment 3 by
\[
 (0,bp^{11},cp^7),\qquad
 b=\frac38-\frac{1281}{2048}p-12p^2,\qquad
 c=\frac12-\frac{33}{16}p-10p^2 .
\]
All other segments remain unchanged. There is one switching value $A(p)$ with
\[
 \frac12+\frac25p<A(p)<\frac12+p,\qquad
 A(p)=\frac12+\frac{427}{1024}p+O(p^2).
\]
Above it $J$ alone is optimal, below it $J'$ alone is optimal, and at equality exactly these two supports tie. Hence every fixed $\alpha>1/2$ up to one works for all sufficiently small $t$. In particular $3/5$ works throughout the stated range. Even the varying choice $\alpha=1/2+p$ gives a unique twelve-face optimum with
\[
          M/(tR)\longrightarrow1/2,\qquad g_{\rm high}/t\longrightarrow1/2
\]
after shortest-full-length normalization. Indeed the margin in the original physical units is the unchanged distance on face 22, the fifth center still determines $R$ for small $t$, and the length ratios are unchanged by translation.

\paragraph{Certificate.}
Use $d_i=4w_i^2$ and the plane data of \hyperref[app:G]{Appendix G} for the translated endpoints. As before $d_{22}>1$ and every other face of $J$ at $\alpha=1$ has larger squared distance. At $\alpha=0$ every face outside $J\cup\{18\}$ is strictly below $d_{22}$. Here the direct comparison to $d_{22}$ matters for face 31, which can exceed one. The midpoint tests still use one as the upper bound. The translations are fixed at each $p$, so the hull inclusion argument and the binary enumeration in \hyperref[app:G]{Appendix G} apply unchanged.

For $2/5\le\alpha\le3/5$ the same signed endpoints give the projections on faces 18 and 22. The support, barycentric and derivative tests of \hyperref[app:G]{Appendix G} hold with $\alpha=(8+12z)/(20(1+z))$. With the same positive denominator $TsK^2$ and numerator convention $F=Rs-rT$ for the difference, the new data give
\[
\begin{aligned}
 F(p,\alpha)&=402653184(1/2-\alpha)p^{29}+O(p^{30}),\\
 F(p,1/2)&=167903232p^{30}+O(p^{31}).
\end{aligned}
\]
The signs at $1/2+2p/5$ and $1/2+p$ are respectively positive and negative. The derivative of $d_{18}$ is strictly negative on this strip. Outside it monotonicity suffices. Applying the mean value theorem to $F/p^{29}$ yields the claimed expansion.

\paragraph{Local optimality for the prescribed support.}
Allow arbitrary bounded $b,c$ in the same translation, possibly varying with $p$. If $J$ is uniquely optimal, then for some constant $C$ depending only on a bound for $|b|+|c|$ and all sufficiently small $p$,
\[
                  \alpha\ge\frac12+\frac{427}{1024}p-Cp^2 .
\]
In particular the correction in the construction is sharp to first order: taking $\alpha=A(p)+p^2$ realizes it with strict uniqueness for small $p$.

\paragraph{Two competitors.}
Besides $J'$ one has the detecting set
\[
          (J\setminus\{27,35,36\})\cup\{31\}.
\]
Both binary tests can be checked directly. If either added face reached the minimum over $J$, the corresponding competitor would match or exceed it. Thus $d_{18}<d_1$ and $d_{31}<d_1$ are necessary. For $D_i=(d_i-1)/p^{11}$ the expansions are
\[
\begin{aligned}
 D_1&=\tfrac3{16}-b+\tfrac34c+\tfrac{1887}{2048}p+O(p^2),\\
 D_{18}&=\tfrac{21}{16}-\tfrac32\alpha-b+O(p^2),\\
 pD_{31}&=c-\tfrac12+(\tfrac{33}8-b-3c)p+O(p^2).
\end{aligned}
\]
For reproducibility the zero-based endpoint triples in signed face order are $(1,3,4),(0,3,4),(1,2,4)$ respectively, listing each segment from its original lower to upper endpoint before signing. The barycentric numerators and all off-triangle supporting products have positive constant leading coefficients in $p$. The scaled denominators have leading terms $65536p^{24}$ for face 1 and $65536p^{12}$ for the other two. Polynomial division therefore gives uniform remainders on bounded parameter sets.

Subtracting $pD_1$ from $pD_{31}$ gives
\[
 (1-15p/4)(c-1/2)+33p/16\le O(p^2).
\]
Consequently $c\le1/2-33p/16+O(p^2)$. Substituting into $D_{18}<D_1$ gives the stated lower bound, since
\[
 \frac23\left(\frac34\frac{33}{16}-\frac{1887}{2048}\right)=\frac{427}{1024}.
\]
This argument requires the original support $J$ and the two specified translation scales. It gives no lower bound for unrestricted changes of the geometry.

\paragraph{Independent numerical check.}
For the displayed construction, a rational projection algorithm bisects the interval for $A(p)$ 48 times. At both resulting endpoints and at $0,1/2,3/5,1$ it computes all forty squared distances and solves the binary problem including ties. In increasing order of the tested fractions, the six optimum sizes are $10,10,10,12,12,12$, each with a single support.
\[
\begin{array}{r|cc}
 1/p&A(p)\ \text{(rounded)}&(A(p)-1/2)/p\ \text{(rounded)}\\ \hline
 64&0.508462157825&0.541578\\
 128&0.503744504120&0.479297\\
 256&0.501750575823&0.448147\\
 1024&0.500414825775&0.424782\\
 65536&0.500006364653&0.417114
\end{array}
\]
The limiting scaled correction is $427/1024=0.4169921875$. The table illustrates the approach from above. The sign proof, rather than extrapolation from the samples, determines the threshold.

\paragraph{Reproduction.}
Run \texttt{python3 audit/replay31.py} from the verification root with assertions enabled and SymPy available. The interval ledger contains 176 strict coefficient rows and 34 supporting identities. The program checks all 8192 subsets of the thirteen candidates. The local calculation checks the two competing ten-face sets separately, including the one using face 31. In \texttt{audit/local31.csv} the variable $a$ denotes $\alpha$. The rational bounds in \texttt{audit/roots31.csv} accompany the rounded values.

\clearpage
\section*{Appendix I. The remaining horizontal displacement}\label{app:I}\addcontentsline{toc}{section}{Appendix I. The remaining horizontal displacement}
Keep \hyperref[app:H]{Appendix H}'s geometry, but translate segment 3 in doubled coordinates by
\[
              (\delta,bp^{11},cp^7),\qquad \delta=o(1),
\]
where $b,c$ remain bounded, $p=t^{1/3}$ and $0\le\alpha\le1$. No initial rate in powers of $p$ is imposed on $\delta$. Put
\[
             B(p)=\frac12+\frac{427}{1024}p+\frac{1367}{384}p^2 .
\]
If $J$ is uniquely optimal, then $\delta=O(p^7)$ and
\[
                       \alpha\ge B(p)-O(p^3).
\]
The two displayed correction coefficients are sharp in this class. In particular a vanishing shift in this additional coordinate does not permit a fixed fraction $1/2$ or less for $J$ at all sufficiently small spreads.

\paragraph{Five tests from competing supports.}
Write $d_i=4w_i^2$ as before. Each row below deletes three members of $J$ and adds a single face, giving a detecting ten-face set by direct binary addition.
\[
\begin{array}{c|c|c}
 \text{added}&\text{deleted}&\text{necessary comparison}\\ \hline
 5&1,15,27&d_5<d_{17},d_{28}\\
 16&0,8,28&d_{16}<d_{22}\\
 18&15,22,37&d_{18}<d_1\\
 29&0,9,17&d_{29}<d_{22}\\
 31&27,35,36&d_{31}<d_1
\end{array}
\]
Indeed every added face must lie strictly below the minimum on $J$. The first step uses the unchanged faces 5 and 22 to control the translation before expanding in the new parameter.

\paragraph{Forcing the scale.}
For $i=16,17$ the signed triples are $(1,3,\pm5)$. In doubled coordinates their closest points converge to $(1,0,0)$ both at zero displacement in the first coordinate and at $\delta=o(1)$. To see this, average the two lower endpoints of 1 and 3 for an upper bound tending to one on the distance. In a closest convex combination the total weight of segment 5 is $O(t)$ by its vertical coordinate and boundedness of the other two segments. The first coordinate therefore tends to one. The other two coordinates must tend to zero. Since the second coordinates on 1 and 3 tend to $1,-1$, the weight on 3 tends to $1/2$.

Transport the minimizing weights at zero to the displaced endpoints and the minimizing weights at the displacement back to zero. The change of the point is the first unit vector times the weight on 3 times the signed displacement. Expanding squared norms in both comparisons gives
\[
                  d_i(\delta)-d_i(0)=\delta+o(|\delta|).
\]
The zero case is exact. At $\delta=0$ the expansions below with $e=0$ give $d_{16},d_{17}=1+O(p^7)$, whereas $d_5,d_{22}=1+O(p^{11})$. For positive displacements use $d_{16}<d_{22}$, and for negative displacements use $d_{17}>d_5$. This proves the claimed rate without a nondegeneracy assumption on the moving minimizers.

Now write $\delta=ep^7$, with $e$ bounded. In the order $16,17,28,29$, the vector of $(d_i-1)/p^7$ is
\[
 e{\bf 1}+\left(\tfrac12-\tfrac32p\right)(-1,1,1,-1)
       +\frac{p^2}{2048}(463,-545,463,-545)+O(p^3).
\]
In particular $e$ lies between $-1/2+3p/2+545p^2/2048$ and $1/2-3p/2-463p^2/2048$, up to errors of order $p^3$.

\paragraph{Eliminating the displacement.}
Put $q=c-e$ and $D_i=(d_i-1)/p^{11}$. The next terms in the projection formulas give
\[
\begin{aligned}
 D_1&=\tfrac3{16}-b+\tfrac34q+\tfrac{1887}{2048}p
           +(\tfrac{111}{256}q-\tfrac{299}{256})p^2+O(p^3),\\
 D_{18}&=\tfrac{21}{16}-\tfrac32\alpha-b+
               (\tfrac{63}{1024}-\tfrac9{128}\alpha)p^2+O(p^3),\\
 pD_{31}&=q-\tfrac12+(\tfrac{33}8-b-3q)p
                        -\tfrac{2041}{2048}p^2+O(p^3).
\end{aligned}
\]
The remaining controls have $D_5=-3/16+O(p)$ and $D_{22}=3/16+O(p^2)$. All expansions are uniform on bounded parameter sets. For each of these nine faces the endpoint indices from \hyperref[app:G]{Appendix G}'s code give a triangle with positive barycentric numerators and positive off-triangle support products at leading order. These leading coefficients and those of the squared-distance denominators are positive constants. Dividing the resulting polynomials proves the expansions, including for varying bounded parameters.

From $p(D_{31}-D_1)<0$,
\[
 (1-15p/4)(q-1/2)+33p/16-3928p^2/2048\le O(p^3).
\]
Thus $q\le1/2-33p/16-1489p^2/256+O(p^3)$. In $D_1-D_{18}>0$ the coefficient of $q$ is positive. Substituting this upper bound gives
\[
 0< (3/2+9p^2/128)(\alpha-1/2)
          -1281p/2048-1367p^2/256+O(p^3).
\]
This proves the lower estimate. The cancellation of $b$ and the occurrence of $c,e$ only through $q$ are essential here.

\paragraph{A matching example.}
Choose
\[
 \begin{aligned}
 e&=1/4,\\
 b&=3/8-1281p/2048-43p^2/8-200p^3,\\
 c&=3/4-33p/16-1489p^2/256-100p^3 .
 \end{aligned}
\]
For every $0<p\le1/64$ the transition $A_I(p)$ satisfies
\[
             B(p)< A_I(p)<B(p)+160p^3.
\]
As in \hyperref[app:G]{Appendix G}, below the transition only $J'$ is optimal, above it only $J$ is optimal, and at equality both and only these two sets are optimal.

Indeed the \hyperref[app:H]{Appendix H} tests at $\alpha=0,1$ again isolate $J$ and face 18 by comparison with face 22. The signed projections on faces 18 and 22 and the strictly decreasing distance on 18 are certified on $[2/5,3/5]$. In the notation of \hyperref[app:G]{Appendix G}, the strict polynomial tests now use $F(p,B(p))>0$ and $F(p,B(p)+160p^3)<0$. Both arguments lie in the strip. Inclusion extends the signs outside it. Taking $\alpha=B(p)+160p^3$ proves sharpness through second order with strict uniqueness and $M/(tR)\to1/2$ by the unchanged face 22 and fifth center.

\paragraph{Checks and scope.}
Run \texttt{python3 audit/replay32.py} from the verification root. The three tables record the 210 interval checks, the nine local expansions and the rational transition brackets. At $p=1/64$ the transition is approximately $0.507892525$, compared with $0.508462158$ in \hyperref[app:H]{Appendix H}. The construction also changes $b,c$, so the numerical improvement cannot be attributed to the extra coordinate alone. The necessity proof concerns $J$ and the specified rates in the other two coordinates. It does not settle the unrestricted high gap.

\clearpage
\section*{Appendix J. Recovering all three displacement scales}\label{app:J}\addcontentsline{toc}{section}{Appendix J. Recovering all three displacement scales}
Keep the coordinates, length factors and four fixed segments of \hyperref[app:I]{Appendix I}. Translate segment 3 by $H=(x,y,z)$ in the doubled coordinates. We remove the rate assumptions on the translation.

\paragraph{Claim.}
If $J$ alone is optimal and the translated third center is $O(1/t)$, then
\[
            x=O(p^7),\qquad y=O(p^{11}),\qquad z=O(p^7).
\]
Consequently the sharp lower estimate $\alpha\ge B(p)-O(p^3)$ of \hyperref[app:I]{Appendix I} holds here too. In particular the fixed fraction $1/2$ cannot work for this support at sufficiently small spreads. If $H=o(1)$ is given, the proof below skips the compactness step entirely.

\paragraph{Quantifiers.}
Fix $L>0$ in the center bound $\|c_3^{\rm moved}\|\le L/t$ in doubled coordinates. The constants and smallness threshold in the claim may depend on $L$ but are common to all admissible translations and $\alpha\in[0,1]$. Indeed failure would give $p_n<1/n$ with the largest of $|x|/p^7,|y|/p^{11},|z|/p^7$ exceeding $n$. We argue along such arbitrary sequences. All extractions preserve this divergence. No positive lower bound on the optimality gap is imposed.

\paragraph{Compactness step.}
Write $m$ for the margin in doubled units and $d_i$ for the squared face distances there. The five competing sets of \hyperref[app:I]{Appendix I} give
\[
       d_5<m^2=\min_{i\in J}d_i\le d_{22},
       \qquad d_{16},d_{18},d_{29},d_{31}<m^2 .
\]
Thus $m\to1$ by the fixed faces 5 and 22. The assumed center bound gives the positive linear scale of \hyperref[th:50]{Theorem 50}. The common length normalization changes by a factor tending to one. From every subsequence extract the two finite pairs of that theorem. The escaping center must be 5. Centers 1 and 2 tend to $(1,1,0)$ and center 4 to $(1,-1,2)$, distinct even up to sign. Hence center 3 must converge to the limit of 4 up to sign. The negative choice would give distance tending to zero on face $15=(1,-3,-4)$ by the signed center midpoint. This proves $H=o(1)$ by subsequence extraction, since the untranslated center has the same positive limit.

\paragraph{The return in the negative square.}
Choose margin witnesses for faces $35,1,22$, in this order. Their labels are
\[
                  (2,-4,-5),\quad (1,2,-3),\quad (1,-4,5).
\]
Their unit normals tend to $(0,1,0)$: the selected upper row and reflected lower column have midpoint tending to this unit vector and both products are at least $m$. Normalize the functionals to $(u,1,v)$ and write $w=tu/2+2v$ for the product with the increment direction.

At the outer witnesses $-3$ fails by faces 31 and 18, respectively. At the middle one $-4$ fails by face 5, and both fifth signs fail by faces 31 and 18. The scores of $-3,-4$ (minimum product minus $m$ times the functional norm) are uniformly Lipschitz in $v$ and strictly decreasing in $u$ with slopes tending to $-1$ on both branches. Their opposite changes in qualification give $|\Delta u|\le C|\Delta v|$ on each consecutive interval. The positive fifth score increases from the middle to the last witness and the negative fifth score decreases from the first to the middle. The fifth vertical center component is asymptotic to $2/t$ and its horizontal components are bounded. Thus $v$ increases strictly on both steps and $\Delta w=(2+o(1))\Delta v$.

Write $(X,Y,Z)$ for the translated lower endpoint of 3 minus the lower endpoint of 4. Then $X=x+O(p^6)$, $Z=z+O(p^6)$. The contrast of $-3$ against $-4$ is
\[
               -Xu-Y-Zv-\alpha t\max(w,0).
\]
Its signs are $-,+,-$. On the first step the last term is nonincreasing and on the second its absolute secant is $O(t)$. Hence
\[
             -O(t+|x|)\le z\le O(p^6+|x|).
\]
This estimate uses no lower bound on either step length.

More explicitly, on a small fixed neighborhood the two finite scores have $u$-slopes at most $-1/2$ and $v$-Lipschitz constants at most some $C$. Comparing at fixed $v$ first, the opposite qualification changes exclude $|\Delta u|>2C|\Delta v|$ in either direction. This holds across a change of active endpoint by taking minima. In each fifth score the vertical center term then dominates all remaining increments, bounded by $O(|\Delta v|)$, so the secants used here remain uniform even for coalescing witnesses.

\paragraph{Estimates at the untranslated projections.}
Put $D=\|H\|$. Denote the closest point before translation by $P_i$ and its squared norm by $d_i^0$. The entries below are leading terms, uniform in $\alpha\in[0,1]$. The last column bounds $d_i^0-1$.
\[
\begin{array}{c|ccc|c}
 i&P_{i,l}&P_{i,s}&P_{i,3}&d_i^0-1\\ \hline
 1&3p^4/4&1&-3p^4/4&O(p^{11})\\
 16&1&13p^3/16&13p^3/16&O(p^7)\\
 17&1&-3p^3/16&-3p^3/16&O(p^7)\\
 18&-9p^8/4&1&3p^8/4&O(p^{11})\\
 31&p^3&1&-p^3&O(p^{10})
\end{array}
\]
These follow from the triangle tests of \hyperref[app:I]{Appendix I} at zero shift.

\paragraph{An explicit check at zero shift.}
For $0<p\le 1/1024$ and $0\le\alpha\le1$, the absolute errors in the last column are bounded by the displayed powers times $1,1,1,4,1$, respectively. For faces 5 and 22 the bound is $p^{11}$ each. Here is a rational certificate, implemented in \texttt{audit/uniform\_rc3.py}. Multiply endpoints by $k=p^3(1-3p)(4-15p)>0$. For each indicated triangle take the cross product $N$ of its edge vectors, $q=N\cdot X$ at its first vertex and $Q=N\cdot N$. The squared distance is $q^2/(Qk^2)$. For the barycentric numerators, supporting slacks $q(N\cdot Y-q)$ at the other endpoints and denominators, remove the lowest power $p^m$. The constant term $b$ is positive and the sum of the absolute remaining coefficients weighted by $1024^{-(i-m)}$ for original power $i$ is less than $b/4$. For $Qk^2$ use this lower bound $3b/4$ after removal. In $q^2-Qk^2$ remove $p^{m+j}$ with the same denominator order $m$ and the stated error exponent $j$, then sum absolute coefficients with the corresponding weights. Division by $3b/4$ gives the bounds above. This interval certifies the reference projections only.

\paragraph{Transport and pullback.} On faces 1 and 17 transport the old minimizing combination. The weight of segment 3 tends to $1/2$. Using $d_i>d_5$ and expanding the transported norm gives
\[
 -x\le O(p^7+p^3D+D^2),\qquad
 y\le O(p^{11}+p^4D+D^2).
\]
For faces 16, 18, 31 use the moved minimizing weights instead. Their total weight on 3 tends to $1/2$ by horizontal cancellation as in \hyperref[app:I]{Appendix I}: the fifth weight is $O(t)$, the remaining horizontal vectors average to a unit vector, and the limiting squared distance is one by continuity under translation. Pulling back gives a point in the original hull with product against $P_i$ at least $d_i^0$. Hence
\[
     d_i\ge d_i^0+2\omega_i\epsilon_i P_i\cdot H,
\]
by the tangent inequality for squared norm, with moved weight $\omega_i$ and sign $\epsilon_i$ of label 3.

Using $d_i<d_{22}$ gives, respectively,
\[
\begin{aligned}
 x&\le O(p^7+p^3D),\\
 -y&\le O(p^{11}+p^8D),\\
 (1+o(1))p^3z&\le (1+o(1))y+O(p^{10}+p^3|x|).
\end{aligned}
\]
In particular $|x|+|y|\le C(p^7+p^3D+D^2)$. The return comparison gives $|z|\le C'(t+|x|)$. Hence $D\le C''(t+p^3D+D^2)$. Since $D=o(1)$ was established before using the projections, the last two terms together contribute at most $D/2$ eventually. Thus $D=O(t)$, then $|x|+|y|=O(p^6)$ and $z\le O(p^6)$. The possible large negative displacement requires a different test.

\paragraph{Transferring row weight.}
Let $z=-h<0$, $r=\min(h,t)$, and write the old closest point on face 1 as
\[
 P_1=\lambda U_1+\mu U_2-\nu L_3
\]
using upper row endpoints and the lower endpoint of 3. Here $\lambda,\nu\to1/2$. The difference $U_1-U_2$ has horizontal components $O(p^6)$ and vertical component $s\sim2t$. Transfer $\nu r/s$ of the weight from row 1 to row 2. This is feasible since it is at most $1/4+o(1)$. On the moved segment use the point at vertical height $h-r$ above its lower endpoint, feasible since $h=O(t)$. The candidate on the signed face is $P_1+E$ with
\[
 E=-\nu H+\frac{\nu r}{s}(U_2-U_1)
           -\nu(h-r)(t/4,0,1).
\]
The three vertical contributions are $\nu h,-\nu r,-\nu(h-r)$ and sum to zero. The transferred weight is bounded and the horizontal slide has magnitude $O(th)=O(p^6)$. Hence $E=O(p^6)$. Since $P_1$ is perpendicular to the row difference,
\[
 P_1\cdot E=\nu\big[-P_{1,l}(x+t(h-r)/4)-P_{1,s}y+P_{1,3}r\big].
\]
The horizontal slide contributes a nonpositive term. The vertical term is strictly negative for $r>0$.

\paragraph{Closing the estimates.}
Since $\|P_1+E\|^2\ge d_1>d_5$, comparison with $d_1^0$ yields
\[
 p^4r\le O(p^{11}+p^4|x|+(-y)_++p^{12}).
\]
Here $(-y)_+=O(p^{11})$ from face 18 and $D=O(t)$. Thus $r=O(p^6)=o(t)$, so $h=r$ eventually. Together with the positive bound this gives $D=O(p^6)$.

Reapply the projection inequalities to obtain $x=O(p^7)$ and $y\le O(p^{10})$. The face 31 estimate now yields $z\le O(p^7)$, and the row transfer inequality with the improved $x$ gives $(-z)_+=O(p^7)$. Therefore $D=O(p^7)$, and the two bounds on $y$ give $y=O(p^{11})$. This proves the claim. \hyperref[app:I]{Appendix I} supplies an example attaining the bound through second order.

\paragraph{Reproduction and scope.}
Run \texttt{python3 audit/replay33.py} with assertions and SymPy. The projection check computes the three coordinates and three weights on each reference triangle, the row difference, the orthogonality identity and five alternative supports. A separate rational stress test uses $1/p=64,256,1024$ and $\alpha=2/5,1/2,3/5$. To each \hyperref[app:I]{Appendix I} translation it adds the nonzero signed grid offsets with multipliers in $\{-1,0,1\}^3$ and coordinate scales $(p^3,p^4,p^2)$ or $(p^6,p^{10},p^6)$. Among the 468 shifted cases, 423 had multiple optima, 27 had a unique ten-face optimum and 18 a unique eight-face optimum. The nine controls gave six unique ten-face and three unique twelve-face optima.

These tests supplement the rate proof. The result keeps four segments fixed and specifies $J$. It does not classify other twelve-face supports or simultaneous movements of several segments.

\clearpage
\section*{Reproducibility and disclosures}\addcontentsline{toc}{section}{Reproducibility and disclosures}
For the Hexagon source ZIP, first change into the outer \texttt{anc/} directory next to \texttt{main.tex}. Run \texttt{python3 restore.py} there to unpack the three JSON files and verify the checksums. This directory is the verification root. For the main and supplementary Python checks, run \texttt{python3 verify.py} in the verification root. The driver makes temporary copies. The option \texttt{--logs DIR} preserves the output of each group. The file \texttt{README.md} lists the groups and dependencies. As a separate check on Section 2, \texttt{python3 audit/threshold\_rc2.py} tests every retained subset of the sixteen sign classes on four labels in dimension three. Exactly 24991 subsets contain a detecting cycle. The other 40545 admit cancellation by a cochain. This checks the finite alternative only.

For individual checks, change from the verification root to \texttt{anc/} and run \texttt{python3 replay.py} in a writable working copy. Use standard Python with assertions enabled. The main driver uses Python 3.12 and the standard library. The driver first restores the bundled CSV files from \texttt{tables.json}. To extract them alone run \texttt{python3 replay.py --tables-only}. Several scripts regenerate tables. The names of the smaller scripts cited throughout the paper refer to this same directory. For Section 27 run \texttt{python3 replay19.py}. For Section 28 also run \texttt{python3 check\_r01.py} and \texttt{python3 check\_r04.py} separately. The latter uses SymPy 1.14.0. For Section 29 run \texttt{python3 check\_r05.py} and \texttt{python3 audit\_r05.py} after table restoration. Appendix checks are listed in Section 29. For Section 30 run \texttt{check\_r07.py} with SymPy and \texttt{audit\_r07.py} for sample projections. For Section 31 run \texttt{check\_r08.py} and \texttt{audit\_r08.py}.

The full driver includes the elementary tests of Sections 3--5, the classification and realization checks, and the later support and lift enumerations. The file \texttt{representatives.log} contains integer triples giving size, mask and orbit cardinality. The Python checks of orbit coverage do not require the optional C++ cross-check mentioned in \hyperref[sec:16]{Section 16}. That independent implementation is outside the TeX submission. Agreement of the programs checks the stated finite computations. It does not formally verify the reductions to finite tests or the limiting arguments.

\paragraph{Use of artificial intelligence.}
OpenAI's ChatGPT was used extensively to develop the arguments, produce the manuscript, write verification programs and examine the resulting computations. The computational checks are not independent human peer review.

\clearpage\phantomsection
\end{document}